\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,xcolor,array,siunitx,microtype}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=7pt]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{ink2}{HTML}{5C5C5C}
\definecolor{hair}{HTML}{CFCFCF}
\definecolor{cblue}{HTML}{257DE0}
\definecolor{corange}{HTML}{F47230}
\definecolor{caqua}{HTML}{00A383}
\definecolor{cgold}{HTML}{B07A00}
\usepackage[colorlinks=true,linkcolor=cblue!65!black,citecolor=cblue!65!black,urlcolor=cblue!65!black]{hyperref}
\makeatletter
\renewcommand*\l@section[2]{\ifnum\c@tocdepth>\z@\addpenalty{-\@highpenalty}\addvspace{1.4em}%
  \setlength\@tempdima{1.8em}\begingroup\bfseries\parindent\z@\hyphenpenalty\@M\rightskip\@pnumwidth plus 5em\parfillskip-\@pnumwidth
  \leavevmode\advance\leftskip\@tempdima\hskip-\leftskip#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\renewcommand*\l@subsection[2]{\ifnum\c@tocdepth>\@ne\begingroup\setlength\@tempdima{2.3em}%
  \parindent\z@\leftskip1.8em\hyphenpenalty\@M\rightskip2.2em plus 5em\parfillskip-2.2em\relax
  \leavevmode\advance\leftskip\@tempdima\hskip-\@tempdima\relax#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\makeatother
\tikzset{
  >={Stealth[length=4.5pt,width=3.6pt]},
  axis/.style={ink2,line width=0.5pt,->},
  guide/.style={hair,line width=0.5pt},
  curve/.style={line width=1.1pt,line cap=round},
  lab/.style={font=\footnotesize,text=ink,inner sep=1.5pt},
  note/.style={font=\footnotesize,text=ink2,inner sep=1.5pt},
  dot/.style={circle,fill=#1,draw=white,line width=0.5pt,inner sep=1.5pt},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cN}{\mathcal{N}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Bc}{\overline{B}}
\newcommand{\Q}{\mathsf{Q}}
\newcommand{\Bf}{\mathsf{B}}
\newcounter{algoline}

\newcommand{\prox}{\operatorname{prox}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\Dg}{D_{\mathrm{good}}}
\newcommand{\zs}{z_{*}}
\newtheorem{example}[theorem]{Example}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{thmi}{Theorem}

\providecommand{\dT}{\delta_{\mathrm T}}

\hypersetup{pdftitle={Interior-Point Methods with Predictions},pdfauthor={Xiaoyu Li}}

\title{Interior-Point Methods with Predictions}
\author{Xiaoyu Li\thanks{xiaoyulics@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Interior-point methods are often run on a sequence of related problems, where the previous solution predicts the next central point. We ask how many factorizations of the constraint system and how many calls (products with the resulting projection) are needed to reach a central point from a prediction, as a function of the prediction's error. The barrier distance is a poor measure of this error: after a change of costs it is of order $1/\tau$ even when only a few coordinates switch between basic and nonbasic. We measure the error instead by the number $k$ of badly predicted coordinates and the barrier distance $D_{\rm good}$ on the others, and put $K=1+k+D_{\rm good}$. With one factorization, $O(K)$ calls suffice when the bad coordinates are known. For linear programs with unique, strictly complementary optima, an exchange of primal and dual coordinates reaches the new centre from the exact old centre with $O(1+\ln(1+k))$ calls, without locating the switches, when a bound $\hat\kappa$ on the condition number of both optimal bases is supplied and $\tau$ lies in the terminal phase $\tau\le\mu^2/(32\Lambda\sqrt n)$ of the path, where $\mu$ and $\Lambda$ are condition parameters of the two optima; the constant is polynomial in $\hat\kappa$. For ill-conditioned bases, one hidden exchange can cost $\Omega(n/\ln^2n)$ deterministic calls. For arbitrary errors in linear and semidefinite programs we prove an $O(w^2(1+\ln K))$ bound, where $w$ is the largest ratio between true and predicted coordinates; for a public box of width $\beta$ it gives $O(\beta\ln n)$. For deterministic algorithms with semidefinite projection access and at most $q$ frames, this box bound is optimal up to a constant factor when $n$ is sufficiently large and $64\le\beta\le n^{1/(4q)}$.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
{\linespread{1.3}\selectfont\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

Linear and semidefinite programs are rarely solved once. A planner re-solves a transport problem every morning after the costs change. A branch-and-bound code solves thousands of relaxations that differ by one bound. A controller solves the same quadratic program at every time step with a shifted horizon. In each case the solver has a \emph{prediction}: the answer to yesterday's problem, the parent node's solution, the previous step's trajectory. This paper asks a simple question. \emph{How much does an interior-point method gain from a prediction, as a function of how wrong the prediction is?}

\subsection{The problem}\label{sec:problem}

\paragraph{Programs and the central path.}
A linear program in standard form is
\[
 \min\ \ip cx\quad\text{subject to}\quad Ax=b,\ x\ge0,
\]
with $A\in\R^{m\times n}$ of full row rank. Interior-point methods replace the constraint $x\ge0$ by the logarithmic barrier $\phi(x)=-\sum_i\ln x_i$ and follow the \emph{central path}: for a parameter $\tau>0$, the \emph{centre} $x_\tau$ is the unique minimizer of $\ip cx/\tau+\phi(x)$ over $\{x>0: Ax=b\}$. As $\tau\to0$ the centre tends to an optimal solution; a point close to $x_\tau$ with $\tau=\eps/(2n)$ is an $\eps$-optimal solution (Section~\ref{sec:core}). A semidefinite program has the same form with $x$ a symmetric matrix, $x\succeq0$, and $\phi(x)=-\ln\det x$. All results extend to programs over a cone with a self-concordant barrier where we say so.

\paragraph{Closeness.}
We measure distance by the symmetric Bregman distance of the barrier,
\[
 D(x,y)=\ip{\nabla\phi(x)-\nabla\phi(y)}{x-y},\qquad\text{so that}\qquad
 D(x,y)=\sum_i\Big(\frac{x_i}{y_i}+\frac{y_i}{x_i}-2\Big)\ \text{ for linear programs.}
\]
It is invariant under scaling of the coordinates and suited to Newton's method: a point with $D(x,x_\tau)\le1/100$ lies within local distance $0.11$ of $x_\tau$ in the norm of the barrier Hessian (Lemma~\ref{lem:sc}), well inside the region where Newton's method on the centring problem converges quadratically. We call such a point a \emph{near point}.

\paragraph{The problem.}
\begin{center}
\fbox{\parbox{0.93\linewidth}{\emph{Centring from a prediction.} Given the data $(A,b,c)$, a parameter $\tau>0$, and a \emph{prediction} $d>0$ of the centre $x_\tau$, compute a near point of $x_\tau$, together with a certificate that it is one. Minimize the number of factorizations and calls, as a function of the error of $d$.}}
\end{center}
The prediction need not satisfy $Ad=b$. In the motivating example it is the centre of yesterday's program at the same parameter; in branch-and-bound it is the parent's centre; in model predictive control it is the previous trajectory, shifted.

\paragraph{Cost model.}
A classical interior-point method factors the matrix $A\diag(x)^2A^\top$ at the current iterate $x$ at every Newton step; this factorization dominates the running time. We count two resources separately. A \emph{factorization} fixes a positive diagonal scaling $d$, the \emph{frame}, and prepares the orthogonal projection $\Pi$ onto the scaled tangent space $\diag(d)^{-1}\cU$, where $\cU=\ker A$ (for semidefinite programs, the analogous congruence-scaled space). A \emph{call} applies $\Pi$ to one vector. With a stored factorization a call costs two triangular solves and products with $A$ and $A^\top$, far less than a new factorization; one can spend more calls to save a factorization. Local work, such as coordinatewise barrier operations and the solution of small systems, is counted separately. In the lower bounds, an algorithm learns about the constraint space only through calls, and its local computation is unlimited.

\subsection{Background: why the barrier distance is the wrong error}

\paragraph{Why the question is not settled.}
The cost of an interior-point method is dominated by factorizations of the constraint system, one per Newton step in a classical implementation. Classical warm-start theory bounds the number of Newton steps after a perturbation of the data in terms of its size and a condition measure \cite{YW02,GG03,Freund96}, and practical warm starts give mixed results in wall-clock time \cite{JY08,EAV10,SAY13}. The theory of algorithms with predictions \cite{LV18,MV20} asks for a cost that degrades gracefully with the prediction error, and it has produced such bounds for matchings and flows from predicted duals \cite{DILMV21,CSVZ22,SO22}. We bring this question to interior-point methods: we count factorizations and calls as a function of the prediction error, and we prove lower bounds in the same terms.

\paragraph{The baseline.}
The frame method \cite{2701.long-steps-self-concordant-barriers} solves the centring problem with few factorizations. It factors once at a frame and then runs a fixed-point iteration whose steps each cost one call. Started from a prediction $d$, it reaches a near point with $O(\log\log E)$ factorizations of about $10E$ calls each, where $E=D(d,x_\tau)$. So the natural first answer to our question is: the cost is linear in the barrier distance of the prediction.

\paragraph{The barrier distance overstates the error.}
For the most common prediction, $E$ is huge although the prediction is good. After the cost vector of a linear program changes, a variable that enters the optimal basis grows by a factor of order $1/\tau$ at the centre, and a variable that leaves shrinks by the same factor. So $E$ is of order $1/\tau$ even when only a few coordinates moved. Figure~\ref{fig:profile} shows a typical case: seven of two hundred coordinates carry all but $3$ of $E\approx6312$, and their ratios reach about $3000$ upward and $1/2200$ downward. The remaining coordinates are predicted to within a factor of $2$.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\fill[hair!40] (0,-0.181) rectangle (12,0.181);
\draw[guide] (0,0) -- (12,0);
\foreach \y/\t in {-1.8/{-3},-1.2/{-2},-0.6/{-1},0.6/{1},1.2/{2},1.8/{3}} {\draw[guide] (-0.08,\y) -- (0,\y); \node[note,anchor=east] at (-0.1,\y) {$\t$};}
\draw[axis,-] (0,-2.15) -- (0,2.25);
\draw[corange,line width=2.2pt] (0.15,0) -- (0.15,2.085);
\draw[cblue,line width=2.2pt] (0.45,0) -- (0.45,-2.010);
\draw[corange,line width=2.2pt] (0.75,0) -- (0.75,1.779);
\draw[cblue,line width=2.2pt] (1.05,0) -- (1.05,-1.319);
\draw[cblue,line width=2.2pt] (1.35,0) -- (1.35,-0.509);
\draw[cblue,line width=2.2pt] (1.65,0) -- (1.65,-0.296);
\draw[corange,line width=2.2pt] (1.95,0) -- (1.95,0.199);
\draw[ink2,line width=2.2pt] (2.25,0) -- (2.25,0.164);
\draw[ink2,line width=2.2pt] (2.55,0) -- (2.55,0.159);
\draw[ink2,line width=2.2pt] (2.85,0) -- (2.85,-0.148);
\draw[ink2,line width=2.2pt] (3.15,0) -- (3.15,0.128);
\draw[ink2,line width=2.2pt] (3.45,0) -- (3.45,-0.093);
\draw[ink2,line width=2.2pt] (3.75,0) -- (3.75,0.092);
\draw[ink2,line width=2.2pt] (4.05,0) -- (4.05,-0.082);
\draw[ink2,line width=2.2pt] (4.35,0) -- (4.35,0.071);
\draw[ink2,line width=2.2pt] (4.65,0) -- (4.65,0.065);
\draw[ink2,line width=2.2pt] (4.95,0) -- (4.95,-0.064);
\draw[ink2,line width=2.2pt] (5.25,0) -- (5.25,0.063);
\draw[ink2,line width=2.2pt] (5.55,0) -- (5.55,0.062);
\draw[ink2,line width=2.2pt] (5.85,0) -- (5.85,-0.060);
\draw[ink2,line width=2.2pt] (6.15,0) -- (6.15,0.060);
\draw[ink2,line width=2.2pt] (6.45,0) -- (6.45,-0.057);
\draw[ink2,line width=2.2pt] (6.75,0) -- (6.75,-0.056);
\draw[ink2,line width=2.2pt] (7.05,0) -- (7.05,0.054);
\draw[ink2,line width=2.2pt] (7.35,0) -- (7.35,0.049);
\draw[ink2,line width=2.2pt] (7.65,0) -- (7.65,0.048);
\draw[ink2,line width=2.2pt] (7.95,0) -- (7.95,-0.046);
\draw[ink2,line width=2.2pt] (8.25,0) -- (8.25,-0.045);
\draw[ink2,line width=2.2pt] (8.55,0) -- (8.55,-0.041);
\draw[ink2,line width=2.2pt] (8.85,0) -- (8.85,-0.039);
\draw[ink2,line width=2.2pt] (9.15,0) -- (9.15,-0.038);
\draw[ink2,line width=2.2pt] (9.45,0) -- (9.45,0.037);
\draw[ink2,line width=2.2pt] (9.75,0) -- (9.75,0.036);
\draw[ink2,line width=2.2pt] (10.05,0) -- (10.05,0.036);
\draw[ink2,line width=2.2pt] (10.35,0) -- (10.35,-0.032);
\draw[ink2,line width=2.2pt] (10.65,0) -- (10.65,0.029);
\draw[ink2,line width=2.2pt] (10.95,0) -- (10.95,0.029);
\draw[ink2,line width=2.2pt] (11.25,0) -- (11.25,-0.029);
\draw[ink2,line width=2.2pt] (11.55,0) -- (11.55,0.028);
\draw[ink2,line width=2.2pt] (11.85,0) -- (11.85,-0.028);
\node[lab,anchor=south west] at (0.35,2.0) {entering: $r_i\approx 3\cdot10^{3}$};
\node[lab,anchor=north west] at (0.7,-1.95) {leaving: $r_i\approx 4.5\cdot10^{-4}$};
\node[note,anchor=west] at (7.2,0.55) {$r_i\in[1/2,2]$ on the other $193$ coordinates};
\node[note,anchor=west] at (7.2,1.0) {$\Dg\approx 2.9$ there};
\node[note,rotate=90,anchor=south] at (-0.6,0) {$\log_{10} r_i$};
\node[note,anchor=north] at (6,-2.25) {coordinates sorted by their contribution $E_i=r_i+1/r_i-2$ (first $40$ of $200$)};
\end{tikzpicture}
\caption{The error of a warm start. A linear program with $n=200$ variables and $80$ equations is re-solved after a relative change of $10^{-3}$ in its cost vector; the prediction is the old centre at $\tau=2^{-20}$. Bars show $\log_{10}$ of the ratio $r_i$ of new to old central coordinates; orange bars grow, blue bars shrink, and the grey band is $[1/2,2]$. Seven coordinates carry $6309$ of the total distance $E=6312$.}\label{fig:profile}
\end{figure}

\paragraph{A finer error measure.}
For a prediction $d$, the target centre $x_*=x_\tau$ of a linear program, and any set $S$ of coordinates, the \emph{exceptional set}, put
\begin{gather*}
 r_i=\frac{x_{*,i}}{d_i},\qquad E_i=E(r_i),\qquad E(t)=t+\frac1t-2,\qquad
 w=\max_i\max\Big\{r_i,\frac1{r_i}\Big\},\\
 k=|S|,\qquad \Dg=\sum_{i\notin S}E_i,\qquad K=1+k+\Dg .
\end{gather*}
So $E=\sum_iE_i$. The exceptional set $S$ is used only to state bounds, and every bound holds for every choice of $S$; no algorithm is given it unless we say so. When $S=\{i: r_i\notin[1/2,2]\}$, the quantity $K$ is within absolute factors of $1+\sum_i\min\{1,(\ln r_i)^2\}$, since $E_i=2(\cosh\ln r_i-1)$. So $K$ counts a badly predicted coordinate once, however bad it is. In Figure~\ref{fig:profile}, $E\approx6312$ while $K\approx11$ and $w\approx3000$. The question becomes: \emph{can the cost depend on $K$ and $\ln w$ instead of $E$?}

\subsection{Results}\label{sec:brief}

The message of the paper fits in one sentence: \emph{what a prediction costs an interior-point method depends not on how wrong it is, but on how many coordinates are wrong, and on whether the algorithm can find them.} We state our three main results informally; the precise statements, with all hypotheses and constants, are in the body. Each algorithm uses one factorization, at the prediction, and returns a certified near point unless we say otherwise. All bounds are asymptotic.

\begin{thmi}[Knowing where suffices; informal version of Theorem~\ref{th:mainnew}]\label{inf:list}
If an algorithm is told which $k$ coordinates are badly predicted, it reaches a near point with $O(1+k+\Dg)$ calls, however wrong those coordinates are, even if the prediction is infeasible.
\end{thmi}

In Figure~\ref{fig:profile} this replaces a cost of order $E\approx6000$ by one of order $K\approx11$. For feasible predictions whose large errors are one-sided or well spread, the algorithm can also find the coordinates by itself at a similar cost (Section~\ref{sec:oneside}).

\begin{thmi}[Warm starts; informal version of Theorem~\ref{th:lead}]\label{inf:warm}
Re-solve a linear program after its costs change, with the exact old centre as prediction. Assume that both programs have unique, strictly complementary optima, and let $k$ be the number of variables that switch between basic and nonbasic. Let $\kappa$ be the condition number of the two optimal bases, and call $\tau$ \emph{terminal} if $\tau\le\mu^2/(32\Lambda\sqrt n)$, where $\mu\ge1/\kappa$ bounds the positive optimal primal entries and reduced costs from below and $\Lambda\le\kappa$ bounds the two tableaux (Definition~\ref{def:warm}).
\begin{enumerate}
\item For terminal $\tau$ and a supplied number $\hat\kappa\ge\kappa$, $O(1+\ln(1+k))$ calls reach a near point of the new centre, without finding out which variables switched. For bounded $\hat\kappa$ this is optimal.
\item For terminal $\tau$ and nothing supplied, $O(\min\{n,\ K,\ 1+\ln K+\ln w\})$ calls give a certified near point, and $\Omega(\min\{k,\ln w\})$ calls are necessary for an algorithm that is correct on every input.
\item Without a condition bound, one hidden switch of two variables can cost $\Omega(n/\ln^2n)$ calls.
\end{enumerate}
\end{thmi}

The hidden constants in parts~1 and~2 are polynomial in $\hat\kappa$ and $\kappa$, of degree up to $25$, and the lower bounds are for deterministic algorithms in the projection model. The terminal phase is the last stretch of the path; our proofs use it to bound the initial distance to the target. Theorem~\ref{inf:warm} describes how the cost grows with $k$ for fixed condition, not a practical bound at moderate sizes. Figure~\ref{fig:ladder} summarizes the three regimes.

\begin{figure}[t]
\centering
\begin{tikzpicture}[box/.style={draw=#1,line width=0.8pt,rounded corners=3pt,fill=#1!7,minimum width=4.6cm,minimum height=1.55cm,align=center,font=\small}]
\node[box=caqua] (a) at (0,0) {\textbf{told which coordinates}\\[2pt] $O(1+k+\Dg)$ calls\\[1pt] {\footnotesize\color{ink2} any ratios, no condition}};
\node[box=cblue] (b) at (5.1,0) {\textbf{well conditioned, not told}\\[2pt] $O(1+\ln(1+k))$ calls\\[1pt] {\footnotesize\color{ink2} bound $\hat\kappa\ge\kappa$ given, terminal $\tau$}};
\node[box=corange] (c) at (10.2,0) {\textbf{no condition, not told}\\[2pt] $\Omega(n/\ln^2 n)$ calls\\[1pt] {\footnotesize\color{ink2} already for $k=2$}};
\draw[axis] (-2.3,-1.25) -- (12.5,-1.25);
\node[note,anchor=north] at (5.1,-1.3) {less information about where the prediction is wrong};
\end{tikzpicture}
\caption{The cost of correcting $k$ badly predicted coordinates of a warm start, with one factorization, as a function of what the algorithm knows. Being correct on every input without a condition bound costs $\Omega(\min\{k,\ln w\})$ calls even when the algorithm is told the switches.}\label{fig:ladder}
\end{figure}

\begin{thmi}[Any error; informal version of Theorem~\ref{th:headline}]\label{inf:spectral}
For linear and semidefinite programs and an arbitrary prediction, $O(w^2(1+\ln K))$ calls suffice, for every exceptional set $S$ of coordinates or eigenvalues. For a public box of width $\beta$ around the target this is $O(\beta\ln n)$. For deterministic algorithms with semidefinite projection access that use at most $q$ frames, the box bound is optimal up to a constant factor when $n$ is sufficiently large and $64\le\beta\le n^{1/(4q)}$.
\end{thmi}

\begin{figure}[t]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.46\linewidth}p{.27\linewidth}p{.19\linewidth}@{}}
\toprule
\textbf{Information} & \textbf{Calls} & \textbf{Result}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Upper bounds, one factorization}}\\
List of exceptional coordinates & $O(K)$ & Thm.~\ref{th:finish}\\
Warm start, terminal $\tau$, bound $\hat\kappa\ge\kappa$, uncertified & $O_{\hat\kappa}(1+\ln(1+k))$ & Thm.~\ref{th:logwarm}\\
Warm start, terminal $\tau$, nothing supplied & $O_\kappa(\min\{n,K,1+\ln K+\ln w\})$ & Thm.~\ref{th:logwarm}\\
Feasible prediction, dual ratios $\le C$ & $O(K+kC^2)$ & Cor.~\ref{th:dual}\\
Feasible prediction, restricted projection & $O(K/\chi^2)$ & Thm.~\ref{th:pursuit}\\
Spectral error, LP or SDP & $O(w^2[1+\ln K])$ & Thm.~\ref{g:spectral}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Lower bounds, deterministic, linear programs, original projection}}\\
Switches known, balanced & $\Omega(k)$ & Thm.~\ref{th:swaplower}\\
Supplied uniform condition bound & $\Omega(\ln k)$ & Thm.~\ref{th:swaplower}\\
Correct on all inputs, exact tail & $\Omega(\min\{k,\ln w\})$ & Thm.~\ref{th:certlower}\\
One hidden exchange, no condition & $\Omega(n/\ln^2n)$ & Thm.~\ref{th:super}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Lower bound, deterministic, semidefinite projection model}}\\
Public box, $64\le\beta\le n^{1/(4q)}$, $q$ frames, $n$ large & $\Omega(\beta\ln n)$ & Thm.~\ref{l:adaptive}\\
\bottomrule
\end{tabular}
\caption{The main bounds. The warm-start rows assume unique, strictly complementary optima, the exact old centre as prediction, and terminal $\tau\le\mu^2/(32\Lambda\sqrt n)$ (Definition~\ref{def:warm}). $O_\kappa$ and $O_{\hat\kappa}$ hide factors of the form $\kappa^{a}(1+\ln\kappa)^{c}$ with $a\le25$ and $c\le3$; the other constants are absolute. $C$ bounds the dual ratios $1/r_i$, $\chi$ is a restricted singular value of $\Pi$ (Section~\ref{sec:oneside}), and $q$ is the number of frames.}\label{fig:map}
\end{figure}

\paragraph{Further results.}
Section~\ref{sec:restarts} shows that the simplest adaptive rule, restarting the fixed-point iteration and re-factoring at its output, can amplify errors: on a one-row linear program with an exact old centre it needs $\Omega(2^{k-1}\ln w/\ln T)$ frames of $T$ iterations, for fixed $k$ and $T$ and all sufficiently large $w$; it works when the exceptional directions split invariantly. Section~\ref{sec:applications} treats new cuts through the old centre, where $k$ cuts through the exact old centre leave the new distance exactly $k$, and shallow cuts change this bound continuously; branching bounds, shifted horizons, semidefinite cost paths, a safeguard that never costs more than twice a prediction-free method, and the selection of predictions from data.

\subsection{Technique overview}\label{sec:techniques}

Every algorithm in this paper builds one frame, at the prediction, and the algorithms differ only in what they do between calls. This subsection describes the common engine and the obstacle it meets on warm starts. It then describes the four ideas that remove the obstacle: elimination, detection, an exchange of primal and dual coordinates, and clipping. It ends with the ideas behind the lower bounds. Figure~\ref{fig:techniques} shows how the pieces fit together. We describe linear programs; the semidefinite case replaces coordinates by eigenvalues.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
 tb/.style={draw=#1,line width=0.7pt,rounded corners=3pt,fill=#1!7,minimum width=3.1cm,minimum height=0.95cm,align=center,font=\footnotesize,inner sep=3pt},
 ar/.style={-{Latex[length=1.8mm]},ink2,line width=0.6pt},
 lb/.style={ar,dashed}]
\node[tb=ink2,minimum height=4.95cm] (eng) at (0,-0.675) {\textbf{engine}\\[3pt] one frame at $d$\\ energy identity\\ Halpern rate\\ local-norm test\\[3pt] {\color{ink2}Section~\ref{sec:core}}};
\node[tb=caqua] (elim) at (4.1,1.35) {\textbf{elimination}\\ solve the list exactly\\ {\color{ink2}Section~\ref{sec:support}}};
\node[tb=caqua] (det) at (4.1,0) {\textbf{detection}\\ repair a dual estimate\\ {\color{ink2}Section~\ref{sec:oneside}}};
\node[tb=cblue] (ex) at (4.1,-1.35) {\textbf{exchange}\\ primal $\leftrightarrow$ dual on $B$\\ {\color{ink2}Section~\ref{sec:exchange}}};
\node[tb=corange] (clip) at (4.1,-2.7) {\textbf{clipping}\\ spectral box in $z$\\ {\color{ink2}Section~\ref{sec:single}}};
\node[tb=caqua] (cap) at (8.2,0.7) {\textbf{capped trial}\\ any list, any budget\\ {\color{ink2}Theorem~\ref{th:finish}}};
\node[tb=cblue] (piv) at (8.2,-1.35) {\textbf{pivot}\\ contraction, in the proof\\ {\color{ink2}Lemma~\ref{lem:excontract}}};
\node[tb=ink2] (adv) at (8.2,-3.55) {\textbf{adversary chains}\\ lower bounds\\ {\color{ink2}Sections~\ref{sec:lplower} and~\ref{sec:lower}}};
\node[tb=caqua,minimum width=2.6cm] (ta) at (12.3,1.35) {\textbf{Theorem~\ref{inf:list}}\\ $O(K)$};
\node[tb=cblue,minimum width=2.6cm] (tB) at (12.3,-0.6) {\textbf{Theorem~\ref{inf:warm}}\\ $O_\kappa(K)$,\ $O(\ln k)$};
\node[tb=corange,minimum width=2.6cm] (tc) at (12.3,-2.7) {\textbf{Theorem~\ref{inf:spectral}}\\ $O(w^2(1+\ln K))$};
\foreach \n in {elim,det,ex,clip} \draw[ar] (eng.east|-\n) -- (\n.west);
\draw[ar] (elim.east) -- (cap.west);
\draw[ar] (det.east) -- (cap.west);
\draw[ar] (ex.east) -- (cap.west);
\draw[ar] (ex.east) -- (piv.west);
\draw[ar] (cap.east) -- (ta.west);
\draw[ar] (cap.east) -- (tB.west);
\draw[ar] (piv.east) -- (tB.west);
\draw[ar] (clip.east) -- (tc.west);
\draw[lb] (adv.north east) -- (tB.south west);
\draw[lb] (adv.east) -- (tc.south);
\end{tikzpicture}
\caption{How the techniques combine. An arrow points from a tool to the tools and results that use it; dashed arrows give the matching lower bounds. Every algorithm uses one factorization, and every return passes the same test.}\label{fig:techniques}
\end{figure}

\paragraph{The engine: a fixed-point map with an energy identity.}
In the frame at $d$ we rescale so that the prediction becomes the all-ones vector: $\xi=x/d$ and $\sigma=d\odot s/\tau$, with entrywise products and quotients. In these coordinates the target is $\xi_*=r$ and $\sigma_*=1/r$, and the affine constraints on the primal point $x$ and the slack $s$ become one linear relation
\[
 \xi-\sigma=\Gamma(\xi+\sigma)+h,\qquad \Gamma=2\Pi-I,
\]
with an offset $h$ that costs two calls. The matrix $\Gamma$ is a reflection, and one product with it is one call. The frame method of \cite{2701.long-steps-self-concordant-barriers} tracks the single variable $z=\xi-\sigma$, the \emph{Minty variable}. Each $z$ determines a unique pair on the curve $\xi\odot\sigma=\one$, namely $\xi=\frac12(z+\sqrt{z^2+4})$ and $\sigma=1/\xi$ coordinatewise, and the map $F(z)=\xi+\sigma$ returns its sum. The target $z_*=r-1/r$ is the unique fixed point of $N=\Gamma F+h$. The map $N$ is nonexpansive and satisfies an energy identity: at every $z$,
\[
 4D(z)\le\norm{z-z_*}^2-\norm{N(z)-z_*}^2,
\]
where $D(z)$ is the distance $D_\tau$ of the primal point given by $\xi(z)$. So whenever a step makes little progress toward $z_*$, the current point is already close to the centre. The Halpern iteration $y_{t+1}=(y_0+(t+1)N(y_t))/(t+2)$ turns this into a rate: after $t$ calls, $D\le R^2/(4(t+1))$, where $R=\norm{z_0-z_*}$ is the initial radius (Lemma~\ref{lem:core}).

\paragraph{A test that makes guessing safe.}
No algorithm in this paper knows the error of its prediction. The algorithms guess parameters on a doubling schedule (a budget, a step size, a condition bound, a width) and stop only when a test certifies a near point. The test (Lemma~\ref{lem:cert}) measures the residual $z-N(z)$ in the primal and the dual local norms of the barrier at the candidate; a value $\rho\le1/11$ implies $D\le1/100$. An unweighted residual cannot serve as a test: in one dimension a point at distance $D=1/2$ can have residual $1/M$ for any $M$. With a sound test, a wrong guess costs only the calls spent on it, and the analysis only has to show that a correct guess passes. We design every subroutine so that its cost stays bounded when its guess is wrong; the capped trial below is the main instance.

\paragraph{The obstacle: one bad coordinate fills the radius.}
At the prediction $z_0=0$, so the squared radius is
\[
 R^2=\sum_i\Big(r_i-\frac1{r_i}\Big)^2=\sum_iE_i(E_i+4).
\]
A coordinate with ratio $w$ contributes about $w^2$, and on a warm start $w$ is of order $1/\tau$. So the Halpern bound is useless for a warm start, although most coordinates are accurate. Every upper bound in this paper keeps the few large coordinates out of the radius. If the algorithm knows where they are, it solves them exactly (elimination). If it does not, it finds them (detection), or it changes variables so that they are no longer large (the exchange), or it uses a contraction whose rate depends only on $w^2$ and pays only a logarithm for the radius (clipping).

\paragraph{Elimination of a known list.}
Let $\cL$ be a list of coordinates. We iterate only on the other coordinates, the \emph{trusted} ones, and solve the listed coordinates exactly inside every step. For a trusted input $p$, the listed part $u$ of the Minty variable must satisfy
\[
 u=\Gamma_{\cL\cL}F(u)+\omega(p),
\]
a nonlinear system of $|\cL|$ equations whose data are the $|\cL|\times|\cL|$ block $\Gamma_{\cL\cL}$ and a vector $\omega(p)$ obtained with one call. Its solution $u(p)$ is unique. Substituting it gives a reduced map $\Psi$ on the trusted coordinates. This map is nonexpansive, has the trusted part of $z_*$ as its fixed point, and satisfies the same energy inequality as $N$ (Lemma~\ref{lem:s:inner}). Its radius involves only trusted coordinates, $R_{\cL^c}\le2(\Dg+\sqrt{\Dg})$, however large the listed ratios are. The columns $\Gamma_{:,\cL}$ cost $|\cL|$ calls once. The correction they carry is not a low-rank update of $N$, since its coefficients depend nonlinearly on the input. We solve the small system by an ellipsoid method in phases with doubling box sizes. The method needs no bound on the root, and the size of the root enters its work only through a logarithm (Lemma~\ref{lem:s:ell}). For one listed coordinate the root has a closed form.

\paragraph{From an approximate list to a certified point: the capped trial.}
Detectors produce lists that are too long and still miss some error. The finishing procedure of Theorem~\ref{th:finish} accepts any list $\cL_0$ and pays $O(1+|\cL_0|+\Dg)$ calls, where $\Dg$ is now the error outside the list. It extends the list by screening. A short run of the reduced iteration approximates every trusted ratio, except on a set of small total error, so the coordinates whose computed ratio lies outside $[1/2,2]$ carry all but a small part of the remaining error. More precisely, the error on unlisted coordinates with ratio outside $[1/4,4]$ squares and shrinks from one batch to the next, $\hat D_{j+1}=\hat D_j^2/(16\Delta_j)$ with $\Delta_j=\Delta2^{-j}$. It falls below $2\sqrt\Delta$ after $O(1+\ln(1+\ln\Delta))$ batches of total length $O(\Delta)$. Given a budget $\Delta$, the batch lengths are fixed in advance, and the procedure stops without output if it would add more than $1000\Delta$ columns or if its final stage fails the test. This \emph{capped trial} costs $O(|\cL_0|+\Delta)$ calls whether or not $\Delta\ge\Dg$, and it returns a certified point when $\Delta\ge\Dg$. Doubling $\Delta$ proves Theorem~\ref{inf:list}. Since the cost of a trial does not depend on the quality of its input, a detector may pass it any list at any budget and keep its own cost linear.

\paragraph{Detection for feasible predictions.}
When the prediction satisfies the equations, the vector $\Pi(\sigma_*-\one)$ is known after one call, so the algorithm can fit the dual errors. A coordinate with a huge primal ratio $r_i$ has a dual ratio $1/r_i$ near zero, and a fit of the large dual errors misses it. We therefore first compute a signed estimate $y$ of $\sigma_*$ on the affine dual space, and then repair it. The repair minimizes the distance to $y$ over the affine dual space, with nonnegativity and a squared hinge penalty on the coordinates flagged so far; it flags the new entries below $1/4$ and repeats. The error of the repaired estimate lies in the normal space, so it is orthogonal to the primal displacement $r-\one$. This orthogonality forces most of the remaining large primal ratios to appear as small entries (Lemma~\ref{th:repair}). The output is a list of length $O(K_y)$ with missed error $O(K_y)$, where $K_y=K+\norm{y-\sigma_*}^2$, and the capped trial finishes. Two ways to obtain $y$ give the bounds $O(K+kC^2)$ when the dual ratios are at most $C$, and $O(K/\chi^2)$ by greedy column selection when sparse vectors stay away from the normal space (Section~\ref{sec:oneside}).

\paragraph{The exchange: both directions of a switch on one side.}
A warm start has errors of both signs. A variable that enters the basis is too small in the prediction, by a factor of order $1/\tau$, and a variable that leaves is too large by the same factor. A detector that sees large primal ratios misses small ones, and the dual detector misses the opposite kind. Applying a one-sided bound once in each direction also fails: on a simplex in two variables, the dual bound charges order $w^2$ (Section~\ref{sec:directfail}). Our device exchanges the roles of the primal and dual variables on the old basic coordinates $B=\{i:d_i>\sqrt\tau\}$, a set read off the prediction. Put
\[
 Y=\tau(\sigma_B,\xi_{\bar B}),\qquad V=(\xi_B,\sigma_{\bar B}),\qquad\text{so that}\qquad Y_*\odot V_*=\tau\one .
\]
A leaving variable has a large $\sigma_B$, and an entering variable has a large $\xi_{\bar B}$. In both cases $Y_*$ is large and $V_*$ is small. The affine relation becomes an explicit parametrization of $Y$ and $V$ by $X=Y+\tau V=\tau(\xi+\sigma)$, through two matrices $J_Y$ and $J_V$ with
\[
 \ip{J_Yv}{J_Vv}=0,\qquad \norm{J_Yv}^2+\tau^2\norm{J_Vv}^2=\norm v^2\qquad\text{for all }v,
\]
because $\diag(-I_B,I_{\bar B})\Gamma$ is orthogonal. On this parametrization we run an operator that moves the current pair $(Y,V)$ to the point $(u,p)$ of the curve $up=\tau$ with the same value of $Y-\eta V$, and corrects $X$ by the defect $\delta=Y-u$. One step costs two calls. The operator is nonexpansive when $\eta\max\{1,\norm{J_V}\}\le1/2$, and its energy decrease contains the cross term $2\eta\tau D(p,V_*)$, a symmetric distance on the $V$ side (Lemma~\ref{lem:exchange}). A missed switch contributes at least a fixed amount to this cross term. So after a number of steps proportional to the squared radius, every switch is flagged.

The scaling by $\tau$ is what makes the exchange pay. The squared radius in the variable $X$ is $R_X^2=\tau^2\sum_iE_i^2$. A switched coordinate has $E_i$ of order $1/\tau$, so it contributes an amount bounded in terms of the condition number; the factor $1/\tau$ that ruined the radius $R$ is gone. The same radius bounds the number of false positives. The flagged list goes to the capped trial, which gives the bound $O_\kappa(K)$. The algorithm searches the step $\eta$ dyadically and never computes $J_Y$, $J_V$ or any condition number.

\paragraph{A logarithmic rate from a pivot that the algorithm never finds.}
An energy inequality alone gives rates linear in the squared radius. For a contraction we change the scalar law. We keep the hyperbola $p=\tau/u$ between two breakpoints and continue it by lines of slope $-1$ outside (Figure~\ref{fig:extended}). The extended graph is symmetric about the line $p=u$, and it still contains every target pair when the supplied bound satisfies $\hat\kappa\ge\kappa$. Its secants are bounded on the side where each target coordinate is large. So the energy decrease controls the change of $V$ on the switched coordinates and the change of $Y$ on the others. The new affine equations, written in the old basis, give $\Delta V=\mathcal M\Delta Y$ for a skew-symmetric matrix $\mathcal M$ built from the old tableau. Its block on the switched coordinates is invertible: its inverse is a block of the new tableau, of norm at most $4M_0^2\Lambda$ (Lemma~\ref{lem:warmpivot}). Pivoting on this block recovers the change of $Y$ on the switched coordinates. The energy decrease then is a fixed fraction $1/\lambda$ of the squared distance, with $\lambda=O(\hat\kappa^{25})$ (Lemma~\ref{lem:excontract}). For terminal $\tau$ the initial squared radius is $O(\hat\kappa^4(1+k))$, so $O(\hat\kappa^{25}(1+\ln\hat\kappa+\ln(1+k)))$ calls suffice. The pivot appears only in the proof; the algorithm never identifies the switched coordinates.

Without a supplied bound the algorithm must pass the test in the original frame, where the residual carries factors up to $1/\tau$. The contraction must then run about $\ln(1/\tau)=O(\ln w)$ rounds longer. The certified algorithm interleaves this search with the screening algorithm and with clipping, and stops at the first certified return. Theorem~\ref{th:certlower} shows that the price $\ln w$ of verification cannot be avoided.

\paragraph{Clipping: one frame for an arbitrary error.}
For the logarithmic and the log-determinant barrier, the derivative of $F$ is $(I-M)(I+M)^{-1}$, where $M$ is the barrier Hessian at the current point in the frame. Where the eigenvalues of $M$ lie in $[1/W,W]$, the map $F$ is a contraction with factor $(W-1)/(W+1)$. In the Minty variable this region is a box: clipping the coordinates of $z$, or its eigenvalues, to $[-\vartheta_W,\vartheta_W]$ with $\vartheta_W=\sqrt W-1/\sqrt W$ is a Euclidean projection, and the box contains $z_*$ exactly when $W\ge w^2$. So clipped fixed-point steps contract toward $z_*$. After $O(W[1+\log_+(R^2/W)])$ of them the radius is at most $\sqrt W$, and a Halpern run of $O(W)$ steps then passes the test (Lemmas~\ref{g:finish} and~\ref{g:clip}). The algorithm guesses $W=1,2,4,\ldots$; a short unclipped run gives an observable estimate of the radius, which is correct for a valid guess and never much too large. For every exceptional set, $R^2\le w^2(k+4\Dg)$, which gives the bound $O(w^2(1+\ln K))$ of Theorem~\ref{inf:spectral}. For a public box $\Sigma\preceq x_*\preceq\beta\Sigma$, the prediction $\sqrt\beta\,\Sigma$ has $w^2\le\beta$ and $R^2\le n\beta$, which gives $O(\beta\ln2n)$.

\paragraph{Lower bounds: a chain hidden behind the projection.}
In the lower-bound model an algorithm learns about the constraint space only through calls: it submits a vector $u$ and receives $\Pi u$, and it computes without limit between calls. An adversary answers with a tangent space that it builds during the run. The tangent contains a chain of hidden directions $u_1,\ldots,u_J$, in which each spanning vector couples two consecutive directions, and the target depends on the whole chain. The adversary chooses $u_{j+1}$ only after the $j$th call, orthogonal to all probes so far, so each call uncovers at most one new link. After $Q<J$ calls it completes the chain in two ways that agree with the transcript but whose centres have no common near point. Three variants give the warm-start lower bounds.
\begin{itemize}
\item For a known list (Theorem~\ref{th:oldlower}) and for genuine switches with growing condition number (Theorem~\ref{th:swaplower}, part~1), the chain spreads the large ratios over $k$ coordinates and gives $\Omega(k)$.
\item With bounded condition numbers (Theorem~\ref{th:swaplower}, part~2), the coefficients along the chain decay like $2^{-j}$. Then $4^{Q+2}$ independent copies add up the small differences in the tail to a constant separation. The number of switches is exponential in $Q$, which gives $\Omega(\ln k)$.
\item For the price of verification (Theorem~\ref{th:certlower}), three completions share the first links and differ in the tail, where the coefficients decay or grow. One completion is well conditioned, and the other two have separated centres. So an algorithm that is correct on every input cannot stop early even on the well-conditioned one, and it needs $\Omega(\min\{k,\ln w\})$ calls.
\end{itemize}
For one hidden exchange without a condition bound (Theorem~\ref{th:super}), the adversary keeps $n/8$ candidate pairs alive. A deletion lemma for positive semidefinite matrices (Lemma~\ref{lem:delete}) shows that after each call it can discard a few candidates and keep the centres of the survivors under control. After $Q$ calls two candidates remain, which gives $\Omega(n/\ln^2n)$. For semidefinite programs (Section~\ref{sec:lower}), the adversary fixes the spectra of the hidden directions in advance, which makes the instance central before any eigenvector is chosen. It then picks the eigenvectors orthogonal to all residuals (Lemma~\ref{l:spectra}). Ranks decrease geometrically along the chain, and a new stage starts at every new frame, which gives $\Omega(\beta\ln n)$ against $q$ adaptive frames.

\paragraph{Restarts.}
The simplest adaptive rule moves the frame to the output after $T$ iterations. Section~\ref{sec:restarts} gives a one-row program on which this rule amplifies the error, so that it needs $\Omega(2^{k-1}\ln w/\ln T)$ frames for fixed $k$ and $T$ and large $w$. It also proves a $\ln w/\ln T$ law when the exceptional directions split invariantly, from a scalar lemma: one frame multiplies the distance of a single free coordinate by at most $5/\sqrt T$ for $T\ge100$.

\subsection{Related work}

Warm starts for interior-point methods have a long history. Y{\i}ld{\i}r{\i}m and Wright bound the Newton steps after a data perturbation through its size and a condition measure \cite{YW02}. Gondzio and Grothey give the perturbations that a well-centred point absorbs in one step \cite{GG03}, and Gondzio treats cutting planes \cite{Gondzio98}. Freund gives a bound that depends on the distance from the start to the optimal set \cite{Freund96}. Practical schemes include \cite{JY08,EAV10,SAY13}, and Chen, Goulart and Jones map an old optimum to a point on the new central path for general cones \cite{CGJ25}. Harish proves a local bound of $\log\log(1/\eps)$ Newton steps for online second-order cone programs with small changes of the right-hand side \cite{Harish26}. Condition measures control how central paths move with the data \cite{Renegar94,NF98}. These results count iterations, each with a fresh factorization. Here we count factorizations and calls, bound them by the prediction error, and prove lower bounds in the same terms.

The theory of algorithms with predictions \cite{LV18,MV20} and its warm-start branch \cite{DILMV21,CSVZ22,SO22,SB24} bound running times by the distance from a prediction to a solution, and learn predictions from data \cite{GR17}. For online covering linear and semidefinite programs, predictions improve competitive ratios \cite{GLSSZ22}. Our cost function counts factorizations and calls of an interior-point method, and our error measure counts badly predicted coordinates once each.

The frame method and its fixed-point analysis are from \cite{2701.long-steps-self-concordant-barriers}, and \cite{2701.long-step-matrix-factorizations} studies how many factorizations a long step needs, with lower bounds in an oracle model and for predictions at another parameter. Fast solvers such as \cite{JKZ26} reduce the arithmetic cost of a solve from scratch; we count the factorizations and calls that a prediction saves.

\subsection{Organization}

Section~\ref{sec:core} collects the fixed-point tools. Section~\ref{sec:support} eliminates a known list and proves case~1 of Theorem~\ref{th:mainnew}. Section~\ref{sec:exchange} proves Theorem~\ref{th:lead}. Section~\ref{sec:oneside} gives the other detectors and completes Theorem~\ref{th:mainnew}, and Section~\ref{sec:restarts} analyses restarts. Section~\ref{sec:lplower} proves the lower bounds for linear programs. Section~\ref{sec:single} proves the upper bounds of Theorem~\ref{th:headline} and Section~\ref{sec:lower} its lower bounds. Section~\ref{sec:applications} gives applications, safeguards and learning. Section~\ref{sec:discussion} discusses open problems.

\section{Frames, errors and certificates}\label{sec:core}

This section fixes the setting and collects the three tools that every later algorithm uses: a comparison of local geometry, the energy identity of the frame method with the Halpern iteration, and a test that certifies a near point in the current frame. The frame method and its energy identity are from \cite{2701.long-steps-self-concordant-barriers}.

\paragraph{Programs and centres.}
We work in a finite-dimensional Euclidean space; for symmetric matrices we use the trace inner product. The primal affine space is $x_b+\cU$, the slack affine space is $c+\cU^\perp$, and the objective is $\ip cx$. For equations $Ax=b$ we take $\cU=\ker A$. The barrier $\phi$ is a self-concordant barrier for the interior of a closed convex cone $\cK$, with positive definite Hessian and parameter $\nu\ge3$:
\[
 |D^3\phi(x)[u,v,v]|\le 2\norm u_x\norm v_x^2,\qquad
 \norm{\nabla\phi(x)}_x^*\le\sqrt\nu .
\]
Here $\norm{\cdot}_x$ is the norm of $\nabla^2\phi(x)$ and $\norm{\cdot}_x^*$ is the norm of its inverse. The barrier is $C^3$ and diverges at the boundary. The \emph{centre} $x_*=x_\tau$ minimizes $f_\tau(x)=\phi(x)+\ip cx/\tau$ on the primal affine space, and $s_*=-\tau\nabla\phi(x_*)$ lies in the slack affine space. We assume that the centres we use exist. For the orthant we use $\phi(x)=-\sum_i\ln x_i$, and for the cone of positive semidefinite matrices $\phi(x)=-\ln\det x$.

\paragraph{Distance.}
The symmetric Bregman distance is
\[
 D(x,y)=\ip{\nabla\phi(x)-\nabla\phi(y)}{x-y}\ \ge 0,\qquad D_\tau(x)=D(x,x_\tau).
\]
For the orthant, $D(d,x_*)=\sum_iE(r_i)$ with $r_i=x_{*,i}/d_i$ and $E(t)=t+1/t-2$. A \emph{near point} is a point $x$ with $D_\tau(x)\le1/100$. A near point need not satisfy the affine equations; Lemma~\ref{lem:cert} below produces a feasible one.

\begin{lemma}[Local geometry]\label{lem:sc}
Let $D=D(x,y)$. Then $\norm{x-y}_y$ and $\norm{\nabla\phi(x)-\nabla\phi(y)}_y^*$ are both at most $D+\sqrt D$, and both at most $D+1$. If $\varrho=\norm{x-y}_y<1$, then
\[
 (1-\varrho)^2\,\nabla^2\phi(y)\preceq\nabla^2\phi(x)\preceq(1-\varrho)^{-2}\,\nabla^2\phi(y).
\]
The open local unit ball $\{x:\norm{x-y}_y<1\}$ lies in the interior of $\cK$.
\end{lemma}

\begin{proof}
Fix a direction $v\ne0$ and put $\theta(t)=\norm v_{y+tv}^{-1}$. Self-concordance gives $|\theta'(t)|\le1$. Take $v=x-y$, so $\theta(0)=1/\varrho$ and $\norm{v}_{y+tv}\ge \varrho/(1+t\varrho)$. Then
\[
 D=\int_0^1\norm{v}_{y+tv}^2\,dt\ \ge\ \int_0^1\frac{\varrho^2}{(1+t\varrho)^2}\,dt=\frac{\varrho^2}{1+\varrho}.
\]
Solving $\varrho^2\le D(1+\varrho)$ for $\varrho$ gives $\varrho\le(D+\sqrt{D^2+4D})/2\le D+\sqrt D$, and also $\varrho\le D+1$.

For $\varrho<1$ the same estimate gives $\norm v_{y+tv}\le \varrho/(1-t\varrho)$ for $t\in[0,1]$. Hence the second derivative of $\phi$ along the segment stays bounded, the segment does not reach the boundary, and the open local unit ball is interior. For any direction $u$, the logarithmic derivative of $t\mapsto\norm u_{y+tv}$ is bounded in absolute value by $\norm v_{y+tv}\le \varrho/(1-t\varrho)$. Integrating from $0$ to $1$ gives the factors $(1-\varrho)^{\pm1}$ for the norm, hence $(1-\varrho)^{\pm2}$ for the Hessian.

For the dual estimate we pass to the convex conjugate $\phi^*$. Let $p=\nabla\phi(x)$ and $p'=\nabla\phi(y)$, and let $\bar p$ be a convex combination of $p$ and $p'$. The function $\phi-\ip{\bar p}{\cdot}$ is a convex combination of $\phi-\ip p\cdot$ and $\phi-\ip{p'}\cdot$. Each of these is coercive: it has its minimum at $x$ (respectively $y$), its excess over the minimum is strictly positive on a small sphere around the minimizer, and convexity gives linear growth outside the sphere. A convex combination of coercive convex functions that diverge at the boundary is again coercive and diverges at the boundary, so $\bar p$ has a unique preimage under $\nabla\phi$. Near each point of the segment, differentiating the inverse equation shows that $\phi^*$ has gradient $(\nabla\phi)^{-1}$, Hessian $\nabla^2\phi^{-1}$ at the preimage, and third derivative obtained by inserting the inverse Hessian into all three slots of $-D^3\phi$. So $\phi^*$ is self-concordant along the segment from $p'$ to $p$, and its symmetric distance between $p'$ and $p$ equals $D$. The argument of the first paragraph, applied to $\phi^*$, bounds $\norm{p-p'}_y^*$ by $D+\sqrt D$ and by $D+1$.
\end{proof}

\paragraph{Scaled equations.}
An interior point that satisfies the equations is the exact centre for a changed linear term, namely the cost $-\tau\nabla\phi(d)$. We do not assume feasibility of the prediction. For an interior point $d$, the \emph{prediction}, put
\[
 H=\nabla^2\phi(d),\qquad \xi=H^{1/2}x,\qquad \sigma=H^{-1/2}s/\tau,\qquad g(\xi)=\phi(H^{-1/2}\xi).
\]
Let $\Pi$ be the orthogonal projection onto $H^{1/2}\cU$, and put $\xi_b=(I-\Pi)H^{1/2}x_b$ and $\sigma_c=\Pi H^{-1/2}c/\tau$. The affine equations become $\xi\in \xi_b+\im\Pi$ and $\sigma\in \sigma_c+\ker\Pi$. Equivalently,
\begin{equation}\label{eq:relation}
 \xi-\sigma=\Gamma(\xi+\sigma)+h,\qquad
 \Gamma=2\Pi-I,\qquad h=2(\xi_b-\sigma_c).
\end{equation}
We call the data $(H,\Pi)$ a \emph{frame}. Building it costs one factorization of the constraint system, and one application of $\Pi$ is one \emph{call}. Later sections also allow \eqref{eq:relation} with any linear contraction $\Gamma$. The relation is monotone: subtracting two instances and squaring gives $\ip{\Delta\xi}{\Delta\sigma}\ge0$.

Assume the target pair $(\xi_*,\sigma_*)$, with $\sigma_*=-\nabla g(\xi_*)$, satisfies \eqref{eq:relation}. Define
\[
 \xi(z)=\prox_g(z)=\arg\min_y\big\{g(y)+\tfrac12\norm{y-z}^2\big\},\qquad
 \sigma(z)=-\nabla g(\xi(z)),\qquad F(z)=2\xi(z)-z .
\]
The minimizer exists because $g$ has an affine lower bound and diverges at the boundary. Then $z=\xi(z)-\sigma(z)$ and $F(z)=\xi(z)+\sigma(z)$; this is the Minty parametrization \cite{Minty62}. Put
\[
 N=\Gamma F+h,\qquad G=I-N,\qquad \zs=\xi_*-\sigma_*,\qquad z_0=H^{1/2}d+H^{-1/2}\nabla\phi(d).
\]
The target is a fixed point: $N(\zs)=\zs$. The start $z_0$ is the Minty variable of the pair $(d,-\tau\nabla\phi(d))$ in the frame of $d$. Lemma~\ref{lem:sc} gives the frame bound
\begin{equation}\label{eq:frame}
 R=\norm{z_0-\zs}\le 2\big(D_\tau(d)+\sqrt{D_\tau(d)}\big).
\end{equation}

\paragraph{Energy and the Halpern iteration.}
The next lemma is the energy identity of \cite{2701.long-steps-self-concordant-barriers} together with the rate of the Halpern iteration \cite{Halpern67,Lieder21}, in the normalization used here.

\begin{lemma}[Energy and Halpern iteration]\label{lem:core}
Write $D(z)=D_\tau(H^{-1/2}\xi(z))$. The maps $F$ and $N$ are nonexpansive, and
\[
 4D(z)=\norm{z-\zs}^2-\norm{F(z)-F(\zs)}^2
 \le \norm{z-\zs}^2-\norm{N(z)-\zs}^2 .
\]
Let $N$ be any nonexpansive map with fixed point $\zs$. Start at any point $y_0$, the anchor, and iterate $y_{t+1}=(y_0+(t+1)N(y_t))/(t+2)$. Put $R_0=\norm{y_0-\zs}$. Then for all $t\ge0$
\[
 \norm{y_t-\zs}\le R_0,\qquad \norm{G(y_t)}\le \frac{2R_0}{t+1},\qquad
 \norm{y_t-\zs}^2-\norm{N(y_t)-\zs}^2\le \frac{R_0^2}{t+1}.
\]
\end{lemma}

\begin{proof}
For two inputs $z,z'$ write $\Delta\xi=\xi(z)-\xi(z')$ and $\Delta\sigma=\sigma(z)-\sigma(z')$. Then $\Delta z=\Delta\xi-\Delta\sigma$ and $\Delta F=\Delta\xi+\Delta\sigma$, so $\norm{\Delta z}^2-\norm{\Delta F}^2=-4\ip{\Delta\xi}{\Delta\sigma}=4\ip{\nabla g(\xi(z))-\nabla g(\xi(z'))}{\xi(z)-\xi(z')}\ge0$ by convexity. With $z'=\zs$ the right side is $4D(z)$, because $\nabla g=H^{-1/2}\nabla\phi(H^{-1/2}\cdot)$ and $\xi=H^{1/2}x$. Since $\Gamma$ is a contraction, $\norm{N(z)-\zs}=\norm{\Gamma(F(z)-F(\zs))}\le\norm{F(z)-F(\zs)}$, which gives the inequality and the nonexpansiveness of $N$. Strict convexity of $g$ makes the fixed point unique.

The radius bound follows by induction: $\norm{y_{t+1}-\zs}\le(\norm{y_0-\zs}+(t+1)\norm{N(y_t)-\zs})/(t+2)\le R_0$. For the residual put $v_t=G(y_t)$ and
\[
 P_t=(t+1)\Big(\frac t2\norm{v_t}^2-\ip{v_t}{y_0-y_t}\Big).
\]
The update gives $y_0-y_{t-1}=(t+1)(y_t-y_{t-1})+t\,v_{t-1}$. Substituting,
\[
 P_t-P_{t-1}=t(t+1)\Big(\tfrac12\norm{v_t-v_{t-1}}^2-\ip{v_t-v_{t-1}}{y_t-y_{t-1}}\Big)\le0,
\]
where the inequality is nonexpansiveness of $N$ written as $\norm{\Delta y-\Delta v}^2\le\norm{\Delta y}^2$. Since $P_0=0$, we get $P_t\le0$. Nonexpansiveness at the fixed point gives $\norm{y_t-\zs}^2-\norm{N(y_t)-\zs}^2=2\ip{v_t}{y_t-\zs}-\norm{v_t}^2\ge0$. Writing $y_t-\zs=(y_t-y_0)+(y_0-\zs)$ and using $P_t\le0$, the energy difference is at most $2\ip{v_t}{y_0-\zs}-(t+1)\norm{v_t}^2$. Nonnegativity of this bound gives $(t+1)\norm{v_t}\le 2R_0$. Completing the square, $2\ip{v_t}{y_0-\zs}-(t+1)\norm{v_t}^2\le R_0^2/(t+1)$.
\end{proof}

\paragraph{A certificate in the current frame.}
Every algorithm in this paper stops only when the following test passes. The test uses the local norms of the scaled barrier $g$ at the candidate.

\begin{lemma}[A test in the current frame]\label{lem:cert}
At $\xi=\xi(z)$ put
\[
 \rho(z)=\tfrac12\Big(\norm{G(z)}_{g,\xi}+\norm{G(z)}_{g,\xi}^*\Big).
\]
Then $D(z)\le\rho(z)\big(D(z)+\sqrt{D(z)}\big)$. In particular $\rho(z)\le1/11$ certifies a near point. For the affine program, the point $H^{-1/2}(\xi-G(z)/2)$ is then an interior feasible primal point.
\end{lemma}

\begin{proof}
The pair $(\xi-G/2,\ \sigma+G/2)$ has the same sum as $(\xi,\sigma)$ and difference $z-G=N(z)=\Gamma F(z)+h$, so it satisfies \eqref{eq:relation}. Monotonicity against the target gives
\[
 0\le\ip{\xi-\tfrac G2-\xi_*}{\sigma+\tfrac G2-\sigma_*},
 \quad\text{hence}\quad
 D(z)=-\ip{\xi-\xi_*}{\sigma-\sigma_*}\le \tfrac12\ip G{(\xi-\xi_*)-(\sigma-\sigma_*)}-\tfrac14\norm G^2 .
\]
By dual Cauchy--Schwarz in the local norm of $g$ at $\xi$ and Lemma~\ref{lem:sc} (applied to $g$, whose symmetric distance between $\xi$ and $\xi_*$ is $D(z)$), the inner product is at most $(\norm G_{g,\xi}^*+\norm G_{g,\xi})(D(z)+\sqrt{D(z)})$. This gives the first claim. If $\rho\le1/11$, then $D\le(D+\sqrt D)/11$ forces $\sqrt D\le 1/10$. The correction $G/2$ has local norm at most $\rho<1$, so by Lemma~\ref{lem:sc} the corrected point is interior.
\end{proof}

An unweighted residual test can fail already in one dimension. In the frame $d=1$, minimize $x/M$ over $x>0$ at $\tau=1$ with $\phi=-\ln x$. At $x=2M$ the residual has norm $1/M$, while $D=1/2$. So norm evaluation at the candidate, including inverse local Hessian operations, is part of the barrier model throughout.

\paragraph{From a near point to an $\eps$-solution.}
Let $\phi$ be $\nu$-logarithmically homogeneous, that is, $\phi(tx)=\phi(x)-\nu\ln t$ for $t>0$. At a passing test, the corrected feasible primal point has objective excess at most $\tau(\nu+\sqrt\nu)\le2\nu\tau$. Indeed, $-\nabla\phi(x_*)$ lies in the dual cone, because $\phi(x_*+ty)=-\nu\ln t+O(1)$ as $t\to\infty$ for interior $y$, and convexity and continuity extend this to the closed cone. Differentiating $\phi$ along the ray through $x_*$ gives $\ip{s_*}{x_*}=\nu\tau$. By Lemma~\ref{lem:sc} the corrected point is at local distance at most $0.11+(1/11)/(1-0.11)<1$ from $x_*$. Pairing its displacement with $s_*$ and using the gradient bound and the affine equations gives the excess bound. So a near point at $\tau=\eps/(2\nu)$ is an $\eps$-solution, and no further accuracy iterations are needed.

\paragraph{Accounting.}
We count three resources separately: factorizations (frames built), calls (products with $\Pi$), and local work. Local work includes barrier operations (proximal points, gradients and local norms, and eigendecompositions for semidefinite programs) and work on small systems. Arithmetic is exact. Lower bounds allow unlimited local computation between calls.

\paragraph{Notation.}
Table~\ref{tab:notation} lists the symbols that keep one meaning throughout the paper.
Vectors and matrices are set in plain italic, and points of every cone, matrices included,
are lower case. We write $\ln$ for the natural logarithm, $\log_2$ for the binary one and
$\log_+t=\ln\max\{1,t\}$. The letter $e$ is Euler's number and $e_i$ the $i$th unit vector;
$I$ is the identity; $O$, $\Theta$ and $\Omega$ denote asymptotic bounds only, and $O_\kappa$
hides factors polynomial in $\kappa$. A star marks a target value ($x_*$, $z_*$, $\xi_*$); a
hat marks a supplied bound or a guess ($\hat\kappa\ge\kappa$, $\hat R\ge R$) or an
algorithm's output; a tilde marks a computed approximation of an exact quantity; a bar marks
the complement of an index set ($\bar S$) or an a priori upper bound; a prime marks a second
object of the same kind ($c'$, $A'$). Every other letter is local: it is declared where it
first appears, and its meaning ends with the statement, proof or paragraph in which it is
declared.

\begin{table}[ht]
\caption{Symbols with a fixed meaning.}\label{tab:notation}
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.25\linewidth}p{.71\linewidth}@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning}\\
\midrule
$A,b,c$;\ $m,n$ & constraint matrix of full row rank, right-hand side, cost; rows, variables\\
$\cU$, $x_b$ & tangent space $\ker A$, a point with $Ax_b=b$\\
$x$, $s$ & primal point, slack\\
$\phi$, $\nu$, $\cK$ & barrier, its parameter, the cone\\
$\tau$, $f_\tau$, $x_\tau$ & parameter, $f_\tau(x)=\phi(x)+\ip cx/\tau$, centre: the minimizer of $f_\tau$ on $x_b+\cU$\\
$x_*$, $s_*$ & target centre $x_\tau$ at the requested $\tau$, and $s_*=-\tau\nabla\phi(x_*)$\\
$D$, $D_\tau$, $E(t)$ & symmetric Bregman distance, $D_\tau(x)=D(x,x_*)$, $E(t)=t+1/t-2$\\
$d$ & prediction of $x_*$, an interior point\\
$r_i$, $E_i$, $E$ & ratios $x_{*,i}/d_i$ (eigenvalues of $d^{-1/2}x_*d^{-1/2}$ for SDP), $E_i=E(r_i)$, $E=D_\tau(d)=\sum_iE_i$\\
$w$, $\dT$ & $w=\min\{t\ge1:\ t^{-1}d\preceq x_*\preceq td\}=\max_i\max\{r_i,1/r_i\}$; Thompson metric, $\ln w=\dT(d,x_*)$\\
$S$, $k$, $\Dg$, $K$ & exceptional set, $k=|S|$, $\Dg=\sum_{i\notin S}E_i$, $K=1+k+\Dg$\\
$\cL$ & list of coordinates given to, or built by, an algorithm\\
$H$, $\Pi$, $\Gamma$ & $H=\nabla^2\phi(d)$, orthogonal projection onto $H^{1/2}\cU$, $\Gamma=2\Pi-I$\\
$\xi$, $\sigma$, $g$ & $\xi=H^{1/2}x$, $\sigma=H^{-1/2}s/\tau$, $g(\xi)=\phi(H^{-1/2}\xi)$\\
$\xi_b$, $\sigma_c$, $h$ & offsets $(I-\Pi)H^{1/2}x_b$ and $\Pi H^{-1/2}c/\tau$, $h=2(\xi_b-\sigma_c)$\\
$z$, $F$, $N$, $G$ & Minty variable, $F(z)=2\xi(z)-z$, $N=\Gamma F+h$, $G=I-N$\\
$z_*$, $z_0$, $R$ & fixed point of $N$, start, $R=\norm{z_0-z_*}$\\
$\rho$ & value of the test of Lemma~\ref{lem:cert}\\
$T$;\ $Q$;\ $q$ & Halpern steps in one run; call budget; number of frames\\
$\kappa$, $\hat\kappa$; $\mu$, $M_0$, $\Lambda$ & condition number of a warm start and a supplied bound; its ingredients (Definition~\ref{def:warm})\\
$B_j$, $\bar B_j$, $\mathsf T_j$ & optimal basis of program $j$, its complement, tableau $A_{B_j}^{-1}A_{\bar B_j}$\\
$C$, $\chi$ & bound on the dual ratios $1/r_i$; restricted singular value of $\Pi$ (Section~\ref{sec:oneside})\\
$W$;\ $\beta$, $\Sigma$ & width bound of Section~\ref{sec:single}; width and lower matrix of a public box\\
$\Phi$ & scaling $d^{-1/2}$ of a frame in the lower-bound models\\
$\mathsf F$, $\mathsf Q$ & factorizations and calls used by a method\\
\bottomrule
\end{tabular}
\end{table}

\noindent A \emph{frame} is the scaling fixed by one factorization, a \emph{call} is one
product with its projection, and a \emph{near point} is a point $x$ with $D_\tau(x)\le1/100$.
For a Minty point $z$ we write $D(z)=D_\tau(H^{-1/2}\xi(z))$.

\section{Eliminating a known list of unreliable coordinates}\label{sec:support}

This section treats predictions that are accurate except on a supplied list of coordinates. The list may also contain accurate coordinates. Inside every step of the frame method we solve the listed coordinates exactly, through a small nonlinear system, and we iterate only on the other coordinates. The number of calls then depends on the length of the list and on the error of the other coordinates. It does not depend on the size of the errors on the list.

\paragraph{Setting.}
The cone is a product $\cK=\cK'\times\R^{\cL}_{+}$ and the barrier is $\phi(x)=\phi'(x')-\sum_{i\in\cL}\ln x_i$. Here $\phi'$ is any self-concordant barrier for $\cK'$, and $\cL$ is a supplied list of $k\ge1$ coordinates. We call the factor $\cK'$ the trusted block and index it by $\cL^{c}$. The affine constraints can couple the two blocks in any way. Fix the target $x_*$ and the prediction $d$, and write $\zs=(z_{*,\cL^c},z_{*,\cL})$ for the fixed point of the frame at $d$. The Hessian $H$ is block diagonal, so $g$, the proximal map and $F$ split along the blocks. On $\cL$, coordinatewise,
\[
 \xi_i=x_i/d_i,\qquad F_{\cL}(u)=\sqrt{u^2+4},\qquad \xi(u)=\tfrac12\big(u+F_{\cL}(u)\big),\qquad z_{*,i}=r_i-1/r_i .
\]
For a block $\mathcal B\in\{\cL^c,\cL\}$, let $D_{\mathcal B}(z_{\mathcal B})$ be the symmetric Bregman distance on that block between the point $H^{-1/2}\xi(z_{\mathcal B})$ and the target. Then $D(z)=D_{\cL^c}(z_{\cL^c})+D_{\cL}(z_{\cL})$ in Lemma~\ref{lem:core}, and the expansion of squares behind the energy identity of \cite{2701.long-steps-self-concordant-barriers}, done on one block, gives
\begin{equation}\label{eq:s:energy}
 4D_{\mathcal B}(z_{\mathcal B})=\norm{z_{\mathcal B}-z_{*,\mathcal B}}^2-\norm{F_{\mathcal B}(z_{\mathcal B})-F_{\mathcal B}(z_{*,\mathcal B})}^2 .
\end{equation}
Let $p_0=z_{0,\cL^c}$ be the trusted part of the start $z_0$. For the orthant $p_0=0$, and $z_{0,\cL}=0$ always. Put
\[
 R_{\cL^c}=\norm{z_{*,\cL^c}-p_0}\le R,\qquad w_{\cL}=\max_{i\in\cL}\max\{r_i,1/r_i\}.
\]
Let $\Dg$ be the symmetric Bregman distance on the trusted block between $d$ and $x_*$. For the orthant $\Dg=\sum_{i\notin\cL}E_i$. The frame bound \eqref{eq:frame}, applied to the trusted block alone, gives $R_{\cL^c}\le2(\Dg+\sqrt{\Dg})$; it compares two interior points and does not need the constraints to split. No algorithm in this section uses $w_{\cL}$.

\paragraph{Counting and precision.}
A call is one product with $\Pi$. Every count below includes two calls that form the offset $h$. All statements hold in exact arithmetic. In floating point, finite precision matters at two places. The small system of Lemma~\ref{lem:s:ell} becomes ill-conditioned, and its solver needs about $2\log_2w_{\cL}$ bits of precision. The test of Lemma~\ref{lem:cert} weights residuals by factors up to $w_{\cL}$, so it needs $\mathrm{eps}\,w_{\cL}^2$ well below $1/11$, where $\mathrm{eps}$ is the unit roundoff.

\subsection{The reduced map}

Precompute the $k$ columns $\Gamma_{:,\cL}$ with $k$ calls. For a trusted input $p$, one call gives
\[
 \omega(p)=\big(\omega_{\cL^c}(p),\omega_{\cL}(p)\big)=\Gamma\big(F_{\cL^c}(p),0\big)+h .
\]
The inner solution $u(p)$ and the reduced map $\Psi$ are defined by
\begin{equation}\label{eq:s:inner}
 u(p)=\Gamma_{\cL\cL}F_{\cL}(u(p))+\omega_{\cL}(p),\qquad
 \Psi(p)=\omega_{\cL^c}(p)+\Gamma_{\cL^c\cL}F_{\cL}(u(p)).
\end{equation}
Thus $N(p,u(p))=(\Psi(p),u(p))$: the listed part of $(p,u(p))$ is fixed by the frame map. The inner equation uses only the $k\times k$ block $\Gamma_{\cL\cL}$ and the vector $\omega_{\cL}(p)$.

\begin{lemma}\label{lem:s:inner}
For every trusted input $p$ the inner equation in \eqref{eq:s:inner} has exactly one solution. For all $p,p'$,
$\norm{\Psi(p)-\Psi(p')}\le\norm{F_{\cL^c}(p)-F_{\cL^c}(p')}\le\norm{p-p'}$. Moreover $\Psi(z_{*,\cL^c})=z_{*,\cL^c}$, and
\begin{align}
 4\big(D_{\cL^c}(p)+D_{\cL}(u(p))\big)&\le\norm{p-z_{*,\cL^c}}^2-\norm{\Psi(p)-z_{*,\cL^c}}^2,\label{eq:s:red}\\
 \norm{u(p)}_\infty&\le w_{\cL}\big(2+\norm{p-z_{*,\cL^c}}^2/4\big).\label{eq:s:size}
\end{align}
\end{lemma}

So the reduced map is a nonexpansive map on the trusted block alone. It has the same fixed point and the same energy decrease as the frame map.

\begin{proof}
Fix $p$ and a level $L\ge w_{\cL}$. Replace $F_{\cL}(u)$ in both formulas of \eqref{eq:s:inner} by $F_{\cL}(\clip_{[-L,L]}u)$. The scalar derivative of $\sqrt{t^2+4}$ is $t/\sqrt{t^2+4}$, clipping is $1$-Lipschitz and $\norm{\Gamma_{\cL\cL}}_\op\le1$. Hence the clipped inner map has Lipschitz constant at most $L/\sqrt{L^2+4}<1$. Its iterates form a Cauchy sequence, so it has a unique fixed point $u_L$. Let $\Psi_L$ be the corresponding outer value.

Since $|z_{*,i}|\le w_{\cL}\le L$ on $\cL$, and $F_{\cL}$ is even and increasing in $|t|$, clipping can only decrease $|F_{\cL}(t)-F_{\cL}(z_{*,i})|$. The pair $(\Psi_L,u_L)$ is $\Gamma$ applied to $(F_{\cL^c}(p),F_{\cL}(\clip u_L))$ plus $h$, and $\zs$ is $\Gamma F(\zs)+h$. Nonexpansiveness of $\Gamma$ therefore gives
\[
 \norm{\Psi_L-z_{*,\cL^c}}^2+\norm{u_L-z_{*,\cL}}^2
 \le\norm{F_{\cL^c}(p)-F_{\cL^c}(z_{*,\cL^c})}^2+\norm{F_{\cL}(u_L)-F_{\cL}(z_{*,\cL})}^2 .
\]
Subtract the last term and apply \eqref{eq:s:energy} to both blocks. This gives \eqref{eq:s:red} for $(\Psi_L,u_L)$, and in particular $D_{\cL}(u_L)\le\norm{p-z_{*,\cL^c}}^2/4$. Each term $y+1/y-2$ of $D_{\cL}$, with $y$ the ratio of $\xi_i(u_L)$ to $\xi_i(z_{*,\cL})$, is at most this bound. So $y$ and $1/y$ are at most $c=2+\norm{p-z_{*,\cL^c}}^2/4$. Since $u=\xi(u)-1/\xi(u)$, we get $|u_{L,i}|\le\max\{\xi_i(u_L),1/\xi_i(u_L)\}\le cw_{\cL}$. This bound does not depend on $L$. For $L>cw_{\cL}$ the clipping is inactive at $u_L$, so $u_L$ solves the unclipped equation.

Any solution $u$ of the unclipped equation is a fixed point of the clipped map for every $L\ge\norm u_\infty$. Two solutions are therefore fixed points of one strictly contractive map, so they coincide. Since $\zs$ is a fixed point of $N$, $u(z_{*,\cL^c})=z_{*,\cL}$ and $\Psi(z_{*,\cL^c})=z_{*,\cL^c}$. For two inputs $p,p'$, nonexpansiveness of $\Gamma$ gives
\[
 \norm{\Psi(p)-\Psi(p')}^2+\norm{u(p)-u(p')}^2\le\norm{F_{\cL^c}(p)-F_{\cL^c}(p')}^2+\norm{F_{\cL}(u(p))-F_{\cL}(u(p'))}^2 .
\]
The last term is at most $\norm{u(p)-u(p')}^2$ because $F_{\cL}$ is nonexpansive, and $F_{\cL^c}$ is nonexpansive by Lemma~\ref{lem:core}.
\end{proof}

\subsection{A small solver with logarithmic range dependence}

Put $\lambda_t=t/\sqrt{t^2+4}$, the Lipschitz constant of $F_{\cL}$ on $[-t,t]$.

\begin{lemma}\label{lem:s:ell}
Let $\norm{\Gamma_{\cL\cL}}_\op\le1$, let $\omega\in\R^k$, and let $\zeta(v)=v-\Gamma_{\cL\cL}F_{\cL}(v)-\omega$ have a root $u$. For $0<\gamma<1$ one can compute, without knowing $\norm u_\infty$, a point $v$ with
\begin{equation}\label{eq:s:res}
 \norm{\zeta(v)}\le\gamma\big(1-\lambda_{\norm v_\infty+\gamma}\big),
\end{equation}
in $O\big(k^4\log(2k(1+\norm u_\infty)/\gamma)\big)$ arithmetic operations, counting square roots and scalar logarithms at unit cost. The root is unique, and every $v$ satisfying \eqref{eq:s:res} has $\norm{v-u}\le\gamma$ and $(1+\norm v_\infty)\norm{\zeta(v)}\le3\gamma$. For $k=1$ the exact root takes constant work.
\end{lemma}

The solver needs no bound on the root, and the size of the root enters its cost only through a logarithm.

\begin{proof}
\emph{Uniqueness and the test.} For two roots $u\ne u'$, $\norm{u-u'}\le\norm{F_{\cL}(u)-F_{\cL}(u')}<\norm{u-u'}$, since $|F_{\cL}(a)-F_{\cL}(b)|<|a-b|$ for $a\ne b$. So the root is unique. Let $v$ satisfy \eqref{eq:s:res} and put $t=\norm v_\infty+\gamma$. On the closed ball of radius $\gamma$ about $v$ all entries lie in $[-t,t]$, so the map $x\mapsto\Gamma_{\cL\cL}F_{\cL}(x)+\omega$ is $\lambda_t$-Lipschitz there. It maps the ball into itself, since $\lambda_t\gamma+\norm{\zeta(v)}\le\gamma$. Its fixed point in the ball is a root, hence equals $u$. For the last bound, $(1+\norm v_\infty)(1-\lambda_t)\le(1+t)(1-\lambda_t)\le3$. This holds for $t\le2$ trivially, and for $t\ge2$ because $1-\lambda_t\le2/t^2$.

\emph{One dimension.} Write $\Gamma_{\cL\cL}=a$, so $\omega$ is a scalar. For $|a|<1$ the root is
\[
 u=\frac{\omega+a\sqrt{\omega^2+4(1-a^2)}}{1-a^2}.
\]
Indeed squaring $u-\omega=a\sqrt{u^2+4}$ gives a quadratic, and this root is the one where $u-\omega$ has the sign of $a$. For $|a|=1$ the quadratic is linear and $u=(\omega^2-4)/(2\omega)$; existence of a root implies $\omega\ne0$.

\emph{Cuts.} For $k\ge2$ we use an ellipsoid method in phases with levels $L_j=(k/\gamma)^{2^j}$, $j=0,1,\ldots$. A phase starts with the ball of radius $2\sqrt kL_j$ about zero. At the current centre $v$: if some entry lies outside $[-L_j,L_j]$, cut through $v$ in that coordinate and keep the side that contains the box $[-L_j,L_j]^k$. Otherwise evaluate \eqref{eq:s:res}. Stop if it holds. If it fails, cut with normal $\zeta(v)$ and keep $\ip{\zeta(v)}{x-v}\le0$. Squaring $\norm{v-u-\zeta(v)}\le\norm{v-u}$, which is nonexpansiveness of $x\mapsto x-\zeta(x)$, gives
\[
 \ip{\zeta(v)}{v-u}\ge\norm{\zeta(v)}^2/2 .
\]
Suppose $L_j\ge2\norm u_\infty$ and put $\eta=\gamma(1-\lambda_{L_j+\gamma})/2$. The ball of radius $\eta$ about $u$ lies in the box, hence in the initial ball and on the kept side of every coordinate cut. It also lies on the kept side of every residual cut: a failed test at a centre in the box gives $\norm{\zeta(v)}>2\eta$, so $\ip{\zeta(v)}{u+\theta-v}\le-\norm{\zeta(v)}^2/2+\eta\norm{\zeta(v)}<0$ for $\norm\theta\le\eta$.

\emph{Ellipsoid update.} Write the current ellipsoid as $v+P^{1/2}\mathbb B_2$ with $P$ positive definite. For a cut with normal $\zeta(v)$ put $y=P\zeta(v)/\sqrt{\zeta(v)^\top P\zeta(v)}$ and update
\[
 v\gets v-\frac{y}{k+1},\qquad P\gets\frac{k^2}{k^2-1}\Big(P-\frac{2yy^\top}{k+1}\Big).
\]
In coordinates where the old ellipsoid is the unit ball and the normal is the first axis, a point of the kept half with first coordinate $\alpha\in[-1,0]$ has new quadratic form at most $1+2(k+1)\alpha(\alpha+1)/k^2\le1$. So the new ellipsoid covers the kept half. Its volume ratio is $\frac{k}{k+1}\big(\frac{k^2}{k^2-1}\big)^{(k-1)/2}\le e^{-1/(2(k+1))}$, by $\log(1+x)\le x$ and $\log(1+1/k)\ge1/(k+1)$. Move to the next phase after $1+\lceil2k(k+1)\log(2\sqrt kL_j/\eta)\rceil$ cuts.

\emph{Cost.} In a phase with $L_j\ge2\norm u_\infty$ the volume cannot shrink below that of the $\eta$-ball, so the test holds before the phase ends. Since $1-\lambda_t\ge2/(t^2+4)$ and $L_j\ge k/\gamma$, a phase uses $O(k^2\log L_j)$ cuts. The numbers $\log L_j$ double from phase to phase. So the sum through the first phase with $L_j\ge2\norm u_\infty$ is at most twice its last term, which is $O(k^2\log(2k(1+\norm u_\infty)/\gamma))$. Each cut, with its residual and shape update, costs $O(k^2)$.
\end{proof}

\subsection{An arbitrary self-concordant trusted block}

\begin{theorem}[Partial elimination with a general trusted block]\label{thm:s:general}
In the setting above, let $\hat R\ge R_{\cL^c}$ and $0<\theta\le1$ be given, and put $J=\lceil4\hat R^2/\theta\rceil$. One factorization and $k+J+3$ calls give a point $x$ with $D_\tau(x)\le\theta$. Beyond the calls and $J+1$ proximal evaluations on the trusted block, the arithmetic cost is
\[
 O\Big((J+1)\Big[nk+k^4\log\frac{2kw_{\cL}(2+\hat R^2)(\hat R+1)(J+1)}{\theta}\Big]\Big),
\]
and for $k=1$ the term $k^4\log(\cdot)$ is replaced by $O(1)$. If $\Dg$ or an upper bound on it is known, then $\hat R=2(\Dg+\sqrt{\Dg})$ is valid.
\end{theorem}

The count depends on $k$ and on the trusted error only. The output is guaranteed but not tested; Proposition~\ref{th:unknown} reaches the same order of calls with a test and without knowing $\Dg$.

\begin{proof}
\emph{Exact iteration.} Consider the Halpern iteration \cite{Halpern67,Lieder21} $p_{j+1}=(p_0+(j+1)\Psi(p_j))/(j+2)$ from $p_0$. By Lemma~\ref{lem:s:inner}, $\Psi$ is nonexpansive and fixes $z_{*,\cL^c}$, so Lemma~\ref{lem:core} applies with $R_0=R_{\cL^c}\le\hat R$. It gives $\norm{p_j-z_{*,\cL^c}}\le\hat R$ for all $j$, and for the potential
\[
 \mathcal E(p)=\tfrac14\big(\norm{p-z_{*,\cL^c}}^2-\norm{\Psi(p)-z_{*,\cL^c}}^2\big)
\]
it gives $\mathcal E(p_J)\le\hat R^2/(4(J+1))\le\theta/16$. By \eqref{eq:s:red}, $D_{\cL^c}(p)+D_{\cL}(u(p))\le\mathcal E(p)$ for every $p$.

\emph{Computed iteration.} In every evaluation use Lemma~\ref{lem:s:ell} with $\gamma=\theta/(64(\hat R+1)(J+1))$, and replace $u(p)$ by the computed $v$ in the formula for $\Psi$. Since $\norm{v-u(p)}\le\gamma$ and $\norm{\Gamma_{\cL^c\cL}}\le1$, the computed value $\widetilde\Psi(p)$ is within $\gamma$ of $\Psi(p)$. Let $\tilde p_j$ be the computed iterates. Nonexpansiveness gives $\norm{\tilde p_{j+1}-p_{j+1}}\le\norm{\tilde p_j-p_j}+\gamma$, so $\norm{\tilde p_J-p_J}\le J\gamma\le1/64$. Both squared norms in $\mathcal E$ move by at most $J\gamma(2\hat R+J\gamma)$, since $\Psi$ is nonexpansive. Hence
\[
 \mathcal E(\tilde p_J)\le\theta/16+J\gamma(\hat R+1)\le\theta/16+\theta/64=5\theta/64,
\]
and $D_{\cL^c}(\tilde p_J)\le5\theta/64$ and $D_{\cL}(u(\tilde p_J))\le5\theta/64$.

\emph{Output.} Solve the inner system once more at $\tilde p_J$ to get $v$ with $\norm{v-u(\tilde p_J)}\le\gamma$, and return $x=H^{-1/2}\xi(\tilde p_J,v)$. On $\cL$ let $\ell_i$ be the logarithm of the ratio of $\xi_i(\cdot)$ to $\xi_i(z_{*,\cL})$. Each term of $D_{\cL}$ equals $2(\cosh \ell_i-1)$, and $\ell^2\le2(\cosh \ell-1)$ for all $\ell$, while $2(\cosh \ell-1)\le2\ell^2$ for $|\ell|\le1$. The scalar map $t\mapsto\log\xi(t)=\operatorname{arsinh}(t/2)$ is $\tfrac12$-Lipschitz. So the vector $\ell$ at $v$ has norm at most $\sqrt{5\theta/64}+\gamma/2<\sqrt\theta/3$. This gives $D_{\cL}(v)\le2\theta/9$ and $D_\tau(x)\le5\theta/64+2\theta/9<\theta$.

\emph{Cost.} The calls are $k$ columns, two for the offset, $J$ iterations and one final evaluation. All inputs satisfy $\norm{\tilde p_j-z_{*,\cL^c}}\le\hat R+1$, so \eqref{eq:s:size} bounds every exact inner root by $w_{\cL}(2+(\hat R+1)^2/4)$. Lemma~\ref{lem:s:ell} then gives the stated cost per inner solve, and applying the stored columns costs $O(nk)$. The last assertion is the frame bound on the trusted block, noted in the setting.
\end{proof}

\subsection{A multiplicative interval on the trusted orthant}

\begin{theorem}[Partial elimination with a trusted box]\label{thm:s:elim}
Let $\phi$ be the logarithmic barrier of the orthant, and let the trusted ratios satisfy $1/\hat w\le r_i\le\hat w$ for $i\notin\cL$, for a supplied $\hat w\ge1$. Put
\[
 Z=\hat w-\hat w^{-1},\qquad \lambda_Z=\frac{\hat w^2-1}{\hat w^2+1},\qquad \alpha=\frac1{200\hat w},\qquad \gamma=\frac{(1-\lambda_Z)\alpha}4,
\]
and $J=1+\big\lceil\log\max\{1,2R_{\cL^c}/\alpha\}/(-\log \lambda_Z)\big\rceil$, with $J=1$ if $\lambda_Z=0$. One factorization and at most $k+J+2$ calls give a point that passes the test of Lemma~\ref{lem:cert}, so $D_\tau\le1/100$. The algorithm uses neither $R_{\cL^c}$ nor $w_{\cL}$, and
\[
 J\le8\hat w^2\big[1+\ln(1+\hat wR_{\cL^c})\big].
\]
Beyond the calls, the arithmetic cost is $O\big(J[nk+k^4\log(2kw_{\cL}(2+R_{\cL^c}^2)/\gamma)]\big)$, and the storage beyond the frame is $O(nk)$. For $k=1$ the extra cost is $O(Jn)$, independent of $w_{\cL}$.
\end{theorem}

The number of calls is independent of the ratios on the list. It grows with the square $\hat w^2$ of the trusted spread, which is the width of the symmetric ratio box, and only logarithmically with $R_{\cL^c}\le\sqrt n\,Z$, hence with the dimension. If the trusted error is bounded, the count is dimension free. If every trusted entry is exact, $\hat w=1$, $J=1$, and $k+3$ calls suffice whatever the ratios on $\cL$ are. Compare the box theorem of \cite{2701.long-step-matrix-factorizations}, which uses several frames.

\begin{proof}
\emph{Algorithm.} Start at $p=0$. At each evaluation put $\bar p=\clip_{[-Z,Z]}p$, apply Lemma~\ref{lem:s:ell} at $\bar p$ with tolerance $\gamma$ to get $v$, and put $\widetilde\Psi=\omega_{\cL^c}(\bar p)+\Gamma_{\cL^c\cL}F_{\cL}(v)$. The candidate is $z=(\bar p,v)$. The stored columns give its full residual without another call:
\[
 G(z)=z-N(z)=\big(\bar p-\widetilde\Psi,\ \zeta(v)\big).
\]
Return $d\,\xi(z)$ if
\begin{equation}\label{eq:s:test}
 \rho=\tfrac12\big(\norm{G(z)/\xi(z)}+\norm{\xi(z)G(z)}\big)\le1/11 .
\end{equation}
Otherwise replace $p$ by $\widetilde\Psi$ and repeat. For the logarithmic barrier the two norms in \eqref{eq:s:test} are the local norm and its dual at $\xi(z)$. So \eqref{eq:s:test} is the test of Lemma~\ref{lem:cert}, and a pass certifies $D_\tau\le1/100$ for every input and every $\hat w$.

\emph{Termination.} Under the promise, $|z_{*,i}|=|r_i-1/r_i|\le Z$ for $i\notin\cL$. Clipping is the projection onto a box that contains $z_{*,\cL^c}$, so $\norm{\bar p-z_{*,\cL^c}}\le\norm{p-z_{*,\cL^c}}$. On $[-Z,Z]$ the map $F_{\cL^c}$ is $\lambda_Z$-Lipschitz, so Lemma~\ref{lem:s:inner} gives $\norm{\Psi(\bar p)-z_{*,\cL^c}}\le \lambda_Z\norm{p-z_{*,\cL^c}}$. As $\norm{\widetilde\Psi-\Psi(\bar p)}\le\gamma$, after $j$ updates
\[
 \norm{p-z_{*,\cL^c}}\le \lambda_Z^jR_{\cL^c}+\gamma/(1-\lambda_Z)=\lambda_Z^jR_{\cL^c}+\alpha/4 .
\]
By the definition of $J$, $\lambda_Z^{J-1}R_{\cL^c}\le\alpha/2$, so at evaluation $J$ we have $\norm{\bar p-z_{*,\cL^c}}\le\alpha$. The trusted residual is then at most $\norm{\bar p-z_{*,\cL^c}}+\norm{\Psi(\bar p)-z_{*,\cL^c}}+\gamma\le2\alpha+\gamma$. For $|t|\le Z$, both $\xi(t)$ and $1/\xi(t)$ are at most $\xi(Z)=\hat w$. On $\cL$, $\max\{\xi_i,1/\xi_i\}\le1+|v_i|$, so both weighted norms are at most $(1+\norm v_\infty)\norm{\zeta(v)}\le3\gamma$ by Lemma~\ref{lem:s:ell}. Hence
\[
 \rho\le\hat w(2\alpha+\gamma)+3\gamma\le\tfrac1{100}+\tfrac1{800}+\tfrac3{800}<\tfrac1{11},
\]
and the algorithm stops by evaluation $J$.

\emph{Bound on $J$.} From $1/\lambda_Z=1+2/(\hat w^2-1)$ and $\log(1+x)\ge x/(1+x)$ we get $-\log \lambda_Z\ge2/(\hat w^2+1)\ge1/\hat w^2$. Also $2R_{\cL^c}/\alpha=400\hat wR_{\cL^c}$, and $\ln\max\{1,400y\}\le6+\ln(1+y)$. So $J\le2+\hat w^2[6+\ln(1+\hat wR_{\cL^c})]\le8\hat w^2[1+\ln(1+\hat wR_{\cL^c})]$.

\emph{Cost.} The calls are $k$ columns, two for the offset and one per evaluation. Throughout, $\norm{\bar p-z_{*,\cL^c}}\le R_{\cL^c}+\alpha/4$, and \eqref{eq:s:size} bounds every exact inner root by $w_{\cL}(2+(R_{\cL^c}+\alpha/4)^2/4)$. The cost follows from Lemma~\ref{lem:s:ell} and $O(nk)$ work per evaluation for the stored columns and the test. For $k=1$ use the closed form.
\end{proof}

\begin{corollary}[One untrusted slack]\label{cor:s:slack}
Add an inequality to an orthant problem, written with one new positive slack, and assume the new problem has a centre. Predict the slack by any positive number and keep the given predictions of the other coordinates. Under the trusted-ratio promise of Theorem~\ref{thm:s:elim}, at most $J+3$ calls suffice, and if the old entries are exact, four calls suffice. Neither the count nor the arithmetic outside the calls depends on the ratio of the new slack to its prediction. For a general trusted barrier, the count of Theorem~\ref{thm:s:general} is likewise independent of the new slack.
\end{corollary}

\begin{proof}
Take $\cL$ to be the new slack and use the new affine relation. Apply Theorem~\ref{thm:s:elim} or Theorem~\ref{thm:s:general} with $k=1$ and the closed form of Lemma~\ref{lem:s:ell}.
\end{proof}

\paragraph{Limits.}
The trusted ratios refer to the new target, even when the prediction comes from an old central path. Knowing that only one inequality was added does not give the promise. For example, the problem $x>0$ with objective $\sum_ix_i$ at parameter $1$ has centre $\one$. Adding $\sum_ix_i+s=s_0$ for a small $s_0>0$, with zero cost on $s$, forces every old coordinate below $s_0$. The test stays sound when a proposed $\hat w$ is too small, so such a run should be capped or interleaved with a fallback.

\subsection{Unknown trusted error}\label{sec:guess}

\begin{proposition}[Unknown trusted error]\label{th:unknown}
In the setting of Theorem~\ref{thm:s:general}, without knowing $\Dg$ or $w_{\cL}$, one factorization and at most $k+2+10^{7}(1+\Dg)^2$ calls give a point that passes the test of Lemma~\ref{lem:cert}. If the list is not given but the orthant coordinates are ranked as candidates, the algorithm uses $O\big(\min_{\cL}\{|\cL|+(1+\Dg(\cL))^2\}\big)$ calls, where $\cL$ ranges over the prefixes of the ranking, the empty prefix included, and $\Dg(\cL)$ is the trusted error when $\cL$ is the list. The arithmetic of the small systems is counted separately.
\end{proposition}

This is Theorem~\ref{thm:s:general} with a test as the stopping rule, at the same order of calls.

\begin{proof}
\emph{Algorithm.} For $t=1,2,4,\ldots$ run $t$ steps of the reduced Halpern iteration from the anchor $p_0$, recomputed from the start, with tolerance $\gamma_t=10^{-4}/(t+1)^2$ in Lemma~\ref{lem:s:ell}. Then solve the inner system once more at the last input $\tilde p$, giving $v$, and evaluate the test of Lemma~\ref{lem:cert} at $(\tilde p,v)$; stop if it passes. With a ranking, the run of length $t$ eliminates the first $\min\{t,\text{length of the ranking}\}$ candidates; for the empty prefix it uses the frame map itself. All columns come from the one frame and are read once.

\emph{Passing.} Consider a fixed list, or a prefix $\cL$ once $t\ge|\cL|$; a longer prefix only lowers the trusted error. Put $L=4(1+\Dg)$. Then $R_{\cL^c}\le2(\Dg+\sqrt{\Dg})\le L$. As in the proof of Theorem~\ref{thm:s:general}, the computed and exact iterates differ by at most $t\gamma_t$, and Lemma~\ref{lem:core} gives
\[
 D_{\cL^c}(\tilde p)\le\frac{L^2}{4(t+1)}+(L+1)t\gamma_t,\qquad
 \norm{\tilde p-\widetilde\Psi(\tilde p)}\le\frac{2L}{t+1}+(2t+1)\gamma_t .
\]
Let $t\ge10^5L^2$. Then $D_{\cL^c}(\tilde p)<10^{-5}$. By Lemma~\ref{lem:sc}, local norms at the trusted proximal point and at $x_*$ differ by at most the factor $1/0.89$. By the two-sided comparison $\norm v_x\le16(1+D(x,d))\norm v_d$ in the proof of Proposition~\ref{g:blocks}, local norms at $x_*$ and at $d$ differ by at most the factor $16(1+\Dg)$. At $d$ the scaled local norms are Euclidean. So both trusted weighted norms of the residual are at most $20(1+\Dg)=5L$ times its Euclidean norm. On $\cL$ both weighted norms are at most $3\gamma_t$ by Lemma~\ref{lem:s:ell}. Hence
\[
 \rho\le5L\Big(\frac{2L}{t+1}+(2t+1)\gamma_t\Big)+3\gamma_t\le1.01\cdot10^{-4}<\tfrac1{11}.
\]

\emph{Count.} The first dyadic $t\ge10^5L^2=1.6\cdot10^6(1+\Dg)^2$ is less than $3.2\cdot10^6(1+\Dg)^2$. The runs up to it use at most $2t+\log_2t+1$ evaluations in total, each one call. Adding $k$ columns and two calls for the offset gives the bound. With a ranking the same argument applies to the best prefix; each run of length $t$ reads at most $t$ cached columns, and the sum is again geometric. The inner roots are bounded through \eqref{eq:s:size}, because $\norm{\tilde p-z_{*,\cL^c}}\le R_{\cL^c}+t\gamma_t$. A long prefix makes this arithmetic expensive.
\end{proof}

For the trusted box one can use a two-dimensional schedule instead. For a known list, at total length $t=1,2,4,\ldots$ run at most $t$ evaluations of Theorem~\ref{thm:s:elim} for each trial $\hat w^2=1,2,4,\ldots,t$, reusing the columns. Let $w_{\cL^c}=\max_{i\notin\cL}\max\{r_i,1/r_i\}$ and $V=1+w_{\cL^c}^2[1+\ln(1+w_{\cL^c}R_{\cL^c})]$. The trial with $w_{\cL^c}^2\le\hat w^2<2w_{\cL^c}^2$ succeeds once $t\ge24V$, by the bound on $J$. This costs $O(k+V\log(2V))$ calls, failed trials included. For ranked candidates, also try each dyadic prefix length up to $t$, truncated to the length of the ranking and including zero. This costs $O((k+V)\log^2(2+k+V))$ for any comparator prefix of length $k$, because a longer prefix lowers both $w_{\cL^c}$ and $R_{\cL^c}$. On an invalid trial the clipping keeps the input in a box, so \eqref{eq:s:size} still applies with $\norm{\bar p-z_{*,\cL^c}}\le\sqrt{|\cL^c|}\,Z+R_{\cL^c}$. Only the full residual authorizes a return.

\subsection{A known spectral subspace}

In an SDP the unreliable part of a prediction may be a subspace instead of a set of coordinates. Work in the scaled coordinates of the prediction $d$, and let $\xi_*=d^{-1/2}x_*d^{-1/2}$.

\begin{corollary}\label{th:subspace}
Consider an SDP of order $n$ and a subspace $\mathcal S$ of dimension $t$. Assume that $\mathcal S$ reduces $\xi_*$, that the eigenvalues of $\xi_*$ on $\mathcal S^\perp$ lie in $[1/\hat w,\hat w]$, and let $w_{\mathcal S}$ be the largest eigenvalue or reciprocal eigenvalue of $\xi_*$ on $\mathcal S$. Run the algorithm of Theorem~\ref{thm:s:elim} on the relation compressed to matrices that are block diagonal for $\mathcal S\oplus\mathcal S^\perp$, with the block on $\mathcal S$ as the list. It returns a point with $D_\tau\le1/100$, using one factorization and at most $k+J+2$ calls, where $k=t(t+1)/2$ and $J$ is as in Theorem~\ref{thm:s:elim} with $R_{\cL^c}=\norm{z_{*,\cL^c}}_F$. Its small solver uses $O(k^2\log(2kw_{\mathcal S}(2+R_{\cL^c}^2)/\gamma))$ cuts, each with $O(k^2)$ arithmetic and one eigendecomposition of order $t$. In addition it uses spectral operations on the two blocks and block extraction and insertion.
\end{corollary}

The reduction hypothesis is essential. Without it the test certifies only the centre of the compressed relation: in a $2\times2$ SDP where $\mathcal S=\operatorname{span}\{e_1\}$ does not reduce $\xi_*$, the compressed test passes with residual zero while the true distance is $0.568$. Checking the output with the original relation in a new frame costs one more factorization and removes the hypothesis.

\begin{proof}
Restrict the input to block diagonal matrices and project the affine output onto them. The linear part of the compressed relation is a contraction, so the relation is monotone. Because $\mathcal S$ reduces $\xi_*$, both $\xi_*$ and $\xi_*^{-1}$ are block diagonal. So $\zs$ and the target pair lie in the compressed relation, and $\zs$ is its fixed point. Lemma~\ref{lem:cert} applies to the compressed relation and certifies the distance to $x_*$. Its corrected point satisfies the compressed affine equations; a point feasible for the original equations needs one more factorization at the output, as in Section~\ref{sec:robust}.

Use the Frobenius norm for the ellipsoid and the spectral norm for the boxes, and let $F$ act by spectral calculus. As in Theorem~\ref{g:spectral}, the squared Frobenius distance of two spectral functions equals the sum of the squared scalar differences, weighted by the squared overlaps of the eigenbases. This gives the Lipschitz constant $\lambda_L$ on the spectral box of radius $L$, and the comparison of clipped and unclipped values against $z_{*,\cL}$. So the proof of Lemma~\ref{lem:s:inner} carries over. In it, the energy bounds every eigenvalue of the relative primal matrix, and its reciprocal, by $2+\norm{p-z_{*,\cL^c}}^2/4$. Comparison with the target in matrix order then bounds $\norm{u(p)}_\op$ as in \eqref{eq:s:size}. In Lemma~\ref{lem:s:ell}, an outside cut uses the signed projector onto an extremal eigenvector, which has Frobenius norm one. For $L_j\ge2\norm u_\op$ a Frobenius ball of radius $\eta$ about the root stays in the spectral box, and the initial ball contains the spectral box because $\norm X_F\le\sqrt t\norm X_\op$. The volume and residual arguments are unchanged in dimension $k$. On $\mathcal S^\perp$ the spectral clip is the Frobenius projection onto a convex set that contains $z_{*,\cL^c}$, and $F$ is $\lambda_Z$-Lipschitz on it. The local norm multipliers are at most $1+\norm v_\op$ on the listed block, by congruence, and at most $\hat w$ on the clipped trusted block. So the test and iteration estimates of Theorem~\ref{thm:s:elim} hold. If the trusted block is exact the count is $k+3$. The count uses the dimension $k$ of the listed matrix block, not its number $t$ of eigenvalues.
\end{proof}

\subsection{Hidden support}

In this subsection the program is an orthant conic program with $\Gamma=2\Pi-I$, normalized to $d=\one$. If the exceptional set is exact, its position and its size need not be given: a sketch finds it with $O(1+k)$ calls. The result needs no restricted singular value condition.

\begin{theorem}[Recovering a hidden exact support]\label{g:sketch}
Suppose exactly $k$ of the ratios $r_i$ differ from one, with $k$ and their positions unknown. A Las Vegas algorithm with independent Gaussian samples uses one factorization and an expected number of calls at most $16(1+k)$, and always returns a point that passes the test of Lemma~\ref{lem:cert}.
\end{theorem}

The theorem bounds calls only. Its enumeration of candidate sets and of a net can take time exponential in $k$ and in the dimension, and we give no polynomial bound on its local work.

\begin{proof}
\emph{Sketch.} Put $f(z)=\sqrt{z^2+4}-2\one$ entrywise. Then $N(z)=\Gamma f(z)+N(0)$ and $G(z)=z-\Gamma f(z)-N(0)$. For guesses $j=1,2,4,\ldots$, truncated at $n$, put $a=2j+1$ and draw $P\in\R^{a\times n}$ with independent standard Gaussian entries. Since $\Gamma$ is symmetric, $P\Gamma$ costs $a$ calls. For every $\mathcal J\subseteq\{1,\ldots,n\}$ with $|\mathcal J|\le j$ put
\[
 V_{\mathcal J}=\operatorname{span}\{N(0),e_i,\Gamma e_i:i\in\mathcal J\},
\]
so $\dim V_{\mathcal J}\le a$. We claim that with probability at least $7/8$, $\norm{Pv}\ge\vartheta\norm v$ on all these subspaces, where $\vartheta=1/(8a^{3/2}(n+1)^j)$. On an orthonormal basis of a fixed $V_{\mathcal J}$, $P$ becomes a matrix with $a'\le a$ independent standard Gaussian columns. If its least singular value is below $\vartheta$, take a unit witness and a largest coefficient, of size at least $1/\sqrt{a'}$; then that column has distance less than $\vartheta\sqrt{a'}$ from the span of the others. Given the other columns, this has probability at most $\vartheta\sqrt{a'}$, by projection onto a unit vector orthogonal to their span. A union bound over the columns and over the at most $(n+1)^j$ sets proves the claim.

\emph{A finite test for each $\mathcal J$.} Seek positive vectors $x^0,s^0$, equal to $\one$ off $\mathcal J$, with
\[
 P\big[(x^0-\one)-(s^0-\one)\big]-(P\Gamma)\big[(x^0-\one)+(s^0-\one)\big]=P\,N(0).
\]
This is a linear system with strict inequalities. Fourier--Motzkin elimination decides it: compare every lower bound on a variable with every upper bound, keep strictness if either bound is strict, and back-substitute inside the resulting intervals; an equality is a pair of weak inequalities. Skip $\mathcal J$ if the system is infeasible. On the event of the claim the unsketched equations hold too, because their defect lies in $V_{\mathcal J}$.

\emph{A bound on the target.} If the true support lies in $\mathcal J$, the target pair $x=\xi(\zs)$, $s=\sigma(\zs)$ satisfies these equations and $x_is_i=1$. On the event, subtracting the two relations gives $(x-x^0)-(s-s^0)=\Gamma[(x-x^0)+(s-s^0)]$, and squaring with $\Gamma$ orthogonal gives $\ip{x-x^0}{s-s^0}=0$. Hence
\[
 \sum_{i\in\mathcal J}\big(x_is_i^0+x_i^0s_i\big)=|\mathcal J|+\sum_{i\in\mathcal J}x_i^0s_i^0 .
\]
Divide the right side by the smallest entry of $x^0$ and $s^0$ on $\mathcal J$ and add one. This gives a computable $Z_{\mathcal J}\ge1$ with $\norm{\zs}_\infty\le Z_{\mathcal J}$, since $|z_{*,i}|\le\max\{x_i,s_i\}$. Put $Z_{\mathcal J}=1$ for $\mathcal J=\emptyset$.

\emph{Net.} In $[-Z_{\mathcal J},Z_{\mathcal J}]^{\mathcal J}$, padded by zeros, take a finite net of radius $\vartheta/[44(1+Z_{\mathcal J})(1+\norm P_F)]$, for instance a grid. Test each point $z$ for $\norm{PG(z)}\le\vartheta/[11(1+Z_{\mathcal J})]$. If $\mathcal J$ contains the support and the event holds, some net point passes, because $G$ is $2$-Lipschitz and $G(\zs)=0$. Every passing point satisfies, on the event, $\norm{G(z)}\le1/[11(1+Z_{\mathcal J})]$, since $G(z)\in V_{\mathcal J}$. Both $\xi_i(z)$ and $1/\xi_i(z)$ are at most $1+Z_{\mathcal J}$, so the test of Lemma~\ref{lem:cert} passes.

\emph{Verification and count.} Check the first passing point of a guess with one true evaluation. If it fails, or if no point passes, double the guess and draw a new sketch. At the last guess one can instead read all $n$ columns and run Theorem~\ref{g:spectral} locally. Computing $N(0)$ and the offset takes three calls. The guesses up to the first $j\ge\max\{k,1\}$ cost at most $8\max\{k,1\}+2\log_2(2\max\{k,1\})$ calls. After that the guess doubles and each further failure has conditional probability at most $1/8$, so the expected remaining cost is at most $\tfrac43\max\{k,1\}+1$. The total is at most $16(1+k)$.
\end{proof}

The exact zeros are essential for the subspace identity, and the proof uses that $\Gamma$ is an orthogonal reflection.

\begin{proposition}[One unlocated error]\label{th:onehidden}
If $k\le1$, a deterministic algorithm uses at most six calls and $O(n)$ additional arithmetic, independently of the size of the error, and returns a point that passes the test of Lemma~\ref{lem:cert}.
\end{proposition}

\begin{proof}
Form the offset (two calls) and $N(0)=2\Gamma\one+h$ (one call), and test $z=0$, where $G(0)=-N(0)$. If $k=0$ then $\zs=0$ and the test passes. Otherwise exactly one index $i$ has $r_i\ne1$. Write $\Delta\xi=\xi(\zs)-\one$ and $\Delta\sigma=\sigma(\zs)-\one$. The relation at the target reads $2\Delta\xi-2\Pi(\Delta\xi+\Delta\sigma)=N(0)$. Applying $I-\Pi$ and $\Pi$ gives, with one more call,
\[
 u=(I-\Pi)N(0)/2=(I-\Pi)\Delta\xi,\qquad v=-\Pi N(0)/2=\Pi \Delta\sigma .
\]
Both $\Delta\xi$ and $\Delta\sigma$ are nonzero multiples of $e_i$, so $e_i=u/(\Delta\xi)_i+v/(\Delta\sigma)_i$ lies in $\operatorname{span}\{u,v\}$. This span contains at most two coordinate vectors. Find them in $O(n)$ operations: $e_l$ lies in the span exactly when the squared $l$-th entries of an orthonormal basis sum to one. For each such index try one evaluation of Theorem~\ref{thm:s:elim} with that singleton as the list and $\hat w=1$. This needs one column, and its input $\omega(0)=N(0)-2\Gamma e_l$ needs no further call. The correct index passes, and every test is sound. Use the closed form of Lemma~\ref{lem:s:ell}.
\end{proof}

\subsection{From an approximate list to a certified centre}\label{sec:finish}

So far the list had to contain every coordinate with a large error. Now we accept any list and let the algorithm extend it. The barrier is the logarithmic barrier of the orthant, and we normalize $d=\one$. Then $z_{*,i}=r_i-1/r_i$ and $z_{*,i}^2=E_i(E_i+4)$, with $r_i,E_i,w$ as in the global notation. The correction that the reduced map adds to one multiplication by $\Gamma$ uses the columns $\Gamma_{:,\cL}$. It lies in a space of dimension at most $|\cL|$, but its coefficients depend nonlinearly on the input, unlike a Woodbury formula.

\begin{theorem}[Linear cost after screening]\label{th:finish}
Let $\phi$ be the logarithmic barrier of the orthant, let $\cL_0$ be any list, and put $\Dg=\sum_{i\notin\cL_0}E_i$.
\begin{enumerate}
\item For every number $\Delta\ge1$, a deterministic procedure, the \emph{capped trial at budget $\Delta$}, uses one factorization and at most
\[
 |\cL_0|+2+4.003\cdot10^{6}\,\Delta
\]
calls, whether or not $\Delta\ge\Dg$. It either stops without output or returns a point that passes the test of Lemma~\ref{lem:cert}. If $\Delta\ge\Dg$, it returns a point. It runs $O(1+\ln(1+\ln\Delta))$ batches of reduced Halpern iteration, of lengths $\lceil512\Delta2^{-j}\rceil$, adds at most $1000\Delta$ columns, and then runs a final stage of dyadic lengths below $2\cdot10^6\Delta$. Its arithmetic is polynomial in $n$, $|\cL_0|+\Delta$ and $\log(2w)$.
\item With no bound supplied, a deterministic algorithm uses one factorization and
\[
 O\big(1+|\cL_0|+\Dg\big)
\]
calls, at most $|\cL_0|+2\cdot10^{7}(1+\Dg)$, stores at most that many columns, and returns a point that passes the test of Lemma~\ref{lem:cert}. It needs no bound on errors or ratios. Its arithmetic is polynomial in $n$, $1+|\cL_0|+\Dg$ and $\log(2w)$.
\end{enumerate}
\end{theorem}

An approximate list costs only its length plus the error it misses. The list may leave large errors on its complement, and no coordinatewise box is needed there. With the empty list, $\Dg=D_\tau(d)$, and the theorem gives $O(1+D_\tau(d))$ calls with one factorization for LP. The arithmetic can be large when the list grows. The capped trial is the form that the detectors of Sections~\ref{sec:exchange} and~\ref{sec:oneside} call: its cost stays linear in the budget even when the budget is wrong.

\begin{proof}
\emph{The capped trial.} Fix $\Delta\ge1$. The trial has three stages: the screening batches below, the additions of columns that they request, and the final stage below. It aborts, without output, if it would add more than $1000\Delta$ columns to $\cL_0$, or if its final stage fails the test at the first dyadic length $t\ge10^6\Delta$. It returns a point only on a passing test, and that test is sound for every $\Delta$. We first prove that it succeeds when $\Delta\ge\Dg$, and then bound its cost for every $\Delta$.

\emph{Screening.} Assume $\Delta\ge\Dg$ until the paragraph on the cost. For a list $\cL\supseteq\cL_0$ put $D_{\mathrm{far}}(\cL)=\sum_{i\notin\cL,\ r_i\notin[1/4,4]}E_i$. On $[1/4,4]$ we have $E_i+4\le6.25$, and $\sum_{i\notin\cL}E_i\le\Dg\le\Delta$, so
\[
 \norm{z_{*,\cL^c}}^2=\sum_{i\notin\cL}E_i(E_i+4)\le D_{\mathrm{far}}(\cL)^2+7\Delta .
\]
Start with $\cL=\cL_0$ and $\hat D_0=\Delta\ge D_{\mathrm{far}}(\cL_0)$. While $\hat D_j>2\sqrt\Delta$, put
\[
 \Delta_j=\Delta2^{-j},\qquad t_j=\lceil512\Delta_j\rceil,\qquad \hat D_{j+1}=\hat D_j^2/(16\Delta_j).
\]
Run $t_j$ reduced Halpern steps from $p_0=0$ on $\cL^c$, with tolerance $\gamma_t=10^{-8}/[(1+\Delta)^2(t+1)^2]$ at every evaluation. If $\cL^c$ is empty skip the steps, and if $\cL$ is empty use the frame map itself. Let $\tilde p$ be the computed last iterate and $y_i=\xi(\tilde p_i)$ for $i\in\cL^c$. As in the proof of Theorem~\ref{thm:s:general}, the computed and exact iterates differ by at most $t\gamma_t$, and the potentials $\mathcal E$ differ by at most $(R_{\cL^c}+1)t\gamma_t\le10^{-6}$, since $R_{\cL^c}\le\sqrt{\Delta^2+7\Delta}\le\Delta+4$. If $D_{\mathrm{far}}(\cL)\le\hat D_j$, then Lemma~\ref{lem:s:inner} and Lemma~\ref{lem:core} give
\[
 \sum_{i\in\cL^c}\Big(\frac{r_i}{y_i}+\frac{y_i}{r_i}-2\Big)\le\frac{\hat D_j^2+7\Delta}{4(t_j+1)}+10^{-6}.
\]
Add to $\cL$ every $i\in\cL^c$ with $y_i\notin[1/2,2]$. For a remaining $i$ with $r_i>4$, the left summand is at least $r_i/2+2/r_i-2\ge E_i/5$, because $5(r/2+2/r-2)-(r+1/r-2)=3r/2+9/r-8>0$ for $r>4$. The case $r_i<1/4$ is symmetric. Since $\hat D_j^2>4\Delta$ and $\Delta_j\le\Delta$, the new list satisfies
\[
 D_{\mathrm{far}}(\cL)\le5\Big[\frac{\hat D_j^2+7\Delta}{2048\Delta_j}+10^{-6}\Big]\le\frac{55}{8192}\cdot\frac{\hat D_j^2}{\Delta_j}+5\cdot10^{-6}\le\hat D_{j+1}.
\]
This proves the invariant $D_{\mathrm{far}}(\cL)\le\hat D_j$. The recursion gives $\hat D_j/\Delta_j=8^{-(2^j-1)}$, so the loop ends after $O(1+\ln(1+\ln\Delta))$ batches, and the batches use at most $1024\Delta+O(1+\ln(1+\ln\Delta))$ steps.

\emph{Added columns.} Indices with true ratio outside $[3/4,4/3]$ have $E_i\ge1/12$, so there are at most $12\Delta$ of them. Any other added index has relative factor $y_i/r_i$ at least $3/2$ or at most $2/3$, so it contributes at least $1/6$ to the sum above at its batch. That sum is at most $(11/8192)\Delta_j+10^{-6}\le0.0014\Delta_j+10^{-6}$. Indeed $\hat D_j\le\Delta_j$ bounds the first term of the right side of the display by $\Delta_j/2048$, and $\Delta_j\ge\hat D_j>2\sqrt\Delta$ gives $\Delta<\Delta_j^2/4$, which bounds the second term by $7\Delta_j/8192$. The $\Delta_j$ sum to at most $2\Delta$. So at most $12.02\Delta\le1000\Delta$ columns are added, and all of them come from the one frame. The first abort does not occur.

\emph{Final stage.} Now $D_{\mathrm{far}}(\cL)\le2\sqrt\Delta$, so $R_{\cL^c}^2\le11\Delta$. For $t=1,2,4,\ldots$ run $t$ reduced steps from $0$ with tolerance $\gamma_t$, solve the inner system once more at the last input, and evaluate the test of Lemma~\ref{lem:cert}; stop when it passes. We show that it passes for every $t\ge10^6\Delta$, so the second abort does not occur and the trial returns a point. The energy argument gives $D_{\cL^c}(\tilde p)<10^{-4}$, so every relative ratio $y_i/r_i$ lies in $(1/2,2)$. Also $\max\{r_i,1/r_i\}\le1+|z_{*,i}|\le1+\sqrt{11\Delta}$. So both weights $y_i$ and $1/y_i$ are at most $2(1+\sqrt{11\Delta})$ on $\cL^c$. By Lemma~\ref{lem:core} and nonexpansiveness, the trusted residual is at most $2\sqrt{11\Delta}/(t+1)+(2t+1)\gamma_t$. On $\cL$ both weighted norms are at most $3\gamma_t$ by Lemma~\ref{lem:s:ell}. Hence, with $\Delta\ge1$,
\[
 \rho\le\frac{4(1+\sqrt{11\Delta})\sqrt{11\Delta}}{10^6\Delta}+10^{-7}\le6\cdot10^{-5}<\tfrac1{11}.
\]

\emph{Cost of the capped trial.} Now let $\Delta\ge1$ be arbitrary. Besides the $|\cL_0|$ columns of the initial list and the two calls for the offset, the trial uses calls in three places. (i) The batches are fixed by $\Delta$ alone: the recursion for $\hat D_j$ and the lengths $t_j$ do not depend on the data. The number $J$ of batches satisfies $8^{2^j-1}<\sqrt\Delta/2$ for every $j<J$, so $J\le1+\log_2(1+\ln\Delta)\le1.5\Delta$, and the batches use at most $\sum_j(512\Delta_j+1)\le1024\Delta+1.5\Delta$ evaluations, one call each. (ii) The first abort limits the added columns to $1000\Delta$ calls. (iii) The second abort stops the final stage at the first dyadic $t^\circ\ge10^6\Delta$, and $t^\circ<2\cdot10^6\Delta$. A run of length $t$ uses $t$ evaluations and one more call for the residual at the output, so the final stage uses at most $\sum_{t\le t^\circ\text{ dyadic}}(t+1)\le2t^\circ+\log_2t^\circ+1\le4\cdot10^6\Delta+22+\log_2\Delta\le(4\cdot10^6+23)\Delta$ calls. The three parts add up to at most $(4\cdot10^6+2050)\Delta\le4.003\cdot10^6\Delta$. This bound holds whether or not $\Delta\ge\Dg$, because neither abort depends on the analysis above.

\emph{Unknown $\Delta$.} Run capped trials at $\Delta=1,2,4,\ldots$, all from $\cL_0$ and in the one frame, with shared columns. Accept only on a passing test. The first trial with $\Delta\ge\max\{1,\Dg\}$ succeeds, and its budget is below $2(1+\Dg)$. The geometric sum of the trial costs is below $4\cdot4.003\cdot10^6(1+\Dg)$, and with the $|\cL_0|$ columns and the two offset calls the total stays below $|\cL_0|+2\cdot10^7(1+\Dg)$.

\emph{Arithmetic.} On every trial, valid or not, the exact outer iterates stay within $\norm{z_{*,\cL^c}}\le\sqrt n\,w$ of $z_{*,\cL^c}$, and the computed ones within $t\gamma_t$ more. So \eqref{eq:s:size} and Lemma~\ref{lem:s:ell} give polynomial work. An outer evaluation with $k'\ge1$ cached columns costs $O\big(nk'+(k')^4\ln(2nw(1+\Delta)(t+1))\big)$ operations beyond coordinatewise work. The tolerances never use $w$.
\end{proof}

\section{Warm starts: both directions of a basis change}\label{sec:exchange}

After a change of data, a variable that enters the optimal basis grows by a factor of order $1/\tau$, and a variable that leaves it shrinks by the same factor. The two errors have opposite signs. We treat them with one device: on the old basic side we follow the slack, and on the old nonbasic side we follow the primal variable. Both kinds of switch then appear as a large value on the same side of the new affine equations. The choice is made from the prediction alone, before the new basis is known. The resulting iteration uses two calls to the old projection per step, also when the right-hand side changes. Warm starts of interior-point methods after a data change have a long practical history \cite{Gondzio98,YW02,GG03,JY08}; here the question is what one factorization at the old centre can certify.

We first give a screening bound that uses no optimal solution (Theorem~\ref{th:finiteexchange}). We then derive its hypotheses from conditions on two LPs (Theorem~\ref{th:warm}), prove a logarithmic rate (Theorem~\ref{th:logwarm}), and explain why the one-sided methods do not suffice. The section ends with the proof of Theorem~\ref{th:lead}.

\subsection{An exchange of primal and dual coordinates}

We use the orthant frame of Section~\ref{sec:finish}. The prediction is normalized to $d=\one$, so $\xi=x/d$ and $\sigma=d\odot s/\tau$ (entrywise), the target is $\xi_*=r$, $\sigma_*=1/r$, and $\Pi$ is the tangent projection in this frame with $\Gamma=2\Pi-I$. Every affine pair satisfies $\xi-\sigma=\Gamma(\xi+\sigma)+h$ (Section~\ref{sec:core}).

Let $B$ be \emph{any} index set and $\Bc$ its complement. When $d$ is the old $\tau$-centre, the intended choice is $B=\{i:d_i>\sqrt\tau\}$. Order the coordinates as $B,\Bc$ and put
\[
 J_0=\diag(-I_B,I_{\Bc}),\qquad
 Y=\tau(\sigma_B,\xi_{\Bc}),\qquad V=(\xi_B,\sigma_{\Bc}).
\]
At the target $Y_*\odot V_*=\tau\one$. A leaving variable has a large $\sigma_B$ and an entering variable has a large $\xi_{\Bc}$. In both cases $Y_*$ is large and $V_*$ is small. Since $X:=Y+\tau V=\tau(\xi+\sigma)$ and $Y-\tau V=\tau J_0(\xi-\sigma)$, every affine pair satisfies
\[
 X=Y+\tau V,\qquad Y-\tau V=J_0(\Gamma X+\tau h).
\]
Conversely every $X$ gives a unique affine pair, namely
\begin{equation}\label{eq:exchange}
 Y=J_YX+\tfrac{\tau}{2}J_0 h,\quad V=J_VX-\tfrac12 J_0h,\qquad
 J_Y=\tfrac12(I+J_0\Gamma),\quad J_V=\tfrac{1}{2\tau}(I-J_0\Gamma).
\end{equation}
The matrix $J_0\Gamma$ is orthogonal. Expanding $\ip{(I+J_0\Gamma)v}{(I-J_0\Gamma)v}$ and the two squared norms gives, for every vector $v$,
\begin{equation}\label{eq:exchangeorth}
 \ip{J_Yv}{J_Vv}=0,\qquad \norm{J_Yv}^2+\tau^2\norm{J_Vv}^2=\norm v^2.
\end{equation}
In particular $\norm{J_Y}_{\op}\le1$, and for two affine pairs $\ip{\Delta Y}{\Delta V}=0$. No invertibility of $J_Y$ is needed. The number
\[
 L=\max\{1,\norm{J_V}_{\op}\}
\]
measures how much of a change of $X$ appears on the $V$ side. It is a parameter of the analysis; no algorithm computes it or the matrices in \eqref{eq:exchange}.

The set $B$ is the old side of the exchange. It is not a list for the finishing procedure. The iteration needs the target offset $h$ of Section~\ref{sec:core}. For a change of cost, $d$ itself is the primal particular point. For a change of the right-hand side to $b_1$ one also needs the new primal offset; in the frame it is $\diag(d)A^\top(A\diag(d)^2A^\top)^{-1}b_1$ after dependent rows are removed. This is a constant number of solves with the stored factorization, and we count them. A tangent projection alone does not encode a new affine translate.

\begin{lemma}[Two calls per step]\label{lem:exchange}
Fix $\eta>0$ and a decreasing scalar function $f$, used entrywise, such that $u\mapsto u-\eta f(u)$ maps onto $\R$ and $V_*=f(Y_*)$. At $X$ evaluate \eqref{eq:exchange} and compute
\begin{equation}\label{eq:exchangeiteration}
 u-\eta p=Y-\eta V,\qquad p=f(u),\qquad
 \delta=Y-u,\qquad \mathcal T X=X-(J_Y+\eta J_V)^\top \delta.
\end{equation}
Then $\mathcal T$ fixes $X_*=Y_*+\tau V_*$. If $\eta L\le1/2$, then $\mathcal T$ is nonexpansive and
\begin{equation}\label{eq:exchangeenergy}
 \norm{X-X_*}^2-\norm{\mathcal T X-X_*}^2
 \ \ge\ \tfrac34\norm\delta^2+2\eta\,\ip{u-Y_*}{V_*-p}.
\end{equation}
One step uses two calls to the old projection and $n$ scalar solves.
\end{lemma}
The scalar solves are well posed: $u-\eta f(u)$ is strictly increasing, so $u$ is unique. The lemma turns the monotone scalar law $p=f(u)$ into a nonexpansive map whose energy decrease contains a cross term. This cross term will detect switches.

\begin{proof}
For two inputs write $\Delta$ for differences. From $\eta(V-p)=Y-u=\delta$ we get $\Delta u=\Delta Y-\Delta \delta$ and $\Delta p=\Delta V-\Delta \delta/\eta$. The linear parts of \eqref{eq:exchange} give $(J_Y+\eta J_V)\Delta X=\Delta Y+\eta\Delta V$. Using $\ip{\Delta Y}{\Delta V}=0$,
\[
 \ip{\Delta X}{(J_Y+\eta J_V)^\top\Delta \delta}
 =\ip{\Delta Y}{\Delta \delta}+\eta\ip{\Delta V}{\Delta \delta}
 =\norm{\Delta \delta}^2-\eta\ip{\Delta u}{\Delta p}.
\]
By \eqref{eq:exchangeorth}, $\norm{(J_Y+\eta J_V)v}^2=\norm{v}^2+(\eta^2-\tau^2)\norm{J_Vv}^2\le(1+\eta^2L^2)\norm v^2$. Expanding the square of $\Delta X-(J_Y+\eta J_V)^\top\Delta \delta$ therefore gives
\[
 \norm{\mathcal T X-\mathcal T X'}^2\le\norm{\Delta X}^2-(1-\eta^2L^2)\norm{\Delta \delta}^2+2\eta\ip{\Delta u}{\Delta p}.
\]
Since $f$ is decreasing, $\ip{\Delta u}{\Delta p}\le0$, and $\eta L\le1/2$ gives nonexpansiveness. At $X_*$ the pair is $(Y_*,V_*)$; the scalar equation has the solution $u=Y_*$, so $\delta=0$ and $\mathcal T X_*=X_*$. Taking $X'=X_*$ gives \eqref{eq:exchangeenergy}. For the count: $Y$ and $V$ need $\Gamma X$, and $(J_Y+\eta J_V)^\top \delta=\frac12(1+\frac\eta\tau)\delta+\frac12(1-\frac\eta\tau)\Gamma J_0\delta$ needs $\Gamma J_0\delta$, since $\Gamma^\top=\Gamma$. We charge both calls in all cases.
\end{proof}

\subsection{Screening with no list}

Take $f(u)=\tau/u$ on $u>0$. The scalar solve in coordinate $i$ is the positive root of $u_i^2-(Y_i-\eta V_i)u_i-\eta\tau=0$. The cross term in \eqref{eq:exchangeenergy} is then a symmetric distance on the $V$ side:
\[
 \ip{u-Y_*}{V_*-p}
   =\tau\sum_i\Big(\frac{p_i}{V_{*,i}}+\frac{V_{*,i}}{p_i}-2\Big)=\tau D(p,V_*),
\]
where $D$ is the symmetric distance of the orthant log barrier. We charge each missed switch to this quantity. The anchor $X_0=2\tau\one$ corresponds to the prediction, and since $X=\tau(\xi+\sigma)$ it has the squared radius
\begin{equation}\label{eq:exR}
 R_X^2=\norm{X_0-X_*}^2=\tau^2\sum_i E_i^2 .
\end{equation}
This value does not depend on $B$, even if $B$ is a poor choice.

\begin{theorem}[Screening by the exchange]\label{th:finiteexchange}
Let $B$ be any index set and $S$ any set of $k$ indices, and put $\Dg=\sum_{i\notin S}E_i$ and $K=1+k+\Dg$. Assume that for some $\alpha>0$
\begin{equation}\label{eq:exmargin}
                Y_{*,i}\ge \alpha,\qquad V_{*,i}\le1/8\qquad(i\in S).
\end{equation}
No condition is imposed on individual ratios outside $S$. Then a deterministic algorithm that is given $B$ returns a point passing Lemma~\ref{lem:cert} with one factorization and
\[
 O\Big(\min\Big\{ n,\ (1+\ln L)^2
             \big[K+R_X^2(L^2+L/\alpha)\big]\Big\}\Big)
\]
calls; for $S=\varnothing$ the term $L/\alpha$ is absent. The algorithm uses none of $S,k,\Dg,\alpha,L,w$. Its local work is polynomial in $n$, the call bound and $\ln(2w)$.
\end{theorem}
The theorem says that the exchange turns both directions of a switch into one detectable event. It needs no optimal solution and no ratio bound off $S$: false positives are paid for by the radius, not by a box.

\begin{proof}
\emph{One trial with a good step.} Let $1/(4L)<\eta\le1/(2L)$. Run the Halpern iteration of Lemma~\ref{lem:core} \cite{Halpern67,Lieder21} on $\mathcal T$ with anchor $X_0$. At iterate $t$ compute $u,p$ and form the candidate list $\cL_t=\{i:p_i<1/4\}$. Lemma~\ref{lem:core} and \eqref{eq:exchangeenergy} give
\[
 \norm{X_t-X_*}\le R_X,\qquad
 \tfrac34\norm\delta^2+2\eta\tau D(p,V_*)\le \frac{R_X^2}{t+1}.
\]
Since $p-V_*=(V-V_*)-\delta/\eta$, $\norm{V-V_*}\le L\norm{X_t-X_*}$ and $\norm \delta\le 2R_X$, we have $\norm{p-V_*}\le LR_X+2R_X/\eta\le 9LR_X$.

\emph{No switch is missed.} Suppose $i\in S$ and $p_i\ge1/4\ge2V_{*,i}$. Using $\tau/V_{*,i}=Y_{*,i}$, its term in $\tau D(p,V_*)$ is
\[
 Y_{*,i}\,p_i\Big(1-\frac{V_{*,i}}{p_i}\Big)^2\ \ge\ \alpha\cdot\frac14\cdot\frac14=\frac{\alpha}{16}.
\]
Hence $2\eta\alpha/16\le R_X^2/(t+1)$, and $t+1>8R_X^2/(\eta\alpha)$ ensures $S\subseteq\cL_t$.

\emph{Few false positives.} Let $i\notin S$ lie in $\cL_t$. Since $V_{*,i}$ is $r_i$ or $1/r_i$, either $V_{*,i}<1/2$, so $E_i\ge1/2$ and there are at most $2\Dg$ such $i$; or $V_{*,i}\ge1/2$, so $(p_i-V_{*,i})^2\ge1/16$ and there are at most $16\cdot81L^2R_X^2$ such $i$. Thus, once $S\subseteq\cL_t$,
\[
     |\cL_t|\le k+2\Dg+1296L^2 R_X^2,\qquad
     \sum_{i\notin \cL_t}E_i\le \Dg .
\]
Theorem~\ref{th:finish} with the list $\cL_t$ then costs $O(K+L^2R_X^2)$ calls, and the screening costs $O(1+R_X^2/(\eta\alpha))=O(1+LR_X^2/\alpha)$ calls. The bound on false positives holds even when many unchanged variables move a little.

\emph{Unknown parameters.} Use dyadic budgets $Q=1,2,4,\ldots$, truncated at $n$. At a budget $Q<n$, for each integer $j\ge0$ with $t=\lfloor Q/(j+1)^2\rfloor\ge1$, run a fresh trial of length $t$ with $\eta=2^{-j-1}$. Discard the list if it has more than $t$ elements, before any of its columns are requested. Otherwise run the capped trial of Theorem~\ref{th:finish} at budget $t$, with $\cL_t$ as initial list. Accept only a point that passes Lemma~\ref{lem:cert}. The screening run uses $2t$ calls, and by Theorem~\ref{th:finish} the capped trial uses at most $|\cL_t|+2+4.003\cdot10^6t\le4.004\cdot10^6t+2$ calls, whether or not the list is good. So each trial costs $O(t)$ calls, and a budget costs $O(Q\sum_j(j+1)^{-2})=O(Q)$. For $j=\lceil\log_2L\rceil$ the step $\eta$ lies in $(1/(4L),1/(2L)]$, and $j+1=O(1+\ln L)$. This trial succeeds once $t+1>32LR_X^2/\alpha\ge8R_X^2/(\eta\alpha)$ and $t\ge2K+1296L^2R_X^2$. Indeed, then $S\subseteq\cL_t$, the list has at most $k+2\Dg+1296L^2R_X^2\le t$ elements, and its missed error $\sum_{i\notin\cL_t}E_i\le\Dg$ is at most $t$, so the capped trial at budget $t$ returns a point. Both conditions hold once $t\ge1296\,[K+R_X^2(L^2+L/\alpha)]$, which happens at a budget within the stated bound; the budgets form a geometric sum. At $Q=n$ read all columns and apply Lemma~\ref{lem:s:ell} to the whole problem with tolerance $10^{-3}$, as in Section~\ref{sec:pursuit}. This ends the search also when $B$ is a poor choice.

A failed screening trial uses only a fixed number of matrix products and scalar operations. The only information it passes to the finishing solver is a list, so the bounds of the capped trial in Theorem~\ref{th:finish}, which hold for every list and every budget, apply unchanged.
\end{proof}

All arithmetic is exact. A trial with $\eta>1/(2L)$ here, or with $\hat\kappa<\kappa$ in Theorem~\ref{th:logwarm}, need not be nonexpansive, and its iterates can have entries exponentially large in $t$. This matters only in a bit model, since acceptance rests on Lemma~\ref{lem:cert} alone.

The margin condition \eqref{eq:exmargin} can be relaxed. Indices of $S$ that fail it can be removed from $S$ and their errors charged to $\Dg$. More generally, the same computation shows that at any length $t$ the missed indices with $V_{*,i}\le1/8$ have total $Y_*$ mass at most $8R_X^2/(\eta(t+1))$. The cutoff $\alpha$ is thus needed only for the switches that we want to detect one by one. Theorem~\ref{th:finiteexchange} states a sufficient condition on the original projection and the target; it assumes no optimal basis and certifies no condition number.

\subsection{Warm starts for two LPs with a common matrix}

Consider the two problems
\[
 \min\{c_j^\top x: Ax=b_j,\ x\ge0\},\qquad
 s=c_j-A^\top y,\qquad j=0,1,
\]
with $A$ of full row rank (redundant rows are removed consistently). Assume that each problem has a unique primal and a unique dual optimum, and that they are strictly complementary. Let $B_j$ be the set of positive primal entries and $\bar B_j$ its complement. The columns $A_{B_j}$ are independent: a dependence would give a small feasible displacement in both directions with no change of objective. They span $\R^m$: otherwise the dual optimum could move slightly in a direction orthogonal to them, keeping feasibility by strict complementarity and the objective by $b_j=A_{B_j}x^{\rm opt}_{B_j}$. So $B_j$ is a basis, and we write $\mathsf T_j=A_{B_j}^{-1}A_{\bar B_j}$ for its tableau.

Let $0<\mu\le1\le M_0$ bound from below and above the entries of the four positive blocks: the two basic primal vectors and the two nonbasic slack vectors. Put
\[
 \Lambda=\max\{1,\norm{\mathsf T_0}_{\op},\norm{\mathsf T_1}_{\op}\},\qquad
 \kappa=\max\{\mu^{-1},M_0,\Lambda\}.
\]
These quantities refer to physical coordinates. The small-parameter range is
\begin{equation}\label{eq:warmsmall}
                 0<\tau\le\frac{\mu^2}{32\Lambda\sqrt n}.
\end{equation}
No algorithm checks this condition or its ingredients.

\begin{lemma}[Central coordinates and the old tableau]\label{lem:warmgeom}
Assume \eqref{eq:warmsmall}. In each problem every central counterpart of a positive optimal entry lies in $[\mu/2,2M_0]$, and the complementary entry is $\tau$ divided by it. Let $d=x_{0,\tau}$ be the exact old centre. Then the default set $\{i:d_i>\sqrt\tau\}$ equals $B_0$. Take $B=B_0$, $S=B_0\triangle B_1$, $\bar S$ its complement, and
\[
     \alpha=\frac{\mu^2}{4},\quad \alpha_+=4M_0^2,\quad
     \gamma=\frac{\mu}{4M_0},\quad \gamma_+=\frac{4M_0}{\mu},\quad L_+=\frac{4\Lambda}{\mu^2} .
\]
Then, for the target $x_*=x_{1,\tau}$,
\begin{align*}
 \alpha\le Y_{*,i}\le \alpha_+,\quad V_{*,i}\le1/8 &\qquad(i\in S),\\
 \gamma\le V_{*,i}\le \gamma_+ &\qquad(i\in \bar S),\qquad\text{and}\qquad L\le L_+ .
\end{align*}
In particular each switched ratio or its reciprocal lies in $[\alpha/\tau,\alpha_+/\tau]$.
\end{lemma}

\begin{proof}
Fix $j$ and write $B=B_j$, $\bar B=\bar B_j$, $\mathsf T=\mathsf T_j$. Primal substitution gives $x_B=x^{\rm opt}_B-\mathsf Tx_{\bar B}$ for every feasible $x$. Dual substitution gives $s_{\bar B}=s^{\rm opt}_{\bar B}+\mathsf T^\top s_B$ for every dual slack. On the central path $x_{\bar B}=\tau/s_{\bar B}$ and $s_B=\tau/x_B$, so the vector of large components $\zeta=(x_B,s_{\bar B})$ solves
\[
 \zeta=\zeta^{\rm opt}+
 \begin{pmatrix}0&-\mathsf T\\ \mathsf T^\top&0\end{pmatrix}(\tau/\zeta).
\]
Consider the closed box of radius $\mu/2$ in the maximum norm about $\zeta^{\rm opt}$. On it $\zeta\ge\mu/2$ entrywise. The displacement on the right has Euclidean norm at most $\Lambda\cdot2\tau\sqrt n/\mu\le\mu/16$, so the right side maps the box into itself. It is Lipschitz in the Euclidean norm with constant at most $4\Lambda\tau/\mu^2\le1/(8\sqrt n)<1$. Its fixed point gives positive vectors $x,s$ that satisfy the affine equations and $x\odot s=\tau\one$, which is the centre. Its big entries lie within $\mu/16$ of optimal ones, hence in $[\mu/2,2M_0]$. For $d=x_{0,\tau}$ we have $d_i\ge\mu/2>\sqrt\tau$ on $B_0$ and $d_i\le2\tau/\mu<\sqrt\tau$ on $\bar B_0$, since $\sqrt\tau\le\mu/\sqrt{32}$.

Put $d^{\mathrm{ex}}=(d_B,\tau/d_{\Bc})$ with $B=B_0$; both blocks of $d^{\mathrm{ex}}$ are big old components. In the exchanged coordinates
\[
     Y=d^{\mathrm{ex}}\odot (s_B,x_{\Bc}),\qquad V=(x_B,s_{\Bc})/d^{\mathrm{ex}} .
\]
On $S$ the entry $Y_{*,i}$ is a product of an old big component and a new big component: $d_is_{1,i}$ for a leaving index and $s_{0,i}x_{1,i}$ for an entering one. Off $S$ the entry $V_{*,i}$ is a ratio of two such components. This gives the bounds on $Y_{*,S}$ and $V_{*,\bar S}$, and $V_{*,i}=\tau/Y_{*,i}\le\tau/\alpha\le1/(8\Lambda\sqrt n)\le1/8$ on $S$. The switched ratio or reciprocal equals $Y_{*,i}/\tau$.

Substituting the old basis into the new affine equations expresses every new affine pair as a graph:
\begin{equation}\label{eq:graphwarm}
 V=v_0+\mathcal M Y,\qquad
 \mathcal M=\begin{pmatrix}0&-\mathsf T^{\mathrm{ex}}\\ (\mathsf T^{\mathrm{ex}})^\top&0\end{pmatrix},
 \qquad \mathsf T^{\mathrm{ex}}=\diag(d^{\mathrm{ex}}_B)^{-1}\,\mathsf T_0\,\diag(d^{\mathrm{ex}}_{\Bc})^{-1},
\end{equation}
with $v_0=(A_B^{-1}b_1,\ c_{1,\Bc}-\mathsf T_0^\top c_{1,B})/d^{\mathrm{ex}}$. Since every entry of $d^{\mathrm{ex}}$ is at least $\mu/2$, $\norm{\mathcal M}_{\op}=\norm{\mathsf T^{\mathrm{ex}}}_{\op}\le L_+$. Comparing \eqref{eq:graphwarm} with \eqref{eq:exchange} for all $X$ gives $J_V=\mathcal MJ_Y$, so $L\le\max\{1,L_+\norm{J_Y}_{\op}\}\le L_+$. The tableau and $v_0$ are used only in this proof.
\end{proof}

Condition \eqref{eq:warmsmall} describes the terminal phase of a path-following run: in physical units $\tau$ is of order $\mu^2/(\Lambda\sqrt n)$. It is sufficient, not necessary.

\begin{theorem}[Certified warm start with no supplied condition bound]\label{th:warm}
Consider the two LPs above with unique strictly complementary optima. Let the prediction be $d=x_{0,\tau}$, the exact old centre, and let the target be $x_{1,\tau}$ with $\tau$ in \eqref{eq:warmsmall}. Let $k=|B_0\triangle B_1|$, let $\Dg$ be the sum of $E_i$ over the complement of $B_0\triangle B_1$, and $K=1+k+\Dg$. Both $b$ and $c$ may change. With one factorization at $d$, and $O(1)$ solves with the stored factorization for the new offset when the right-hand side changes, a deterministic algorithm returns a point passing Lemma~\ref{lem:cert} with
\begin{align*}
 &O\Big(\min\Big\{n,\ (1+\ln L_+)^2
       \big[K+(L_+^2+L_+/\alpha)(\alpha_+^2 k+\gamma_+\tau^2 \Dg)\big]\Big\}\Big)\\
 &\qquad=O\big(\min\{n,\ 2^{10}\kappa^{10}(1+\ln 4\kappa^3)^2\,K\}\big)
 =O\big(\min\{n,\ \kappa^{10}(1+\ln\kappa)^2K\}\big)
\end{align*}
calls and polynomial local work, where $\alpha=\mu^2/4$, $\alpha_+=4M_0^2$, $\gamma_+=4M_0/\mu$ and $L_+=4\Lambda/\mu^2$. It uses no optimal index set, no error estimate and no condition bound.
\end{theorem}
For fixed $\kappa$ a warm start thus costs $O(K)$ calls with the old factorization, whatever the direction of each switch.

\begin{proof}
On $S$, $V_{*,i}\le1/8$ gives $E_i=Y_{*,i}/\tau+V_{*,i}-2\le Y_{*,i}/\tau$, so $\tau^2E_i^2\le\alpha_+^2$. Off $S$, $E_i\le\max\{V_{*,i},1/V_{*,i}\}\le\gamma_+$, so $\tau^2E_i^2\le\gamma_+\tau^2E_i$. By \eqref{eq:exR}, $R_X^2\le \alpha_+^2k+\gamma_+\tau^2\Dg$. Lemma~\ref{lem:warmgeom} gives \eqref{eq:exmargin} with margin $\alpha$ and $L\le L_+$, and the bound of Theorem~\ref{th:finiteexchange} increases with $L$ and $R_X$. This proves the first bound; no factor-two promise on the unchanged coordinates is used.

For the second form, $L_+\le4\kappa^3$ and, since $\Lambda\ge1$, $L_+^2+L_+/\alpha=16\Lambda(\Lambda+1)/\mu^4\le32\Lambda^2/\mu^4$. Hence $(L_+^2+L_+/\alpha)\alpha_+^2k\le 2^9\Lambda^2M_0^4\mu^{-4}k\le2^9\kappa^{10}k$. By \eqref{eq:warmsmall}, $\tau^2\le\mu^4/(1024\Lambda^2n)$, so $(L_+^2+L_+/\alpha)\gamma_+\tau^2\Dg\le M_0\Dg/(8\mu n)\le\kappa^2\Dg/8$. The bracket is therefore at most $(1+2^9\kappa^{10})K\le2^{10}\kappa^{10}K$. Finally $(1+\ln L_+)^2\le(1+\ln4\kappa^3)^2\le9(1+\ln\kappa)^2$, since $1+\ln4<3$ and $L_+\le4\kappa^3$. This gives the second and the third form.
\end{proof}

\begin{remark}[Scaling]
Rescale the columns: $x\mapsto\diag(\vartheta)x$ and $s\mapsto\diag(\vartheta)^{-1}s$ for a positive vector $\vartheta$, with $A$ and $c$ changed accordingly. The centres transform in the same way, so $\xi$, $\sigma$, $\Pi$ and $h$ are unchanged. Hence the exchange operator $\mathcal T$ for a given $B$ and $\eta$, the call counts, and the quantities that drive the proofs ($\norm{\mathcal M}_{\op}$, $\norm{\mathcal M_{SS}^{-1}}_{\op}$, the range of $Y_{*,S}$ and of $V_{*,\bar S}$) are invariant. The parameter $\kappa$ is not invariant, and neither is the default threshold $\sqrt\tau$ for $B$. Thus $\kappa$ is a convenient sufficient bound, not the intrinsic one. In the algorithms of the next subsection the step $\eta$ derived from $\kappa$ could instead be searched dyadically, exactly as in Theorem~\ref{th:finiteexchange}.
\end{remark}

\subsection{A logarithmic rate with bounded changes of basis}\label{sec:warmfast}

The screening theorem uses no inverse on the switched set. For a faster rate we use such an inverse in the analysis. We separate a guarantee under a supplied condition bound from a return that is certified when no bound is given.

\begin{lemma}[Pivot on the switched coordinates]\label{lem:warmpivot}
Under the assumptions of Lemma~\ref{lem:warmgeom}, if $S\ne\varnothing$ then $\mathcal M_{SS}$ is invertible and
\[
                   \norm{\mathcal M_{SS}^{-1}}_{\op}\le 4M_0^2\Lambda .
\]
\end{lemma}

\begin{proof}
Let $S_{\rm out}=B_0\setminus B_1$ and $S_{\rm in}=B_1\setminus B_0$. They have the same size, since both bases have $m$ elements. In the coordinates of the old basis, $A_{B_0}^{-1}A=[\,I\ \ \mathsf T_0\,]$. The new basis consists of the retained unit columns and the entering columns $(\mathsf T_0)_{:,S_{\rm in}}$. With rows ordered as $B_0\cap B_1$, $S_{\rm out}$, the matrix $A_{B_0}^{-1}A_{B_1}$ is block upper triangular with diagonal blocks $I$ and $(\mathsf T_0)_{S_{\rm out},S_{\rm in}}$. It is invertible, so this block is invertible, and the corresponding block of the inverse $A_{B_1}^{-1}A_{B_0}$ is $(\mathsf T_0)_{S_{\rm out},S_{\rm in}}^{-1}$. That block expresses the old columns $S_{\rm out}\subseteq \bar B_1$ in the new basis, restricted to the rows $S_{\rm in}$; so it equals $(\mathsf T_1)_{S_{\rm in},S_{\rm out}}$, of norm at most $\Lambda$.

Since $S_{\rm out}\subseteq B_0$ and $S_{\rm in}\subseteq \bar B_0$, the block $\mathcal M_{SS}$ is skew with off-diagonal block $\mathsf T^{\mathrm{ex}}_{S_{\rm out},S_{\rm in}}$, and $\norm{\mathcal M_{SS}^{-1}}_{\op}=\norm{(\mathsf T^{\mathrm{ex}}_{S_{\rm out},S_{\rm in}})^{-1}}_{\op}$. Now $(\mathsf T^{\mathrm{ex}}_{S_{\rm out},S_{\rm in}})^{-1}=\diag(d^{\mathrm{ex}}_{S_{\rm in}})\,(\mathsf T_1)_{S_{\rm in},S_{\rm out}}\diag(d_{S_{\rm out}})$, and both diagonal factors are big old components, of norm at most $2M_0$.
\end{proof}

Fix a trial bound $\hat\kappa\ge1$ for $\kappa$ and put
\[
 \theta_{\hat\kappa}=\frac{1}{4\hat\kappa^2},\qquad \omega_{\hat\kappa}=8\hat\kappa^2=\frac{2}{\theta_{\hat\kappa}},\qquad L_{\hat\kappa}=4\hat\kappa^3,\qquad
 \eta_{\hat\kappa}=\frac{1}{2L_{\hat\kappa}}.
\]
We analyse the case $\hat\kappa\ge\kappa$. By Lemma~\ref{lem:warmgeom}, the big members of the complementary pairs, $Y_{*,S}$ and $V_{*,\bar S}$, lie in $[\theta_{\hat\kappa},1/\theta_{\hat\kappa}]$. The small members are at most $4\hat\kappa^2\tau\le1/\theta_{\hat\kappa}$. Also $L_+\le L_{\hat\kappa}$ and $4M_0^2\Lambda\le L_{\hat\kappa}$. In \eqref{eq:exchangeiteration} replace $f$ by the extended graph
\begin{equation}\label{eq:extended}
 f(u)=
 \begin{cases}
 \omega_{\hat\kappa}+\tau/\omega_{\hat\kappa}-u,&u\le\tau/\omega_{\hat\kappa},\\
 \tau/u,&\tau/\omega_{\hat\kappa}\le u\le \omega_{\hat\kappa},\\
 \omega_{\hat\kappa}+\tau/\omega_{\hat\kappa}-u,&u\ge \omega_{\hat\kappa} .
 \end{cases}
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95]
 \draw[guide] (-0.6,-0.6) -- (4.0,4.0);
 \node[note,anchor=west] at (3.55,3.85) {$p=u$};
 \draw[axis] (-0.9,0) -- (4.5,0) node[lab,anchor=west] {$u$};
 \draw[axis] (0,-0.9) -- (0,4.5) node[lab,anchor=south] {$p$};
 \draw[guide,dashed] (1/3,3) -- (3,1/3);
 \draw[curve,cblue,domain=0.3333:3,samples=80] plot (\x,{1/\x});
 \draw[curve,corange] (-0.7,{10/3+0.7}) -- (1/3,3);
 \draw[curve,corange] (3,1/3) -- (4.1,{10/3-4.1});
 \node[dot=ink] at (1/3,3) {};
 \node[dot=ink] at (3,1/3) {};
 \node[lab,anchor=west] at (0.45,3.1) {$(\tau/\omega_{\hat\kappa},\,\omega_{\hat\kappa})$};
 \node[lab,anchor=south west] at (3.05,0.4) {$(\omega_{\hat\kappa},\,\tau/\omega_{\hat\kappa})$};
 \node[lab,text=cblue] at (2.05,0.22) {$p=\tau/u$};
 \node[note,text=corange,anchor=east] at (-0.8,3.6) {slope $-1$};
 \node[note,text=corange,anchor=west] at (4.2,-0.75) {slope $-1$};
\end{tikzpicture}
\caption{The extended graph \eqref{eq:extended}, drawn for $\tau=1$, $\omega_{\hat\kappa}=3$. The hyperbola is kept between the two breakpoints. Outside, both linear pieces lie on the chord through the breakpoints (dashed), so the graph is symmetric about $p=u$. Values can be negative on the linear pieces.}
\label{fig:extended}
\end{figure}

The function \eqref{eq:extended} is continuous and decreasing, and both linear pieces lie on the line $p=\omega_{\hat\kappa}+\tau/\omega_{\hat\kappa}-u$ through the two breakpoints (Figure~\ref{fig:extended}). Hence $f$ is an involution: $p=f(u)$ if and only if $u=f(p)$. It preserves the target, since both members of each target pair lie in $[\tau/\omega_{\hat\kappa},\omega_{\hat\kappa}]$. Also $u-\eta f(u)$ maps onto $\R$. A scalar solve needs one branch test and one linear or quadratic solve. Intermediate pairs can have negative entries; they are never returned as such.

\begin{lemma}[Geometric contraction toward the target]\label{lem:excontract}
Assume the hypotheses of Lemma~\ref{lem:warmgeom}, $\hat\kappa\ge\kappa$, and use \eqref{eq:exchangeiteration} with \eqref{eq:extended} and $\eta=\eta_{\hat\kappa}$. Put
\[
 \psi_{\hat\kappa}=\sqrt{\frac{\omega_{\hat\kappa}}{2\theta_{\hat\kappa}\eta_{\hat\kappa}}}+2\Big(1+\frac{1}{\eta_{\hat\kappa}}\Big),\qquad
 \lambda_{\hat\kappa}=2+\big[(1+L_{\hat\kappa})(1+L_{\hat\kappa}(1+L_{\hat\kappa}))\,\psi_{\hat\kappa}\big]^2 .
\]
Then $\lambda_{\hat\kappa}=2^{19}\hat\kappa^{25}(1+o(1))$ as $\hat\kappa\to\infty$, $\lambda_{\hat\kappa}\le2^{24}\hat\kappa^{25}$ for all $\hat\kappa\ge1$, and at every $X$
\[
 \norm{\mathcal T X-X_*}^2\le(1-1/\lambda_{\hat\kappa})\norm{X-X_*}^2,
 \qquad \norm{X-X_*}\le4 \lambda_{\hat\kappa}\norm \delta .
\]
\end{lemma}
The pivot of Lemma~\ref{lem:warmpivot} converts the energy decrease into a fixed fraction of the squared distance. This is what the one-sided methods lack.

\begin{proof}
\emph{Size of $\lambda_{\hat\kappa}$.} We have $\omega_{\hat\kappa}/(2\theta_{\hat\kappa}\eta_{\hat\kappa})=128\hat\kappa^7$, so $\psi_{\hat\kappa}=8\sqrt2\,\hat\kappa^{7/2}+2+16\hat\kappa^3$. As $\hat\kappa\to\infty$, $(1+L_{\hat\kappa})(1+L_{\hat\kappa}(1+L_{\hat\kappa}))\psi_{\hat\kappa}\sim4\hat\kappa^3\cdot16\hat\kappa^6\cdot8\sqrt2\,\hat\kappa^{7/2}=2^{9.5}\hat\kappa^{12.5}$, whose square is $2^{19}\hat\kappa^{25}$. For $\hat\kappa\ge1$, $1+L_{\hat\kappa}\le5\hat\kappa^3$, $1+L_{\hat\kappa}(1+L_{\hat\kappa})\le21\hat\kappa^6$ and $\psi_{\hat\kappa}\le(8\sqrt2+18)\hat\kappa^{7/2}<29.4\,\hat\kappa^{7/2}$, so $\lambda_{\hat\kappa}\le2+(3087\,\hat\kappa^{12.5})^2\le2^{24}\hat\kappa^{25}$.

\emph{Secant bounds.} Write $\Delta$ for differences from the target. Let $i\in S$. On the central piece the absolute secant slope of $f$ between $Y_{*,i}$ and $u_i$ is $\tau/(Y_{*,i}u_i)\le\tau/(\theta_{\hat\kappa}\cdot\tau/\omega_{\hat\kappa})=\omega_{\hat\kappa}/\theta_{\hat\kappa}$. If $u_i$ is outside the central piece, split the secant at the breakpoint and use slope $1\le\omega_{\hat\kappa}/\theta_{\hat\kappa}$ beyond it. Since $f$ is decreasing, $(\Delta p_i)^2\le(\omega_{\hat\kappa}/\theta_{\hat\kappa})(-\Delta u_i\Delta p_i)$. For $i\in\bar S$ the same argument applies with $u$ and $p$ interchanged, because $u=f(p)$ and $V_{*,i}\ge\theta_{\hat\kappa}$. Summing,
\[
          \norm{\Delta p_S}^2+\norm{\Delta u_{\bar S}}^2\le \frac{\omega_{\hat\kappa}}{\theta_{\hat\kappa}}\,\big(-\ip{\Delta u}{\Delta p}\big).
\]

\emph{Energy.} Let $\mathcal E(X)=\norm{X-X_*}^2-\norm{\mathcal T X-X_*}^2$. Lemma~\ref{lem:exchange} applies since $\eta_{\hat\kappa}L\le\eta_{\hat\kappa}L_{\hat\kappa}=1/2$, and \eqref{eq:exchangeenergy} gives $\norm\delta^2\le\frac43\mathcal E(X)$ and $-\ip{\Delta u}{\Delta p}\le\mathcal E(X)/(2\eta_{\hat\kappa})$. From $\Delta V=\Delta p+\delta/\eta_{\hat\kappa}$ and $\Delta Y=\Delta u+\delta$,
\[
       \max\{\norm{\Delta V_S},\norm{\Delta Y_{\bar S}}\}\le \psi_{\hat\kappa}\sqrt{\mathcal E(X)}.
\]

\emph{Pivot.} By \eqref{eq:graphwarm}, $\Delta V=\mathcal M\Delta Y$, so $\Delta Y_S=\mathcal M_{SS}^{-1}(\Delta V_S-\mathcal M_{S\bar S}\Delta Y_{\bar S})$. Lemma~\ref{lem:warmpivot} and $\norm{\mathcal M}_{\op}\le L_{\hat\kappa}$ give $\norm{\Delta Y_S}\le L_{\hat\kappa}(1+L_{\hat\kappa})\psi_{\hat\kappa}\sqrt{\mathcal E(X)}$; this holds trivially for $S=\varnothing$. Hence $\norm{\Delta Y}\le(1+L_{\hat\kappa}(1+L_{\hat\kappa}))\psi_{\hat\kappa}\sqrt{\mathcal E(X)}$. Finally $\Delta X=\Delta Y+\tau\mathcal M\Delta Y$ and $\tau\le1$ give $\norm{X-X_*}^2\le(\lambda_{\hat\kappa}-2)\mathcal E(X)$, which is the first bound.

For the second, $\norm{X-X_*}\le\norm{X-\mathcal TX}+\sqrt{1-1/\lambda_{\hat\kappa}}\,\norm{X-X_*}$ and $1-\sqrt{1-1/\lambda_{\hat\kappa}}\ge1/(2\lambda_{\hat\kappa})$. By the proof of Lemma~\ref{lem:exchange}, $\norm{X-\mathcal TX}\le\sqrt{1+\eta_{\hat\kappa}^2L^2}\,\norm \delta\le2\norm \delta$.
\end{proof}

\begin{theorem}[Logarithmic rate and the price of verification]\label{th:logwarm}
Assume the hypotheses of Theorem~\ref{th:warm}. The following deterministic bounds use the original factorization, $O(1)$ solves with it for the new offset when the right-hand side changes, and polynomial local work.
\begin{enumerate}
\item Given a number $\hat\kappa\ge\kappa$, an algorithm returns a near point of $x_{1,\tau}$ with
\[
 O\big(\hat\kappa^{25}(1+\ln \hat\kappa+\ln(1+k))\big)
\]
calls. It needs neither $k$ nor either optimal basis. Its correctness relies on $\hat\kappa\ge\kappa$.
\item With no supplied bound, an algorithm returns a point passing Lemma~\ref{lem:cert} with
\[
      O\Big(\min\big\{n,\ \kappa^{10}(1+\ln\kappa)^2K,\ \kappa^{25}(1+\ln\kappa)^3(1+\ln K+\ln w)\big\}\Big)
      =O_\kappa\big(\min\{n,K,1+\ln K+\ln w\}\big)
\]
calls. The return is certified on every input, whether or not any condition hypothesis holds.
\end{enumerate}
\end{theorem}
A promise on $\kappa$ thus buys a rate logarithmic in the number of switches, and without the promise the price of verification is an additional $\ln w$. Both rates are asymptotic: the factors $\hat\kappa^{25}$ and $\kappa^{25}$ are large, and the theorem makes no claim at moderate $n$.

\begin{proof}
\emph{Part 1.} Let $\eta=\eta_{\hat\kappa}$ and use the plain iteration $X\gets\mathcal TX$ from $X_0=2\tau\one$, with the default $B$. Off $S$, $E_i\le\gamma_+\le4\hat\kappa^2$, so $\Dg\le4\hat\kappa^2n$; with $\tau^2n\le1/1024$ the bound $R_X^2\le\alpha_+^2k+\gamma_+\tau^2\Dg$ from the proof of Theorem~\ref{th:warm} gives $R_X^2\le16\hat\kappa^4(1+k)$. Stop as soon as
\[
           \norm \delta\le\bar\delta_{\hat\kappa}:=\frac{\theta_{\hat\kappa}}{20\,(4\lambda_{\hat\kappa}(1+L_{\hat\kappa})+1+1/\eta_{\hat\kappa})} .
\]
By Lemma~\ref{lem:excontract}, $\norm{X_t-X_*}^2\le e^{-t/\lambda_{\hat\kappa}}R_X^2$, and \eqref{eq:exchangeenergy} gives $\norm \delta\le(2/\sqrt3)\norm{X_t-X_*}$. So the rule stops after at most $\lceil2\lambda_{\hat\kappa}\ln(2R_X/\bar\delta_{\hat\kappa})\rceil$ steps. Using $\lambda_{\hat\kappa}\le2^{24}\hat\kappa^{25}$ one checks $1/\bar\delta_{\hat\kappa}\le2^{36}\hat\kappa^{30}$, hence $\ln(2R_X/\bar\delta_{\hat\kappa})\le39\ln2+32\ln \hat\kappa+\frac12\ln(1+k)\le32(1+\ln \hat\kappa+\ln(1+k))$. With two calls per step this is at most $2^{31}\hat\kappa^{25}(1+\ln \hat\kappa+\ln(1+k))+2$ calls.

At the stopping point, $\Delta u=J_Y\Delta X-\delta$ and $\Delta p=J_V\Delta X-\delta/\eta_{\hat\kappa}$ give
\[
 \norm{\Delta u}+\norm{\Delta p}\le(1+L_{\hat\kappa})\norm{\Delta X}+(1+1/\eta_{\hat\kappa})\norm \delta
 \le\big(4\lambda_{\hat\kappa}(1+L_{\hat\kappa})+1+1/\eta_{\hat\kappa}\big)\norm \delta\le\theta_{\hat\kappa}/20 .
\]
In each coordinate the current value of the big member ($u_i$ for $i\in S$, $p_i$ for $i\in\bar S$) is within $\theta_{\hat\kappa}/20$ of its target, which lies in $[\theta_{\hat\kappa},1/\theta_{\hat\kappa}]$. So it is within a factor $1\pm1/20$ of the target and lies in $(\tau/\omega_{\hat\kappa},\omega_{\hat\kappa})$, because $0.95\,\theta_{\hat\kappa}>\tau\theta_{\hat\kappa}/2$ and $1.05/\theta_{\hat\kappa}<2/\theta_{\hat\kappa}$. An output $p_i$ in this open interval forces $u_i$ onto the central piece as well. Thus $u_ip_i=\tau$ in every coordinate. Read off $\widehat\xi=(p_B,u_{\Bc}/\tau)$ and return $d\odot\widehat\xi$. By the reciprocal symmetry of $v/v_*+v_*/v-2$, each coordinate contributes to $D_\tau$ the amount $(v-v_*)^2/(vv_*)$, where $v$ is its big member and $v_*$ the target of $v$. The sum is at most $(\theta_{\hat\kappa}/20)^2/(0.95\,\theta_{\hat\kappa}^2)<1/100$.

\emph{Part 2.} Interleave three procedures call by call in the same frame, and stop at the first certified return: (a) the algorithm of Theorem~\ref{th:warm}, which includes the full-column fallback; (b) the extended-graph trials below; (c) the algorithm of Theorem~\ref{g:spectral}. The total is at most three times the smallest of the three counts. Every return passes Lemma~\ref{lem:cert}, so soundness needs no hypothesis, and (a) always terminates. Procedure (a) gives the terms $n$ and $2^{10}\kappa^{10}(1+\ln4\kappa^3)^2K\le2^{14}\kappa^{10}(1+\ln\kappa)^2K$.

For (b), skip all trials if $\tau>1$, so that the breakpoints are ordered; under \eqref{eq:warmsmall} this never happens. Use dyadic budgets $Q$ and, for each $j\ge0$ with $t=\lfloor Q/(j+1)^2\rfloor\ge1$, a fresh trial of $t$ steps with $\hat\kappa=2^j$ from $X_0=2\tau\one$. At every iterate whose pairs are all central, test $\widehat z=\widehat\xi-1/\widehat\xi$ by Lemma~\ref{lem:cert} (one more call). The candidate in exchanged coordinates is $(u,p)$, while the affine pair of \eqref{eq:exchange} is $(Y,V)=(u+\delta,\,p+\delta/\eta_{\hat\kappa})$. In the $(\xi,\sigma)$ coordinates the two pairs therefore differ by vectors $\Delta\xi,\Delta\sigma$ with $\norm{\Delta\xi}^2+\norm{\Delta\sigma}^2=(\tau^{-2}+\eta_{\hat\kappa}^{-2})\norm\delta^2$. Subtracting the affine relation at the two pairs gives $G(\widehat z)=-(\Delta\xi-\Delta\sigma)+\Gamma(\Delta\xi+\Delta\sigma)$, so
\[
 \norm{G(\widehat z)}\le 2(1/\tau+1/\eta_{\hat\kappa})\norm \delta,\qquad
 \rho(\widehat z)\le \frac{\omega_{\hat\kappa}}{\tau}\norm{G(\widehat z)},
\]
where the second bound uses that $\widehat\xi_i$ and $1/\widehat\xi_i$ are at most $\omega_{\hat\kappa}/\tau$ on central pairs. Hence the test passes once $\norm \delta\le\tau^2\eta_{\hat\kappa}/(22\,\omega_{\hat\kappa}(\tau+\eta_{\hat\kappa}))$.

Let $\hat\kappa=2^j$ be the first dyadic value with $\hat\kappa\ge\kappa$, so $\hat\kappa<2\kappa$ and $j+1=O(1+\ln\kappa)$. By the argument of Part 1, all pairs are central once $\norm \delta\le\bar\delta_{\hat\kappa}$, and both thresholds are reached after
\[
 2\lambda_{\hat\kappa}\Big[\ln(2R_X/\bar\delta_{\hat\kappa})+\ln\big(22\,\omega_{\hat\kappa}(1+8\hat\kappa^3)\big)+2\ln(1/\tau)\Big]
 =O\big(\hat\kappa^{25}(1+\ln \hat\kappa+\ln(1+k)+\ln(1/\tau))\big)
\]
steps. For $k>0$, Lemma~\ref{lem:warmgeom} gives $w\ge\alpha/\tau$, so $\ln(1/\tau)\le\ln w+\ln(4\kappa^2)$. With $\hat\kappa<2\kappa$, $\ln(1+k)\le\ln K$ and the factor $(j+1)^2$ of the schedule, the budgets sum geometrically to $O(\kappa^{25}(1+\ln\kappa)^3(1+\ln K+\ln w))$ calls.

For $k=0$, every ratio and its reciprocal is at most $\gamma_+\le4\kappa^2$. In the notation of Theorem~\ref{g:spectral}, $w^2\le16\kappa^4$ and, since $4\sinh^2(\ln r_i)=E_i(E_i+4)$, $R^2=\sum_iE_i(E_i+4)\le(\gamma_++4)\Dg\le8\kappa^2\Dg$. Procedure (c) then costs $O(\kappa^4(1+\ln\kappa+\ln K))$, which is within the stated bound. This covers all $k$.
\end{proof}

The first return rests on the promise $\hat\kappa\ge\kappa$, just as a promised invariant subspace would; a small exchange correction alone is not an unconditional certificate. The second return and the screening algorithm can be used without deciding whether a given pair of LPs satisfies any conditioning hypothesis.

\subsection{Why two direct applications of the one-sided argument fail}\label{sec:directfail}

Consider the simplex $x_1+x_2=1$, $x\ge0$, with the cost changing from $(0,1)$ to $(1,0)$. For $0<t<1/2$ put $\tau=t(1-t)/(1-2t)$. Stationarity shows that the two centres are $(1-t,t)$ and $(t,1-t)$. Take $d=(1-t,t)$ and $w=(1-t)/t$. Then
\[
 r=(1/w,\,w),\qquad \sigma_*=(w,\,1/w),\qquad
 \im \Pi=\operatorname{span}\{(-t,1-t)\}.
\]
Here $\norm{\Pi e_1}=\Theta(t)$ and $\norm{\Pi(\sigma_*-\one)}=O(1)$, while $\norm{(I-\Pi)(\sigma_*-\one)}=\Theta(w)$. So the bound of Corollary~\ref{th:dual} with $y_0=\one$ can charge order $w^2$, although the physical data and tableaux are bounded. In the dual formulation the old slack prediction is not feasible for the new slack equations, since $\Pi(\sigma_*-\one)\ne0$. So exchanging only the names of primal and dual does not justify a second use of Corollary~\ref{th:dual}. Also the fixed point $\zs=r-\sigma_*$ has norm $\Theta(w)$, while $N(0)=-2\Pi(\sigma_*-\one)$ stays bounded. The example shows that the estimate is poor, not that the instance is hard: a search over two variables takes constant work. The oracle obstruction comes from the many-candidate constructions of Section~\ref{sec:super}.

On the same simplex the old graph \eqref{eq:graphwarm} has bounded norm as $t\to0$, and both switches enter $Y_*$ at order one. The exchange swaps the two roles \emph{separately on each old block} and uses the full affine pair \eqref{eq:exchange}. It needs neither primal nor dual feasibility of the old prediction for the new instance.

\subsection{The warm-start theorem}\label{sec:warmthm}

We now state the main result for warm starts in its final form. The setting is the motivating example: two linear programs with the same constraint matrix, and the old centre as prediction.

\begin{definition}[Warm-start instance]\label{def:warm}
A \emph{warm-start instance} consists of two linear programs $\min\{\ip{c_j}x: Ax=b_j,\ x\ge0\}$, $j=0,1$, with the same full-row-rank matrix $A$, each with a unique and strictly complementary primal-dual optimal pair. Let $B_j$ be the support of the optimal primal solution of program $j$ and $\bar B_j$ its complement. The \emph{switches} are the $k=|B_0\triangle B_1|$ variables in $B_0\triangle B_1$. The prediction is the exact old centre $d=x_{0,\tau}$ and the target is the new centre $x_{1,\tau}$; $\Dg$ is summed over the variables that do not switch. The \emph{condition number} is
\[
 \kappa=\max\{\mu^{-1},M_0,\Lambda\},\qquad
 \Lambda=\max_{j=0,1}\max\big\{1,\norm{A_{B_j}^{-1}A_{\bar B_j}}_{\op}\big\},
\]
where $0<\mu\le1\le M_0$ bound all positive optimal primal entries and all positive optimal reduced costs from below and above. The instance is \emph{terminal} if $\tau\le\mu^2/(32\Lambda\sqrt n)$.
\end{definition}

\begin{theorem}[Warm starts]\label{th:lead}
For terminal warm-start instances, with one factorization at $d$ and without knowing the switches, $k$, $w$ or $\Dg$:
\begin{enumerate}
\item Given a number $\hat\kappa\ge\kappa$, a near point costs $O\big(\hat\kappa^{25}(1+\ln\hat\kappa+\ln(1+k))\big)$ calls. (This output is not certified; its correctness rests on $\hat\kappa\ge\kappa$.) An $\Omega(\ln k)$ lower bound holds on instances with $\kappa$ bounded by an absolute constant.
\item Given nothing, a certified near point costs
\[
 O\Big(\min\big\{n,\ \kappa^{10}(1+\ln\kappa)^2K,\ \kappa^{25}(1+\ln\kappa)^3(1+\ln K+\ln w)\big\}\Big)
\]
calls. Any algorithm that is correct on all inputs needs $\Omega(\min\{k,\ln w\})$ calls on some instances with $\kappa\le10$ and $\Dg=0$, even if it is told the switches.
\item Without the condition, one hidden exchange ($k=2$) can need $\Omega(n/\ln^2n)$ deterministic calls, even with $w=\Theta(n^2)$, $0<\Dg<1/100$, the old optimum known, $\mu=1/2$, $M_0=2$, and identical basis matrices after reordering.
\end{enumerate}
If the right-hand side changes, the algorithms use $O(1)$ further solves with the stored factorization.
\end{theorem}

The instances of part~3 are not terminal (Theorem~\ref{th:super}), and one random Gaussian projection breaks them (Remark~\ref{rem:oneprobe}). On the family of Figure~\ref{fig:profile}, sixteen measured instances have terminal thresholds $\mu^2/(32\Lambda\sqrt n)$ between $4\cdot10^{-12}$ and $2\cdot10^{-8}$, so the figure's $\tau=2^{-20}$ is not yet terminal.

\paragraph{Proof of Theorem~\ref{th:lead}.}

The hypotheses of Theorem~\ref{th:lead} are those of Theorem~\ref{th:warm}: unique strictly complementary optima, the prediction $d=x_{0,\tau}$ (the exact old centre), $\tau$ in \eqref{eq:warmsmall}, and $\Dg$ summed over the complement of $B_0\triangle B_1$. All algorithms below use one factorization at $d$ and no optimal index set, and none of them uses $w$, $k$ or $\Dg$. The lower bounds are in the projection-oracle model, as are the oracle lower bounds of \cite{2701.long-step-matrix-factorizations}.

\emph{Part 1.} Theorem~\ref{th:logwarm}(1) gives a near point with $O(\hat\kappa^{25}(1+\ln \hat\kappa+\ln(1+k)))=O_{\hat\kappa}(1+\ln(1+k))$ calls. For the lower bound take the family of Theorem~\ref{th:swaplower} with $\kappa_{01}=O(1)$. In the unpadded constructions the two bases partition the columns, so $\Lambda=\max\{1,\kappa_{01}\}$; all positive basic entries and reduced costs lie in $[1/2,2]$, so $\mu=1/2$ and $M_0=2$. Hence $\kappa$ is bounded along the sequence, and a common constant $\hat\kappa$ can be supplied. Since $\tau$ can be taken arbitrarily small, the instances lie in \eqref{eq:warmsmall}. Theorem~\ref{th:swaplower} gives $\Omega(\ln k)$ along an unbounded sequence of $k$.

\emph{Part 2.} Theorem~\ref{th:logwarm}(2) gives a certified near point with $O_\kappa(\min\{n,K,1+\ln K+\ln w\})$ calls. The lower bound is Theorem~\ref{th:certlower}: $\Omega(\min\{k,\ln w\})$ calls on instances with $n=k$, $\kappa\le10$ and $\Dg=0$, with the old centre and both optimal index sets supplied. Its first completion satisfies \eqref{eq:warmsmall}, since $\mu=1/2$, $\Lambda\le10$ and $n=k$ give $\mu^2/(32\Lambda\sqrt n)\ge1/(1280\sqrt k)$. On such instances the two bounds match for fixed $\kappa$. Indeed $\Dg=0$ gives $K=1+k$, and for $k>0$ Lemma~\ref{lem:warmgeom} gives $w\ge\alpha/\tau\ge8\Lambda\sqrt n\ge8\sqrt k$, that is,
\[
 \ln k\le2\ln(w/8).
\]
So $1+\ln K+\ln w=O(1+\ln w)$, and the upper bound becomes $O_\kappa(\min\{k+1,1+\ln w\})$. The match holds for fixed $\kappa$ only: the upper constant has degree $25$ in $\kappa$, while the lower instances have $\kappa\le10$.

\emph{The unconditioned case.} The last assertion is Theorem~\ref{th:super}, with $k=2$, $w=\Theta(n^2)$, $0<\Dg<1/100$, the old optimum known, $\mu=1/2$, $M_0=2$, identical basis matrices after ordering, and, if wished, a nonzero error in every coordinate that keeps its basis status. The bound $\Omega(n/\ln^2n)$ holds for all $n\ge9600$. These instances lie outside the small-parameter range: by item~4 of Theorem~\ref{th:super} their tableau norm violates \eqref{eq:warmsmall}. This shows that a condition restriction is needed for any bound of the form $O(K\operatorname{polylog}(nw))$. \qed

\section{Detecting large errors without a list}\label{sec:oneside}

This section gives the detectors behind cases~2 and~3 of Theorem~\ref{th:mainnew}, where the algorithm gets no list of exceptional coordinates, and then proves that theorem. Throughout the section $d$ satisfies the primal equalities, as after a change of cost on a fixed feasible set. We work in the orthant frame of Section~\ref{sec:finish}: $d$ is normalized to $\one$, the scaled target is $\xi_*=r$, the scaled target slack is $\sigma_*=1/r$ (entrywise), and $\Pi$ is the tangent projection. Feasibility of $d$ means $r-\one\in\im\Pi$. The slack equations give $\Pi\sigma_*=\sigma_c$. Hence the vector
\[
 \omega=\sigma_c-\Pi\one=\Pi(\sigma_*-\one)
\]
is known after one call. We also use $(\sigma_{*,i}-1)^2=\sigma_{*,i}E_i$, and $(r_i-1)^2=r_iE_i$.

\paragraph{The idea.}
A coordinate with a very large primal ratio $r_i$ has a dual ratio $\sigma_{*,i}$ close to zero. A fit of the large dual errors can therefore miss it completely. We first fit the large dual errors by a signed estimate of $\sigma_*$. Then we turn the signed estimate into a nonnegative one on the same affine space. The repaired estimate is orthogonal to the true primal displacement $r-\one$. This orthogonality forces most of the remaining large primal ratios to show up as small entries of the repaired estimate. Table~\ref{tab:stages} lists the stages in the coordinates of the initial frame.

\begin{table}[ht]
\caption{One trial of the detector at budget $Q$. Trials run for $Q=1,2,4,\ldots$ up to $n$.}\label{tab:stages}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.13\linewidth}p{.83\linewidth}@{}}
\toprule
\textbf{Stage} & \textbf{Action and stopping rule}\\
\midrule
Budget & Try $Q=1,2,4,\ldots$ up to $n$. Cache every column of $\Pi$ that is read. At $Q=n$ read all columns and solve the full small system.\\
Fit & Greedy: start from $\omega$, select the largest residual coordinate, refit $\omega$ on the selected columns; after $Q$ selections add back the residual so that the affine dual equations hold. Alternative: project $\one$ onto the affine dual space.\\
Repair & Minimize the distance to the fit on the affine dual space, with nonnegativity and a squared hinge on the indices flagged so far. Flag all other entries below $1/4$ and repeat. Cap: $57Q$ flagged indices.\\
Screen & List every index whose repaired dual estimate lies outside $[1/4,3]$. Cap: $145Q$ listed indices.\\
Refine & Run the capped trial of Theorem~\ref{th:finish} at budget $200Q$, with the listed coordinates as initial list.\\
Verify & Accept only if the true residual passes Lemma~\ref{lem:cert}. On a cap violation or a failed test, go to the next budget.\\
\bottomrule
\end{tabular}
\end{table}

The detector does not need the exact support. It only needs to make the sum of the remaining errors small enough to pay for the finishing stage. The cached columns let all later work on the listed coordinates proceed without a new factorization. The bounds below compare resources in the frame model. They do not predict the elapsed time of an implementation.

\subsection{A signed estimate and a finite penalty}\label{sec:hinge}

The next lemma starts from a dual estimate $y$ that satisfies the affine dual equations but can have negative entries. Truncation of the negative entries would break the affine equations. The lemma repairs positivity and reads only the columns it needs.

\begin{lemma}[Repair of a signed dual estimate]\label{th:repair}
Let $d$ be primal feasible. Let $S$ be any set of $k$ indices with $r_i\in[1/2,2]$ for $i\notin S$, and put $K=1+k+\Dg$. Let $y$ satisfy $\Pi(y-\sigma_*)=0$, and put
\[
 K_y=K+\norm{y-\sigma_*}^2 .
\]
A deterministic algorithm that receives $y$, but none of $S$, $k$, $\Dg$, $K_y$ and $w$, reads at most $57K_y$ columns of $\Pi$ and returns a list $\cL$ with
\[
 |\cL|\le k+144K_y,\qquad \sum_{i\notin \cL}E_i\le 200K_y .
\]
Its other work is polynomial in $n$, $K_y$ and $\ln(2w)$; it solves convex problems in dimension at most four times the number of columns read. If the number of columns reaches $n$, it may stop with $\cL=\{1,\ldots,n\}$.
\end{lemma}

The lemma turns any good signed dual estimate into a short list with a small residual error, which is exactly the input that Theorem~\ref{th:finish} needs.

\begin{proof}
\emph{The loop.} Start with $\mathcal J=\varnothing$. For the current $\mathcal J$ let
\[
 J_{\mathcal J}(\sigma)=\norm{\sigma-y}^2+\sum_{i\in \mathcal J}(1/2-\sigma_i)_+^2
 \quad\text{on}\quad
 \{\sigma:\ \Pi(\sigma-y)=0,\ \sigma_i\ge0\ (i\in \mathcal J)\}.
\]
Compute a feasible $\hat\sigma$ with $J_{\mathcal J}(\hat\sigma)\le J_{\mathcal J}^\star+1/256$, where $J_{\mathcal J}^\star$ is the minimum and $\hat\sigma^{\mathcal J}$ the minimizer. Let $\mathcal J'$ be the set of all $i\notin \mathcal J$ with $\hat\sigma_i<1/4$. If $\mathcal J'=\varnothing$, stop. Otherwise replace $\mathcal J$ by $\mathcal J\cup\mathcal J'$ and repeat.

\emph{Column count.} The point $\sigma_*$ is feasible for every $\mathcal J$. Its hinge terms vanish unless $\sigma_{*,i}<1/2$, that is $r_i>2$, so at most $k$ of them are nonzero, each at most $1/4$. Thus $J_{\mathcal J}^\star\le\norm{\sigma_*-y}^2+k/4\le K_y$. The objective is the squared distance plus a convex function, so $J_{\mathcal J}(v)\ge J_{\mathcal J}^\star+\norm{v-\hat\sigma^{\mathcal J}}^2$ for every feasible $v$. Hence $\norm{\hat\sigma-\hat\sigma^{\mathcal J}}\le1/16$, and $\hat\sigma^{\mathcal J}_i<5/16$ for every $i\in \mathcal J'$. The minimizer $\hat\sigma'$ for $\mathcal J\cup\mathcal J'$ is feasible for $\mathcal J$, so
\[
 J^\star_{\mathcal J\cup\mathcal J'}=J_{\mathcal J}(\hat\sigma')+\sum_{i\in \mathcal J'}(1/2-\hat\sigma'_i)_+^2
 \ge J_{\mathcal J}^\star+\sum_{i\in \mathcal J'}\inf_{t\in\R}\big\{(t-\hat\sigma^{\mathcal J}_i)^2+(1/2-t)_+^2\big\}
 \ge J_{\mathcal J}^\star+\tfrac{9}{512}|\mathcal J'| .
\]
The infimum equals $(1/2-\hat\sigma^{\mathcal J}_i)^2/2>(3/16)^2/2$. The hinge is what charges even a small violation of the hard bound. Since $J^\star\le K_y$ throughout, the final $\mathcal J$ has $|\mathcal J|\le512K_y/9<57K_y$.

\emph{The list.} At termination $\hat\sigma_i\ge0$ on $\mathcal J$ and $\hat\sigma_i\ge1/4$ off $\mathcal J$. Also $\norm{\hat\sigma-y}^2\le K_y+1/256$ and $\norm{y-\sigma_*}\le\sqrt{K_y}$, so $\norm{\hat\sigma-\sigma_*}\le3\sqrt{K_y}$ since $K_y\ge1$. Put $\cL=\{i:\hat\sigma_i\notin[1/4,3]\}$. For $i\notin S$ we have $\sigma_{*,i}\in[1/2,2]$, so $i\in \cL$ forces $(\hat\sigma_i-\sigma_{*,i})^2\ge1/16$. Thus $|\cL|\le k+16\cdot9K_y=k+144K_y$.

\emph{The residual error.} Both $\hat\sigma-y$ and $y-\sigma_*$ lie in $\ker\Pi$, and $r-\one\in\im\Pi$. Hence
\[
 \sum_i(r_i-1)(\hat\sigma_i-\sigma_{*,i})=0 .
\]
On the indices with $r_i\le8$ we have $(r_i-1)^2\le2E_i$ off $S$ and $(r_i-1)^2\le49$ on $S$. By Cauchy--Schwarz the sum over these indices has absolute value at most $3\sqrt{K_y}\sqrt{2\Dg+49k}\le21K_y$. Now take $r_i>8$; such $i$ lie in $S$. Since $\hat\sigma_i\ge0$, each term is at least $-(r_i-1)/r_i>-1$. If moreover $i\notin \cL$, then $\hat\sigma_i\ge1/4$ and $\sigma_{*,i}<1/8$, so the term is at least $(r_i-1)/8\ge E_i/8$. Therefore
\[
 \sum_{i\notin \cL,\ r_i>8}E_i\le8(21K_y+k).
\]
The remaining indices of $S\setminus \cL$ have $r_i\le8$. If $2<r_i\le8$ then $E_i\le8$. If $1/2\le r_i\le2$ then $E_i\le1/2$. If $r_i<1/2$ then $E_i\le\sigma_{*,i}\le3+|\hat\sigma_i-\sigma_{*,i}|$, since $\hat\sigma_i\le3$. These indices contribute at most $11k+3\sqrt{kM}$. Adding $\Dg$ for the indices outside $S$ gives $\sum_{i\notin \cL}E_i\le191K_y\le200K_y$, because $k$, $\Dg$ and $\sqrt{kM}$ are at most $K_y$.

\emph{Finite implementation without knowing $w$.} Read $\Pi e_i$ for $i\in \mathcal J$, form $(I-\Pi)e_i$, and let the columns of $V$ be an orthonormal basis of their span. Write a feasible $\hat\sigma$ as $\hat\sigma=y+Vu+u'$ with $u'\in\ker\Pi$ orthogonal to these columns. For $i\in \mathcal J$ we get $u'_i=\ip{(I-\Pi)e_i}{u'}=0$. So $u'$ changes no constraint and no hinge term and only adds $\norm{u'}^2$; we set $u'=0$. If $\mathcal J=\varnothing$, return $y$. Otherwise put $a=|\mathcal J|$, let $V_{\mathcal J}$ consist of the rows of $V$ indexed by $\mathcal J$, and add a free variable $u''\in\R^a$:
\[
 y_{\mathcal J}+V_{\mathcal J}u\ge0,\qquad u''+y_{\mathcal J}+V_{\mathcal J}u\ge\tfrac12\one,\qquad
 \text{minimize } J=\norm u^2+\norm{u''}^2 .
\]
Minimizing over $u''$ recovers the squared hinge. For multipliers $\lambda,\theta\ge0$ of the two constraints, minimizing the Lagrangian over $u$ and $u''$ gives the dual function
\[
 \psi(\lambda,\theta)=
 -\tfrac14\norm{V_{\mathcal J}^\top(\lambda+\theta)}^2-\tfrac14\norm\theta^2
 -\ip{y_{\mathcal J}}{\lambda+\theta}+\tfrac12\ip\one\theta ,
\]
with $\psi\le J$ on feasible points. Equality holds at some multipliers. Indeed, at the optimum the gradient lies in the cone of the active inward normals: otherwise separation gives a direction that strictly decreases $J$ and respects all active inequalities, hence a short feasible descent step. This cone is finitely generated and therefore closed (a nonnegative representation reduces to independent generators by removing linear dependences, and there are finitely many subsets). Its coefficients are optimal multipliers.

We solve the convex feasibility problem in at most $4a$ variables $(u,u'',\lambda,\theta)$ given by both primal inequalities, $\lambda,\theta\ge0$ and $J-\psi\le1/256$. A feasible tuple gives the required $\hat\sigma$. To bound the work, note that $u_*=V^\top(\sigma_*-y)$ has $\norm{u_*}\le\sqrt{K_y}$ and reproduces $\sigma_*$ exactly on $\mathcal J$. With $u''=\one$ all its primal slacks are at least $1/w$, and its objective is at most $K_y+a$. Evaluating the Lagrangian at this point shows $\norm{\lambda+\theta}_1\le w(K_y+a)$ for optimal multipliers, and the optimal $(u,u'')$ has norm at most $\sqrt{K_y}$. Mix an optimal tuple with the tuple $(u_*,\one,\one,\one)$, giving the latter weight $1/[1024(1+J_0-\psi_0)]$, where $J_0,\psi_0$ are its primal and dual values. By convexity of $J-\psi$ the gap is at most $1/1024$, and every linear slack is at least the weight divided by $w$. The norm of this tuple, $J_0-\psi_0$, and the Lipschitz constant of the gap on its unit neighbourhood are polynomial in $n,K_y,w$, since $\norm{V_{\mathcal J}}_{\op}\le1$ and $\norm y\le\sqrt n\,w+\sqrt{K_y}$. So the feasible set contains a ball of inverse-polynomial radius whose centre has polynomial norm.

Run central-cut ellipsoid iterations from balls of radius $2,4,16,\ldots$ (squaring each time), and restart with the next radius once the volume falls below that of the ball of the reciprocal radius. Cut with a violated linear constraint or with the gradient of the violated quadratic. By the ball argument a radius with logarithm $O(\ln(2nK_yw))$ succeeds. The volume count of Lemma~\ref{lem:s:ell} gives $O(a^2\ln(2nK_yw))$ cuts in total, each with $O(a^2)$ operations after $V$ and $V_{\mathcal J}$ are formed. No eigenvalue bound on a Gram matrix of nearly dependent columns is needed.
\end{proof}

\begin{corollary}[Advice in dual coordinates]\label{th:dual}
Let $d$ be primal feasible, let $S$, $k$, $\Dg$, $K$ be as in Lemma~\ref{th:repair}, and let $y^0$ be any vector. Compute $y=y^0+\Pi(\sigma_*-y^0)$ from the cost and the stored projection. Without knowledge of $S$ or of any scale, a deterministic algorithm with one factorization returns a certified near point with
\[
 O\big(K+\norm{(I-\Pi)(y^0-\sigma_*)}^2\big)
\]
calls and columns. In particular, if $\sigma_{*,i}\le C$ for all $i$ with some $C\ge1$, then $y^0=\one$ gives $O(K+kC^2)$. The algorithm does not use $C$, and the primal ratios $r_i$ may be arbitrarily large.
\end{corollary}

\begin{proof}
Here $y-\sigma_*=(I-\Pi)(y^0-\sigma_*)$. Apply Lemma~\ref{th:repair} and then Theorem~\ref{th:finish} with the list $\cL$; both bounds are $O(K_y)$. For $y^0=\one$, $\norm{(I-\Pi)(\one-\sigma_*)}^2\le\norm{\one-\sigma_*}^2\le2\Dg+k(1+C)^2$, because $(1-\sigma_{*,i})^2=\sigma_{*,i}E_i\le2E_i$ off $S$ and $|1-\sigma_{*,i}|\le1+C$ on $S$. Thus $K_y\le3K+4kC^2$.
\end{proof}

The bounded-dual-ratio case fits changes in which primal coordinates only grow, for instance when the new optimal face contains the old support. A change that also shrinks some coordinates by a large factor makes $C$ large.

\subsection{Finding the list by greedy column selection}\label{sec:pursuit}

The next theorem needs no dual estimate. Define the restricted singular values of the scaled tangent projection,
\[
 \chi_j=\inf\big\{\norm{\Pi u}:\ \norm u=1,\ |\operatorname{supp}u|\le j\big\},
\]
and put $\chi_j=\chi_n$ for $j\ge n$. They decrease in $j$. A vector on a few coordinates that lies almost in the normal space makes them small.

\begin{theorem}[Hidden outliers with a trusted tail]\label{th:pursuit}
Let $d$ be primal feasible. Let $S$ be any set of $k$ indices with $r_i\in[1/2,2]$ for $i\notin S$, put $K=1+k+\Dg$, and let $0<\chi\le1$. Let $Q_0$ be the least power of two with $Q_0\ge256K/\chi^2$, and assume
\begin{equation}\label{eq:observable}
 Q_0\ge n \qquad\text{or}\qquad \chi_{Q_0+k}\ge\chi .
\end{equation}
Then a deterministic algorithm with one factorization at $d$ returns a point that passes Lemma~\ref{lem:cert} after $O(K/\chi^2)$ calls, and it stores $O(K/\chi^2)$ columns. It receives none of $S$, $k$, $\Dg$, $w$ and $\chi$. Its other work is polynomial in $n$, $K/\chi^2$ and $\ln(2w)$ in exact real arithmetic, square roots included. If \eqref{eq:observable} fails, the algorithm still terminates after $O(n)$ calls.
\end{theorem}

If $\Dg=O(k)$ and $\chi$ is a constant, the theorem gives $O(k)$ calls and columns although the trusted tail is not zero.

Condition~\eqref{eq:observable} is an analysis device, and an algorithm cannot check it: $Q_0$ depends on the unknown $K$, and $\chi_j$ is an infimum over all supports of size $j$. The algorithm neither computes nor tests it. Since $\chi_j=0$ for $j>\dim\cU$, the second alternative requires $\dim\cU\ge256K/\chi^2+k$. No restricted lower bound on $I-\Pi$ is assumed, and $I-\Pi$ can annihilate the large primal displacement.

\paragraph{Candidate generation.}
We use orthogonal matching pursuit on the dictionary $\{\Pi e_i\}$ with right-hand side $\omega$, and prove the bound we need for raw projection columns. Start with $\mathcal J=\varnothing$. At each step let $v_{\mathcal J}$ be a least-squares solution of $\min\norm{\omega-\Pi v}$ over $v$ supported on $\mathcal J$, and let $u=\omega-\Pi v_{\mathcal J}$. If $u=0$, keep this solution for all later steps. Otherwise add to $\mathcal J$ an index of a largest $|u_i|$ and read its column. Since $u\in\im\Pi$ we have $\ip{\Pi e_i}u=u_i$; as $u$ is orthogonal to the earlier columns, the new column is independent of them. At budget $Q$ let $v$ be the solution after $Q$ steps, and define the signed estimate
\[
 y=\one+v+(\omega-\Pi v).
\]
It satisfies $\Pi(y-\sigma_*)=\Pi v+\omega-\Pi v-\omega=0$ at every budget, as Lemma~\ref{th:repair} requires.

\begin{lemma}[A linear bound on greedy selections]\label{th:epochs}
Let $\omega=\Pi(\gamma+\zeta)$, where $\gamma$ is supported on at most $k$ coordinates and $\norm\zeta\le\eta$. Let $Q\ge256k/\chi^2$ and $\chi_{Q+k}\ge\chi>0$. After $Q$ steps of candidate generation,
\[
 \norm{\omega-\Pi v}\le2\eta,\qquad \norm{v-\gamma}\le3\eta/\chi .
\]
\end{lemma}

The lemma says that greedy selection finds a sparse dual signal with a number of columns linear in its support size, up to the factor $\chi^{-2}$.

\begin{proof}
If $k=0$ the first claim holds at the start and the residual does not increase. Let $k>0$. Consider the initial segment of nonzero steps at which the residual norm $\alpha=\norm u$ exceeds $2\eta$. At such a step let $\gamma'$ be the restriction of $\gamma$ to the complement of $\mathcal J$. The vector $\gamma-v_{\mathcal J}$ has support of size at most $Q+k$ and agrees with $\gamma'$ off $\mathcal J$, so
\[
 \norm{\gamma'}\le\norm{\gamma-v_{\mathcal J}}\le\norm{\Pi(\gamma-v_{\mathcal J})}/\chi=\norm{u-\Pi\zeta}/\chi\le(\alpha+\eta)/\chi .
\]
The residual is orthogonal to all chosen columns, so $\ip u{\Pi\gamma'}=\ip u{\Pi\gamma}=\ip u{u-\Pi\zeta}\ge\alpha^2-\alpha\eta\ge\alpha^2/2$. Since $\ip u{\Pi\gamma'}=\ip u{\gamma'}\le\norm u_\infty\norm{\gamma'}_1$, we get $\norm u_\infty\ge\alpha^2/(2\norm{\gamma'}_1)$. The next selection lowers the squared residual by at least $\norm u_\infty^2$: the new column has norm at most one, and optimizing its coefficient alone already gives this decrease.

Group the steps into epochs. Epoch $j$ starts at residual $\alpha_j$ and ends as soon as the residual is at most $\alpha_j/2$, or when the segment ends. Let $\gamma_j$ be the remaining signal (the restriction of $\gamma$ off $\mathcal J$) at its start, and let $a_j$ be the number of indices of $\operatorname{supp}\gamma$ selected during epoch $j$, counting all remaining ones in the last epoch. Then $\sum_ja_j\le k$. The groups partition $\gamma_j$ into the parts selected in epochs $j'\ge j$, and the part of epoch $j'$ has norm at most $\norm{\gamma_{j'}}\le3\alpha_{j'}/(2\chi)$ with $\alpha_{j'}\le2^{j-j'}\alpha_j$. Hence
\[
 \frac{\norm{\gamma_j}_1}{\alpha_j}\le\frac{3}{2\chi}\sum_{j'\ge j}2^{j-j'}\sqrt{a_{j'}} .
\]
By the weighted Cauchy--Schwarz inequality and two geometric series, the squares of these ratios sum over $j$ to at most $\frac{9}{4\chi^2}\cdot4k=9k/\chi^2$.

To count the steps of epoch $j$, use the reciprocal squared residual. At each step before the last one, with residuals $\alpha$ before and $\alpha'$ after,
\[
 \frac1{\alpha'^2}-\frac1{\alpha^2}\ge\frac{\alpha^2-\alpha'^2}{\alpha^4}\ge\frac{1}{4\norm{\gamma_j}_1^2}.
\]
Before the last step the reciprocal grows from $1/\alpha_j^2$ to less than $4/\alpha_j^2$. So the epoch has at most $1+12\norm{\gamma_j}_1^2/\alpha_j^2$ steps. Testing the fit with the coefficients of $\gamma$ on its selected indices gives $\alpha_j\le\norm{\Pi\gamma_j}+\eta\le\norm{\gamma_j}_1+\eta$. As $\eta<\alpha_j/2$, this gives $\alpha_j<2\norm{\gamma_j}_1$, and the epoch length is at most $16\norm{\gamma_j}_1^2/\alpha_j^2$. The whole segment has at most $144k/\chi^2<Q$ steps. So the residual is at most $2\eta$ after $Q$ steps. Finally $v-\gamma$ has support of size at most $Q+k$, so $\norm{v-\gamma}\le\norm{\Pi v-\omega+\Pi\zeta}/\chi\le3\eta/\chi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pursuit}]
Try $Q=1,2,4,\ldots$, truncated at $n$. At $Q=n$ read all columns and apply Lemma~\ref{lem:s:ell} to the full problem with tolerance $10^{-3}$; the weighted residual bound then passes Lemma~\ref{lem:cert}. For $Q<n$ run candidate generation; then Lemma~\ref{th:repair} with a cap of $57Q$ repair columns; then the screen with the separate cap $|\cL|\le145Q$, checked before any column of $\cL$ is read; then the capped trial of Theorem~\ref{th:finish} at budget $200Q$ with initial list $\cL$. Abandon the budget if a cap would be exceeded or the capped trial stops without output. The algorithm never needs to know whether the hidden hypotheses of a stage hold: every answer is checked by the true residual. Columns are shared across budgets.

Suppose $Q_0<n$. Let $\gamma$ equal $\sigma_*-\one$ on $S$ and zero elsewhere, and let $\zeta=\sigma_*-\one-\gamma$. Then $\norm\zeta^2=\sum_{i\notin S}\sigma_{*,i}E_i\le2\Dg$. Apply Lemma~\ref{th:epochs} at $Q_0$ with $\eta=\sqrt{2\Dg}$; its hypotheses hold by \eqref{eq:observable} and $Q_0\ge256k/\chi^2$. Then $y-\sigma_*=(I-\Pi)(v-\gamma-\zeta)$, so $\norm{y-\sigma_*}\le(3/\chi+1)\sqrt{2\Dg}$. The parameter of Lemma~\ref{th:repair} is therefore $K_y\le K+32\Dg/\chi^2\le33K/\chi^2\le Q_0$. All caps hold at $Q_0$: the repair reads at most $57K_y\le57Q_0$ columns, the list has at most $k+144K_y\le145Q_0$ indices, and the residual error $\sum_{i\notin \cL}E_i$ is at most $200K_y\le200Q_0$. By Theorem~\ref{th:finish} the capped trial at budget $200Q_0$ then returns a point, so the trial at $Q_0$ succeeds unless an earlier one did. A trial at budget $Q$ costs at most $Q+1$ calls for candidate generation, $57Q$ for the repair, and, by Theorem~\ref{th:finish}, $145Q+2+4.003\cdot10^6\cdot200Q$ for the capped trial, whether or not its hidden hypotheses hold. So each trial costs $O(Q)$ calls, and the geometric sum gives $O(Q_0)=O(K/\chi^2)$. In every case the last budget $n$ succeeds, so the total is always $O(n)$; if $Q_0\ge n$ this is $O(Q_0)=O(K/\chi^2)$.

On a failed budget the estimate $y$ can be inaccurate, but $\ln(2+\norm y)$ is bounded by a polynomial in $n$ and $\ln(2w)$. Indeed, the normalized residual at each selection shows that the chosen column has distance at least $1/\sqrt n$ from the span of the earlier ones. In the triangular factor of the selected columns the diagonal entries are therefore at least $1/\sqrt n$, and all entries are at most one in absolute value. Back substitution gives $\norm v_1\le(1+\sqrt n)^n(1+\norm\omega)$, and $\norm\omega\le\sqrt n\,w$. This bounds the logarithms in the repair problems also on failed trials. The statement counts exact real operations.
\end{proof}

\paragraph{A parameter-free comparison on every input.}
Let $y_Q$ be the signed estimate of the actual greedy path after $Q$ selections. The same proof, without \eqref{eq:observable}, shows success with $O(Q)$ calls at every dyadic $Q<n$ with
\[
 K+\norm{y_Q-\sigma_*}^2\le Q .
\]
The least such $Q$, or $n$ if there is none, is an instance-dependent upper bound. It can be much smaller than the budget from the worst restricted singular value, and it shows what a better detector must supply.

\begin{proposition}[A nonvacuous model for the geometry]\label{th:randomtangent}
Fix any $r>0$ and put $n_1=\lceil n/2\rceil$. In prediction coordinates let the tangent space $\cU$ contain $r-\one$ and an independent uniformly random subspace of dimension $n_1$ (for instance, let $\cU$ be their sum). Take the slice $\one+\cU$, old cost $\one$ and new cost $1/r$ at parameter one; then $\one$ and $r$ are the old and new centres. For each $j$ with $1\le j\le n$,
\[
 \Pr(\chi_j\ge1/4)\ge1-2\exp\{j\ln(17en/j)-n/32\}.
\]
In particular Theorem~\ref{th:pursuit} applies with $\chi=1/4$ with probability $1-o(1)$ when $K=o(n)$, and the outlier sizes are unrestricted.
\end{proposition}

\begin{proof}
The centres follow from stationarity: $\one-1/x$ vanishes at $x=\one$, and $1/r-1/x$ vanishes at $x=r\in\one+\cU$. Fix a unit vector. Its squared projection onto the random subspace has the law of $Y/(Y+Y')$, where $Y$ is a sum of $n_1$ and $Y+Y'$ a sum of $n$ independent squared standard Gaussians; this follows by normalizing a rotation-invariant Gaussian vector. A squared standard Gaussian has exponential moment $(1-2t)^{-1/2}$ for $t<1/2$. Markov's inequality at $t=-1/2$ and $t=1/4$ gives
\[
 \Pr(Y<n_1/2)\le e^{n_1/4}2^{-n_1/2}\le e^{-n/32},\qquad
 \Pr(Y+Y'>7n/4)\le e^{-7n/16}2^{n/2}\le e^{-n/32}.
\]
Off these events the squared projection is at least $1/7$. On each support of size $j$ take a $1/8$-net of the unit sphere with at most $17^j$ points (compare the volumes of disjoint balls of radius $1/16$ inside the ball of radius $17/16$). Moving from a net point to a unit vector within distance $1/8$ changes the projected norm by at most $1/8$, and $\sqrt{1/7}-1/8>1/4$. There are at most $(en/j)^j$ supports. The union bound gives the claim for the random subspace, and enlarging the subspace to $\cU$ only increases projected norms. For the last claim, $j=Q_0+k=O(K)=o(n)$ and then $j\ln(17en/j)=o(n)$.
\end{proof}

The model lives in prediction coordinates. An unscaled random equality matrix, scaled at a centre with a small parameter, can have very different geometry. One coordinate with tiny $\norm{\Pi e_i}$ already rules out a constant $\chi$ in \eqref{eq:observable} when $p_0<n$. The hypothesis is sufficient; random data or a sparse error histogram alone does not imply it.

\subsection{The sparse-changes theorem}\label{sec:mainproof}

The following theorem collects case~1 (Section~\ref{sec:finish}) and the two detectors of this section. It needs no optimal bases. Its last two cases assume $r_i\in[1/2,2]$ off the exceptional set.

\begin{theorem}[Locating and correcting sparse changes of scale]\label{th:mainnew}

For the logarithmic barrier of the orthant, one factorization at $d$ suffices to reach a certified near point with the following numbers of calls, with absolute constants.

\begin{enumerate}

\item Given any list of $k$ exceptional coordinates: $O(K)$, with no restriction on the ratios, even if $d$ is infeasible.

\item For a feasible prediction, with no list, if $1/r_i\le C$ for all $i$ and some $C\ge1$: $O(K+kC^2)$. The primal ratios $r_i$ can be arbitrarily large.

\item For a feasible prediction, with no list and both directions of error allowed: $O(K/\chi^2)$, if the scaled tangent projection preserves a fraction $\chi$ of the norm of every vector supported on $O(K/\chi^2)$ coordinates, in the sense of \eqref{eq:observable}.

\end{enumerate}

No algorithm is given $k$, $\Dg$, $w$, $C$ or $\chi$. Local work is polynomial in $n$ and the number of calls, times $1+\ln(2w)$. In case~2, $\Omega(k)$ calls can be necessary even with $C=2$, known exceptional coordinates and $\Dg\le1/2$.

\end{theorem}

\paragraph{Proof of Theorem~\ref{th:mainnew}.}

\emph{Case~1.} Run Theorem~\ref{th:finish} with the initial list $S$. It needs no bound on the ratios and no feasibility of $d$, and it uses $O(1+k+\Dg)=O(K)$ calls and columns.

\emph{Cases~2 and~3.} One algorithm covers both. For each dyadic budget $Q<n$ run two separate trials from scratch in the same frame; a column read once stays cached. The first trial uses the greedy signed estimate of Theorem~\ref{th:pursuit}. The second uses $y^0=\one$ as in Corollary~\ref{th:dual}, that is $y=\one+\omega$. Each trial then runs the stages of Table~\ref{tab:stages} with its own caps: at most $57Q$ repair columns, at most $145Q$ listed indices, and the capped trial of Theorem~\ref{th:finish} at budget $200Q$. A trial that would exceed a cap is abandoned. As in the proof of Theorem~\ref{th:pursuit}, each trial costs $O(Q)$ calls whether or not it succeeds, and only a passing test of Lemma~\ref{lem:cert} on the true residual permits acceptance. At budget $n$ read all columns and solve the full problem. The budgets grow geometrically, so the total is $O(Q)$ for the first budget $Q$ at which one of the trials is sure to succeed; running two kinds of trial costs only a factor two.

For case~3 the proof of Theorem~\ref{th:pursuit} shows that the first trial succeeds at $Q_0$, or at $n$ if $Q_0\ge n$. For case~2, Corollary~\ref{th:dual} has no caps, so we check them. Put $K_2=K+\norm{(I-\Pi)(\one-\sigma_*)}^2\le3K+4kC^2$. At every dyadic $Q\ge K_2$, Lemma~\ref{th:repair} reads at most $57K_2\le57Q$ columns, lists $|\cL|\le k+144K_2\le145Q$ indices, and leaves $\sum_{i\notin \cL}E_i\le200K_2\le200Q$. So the capped trial at budget $200Q$ returns a point by Theorem~\ref{th:finish}, and the second trial succeeds. This gives $O(K+kC^2)$ in case~2 and $O(K/\chi^2)$ in case~3. The columns read are at most the calls.

No cap or tolerance depends on $k$, $\Dg$, $w$, $C$ or $\chi$: every cap is a function of $Q$, the ellipsoid radii of Lemma~\ref{th:repair} square themselves, and the inner tolerances of Theorem~\ref{th:finish} do not involve $w$. Local work is polynomial in $n$ and the number of calls, times $1+\ln(2w)$; on failed trials $\ln\norm y=O(n\ln n+\ln w)$ enters only inside logarithms, and $\ln(tt')\le(1+\ln t)(1+\ln t')$ for $t,t'\ge1$ puts the bounds into this product form.

\emph{Constants.} The constants in cases~2 and~3 are absolute but large. At budget $Q$ the capped trial runs at budget $\Delta=200Q$. Its final stage runs dyadic lengths up to the first $t\ge2\cdot10^8Q$, and by Theorem~\ref{th:finish} the whole capped trial uses at most $4.003\cdot10^6\Delta+145Q+2\le8.008\cdot10^8Q$ calls. With the $Q+1$ calls of the fit and the $57Q$ repair columns, one trial uses at most $8.01\cdot10^8Q$ calls, and the two trials of a budget at most $1.602\cdot10^9Q$. The budgets up to a successful budget $Q^\circ$ sum to at most $3.204\cdot10^9Q^\circ$ calls. In case~3, $Q^\circ\le Q_0<512K/\chi^2$, so the total is at most $1.65\cdot10^{12}K/\chi^2$ calls. In case~2, $Q^\circ<2K_2\le6K+8kC^2$, so the total is at most $2.57\cdot10^{10}(K+kC^2)$ calls.

\emph{Lower bound.} Theorem~\ref{th:oldlower}, first case, gives feasible predictions (the exact old centre $\one$) with $k$ known exceptional coordinates, all reciprocals at most two (so $C=2$) and trusted error at most $1/2$, on which every deterministic algorithm that uses the original projection needs $\Omega(k)$ calls. Thus the bound of case~2 is tight in $k$ for fixed $C$. \qed

\paragraph{The motivating warm start.}
A basis change at a small parameter $\tau$, the warm start that motivates this paper, satisfies neither no-list hypothesis. Its switches go both ways in equal numbers, so entering coordinates have $r_i$ and leaving coordinates have $1/r_i$ of order $1/\tau$; hence $C$ is of order $1/\tau$, and since a basic coordinate vector lies within $O(\tau)$ of the normal space, $\chi\le\chi_1=O(\tau)$. Section~\ref{sec:exchange} treats this case with a different iteration.

\section{When do plain restarts work?}\label{sec:restarts}

The simplest way to use a prediction is to restart: run $T$ iterations in the frame at $d$, move the frame to the output, and repeat. On random LPs this works well. We took $n=200$ coordinates and $80$ rows, predicted the centre at $\tau=2^{-20}$ by the exact old centre, and added to the cost a standard Gaussian vector times $10^{-3}$ or $10^{-2}$ times the mean absolute cost entry. At $10^{-3}$ we found $k=3$--$7$ ratios outside $[1/2,2]$, $\Dg=1$--$3$ and largest ratio or reciprocal $w\le5\cdot10^3$, and restarts with $T=100$ took $2$--$4$ frames. At $10^{-2}$ we found $k=30$--$38$, $\Dg=8$--$12$ and $w\le2\cdot10^5$, and restarts took $6$--$20$ frames. These runs stop when the distance to the known target falls below $1/100$, a rule that an algorithm cannot use on an unlabelled problem. The counts suggest a law of $O(1+\ln w/\ln T)$ frames. This section shows that no such law holds uniformly for plain restarts (Section~\ref{sec:plain}), and proves it under an invariant splitting (Section~\ref{sec:plainpos}).

\subsection{A simplex on which plain restarting amplifies the error}\label{sec:plain}

We study the following rule for the ordinary orthant barrier. In the frame at $d$ start at $z_0=0$, take $T$ Halpern iterations and move the frame:
\[
 z_t=\frac{t}{t+1}N(z_{t-1})\quad(1\le t\le T),\qquad
 d_i^+=d_i\,\xi(z_{T,i}),\qquad
 \xi(v)=\frac{v+\sqrt{v^2+4}}2 .
\]
Then restart from the frame at $d^+$. We count success at any inner iterate. All examples keep the equality constraints and the parameter fixed and change only the linear cost.

\begin{theorem}[Amplification under plain restarting]\label{th:plain}
Fix integers $k\ge2$ and $T\ge10$. For all sufficiently large $w$, depending on $k$ and $T$, there is an orthant instance with one equality row on $k$ coordinates, exact old centre $\one$, and largest target ratio or reciprocal $w$, in which all $k$ ratios lie outside $[1/2,2]$; any number of further, exactly predicted coordinates can be added. After $k-1$ frames the last coordinate of the prediction is of order $w^{\gamma}$ for an exponent $\gamma\ge0.9(2^{k-1}-1)$, and plain restarting needs at least
\[
 0.3\cdot2^{k-1}\,\frac{\ln w}{\ln T}
\]
frames to reach symmetric distance $1/100$. The same holds for diagonal SDP, and for the rule that takes the new scale only at coordinates of the output outside $[1/2,2]$ relative to the initial scales and resets all other scales to their initial values.
\end{theorem}

So each additional large error can double the number of frames: the first correction creates a larger error on the next coordinate.

\begin{proof}
\emph{The instance.} Put $\theta=\pi/(T+1)$ and $a_k=1$. Choose the coefficients backwards by
\[
 a_i^{2^i}=\cot^2(\theta/2)\sum_{j>i}a_j^{2^i}\qquad(i=k-1,\ldots,1).
\]
Each $a_i>1$. Impose $a^\top x=a^\top\one$. Fix $1=\lambda_1>\lambda_2>\cdots>\lambda_{k-1}>0.9$, for instance $\lambda_i=1-(i-1)/(10(k-1))$, and prescribe
\[
 r_i=w^{-\lambda_i}\quad(i<k),\qquad r_k=1+\sum_{i<k}a_i(1-r_i).
\]
Then $a^\top r=a^\top\one$, and $r_k$ tends to $1+\sum_{i<k}a_i>2$. Old and new costs at parameter one are $\one$ and $1/r$; stationarity and feasibility show that $\one$ and $r$ are the centres. At another parameter multiply both costs by it. Extra coordinates of unit ratio decouple and stay at one.

In the frame at $d$ write $r'=r/d$ for the current ratios, $p=(a_jd_j)_j/\norm{(a_jd_j)_j}$ for the unit normal, and $f(v)=\sqrt{v^2+4}$ entrywise. The frame map is
\[
 N(z)=(I-2pp^\top)f(z)+2pp^\top r'-2(I-pp^\top)r'^{-1},
\]
the reflection in the scaled tangent with the offset fixed by the target. Let $\gamma_0=0$ and $\gamma_i=2\gamma_{i-1}+\lambda_i$; then $\gamma_i\ge0.9(2^i-1)$. All limits below take $w\to\infty$ with $k,T$ fixed.

\emph{One large error creates the next.} We claim that at entry to frame $i\le k-1$,
\begin{align*}
 &1/2\le d_j/r_j\le2 &&(j<i),\\
 &a_jd_j=(c_i+o(1))\,a_j^{2^{i-1}}w^{\gamma_{i-1}} &&(j\ge i)
\end{align*}
for a constant $c_i>0$ that does not depend on $j$. This holds for $i=1$ with $c_1=1$. Let $M=d_i/r_i$ and let $e_j$ be the $j$th unit vector. Then $M$ is of order $w^{\gamma_{i-1}+\lambda_i}$, and $r'^{-1}/M\to e_i$ and $r'/M\to0$: the ratio $d_j/r_j$ is at most $2$ for $j<i$, of order $w^{\gamma_{i-1}+\lambda_j}$ with $\lambda_j<\lambda_i$ for $i<j<k$, and of order $w^{\gamma_{i-1}}$ for $j=k$, while $r'$ is bounded. By the backward choice of the coefficients,
\[
 p\to p_*=\cos(\theta/2)\,e_i+\sin(\theta/2)\,u ,
\]
where $u$ is the unit vector proportional to $(a_j^{2^{i-1}})_{j>i}$ on the coordinates $j>i$ and zero elsewhere.

For each $0\le t\le T$ we show
\[
 \frac{z_t}{M}\to-\alpha_te_i+\eta_tu,\qquad
 \alpha_t=1-\frac{1}{t+1}\sum_{l=0}^t\cos(l\theta),\qquad
 \eta_t=\frac{1}{t+1}\sum_{l=0}^t\sin(l\theta).
\]
Indeed $f(Mv)/M$ differs from $|v|$ by at most $2/M$ in each coordinate. Both coefficients vanish at $t=0$ and are positive for $t\ge1$, because $0<t\theta<\pi$. In the plane of $e_i$ and $u$, the reflection $I-2p_*p_*^\top$ has matrix $\left(\begin{smallmatrix}-\cos\theta&-\sin\theta\\-\sin\theta&\cos\theta\end{smallmatrix}\right)$, and $-2(I-p_*p_*^\top)e_i=(-(1-\cos\theta),\sin\theta)$. So the limiting update in the nonnegative quadrant is
\[
 (\alpha,\eta)\mapsto\frac{t}{t+1}\big(1-\cos\theta+\alpha\cos\theta+\eta\sin\theta,\ \sin\theta-\alpha\sin\theta+\eta\cos\theta\big).
\]
In complex form, $\zeta_t=(t+1)(1-\alpha_t+\mathrm i\eta_t)$ satisfies $\zeta_t=1+e^{\mathrm i\theta}\zeta_{t-1}$ with $\zeta_0=1$, which gives the displayed sums. At $t=T$ the cosine sum equals one, since $\cos((T+1-l)\theta)=-\cos(l\theta)$ for $1\le l\le T$; hence $\alpha_T=T/(T+1)$.

Since $\xi(-v)=1/\xi(v)$ and $\xi(v)\sim v$, we get $d_i^+/r_i=M\xi(z_{T,i})\to1/\alpha_T\in[1/2,2]$. For $j>i$, $a_jd_j^+\sim a_jd_j\,M\eta_Tu_j$. This squares the power of $a_j$ and gives the claimed form with exponent $\gamma_i$ and a common constant $c_{i+1}$. In particular the last coordinate tends to infinity at every inner iterate $t\ge1$ of these frames, so none of them succeeds early.

\emph{Corrected coordinates stay controlled.} For $j<i$, $p_jM=O(w^{\lambda_i-\lambda_j})=o(1)$. All inner iterates have norm $O_{k,T}(M)$ by the limit above. Hence on coordinate $j$ the map is $f(z_j)-2d_j/r_j+o(1)$ at every inner step. By the Lipschitz bound on $f$ and fixed $T$, the trajectory differs by $o(1)$ from that of the scalar map $v\mapsto f(v)-2\psi$ with $\psi=d_j/r_j\in[1/2,2]$. This scalar map is the frame map of a free coordinate with fixed point $1/\psi-\psi$. Lemma~\ref{lem:core} bounds its output ratio $y=\psi\,\xi(v_T)$ by
\[
 y+1/y-2\le\frac{(\psi-\psi^{-1})^2}{4(T+1)}\le\frac{9}{16(T+1)}\le\frac{9}{176},
\]
so $y\in[0.79,1.27]$, uniformly inside $[1/2,2]$. This completes the induction. After $k-1$ frames, $d_k$ is of order $w^{\gamma_{k-1}}$ and all other ratios $d_j/r_j$ lie in $[1/2,2]$.

\emph{The last coordinate falls slowly.} Consider any later frame with $d_k\ge w^{1/10}$ and the same bounds on the other ratios. Uniformly in this region $p\to e_k$. On $j<k$ the offsets are $-2d_j/r_j+o(1)$, since $p_j=O_{k,T}(r_j/d_k)$, $\norm{r'}=O_{k,T}(1)$ and $\norm{r'^{-1}}=O_{k,T}(d_k)$. On coordinate $k$, $(1-p_k^2)/r'_k=O_{k,T}(1/d_k)$, $\sum_{j<k}p_j/r'_j=O_{k,T}(1/d_k)$ and $p^\top r'=a^\top\one/\norm{(a_jd_j)_j}\to0$, so the offset tends to zero. The offsets are bounded and $T$ is fixed, so the iterates stay bounded and differ uniformly by $o(1)$ from the decoupled scalar trajectories of $f(v)-2d_j/r_j$ for $j<k$ and of $-f(v)$ for $j=k$. The former keep the ratio bounds, as above. For the latter, started at zero, squaring the update gives $(t+1)^2v_t^2=4\sum_{l\le t}l^2$, so $|v_t|\le2\sqrt t$. Since $\xi(-v)\ge1/(1+v)$ for $v\ge0$, every inner candidate on coordinate $k$ is at least $d_k/(4\sqrt T)$ once $w$ is large. Hence no such frame succeeds, and leaving the region takes at least
\[
 \frac{(\gamma_{k-1}-1/10)\ln w-O_{k,T}(1)}{\ln(4\sqrt T)}
\]
frames. Now $\gamma_{k-1}-1/10\ge(0.9-2^{1-k})2^{k-1}\ge0.4\cdot2^{k-1}$ and $\ln(4\sqrt T)\le1.11\ln T$ for $T\ge10$, which gives the bound for large $w$.

\emph{Other rules.} Before the region is left, at every restart each corrected coordinate tends to zero and each uncorrected one to infinity, relative to its initial value. So the threshold rule changes exactly the same scales as plain restarting. Restricting a positive definite matrix variable to the diagonal, with the same equality on the diagonal entries and the same diagonal cost, keeps all iterates diagonal; this gives the SDP claim.
\end{proof}

Taking $T$ proportional to $k$ and then $w$ large rules out a uniform $O(1+\ln w/\ln T)$ bound for plain restarting. Even $T$ of order $k^2$ does not give $O(1+\ln w/\ln(T/k))$. These statements concern one specific update: an algorithm that uses the explicit row of this example could instead solve a scalar multiplier equation.

\begin{corollary}[A threshold can flag every coordinate]\label{cor:plainall}
Fix $n\ge3$ and $T\ge10$. For all sufficiently large $w$ there is an orthant instance in which only two true ratios differ from one, but all $n$ output ratios of the first plain frame lie outside $[1/2,2]$ relative to the initial frame.
\end{corollary}

Hence the threshold rule of Theorem~\ref{th:plain} has no $O(k)$ bound on the number of coordinates it selects.

\begin{proof}
Use one row with $a_1=\sqrt{n-1}\cot(\theta/2)$ and $a_j=1$ for $j>1$, and take $r_1=1/w$, $r_2=1+a_1(1-1/w)$ and $r_j=1$ otherwise. Then $a^\top r=a^\top\one$, and in the first frame $p=\cos(\theta/2)e_1+\sin(\theta/2)u$ exactly, with $u_j=1/\sqrt{n-1}$ for $j>1$. The first-frame limit in the proof of Theorem~\ref{th:plain} holds with $M=w$: $z_{T,1}/w\to-\alpha_T$ and $z_{T,j}/w\to\eta_T/\sqrt{n-1}>0$ for $j>1$. So the first output coordinate tends to zero and all others tend to infinity.
\end{proof}

The example also forces a large \emph{matrix} rank, although one row gives a scalar normal equation. Add $m'\le n-3$ orthonormal zero-sum rows supported on coordinates $3,\ldots,n$, with right-hand side zero. Both centres stay feasible. In the initial frame the added normal directions are orthogonal to the original row and to every vector that is constant on coordinates $3,\ldots,n$. The first-frame iterates and the target are constant there by symmetry, so the added rows change neither the offset nor the iterates. If $\bar d>2$ is the common output scale on those coordinates, then $A\diag(d^+)^2A^\top-AA^\top$ equals $(\bar d^2-1)I_{m'}$ on the added principal block. So the update of the normal matrix has rank at least $m'$.

\paragraph{Numerical check.}
Table~\ref{tab:restartframes} gives the number of frames until the first frame endpoint at symmetric distance below $1/100$, for the instance of Theorem~\ref{th:plain} with $T=30$ and $\lambda_i=1-(i-1)/(10(k-1))$, started at $d=\one$. We computed each offset from $p^\top r'=a^\top\one/\norm{(a_jd_j)_j}$ and $[(I-pp^\top)r'^{-1}]_i=\sum_{j\ne i}p_j(p_jr_i'^{-1}-p_ir_j'^{-1})$, which avoids cancellation between terms of order $d_k$, and evaluated $\xi$ at negative inputs by reciprocation. Runs at 60 and 100 digits agree; success at inner iterates and the threshold rule change no count.

\begin{table}[ht]
\caption{Frames of plain restarting on the instance of Theorem~\ref{th:plain}, $T=30$. Bold entries ($k\ge3$) lie past the onset of amplification.}\label{tab:restartframes}
\centering\small
\begin{tabular}{@{}c|rrrrr@{}}
\toprule
$k$ & $w=10^{6}$ & $10^{20}$ & $10^{30}$ & $10^{60}$ & $10^{120}$\\
\midrule
2 & 8 & 25 & 37 & 74 & 149\\
3 & 6 & 24 & \textbf{107} & \textbf{218} & \textbf{437}\\
4 & 6 & 23 & 104 & \textbf{504} & \textbf{1016}\\
5 & 5 & 23 & 35 & 504 & \textbf{2177}\\
6 & 5 & 22 & 35 & 499 & \textbf{4504}\\
\bottomrule
\end{tabular}
\end{table}

The amplification appears only for astronomically large $w$. At $T=30$ the chain gains its last link for $k=3$ once $w$ passes a value between $10^{20}$ and $10^{30}$, for $k=4$ between $10^{30}$ and $10^{60}$, and for $k=5,6$ between $10^{60}$ and $10^{120}$. Below this onset all $k$ need about the same number of frames; at $k=5$ and $w=10^{60}$, for instance, the second frame corrects two coordinates at once. This agrees with the theorem, which takes $w$ large after fixing $k$ and $T$. Past the onset the data match the proof. After $k-1$ frames, $\log_{10}d_k$ is $59.80$, $175.72$, $406.02$ ($k=2,3,4$, $w=10^{60}$) and $1758.07$ ($k=5$, $w=10^{120}$), close to $\gamma_{k-1}\log_{10}w$. Each later frame divides $d_k$ by $6.43$, the per-frame factor of the scalar map $-f$ from zero at $T=30$ (the proof uses only the bound $4\sqrt T$), and the measured growth per unit of $\ln w$ agrees with $\gamma_{k-1}/\ln 6.43$ to three digits. Over $T=10,30,100$ the count divided by $2^{k-1}\ln w/\ln T$ lies between $0.86$ and $1.74$ in this regime.

\subsection{An invariant splitting gives the logarithmic frame law}\label{sec:plainpos}

One freely moving coordinate does obey a $\ln w/\ln T$ law. The next condition isolates this mechanism. It allows arbitrary coupling inside the trusted part, and the iteration needs no knowledge of the splitting.

\begin{lemma}[Scalar change of scale]\label{lem:scalar}
For the scalar log barrier with a fixed or a free coordinate and $T\ge100$, one plain frame multiplies the symmetric distance by at most $5/\sqrt T$, uniformly over all target ratios.
\end{lemma}

The lemma is the one-dimensional form of the desired law: a frame of $T$ steps shrinks a scale error by a factor of order $\sqrt T$, whatever its size.

\begin{proof}
Put $\psi=d/x_*$, $E(\psi)=\psi+1/\psi-2$ and $f(z)=\sqrt{z^2+4}$. For a free coordinate the frame is
\[
 z_0=0,\qquad z_t=\frac{t}{t+1}\big(f(z_{t-1})-2\psi\big),\qquad y=\psi\,\xi(z_T),
\]
and the distance after the frame is $E(y)$.

\emph{Moderate ratios.} If $\max(\psi,1/\psi)\le16\sqrt T$, Lemma~\ref{lem:core} gives
\[
 E(y)\le\frac{(\psi-1/\psi)^2}{4(T+1)}=\frac{\psi+1/\psi+2}{4(T+1)}\,E(\psi)\le\frac{5}{\sqrt T}\,E(\psi).
\]

\emph{Target far above.} Let $\psi<1/(16\sqrt T)$. By induction the trajectory stays in $[0,1/\psi-\psi]$, since $f$ increases on $[0,\infty)$ and $f(1/\psi-\psi)-2\psi=1/\psi-\psi$; hence $\psi\le y\le1$. The trajectory with $\psi$ replaced by $0$ satisfies $(t+1)^2z_t^2=4\sum_{l\le t}l^2$, so its endpoint is at least $\sqrt T$. Since $f$ is $1$-Lipschitz, multiplying the error recursion by $t+1$ and summing shows that the two endpoints differ by at most $Te<\sqrt T/16$. So $\xi(z_T)\ge z_T\ge15\sqrt T/16$, and
\[
 E(y)=\frac{(1-y)^2}{y}\le\frac{(1-\psi)^2}{\psi\,\xi(z_T)}=\frac{E(\psi)}{\xi(z_T)}\le\frac{5}{\sqrt T}E(\psi).
\]

\emph{Target far below.} Let $\psi>16\sqrt T$ and put $\omega_t=-z_t/(2\psi)$. Then $\omega_0=0$ and $\omega_t=\frac{t}{t+1}\big(1-\sqrt{\omega_{t-1}^2+\psi^{-2}}\big)$. For $\psi^{-1}=0$ the iterates are $\omega'_t=\lceil t/2\rceil/(t+1)\in[1/3,1/2]$ for $t\ge1$. We have
\[
 |\omega_t-\omega'_t|\le\frac1{2\psi}+\frac{2(t-1)}{\psi^2}<\frac1{16}\qquad(1\le t\le T).
\]
Indeed the first step has error $1/(2\psi)$, and whenever $\omega_{t-1}\ge1/4$ the square root differs from $\omega_{t-1}$ by at most $2/\psi^2$; the bound keeps $\omega_t\ge1/4$, so induction applies. Thus $1/4\le\omega_T\le3/4$ and $y=1/\big(\omega_T+\sqrt{\omega_T^2+\psi^{-2}}\big)\in[1/2,2]$. Then $E(y)\le1/2$, whereas $E(\psi)\ge \psi-2\ge14\sqrt T$, so $E(y)\le E(\psi)/(28\sqrt T)$.

\emph{Fixed coordinate.} Here the map is $-f(z)+2/\psi$. Negating $z$ and replacing $\psi$ by $1/\psi$ gives the free case, with reciprocal output ratio and the same distances.
\end{proof}

\begin{proposition}[Reducing blocks]\label{prop:scalar}
In the orthant scale the prediction to $\one$; in SDP make the initial prediction $I$ by a congruence. Suppose the target splits into mutually orthogonal exceptional blocks, on which it equals $r_jI$, of total dimension $k\ge1$, and a trusted block with ratios in $[1/2,2]$ and distance $\Dg$. Suppose the tangent projection in this normalization preserves the space of vectors (respectively matrices) supported on the trusted block, and each exceptional block identity is an eigenvector of the projection. Put $w=\max_j\max\{r_j,1/r_j\}$. If $T\ge\max\{100,k,4\Dg\}$, plain restarting reaches distance $1/100$ within
\[
 \max\left\{2,\left\lceil\frac{\ln(200kw)}{\ln(\sqrt T/5)}\right\rceil\right\}
 =O\left(1+\frac{\ln w}{\ln T}\right)
\]
frames.
\end{proposition}

Under the splitting, the measured logarithmic law holds with an absolute constant, and neither $k$ nor $w$ needs to be known.

\begin{proof}
The tangent projection is symmetric. So the trusted space, each identity direction of an exceptional block, and the orthogonal complement of their sum all reduce it. The tangent splits accordingly; on each identity direction it contains either the whole line or nothing, so the initial reflection acts there by a sign. The offsets are determined by the target fixed point and have no component in the remaining complement. The proximal map and the barrier reflection preserve the sum of the trusted space and the identity lines. Hence every iterate stays there. The new frame is block diagonal and scalar on each exceptional block, so rescaling preserves the decomposition. In SDP the initial normalization stays harmless: if $d'=VdV^\top$ is a changed coordinate representation, the primal frame systems are related by congruence with the orthogonal matrix $(d')^{-1/2}Vd^{1/2}$, the dual frames transform in the same way, and projections, proximal maps and restarts commute with this change.

By Lemma~\ref{lem:scalar} the exceptional distance after $j$ frames is at most $kw(5/\sqrt T)^j$, which is at most $1/200$ for $j\ge\ln(200kw)/\ln(\sqrt T/5)$. On the trusted part with ratios $r$, the squared initial Minty radius is $\sum(r+1/r+2)(r+1/r-2)$. It is at most $4.5\Dg$ in the first frame and at most $(4+D)D$ in a later frame of trusted distance $D$. By Lemma~\ref{lem:core}, $D\le4.5\Dg/(4T)\le4.5/16$ after the first frame, $D<1/200$ after the second, and $D$ does not increase afterwards. Adding the two parts gives the bound. The condition $T\ge k$ gives the $O(1+\ln w/\ln T)$ form.
\end{proof}

The order in the ratio is necessary for plain restarts, even with one free coordinate. For $x_*=w>1=d$ the iteration never overshoots, and the trajectory with $\psi=0$ bounds the factor per frame by $1+2\sqrt T$. A near point is at least $w/1.11$, so at least $\ln(w/1.11)/\ln(1+2\sqrt T)$ frames are needed. This gives no lower bound for methods that use the affine data directly.

\begin{corollary}[The literal threshold reset under the same splitting]\label{th:literal}
Assume the hypotheses of Proposition~\ref{prop:scalar} and $T\ge10^6(1+k+\Dg)$. At each restart keep the current output scale on ratios outside $[1/2,2]$ relative to the original frame and reset all other scales to their initial values; in SDP do this spectrally in the initial prediction coordinates. Then some output has distance at most $1/100$ within $O(1+\ln w/\ln T)$ rounds, and at every restart at most $k+O(\Dg)$ coordinates or eigenvalues differ from the original frame.
\end{corollary}

So under the splitting the threshold rule is as fast as plain restarting and touches only $O(k+\Dg)$ scales.

\begin{proof}
The reset preserves the splitting.

\emph{Exceptional blocks with $r\notin[1/4,4]$.} By the comparison in the proof of Theorem~\ref{th:finish}, $r/y+y/r-2\ge E(r)/5$ for $y\in[1/2,2]$, where $E(r)=r+1/r-2$. So a reset increases the distance of such a block by a factor of at most five, and by Lemma~\ref{lem:scalar} its distance at frame entry shrinks by $25/\sqrt T$ per round.

\emph{Exceptional blocks with $r\in[1/4,4]$.} The distance of the original unit scale from $r$ is at most $9/4$ per eigenvalue, and the scalar map contracts. So the entry distance stays at most $9/4$ per eigenvalue. Its squared Minty radius is at most $(4+9/4)\cdot9/4$, and Lemma~\ref{lem:core} bounds the total output distance of these blocks by $4k/T$.

\emph{The trusted block.} Work in the initial coordinates; the LP case uses diagonal matrices. Let $X$ be the target, with spectrum in $[1/2,2]$, let $Y$ be the last output, and let $D$ be their distance. The first output has $D\le4.5\Dg/(4T)$. Suppose $D\le1/100$. The relative eigenvalues $\lambda$ of $Y$ with respect to $X$ satisfy $\sum(\lambda+1/\lambda-2)=D$, so $X/1.11\preceq Y\preceq1.11X$, and $(\lambda-1)^2=\lambda(\lambda+1/\lambda-2)$ gives $\norm{Y-X}_F^2\le4.44D$. Also $\norm{X-I}_F^2\le2\Dg$. The reset $Z$ shares eigenvectors with $Y$, moves some eigenvalues to one, and satisfies $0.4I\preceq Z\preceq2.3I$ and
\[
 \norm{Z-I}_F^2\le\norm{Y-I}_F^2\le9D+4\Dg,\qquad
 \norm{Z-X}_F^2\le18D+12\Dg .
\]
An eigenvalue of $Y$ outside $[1/2,2]$ contributes at least $1/4$ to $\norm{Y-I}_F^2$, so at most $4(9D+4\Dg)$ trusted eigenvalues change. In the new frame the target relative eigenvalues lie in $[1/5,5]$, and
\[
 D(X,Z)=\norm{X^{-1/2}(X-Z)Z^{-1/2}}_F^2\le5(18D+12\Dg).
\]
Since $\lambda+1/\lambda+2\le7.2$ on $[1/5,5]$, the squared Minty radius is at most $8D(X,Z)$, and Lemma~\ref{lem:core} gives $D_{\rm next}\le(180D+120\Dg)/T$. As $T\ge10^6$, induction gives $D\le250\Dg/T\le1/4000$ at every output.

\emph{Conclusion.} The extreme blocks need only enough rounds to make $kw(25/\sqrt T)^j\le1/200$, that is $O(1+\ln w/\ln T)$ rounds since $k\le T$. The other blocks contribute at most $4k/T+250\Dg/T<1/200$. At every restart at most $k$ exceptional and $4(9D+4\Dg)\le17\Dg$ trusted scales differ from the original frame.
\end{proof}

This bounds the output distance. It does not claim that the first good output passes a residual test in its old frame. A free coordinate that starts at one with target $w$ needs $\Omega(\ln w/\ln T)$ rounds also under resetting, because a reset never enlarges it. In the orthant a set of $k'$ changed scales allows a rank-$k'$ correction, as explained in Section~\ref{sec:oldlower}. In a dense SDP, changing $k'$ eigenvalues need not be a rank-$k'$ update of the linear operator on symmetric matrices: scaling one physical axis changes its diagonal entry and all $n-1$ mixed entries.

\section{Lower bounds in the projection model for linear programs}\label{sec:lplower}

This section shows that the dependence on $k$ in Corollary~\ref{th:dual} and Theorem~\ref{th:logwarm} cannot be improved, that correctness without a supplied condition bound has a price, and that without a condition restriction one hidden basis exchange costs a polynomial number of calls. All results are deterministic lower bounds in the model below. They parallel the oracle lower bounds of \cite{2701.long-step-matrix-factorizations}.

\paragraph{The original projection model.}
Let $d$ be the prediction and $H=\nabla^2\phi(d)$. We use prediction coordinates $\xi=H^{1/2}x=x/d$, in which the prediction is $\one$, and let $\Pi$ be the orthogonal projection onto the scaled tangent $H^{1/2}\cU$. An \emph{instance} consists of public data and a hidden tangent. The public data are the dimensions, both costs, the right-hand side, a feasible point, and whatever else a theorem lists (optimal index sets, old optimal solutions, a supplied bound $\hat\kappa$). In every theorem below the feasible point is the prediction, and the right-hand side is normalized so that it is the same for all instances of the theorem. A \emph{call} submits an arbitrary vector $u\in\R^n$ and returns $\Pi u$; each call costs one unit, including every column $\Pi e_i$ read and every product used to prepare a low-rank correction. Between calls the algorithm does unlimited deterministic computation in exact real arithmetic, so each probe and the output are functions of the public data and the earlier replies. It has no other access to the tangent; in particular it cannot read entries of the equality matrix or of a factorization. It outputs one point $x$, which is correct if $D_\tau(x)\le1/100$ for the new centre $x_*$. An adversary answers the calls so that several instances with the same public data stay consistent. If after $Q$ calls two consistent instances have no common near point, every deterministic algorithm with at most $Q$ calls outputs the same point on both and fails on one. The bounds say nothing about algorithms that read matrix entries or use randomness (Remark~\ref{rem:oneprobe}).

For the log barrier $D(x,x_*)=\sum_iE(a_i)$ with $a_i=x_i/x_{*,i}$. If this is at most $1/100$, every $a_i$ lies in $[1/1.11,1.11]$, and $(a_i-1)^2=a_iE(a_i)$ gives, for every index set $\mathcal J$,
\begin{equation}\label{eq:lpnear}
 \textstyle\sum_i(a_i-1)^2\le1.11/100,\qquad \norm{(x-x_*)_{\mathcal J}}\le 0.106\,\max_{i\in\mathcal J}x_{*,i}.
\end{equation}
Hence two targets $x_*,x_*'$ have no common near point if $\norm{(x_*-x_*')_{\mathcal J}}>0.106(\max_{\mathcal J} x_{*,i}+\max_{\mathcal J} x'_{*,i})$ for some $\mathcal J$.

\subsection{A linear lower bound for a fixed prediction factorization}\label{sec:oldlower}

\begin{theorem}[Linear cost in the number of outliers]\label{th:oldlower}
Let $Q\ge1$ and $n=8(Q+1)$. Consider linear programs with primal slice $\one+\cU\subset\R^{n}$, $\dim\cU=2Q+3$, the log barrier at $\tau=1$, old cost $\one$ (so the prediction $d=\one$ is the old centre and $H=I$) and a public new cost. For every deterministic algorithm in the original projection model with at most $Q$ calls there are two such programs with the same public data and identical transcripts whose new centres have no common near point. Either case can be prescribed:
\begin{enumerate}
\item exactly $k=n/2$ exceptional coordinates, at public locations, all other ratios in $[1/2,2]$ and $\Dg\le1/2$;
\item exactly $k=n$ exceptional coordinates and $\Dg=0$.
\end{enumerate}
Every ratio $r_i$ is at most $10^4k$, every reciprocal $1/r_i$ is at most $2$, and any number of exact coordinates can be appended. Hence a near point requires at least $k/4$ calls in case~1 and $k/8$ calls in case~2.
\end{theorem}

With $C=2$ the bound $O(K+kC^2)$ of Corollary~\ref{th:dual} is thus tight in $k$, even when the exceptional locations are known.

\begin{proof}
Put $J=2(Q+1)$ and $p=2J=n/2$. Put $\theta_X=10^4J$, $\theta_Y=1$ in case~1 and $\theta_Y=4$ in case~2, and $\eta=\theta_X/(6\sqrt J)$. The coordinates form blocks $X,Y$ of $p$ entries each. Let $u_1,\ldots,u_J$ and $v_1,\ldots,v_J$ be orthonormal lists of zero-sum vectors in the $X$ and the $Y$ block, chosen by the adversary below. With parameters $t,y_1,\ldots,y_J$ and $y_0=\eta t$ the slice is
\[
 X=\bigl(1+(\theta_X-1)t\bigr)\one+\sum_{j=1}^J(y_{j-1}+y_j)u_j,\qquad
 Y=\bigl(1+(\theta_Y-1)t\bigr)\one+\sum_{j=1}^J(y_j-y_{j-1})v_j .
\]
The parameter origin gives $\one$. The new cost is $(\one/\theta_X,\one/\theta_Y)$, so up to a constant the new barrier objective is $\sum_if(X_i/\theta_X)+\sum_if(Y_i/\theta_Y)$ with $f(v)=v-1-\ln v$. It is strictly convex, coercive and divergent at the boundary, so the new centre exists and is unique.

\paragraph{Location of the new centre.}
The trial point $t=1$, $y_j=\eta$ for all $j$ has $Y=\theta_Y\one$ and $\norm{X/\theta_X-\one}=2\eta\sqrt J/\theta_X=1/3$. Since $f(1+\delta)=\sum_{l\ge2}(-\delta)^l/l\le \delta^2/(2(1-|\delta|))$ for $|\delta|<1$, its objective is at most $(1/9)/(4/3)=1/12$. Integrating $f'(v)=(v-1)/v$ gives $f(v)\ge(v-1)^2/(2\max(1,v))$, strictly for $v\ne1$, so $f(1/2),f(3/2)>1/12$. Hence every normalized coordinate $X_i/\theta_X$, $Y_i/\theta_Y$ of the new centre lies in $(1/2,3/2)$, and $(v-1)^2\le3f(v)$ there gives $\norm{X/\theta_X-\one}^2+\norm{Y/\theta_Y-\one}^2\le1/4$. This proves the ratio bounds $X_i<1.5\,\theta_X\le10^4k$, $1/X_i<1$, $1/Y_i<2/\theta_Y\le2$, and in case~1 the trusted distance is $\sum_i(Y_i-1)^2/Y_i\le1/2$. By orthogonality in each block,
\[
 p(1-1/\theta_X)^2(t-1)^2+\theta_Y^{-2}\textstyle\sum_{j=1}^J(y_j-y_{j-1})^2\le1/4 .
\]
So $|y_0-\eta|=\eta|t-1|\le\eta/(2\sqrt p(1-1/\theta_X))$ and, by Cauchy--Schwarz, $|y_j-y_0|\le\sqrt J\theta_Y/2\le2\sqrt J=0.0012\,\eta$. Since $p\ge8$, $|y_j-\eta|<0.18\,\eta$ for $0\le j\le J$, whatever the lists are.

\paragraph{Identical transcripts.}
Extend block vectors by zero. Put $u_j^\pm=u_j\pm v_j$ and $u_0=((\theta_X-1)\one,(\theta_Y-1)\one)$. The derivatives of the parametrization with respect to $t$, $y_j$ ($j<J$) and $y_J$ are
\[
 a_0=u_0+\eta u_1^-,\qquad a_j=u_j^++u_{j+1}^-\quad(1\le j<J),\qquad a_J=u_J^+ .
\]
They are nonzero and pairwise orthogonal: $\ip{u_j^+}{u_j^-}=\norm{u_j}^2-\norm{v_j}^2=0$, link vectors with different indices are orthogonal, and all have zero sum on each block, hence are orthogonal to $u_0$.

The adversary fixes $(u_1,v_1)$ first. After the $j$th probe $\psi_j$ ($j\le Q$) it chooses $u_{j+1}$ orthogonal to the $X$ parts of $\psi_1,\ldots,\psi_j$, to $u_1,\ldots,u_j$ and to $\one$, and $v_{j+1}$ likewise in the $Y$ block, and returns the projection of $\psi_j$ onto $\operatorname{span}(a_0,\ldots,a_j)$. After the run it chooses the remaining pairs orthogonal to all probes, to the earlier vectors and to $\one$. Each choice meets at most $Q+J<p$ conditions; shorter runs are padded with ignored probes. An omitted column $a_i$, $i>j$, involves only pairs of index at least $j+1$ and is orthogonal to $\psi_j$. As all columns are orthogonal, each reply equals $\Pi\psi_j$. The replies use only $u_1,\ldots,u_{Q+1}$, so reversing the signs of all $u_j$ with $j>Q+1$ gives a second completion with the same replies and the same deterministic execution. Choose the equality rows $A$ so that $A\one$ is the same in both completions. This is possible because $\Pi\one=\ip{a_0}{\one}a_0/\norm{a_0}^2$ is the same in both: every other column is orthogonal to $\one$, and $a_0$ involves only $u_0,u_1,v_1$. Take as rows an orthonormal basis of $\cU^\perp$ whose first vector is parallel to $(I-\Pi)\one$; then $A\one=\norm{(I-\Pi)\one}e_1$ in both completions.

\paragraph{Separation.}
For each of the $J-Q-1=J/2$ indices $j>Q+1$, the $u_j$ component of the target $X$ is $y_{j-1}+y_j>1.64\eta$ in the first completion and $-(y'_{j-1}+y'_j)<-1.64\eta$ in the second. The two $X$ blocks are at distance at least $3.28\eta\sqrt{J/2}>0.38\,\theta_X$, while their entries are below $1.5\,\theta_X$ and $0.106\cdot3\,\theta_X<0.32\,\theta_X$. By \eqref{eq:lpnear} no point is near both. Appending free coordinates with old and new cost one adds an identity block to $\Pi$ and exact coordinates. Finally $Q+1=J/2$, which is $k/4$ in case~1 and $k/8$ in case~2.
\end{proof}

\paragraph{Implication for Woodbury updates.}
A projection in a diagonal scale $\Phi$ that differs from $I$ only on a set $\mathcal J$ can be simulated with one original call once the columns $\Pi e_i$, $i\in\mathcal J$, are stored. The projection of $u$ onto $\Phi\cU$ is $\Phi v$, where $v\in\cU$ solves $v=\Pi\Phi u-\Pi(\Phi^2-I)v$; these are the normal equations $\Pi\Phi^2v=\Pi\Phi u$ on $\cU$. As $(\Phi^2-I)v$ depends only on $v_{\mathcal J}$, restricting to $\mathcal J$ gives a $|\mathcal J|$-dimensional system for $v_{\mathcal J}$ with the stored columns as coefficients, and the equation then reconstructs $v$. The small system is nonsingular: a kernel vector extends by the equation with $u=0$ to some $v\in\cU$ with $\Pi\Phi^2v=0$, so $\ip v{\Phi^2v}=0$ and $v=0$. Hence $Q_1$ calls in diagonal scales that differ from $I$ on $Q_2$ coordinates in total cost $Q_1+Q_2$ original calls, and Theorem~\ref{th:oldlower} gives $Q_1+Q_2=\Omega(k)$. The argument gives no lower bound logarithmic in the largest ratio: for a supplied set of $k$ unreliable coordinates, partial elimination has no dependence on the ratios in the call count.

\subsection{Lower bounds for genuine exchanges of bases}\label{sec:swaplower}

The next instances are warm starts in the sense of Theorem~\ref{th:warm}. Write $A_{B_0},A_{B_1}$ for the two basis matrices and $\kappa_{01}=\max\{\norm{A_{B_0}^{-1}A_{B_1}}_{\op},\norm{A_{B_1}^{-1}A_{B_0}}_{\op}\}$.

\begin{theorem}[Cost-only switches in both directions]\label{th:swaplower}
Let $Q\ge1$. Consider deterministic algorithms in the original projection model that are given both costs, the common right-hand side, the exact old $\tau$-centre and both optimal index sets, and make at most $Q$ calls.
\begin{enumerate}
\item For every $0<\tau\le1/(2\cdot10^4(Q+1))$ there are two instances with $k=8(Q+1)$ switches, identical transcripts, no common near point and $\kappa_{01}\le2\sqrt k$. Hence a near point requires more than $k/8-1$ calls.
\item For every $0<\tau\le2^{-(Q+2)}/(2\cdot10^4(Q+1))$ there are two instances with $k=8(Q+1)4^{Q+2}$ switches, identical transcripts, no common near point and $\kappa_{01}\le5$. Hence a near point requires at least $(\ln k)/4$ calls along this sequence of $k$.
\end{enumerate}
In both parts the two programs of an instance share their equalities and have unique, nondegenerate, strictly complementary optima whose positive basic variables and positive reduced costs lie in $[1/2,2]$. Half of the switched variables enter and half leave. Every switched ratio or reciprocal lies in $[1/(2\tau),2/\tau]$, so $w=\Theta(1/\tau)$, and $\Dg=0$. For the unpadded instances $\Lambda=\max(1,\kappa_{01})$, $\kappa\le\max(2,\kappa_{01})$, and every admissible $\tau$ satisfies \eqref{eq:warmsmall}. Any number of exact coordinates with their own equality rows can be appended.
\end{theorem}

Part~2 allows the constant bound $\hat\kappa=5$ in part~1 of Theorem~\ref{th:logwarm}, so its $O(1+\ln(1+k))$ bound is asymptotically tight along this sequence.

\begin{proof}
Put $J=2(Q+1)$, $p=2J$ and $j_0=Q+2=J/2+1$. We take $L$ independent copies of a construction on $2p$ variables, with $(\alpha,\gamma,L)=(1,\sqrt J,1)$ in part~1 and $(\alpha,\gamma,L)=(1/2,1,4^{j_0})$ in part~2. In both parts $\tau\le\alpha^{j_0}/(10^4J)$. Put $\gamma_\tau=\tau\gamma\le10^{-4}$, $M=(\sum_{j=1}^J\alpha^{2j})^{1/2}$ and $\eta=1/[3\tau(1+\gamma_\tau^2)M]$; note $\alpha\le M\le\sqrt J$ and $M\ge1/2$.

\paragraph{The slice and the two bases.}
In each copy the adversary chooses orthonormal zero-sum vectors $u_1,\ldots,u_J\in\R^p$ and puts $u'_j=\pm u_j$. Let $Z=\operatorname{span}(\one,u_1,\ldots,u_J)^\perp$. The physical variables are $(\tau X,Y)$, so $(X,Y)$ are prediction coordinates for the old point $(\tau\one,\one)$. With parameters $t,y_1,\ldots,y_J$, $\zeta\in Z$ and $y_0=\eta t$ the slice is
\begin{align*}
 X&=\bigl(1+(\tau^{-1}-1)t\bigr)\one+\textstyle\sum_{j=1}^J(y_j+\alpha\gamma_\tau^2y_{j-1})u'_j+\zeta,\\
 Y&=\bigl(1+(\tau-1)t\bigr)\one+\gamma_\tau\textstyle\sum_{j=1}^J(y_j-\alpha y_{j-1})u_j+\gamma_\tau\zeta .
\end{align*}
The old and new physical costs are $(\one,\tau\one)$ and $(\tau\one,\one)$. At parameter $\tau$ the old barrier objective is $\sum_i(X_i-\ln X_i+Y_i-\ln Y_i)$ up to a constant; its unconstrained minimizer is the parameter origin, so the prediction is the exact old centre. In each copy $\tau\sum_iX_i+\sum_iY_i=p(1+\tau)$. The old cost equals this constant minus $(1-\tau)\sum_iY_i$ and the new cost equals it minus $(1-\tau)\tau\sum_iX_i$, so the old program minimizes the physical $X$ mass and the new one the $Y$ mass. Either block determines all parameters, by its mean, its $Z$ component and a triangular recurrence. So the slice is $\Bf(\tau X)+Y=b$ with $\Bf$ invertible, and since $\one^\top(\tau X)+\one^\top Y$ is constant on it, $\Bf^\top\one=\one$.

For $X=0$ take $t=-\tau/(1-\tau)$, $\zeta=0$, $y_j=(-\alpha\gamma_\tau^2)^jy_0$. Then $Y=b$ has mean $1+\tau$ and departure from its mean of norm at most $\gamma_\tau\alpha(1+\gamma_\tau^2)\eta\frac{\tau}{1-\tau}(1-\gamma_\tau^4)^{-1/2}=\gamma_\tau\alpha/(3M(1-\tau)\sqrt{1-\gamma_\tau^4})\le2\gamma_\tau$. For $Y=0$ take $t=1/(1-\tau)$, $\zeta=0$, $y_j=\alpha^jy_0$; then $\tau X$ has mean $1+\tau$ and departure of norm $\tau(1+\gamma_\tau^2)My_0=1/[3(1-\tau)]$. Both points are feasible with positive blocks in $[1/2,2]$, and they are the unique optima, since the optimal block vanishes and determines the point. For the matrix $[\Bf,I]$ the old multiplier is $\tau\one$ and the old reduced costs are $\one-\tau\Bf^\top\one=(1-\tau)\one$; the new multiplier is $\tau\Bf^{-\top}\one=\tau\one$ and the new reduced costs are $(1-\tau)\one$. So the optima are strictly complementary, and the dual optima are unique because the bases are nonsingular. Scaling the rows by $\diag(b)^{-1}$ makes the right-hand side $\one$ in every program and completion and leaves $A_{B_0}^{-1}A_{B_1}=\Bf$ and all primal and dual values unchanged. In the unpadded construction the bases partition the columns, so the tableaux are $\Bf$ and $\Bf^{-1}$, $\Lambda=\max(1,\kappa_{01})$, and $\mu=1/2$, $M_0=2$ are valid.

\paragraph{Basis condition.}
For a tangent displacement with physical blocks $x,y$ put $v_j=\tau\Delta y_j$ and $v_0=\tau\eta\Delta t$. The constant parts of $x$ and $y$ are opposite with entries $\pm(1-\tau)\Delta t$, so $M|v_0|=|\Delta t|/(3(1+\gamma_\tau^2))\le\min(\norm x,\norm y)$. The $Z$ part of $y$ is $\gamma$ times that of $x$. With $\mathsf S$ the lower shift on $\R^J$, the coefficients of $x$ on $(u'_j)$ and of $y$ on $(u_j)$ are
\[
 x_u=(I+\alpha\gamma_\tau^2\mathsf S)v+\alpha\gamma_\tau^2v_0e_1,\qquad
 y_u=\gamma\bigl[(I-\alpha \mathsf S)v-\alpha v_0e_1\bigr].
\]
The first gives $\norm v\le1.01\norm x$. The constant and $Z$ parts of $y$ have norm at most $\gamma\norm x$, so $\norm y\le\gamma\norm x+\gamma(2\norm v+|v_0|)\le3.6\gamma\norm x$ in part~1 ($|v_0|\le\norm x/2$), and $\norm y\le\norm x+1.5\norm v+|v_0|/2\le3.6\norm x$ in part~2 ($|v_0|\le2\norm x$). Since $(I-\alpha\mathsf S)^{-1}(\alpha e_1)=(\alpha^j)_{j=1}^J$ has norm $M$, the second gives $\norm v\le\norm{(I-\alpha\mathsf S)^{-1}}_{\op}\norm y/\gamma+M|v_0|$, where the operator norm is at most $J$ in part~1 and $2$ in part~2. With $\norm x\le\norm y+1.01\norm v+\gamma_\tau^2|v_0|$ this gives $\norm x\le(1.01\sqrt J+2.02)\norm y\le2.5\sqrt J\norm y$ in part~1 and $\norm x\le4.1\norm y$ in part~2. Hence $\kappa_{01}\le3.6\sqrt J=1.8\sqrt k$ in part~1 and $\kappa_{01}\le5$ in part~2, also for the block diagonal sum over copies. For \eqref{eq:warmsmall} with $\mu=1/2$ and $n=k$: in part~1, $\mu^2/(32\Lambda\sqrt n)\ge1/(256k)\ge1/(10^4J)$; in part~2, $\sqrt k=2\sqrt J\,2^{j_0}$ and $\mu^2/(160\sqrt k)=2^{-j_0}/(1280\sqrt J)\ge2^{-j_0}/(10^4J)$.

\paragraph{Location of the new centre.}
Up to a constant the new barrier objective is $\sum_i[f(\tau X_i)+f(Y_i/\tau)]$ per copy, and the copies are minimized independently. The trial point $t=1$, $\zeta=0$, $y_j=\eta\alpha^j$ has $Y=\tau\one$ and $\norm{\tau X-\one}=\tau(1+\gamma_\tau^2)\eta M=1/3$. As in the proof of Theorem~\ref{th:oldlower}, the entries $\tau X_i$, $Y_i/\tau$ of the new centre lie in $(1/2,3/2)$, which gives the ratio bounds, and $\norm{\tau X-\one}^2+\norm{Y/\tau-\one}^2\le1/4$ in each copy. The constant part of $Y/\tau-\one$ is $(1-\tau)(1-t)/\tau$ and its $u_j$ coefficients are $\gamma(y_j-\alpha y_{j-1})$, so $|t-1|\le\tau/(2\sqrt p(1-\tau))$ and $\sum_j(y_j-\alpha y_{j-1})^2\le1/(4\gamma^2)$. Expanding $y_j=\alpha^jy_0+\sum_{i\le j}\alpha^{j-i}(y_i-\alpha y_{i-1})$ and using Cauchy--Schwarz,
\[
 |y_j-\eta\alpha^j|\le\eta\alpha^j|t-1|+\sqrt J/(2\gamma)<0.01\,\eta\alpha^j
\]
for $0\le j\le J$ in part~1 and $0\le j\le j_0$ in part~2, because $\eta\ge1/(3.01\tau\sqrt J)$, $\gamma\ge1$ and $\tau\le\alpha^{j_0}/(10^4J)$.

\paragraph{An adaptive transcript.}
Put $u_j^+=(u'_j,\gamma_\tau u_j)$, $u_j^-=(\alpha\gamma_\tau^2u'_j,-\alpha\gamma_\tau u_j)$ and $u_0=((\tau^{-1}-1)\one,(\tau-1)\one)$. The tangent of a copy is spanned by the mutually orthogonal directions $u_0+\eta u_1^-$, $u_j^++u_{j+1}^-$ ($1\le j<J$), $u_J^+$ (note $\ip{u_j^+}{u_j^-}=0$), and the orthogonal graph $\{(\zeta,\gamma_\tau\zeta):\zeta\in Z\}$. The adversary fixes $u_1$ and uses positive signs during the run. After the $j$th probe ($j\le Q$) it chooses, in each copy, $u_{j+1}$ orthogonal to both blocks of all probes so far, to $\one$ and to $u_1,\ldots,u_j$. It returns the projection onto the first direction, the first $j$ interior directions, and the graph over $Z_j=\operatorname{span}(\one,u_1,\ldots,u_{j+1})^\perp$. After the run it completes each list orthogonally to both blocks of every probe, to the earlier vectors and to $\one$; each choice meets at most $2Q+J<p$ conditions. At the $j$th probe every omitted direction involves only $u_i$ with $i\ge j+1$ and is orthogonal to the probe, and the graph over $Z_j$ is the orthogonal sum of the graph over $Z$ and the graph over $\operatorname{span}(u_{j+2},\ldots,u_J)$, which is orthogonal to the probe. So every reply is exact. The replies use only $u_1,\ldots,u_{Q+1}$, so they stay exact if the signs of $u'_j$ are reversed for all $j\ge j_0$. These two sign choices are the two completions.

\paragraph{Separation.}
For a reversed index $j$ in the range of the recurrence estimate, the physical entering blocks $\tau X$ of the two targets differ in their $u_j$ components by at least $1.98\,\tau(1+\gamma_\tau^2)\eta\alpha^j=1.98\,\alpha^j/(3M)$. In part~1 the $J/2$ indices $j_0\le j\le J$ give total separation at least $1.98/(3\sqrt2)>0.46$. In part~2 the index $j_0$ in each of the $L$ copies gives at least $1.98\sqrt L\,2^{-j_0}/(3M)\ge0.66$, since $\sqrt L\,2^{-j_0}=1$ and $M\le1$. The entering entries are below $3/2$ and $0.106\cdot3<0.32$, so by \eqref{eq:lpnear} there is no common near point. The number of switched variables is $k=2pL$. In part~1, $Q+1=k/8$. In part~2, $\ln k=\ln(8(Q+1))+(Q+2)\ln4\le3.5(Q+1)$. Fixed positive coordinates with their own equality rows add exact coordinates and unit basis blocks.
\end{proof}

The first family allows arbitrarily small $\tau$ at fixed $k$ without deterioration of its basis bound. It concerns recovery of a near centre, and its bound does not grow with $w$; with a known switched set and an exact tail, the upper bound of Theorem~\ref{th:finish} does not grow with $w$ either. Both families lie inside the small-parameter range \eqref{eq:warmsmall}, with $\kappa\le2\sqrt k$ and $\kappa\le5$ respectively.

\subsection{A lower bound on the price of verification}\label{sec:certlower}

A method that must be correct without a supplied bound on the tableaux can be forced into a long verification on a well-conditioned input, even when the complete list of switches is given.

\begin{theorem}[Cost of being correct without a condition promise]\label{th:certlower}
Let $k\ge16$ be even and $0<\tau\le\min\{10^{-12},1/(1280\sqrt k)\}$. A deterministic algorithm in the original projection model that returns a near point for every linear program cost change needs at least
\[
 \min\bigl\{\lfloor k/8\rfloor,\ \lfloor\tfrac12\log_2(1/\tau)\rfloor\bigr\}=\Omega\bigl(\min\{k,\ln w\}\bigr)
\]
calls on some instance satisfying the hypotheses of Theorem~\ref{th:warm} with $n=k$, $\mu=1/2$, $M_0=2$, $\kappa\le10$, $w\in[1/(2\tau),2/\tau]$ and $\Dg=0$, even when the old $\tau$-centre and both optimal index sets are supplied. All $k$ coordinates switch, and all instances in the proof have unique, nondegenerate, strictly complementary optima with positive basic variables and positive reduced costs in $[1/2,2]$. No form of certificate is required.
\end{theorem}

Together with part~2 of Theorem~\ref{th:swaplower}, this shows that both rates of Theorem~\ref{th:logwarm} occur in their respective worst cases.

\begin{proof}
Use the construction of Theorem~\ref{th:swaplower} with one copy. Put $a=\min\{\lfloor k/8\rfloor,\lfloor\frac12\log_2(1/\tau)\rfloor\}$, $Q=a-1$, $J=2a$, $p=2J$. The proof uses only
\[
 a\ge2,\qquad 8a\le k,\qquad 4^a\tau\le1,\qquad \tau\le10^{-12},
\]
and $\tau\le1/(1280\sqrt k)$ for \eqref{eq:warmsmall} in the first completion below. Also $Q+1=a=\Omega(\min\{k,\ln(1/\tau)\})$.

Take $\gamma=1$, so $\gamma_\tau=\tau$, and replace the coefficient $\alpha$ of $y_{j-1}$ by $\alpha_j$ in both blocks: $\alpha_j=1/2$ for $j\le a$; for $a<j\le2a$, $\alpha_j=1/2$ in the first completion and $\alpha_j=2$ in two further completions. Write $P_j=\prod_{i\le j}\alpha_i$, $P_0=1$. All three completions use the \emph{same} $M^2=\frac53(1-4^{-a})$ and $\eta=1/[3\tau(1+\tau^2)M]$. Then $\sum_{j=1}^{2a}P_j^2\le M^2$ in the first completion, with equality in the other two, where $\sum_{j>a}P_j^2=\frac45M^2$. Also $P_j\le1$, $P_j\ge2^{-a}$ in the last two completions, and $M>1$.

\paragraph{Optima and tableaux.}
Costs, old centre and complementary bases are as before. For $X=0$ use $y_j=(-\tau^2)^jP_jy_0$ and for $Y=0$ use $y_j=P_jy_0$. Both positive blocks have mean $1+\tau$ and departures of norm at most $\tau(1+\tau^2)|y_0|/\sqrt{1-\tau^4}\le2\tau$ (as $P_j\le1$) and $\tau(1+\tau^2)y_0(\sum_jP_j^2)^{1/2}\le1/[3(1-\tau)]$. Reduced costs, uniqueness and the common right-hand side follow as in Theorem~\ref{th:swaplower}. For the tableaux take $x,y,v,v_0$ as in that proof and let $\mathsf S_\alpha$ be the lower shift weighted by $\alpha_j$ in row $j$, so $\norm{\mathsf S_\alpha}_{\op}\le2$ and
\[
 x_u=(I+\tau^2\mathsf S_\alpha)v+\tau^2\alpha_1v_0e_1,\qquad y_u=(I-\mathsf S_\alpha)v-\alpha_1v_0e_1 .
\]
The constant parts of $x,y$ are opposite, their $Z$ parts agree, and $M|v_0|\le\min(\norm x,\norm y)$ with $M>1$. Thus $\norm v\le2\norm x$ and $\norm y\le\norm x+3\norm v+|v_0|\le8\norm x$. Conversely $(I-\mathsf S_\alpha)^{-1}(\alpha_1e_1)=(P_j)_{j=1}^J$ has norm at most $M$, so $\norm v\le\lambda_\alpha\norm y+M|v_0|\le(\lambda_\alpha+1)\norm y$ with $\lambda_\alpha=\norm{(I-\mathsf S_\alpha)^{-1}}_{\op}$, and $\norm x\le\norm y+1.01\norm v+\tau^2|v_0|\le(4+2\lambda_\alpha)\norm y$. The $(i,j)$ entry, $i\ge j$, of $(I-\mathsf S_\alpha)^{-1}$ is $\alpha_{j+1}\cdots\alpha_i$. In the first completion $\lambda_\alpha\le2$. In the other two every row sum and column sum of this nonnegative matrix is at most $3\cdot2^a$: a row $i>a$ sums to at most $2^{i-a+1}+2^{i-a}$, a column $j<a$ to at most $2+2^{-(a-j)}2^{a+1}$, a column $j\ge a$ to at most $2^{2a-j+1}$, and the other rows to at most $2$. The Schur test gives $\lambda_\alpha\le3\cdot2^a$, so $\norm x\le(4+6\cdot2^a)\norm y\le7\cdot2^a\norm y$. The bases are complementary, so these ratios bound both tableaux.

Pad to $k$ variables with independent pairs $\tau X+Y=1+\tau$ with the same costs. Each pair has exact old centre $(\tau,1)$ and new centre $(1,\tau)$ in physical variables, switches, and has unit tableau norms. Thus $\Lambda\le8$ and $\kappa\le10$ in the first completion, and $\Lambda\le7\cdot2^a$ in all three. The first completion satisfies \eqref{eq:warmsmall}, since $\mu^2/(32\cdot10\sqrt k)=1/(1280\sqrt k)$. Correctness is required on the other two as well.

\paragraph{Indistinguishability and separation.}
With $u_j^-=(\alpha_j\tau^2u'_j,-\alpha_j\tau u_j)$ the directions stay mutually orthogonal. The first $Q$ probes are answered as in Theorem~\ref{th:swaplower}. Every reply uses only $u_1,\ldots,u_a$, the coefficients $\alpha_1,\ldots,\alpha_a$ and $\eta$, which agree in all three completions, so the later links can be completed with either choice of coefficients. The two growing completions use opposite signs on $u'_j$ for $j>a$. The trial point $t=1$, $\zeta=0$, $y_j=\eta P_j$ has $Y=\tau\one$ and $\norm{\tau X-\one}\le1/3$. As before, in all three completions the new centre has normalized entries in $(1/2,3/2)$, which gives the width of $w$, $|t-1|\le\tau/(2\sqrt p(1-\tau))$ and $\sum_j(y_j-\alpha_jy_{j-1})^2\le1/4$. In the growing completions divide each link equation by $P_j\ge2^{-a}$ and sum:
\[
 \bigl|y_j/(\eta P_j)-1\bigr|\le|t-1|+2^a\sqrt J/(2\eta)<0.01,
\]
by $1/\eta\le4\tau$, $2^a\sqrt J\,\tau\le\sqrt{\tau\log_2(1/\tau)}$ (from $4^a\le1/\tau$ and $J=2a\le\log_2(1/\tau)$) and $\tau\le10^{-12}$. The entering physical blocks of these two targets are separated by at least $\frac{1.98}{3M}(\sum_{j>a}P_j^2)^{1/2}=\frac{1.98}3\sqrt{4/5}>0.59$, while $0.106\cdot3<0.32$; by \eqref{eq:lpnear} they have no common near point. So an algorithm stopping within $Q$ calls on this transcript fails on one of them. The first completion has the same transcript, so on it the algorithm uses more than $Q$ calls.
\end{proof}

\begin{remark}[The supplied bound enters the logarithmic rate]\label{rem:certb}
Fix integers $a\ge2$ and even $k\ge8a$, and let $0<\tau\le\min\{10^{-12},4^{-a},1/(896\cdot2^a\sqrt k)\}$. The proof above applies verbatim with this $a$, as it uses only the four listed properties and $\tau\le1/(1280\sqrt k)$. Now the second and third completions also satisfy the hypotheses of Theorem~\ref{th:warm}: their entries lie in $[1/2,2]$, $\kappa=\max(2,\Lambda)\le7\cdot2^a$, and \eqref{eq:warmsmall} holds because $32\Lambda\sqrt k/\mu^2\le896\cdot2^a\sqrt k$. Hence a deterministic algorithm that is supplied a bound $\hat\kappa\ge7\cdot2^a$ and returns a near point on every instance of Theorem~\ref{th:warm} with $\kappa\le\hat\kappa$ needs at least $a$ calls on an instance with $\kappa\le10$. Take $k=8a$ and $\hat\kappa=7\cdot2^a$, so $a>\log_2\hat\kappa-3$. If such an algorithm uses at most $c_{\hat\kappa}(1+\ln(1+k))$ calls, as in part~1 of Theorem~\ref{th:logwarm}, then
\[
 c_{\hat\kappa}\ \ge\ \frac{a}{1+\ln(1+8a)}\ >\ \frac{\log_2\hat\kappa-3}{1+\ln(1+k)} .
\]
So the factor depending on $\hat\kappa$ in part~1 of Theorem~\ref{th:logwarm} must grow at least like $\log\hat\kappa/\log(1+k)$, that is like $\log\hat\kappa/\log\log\hat\kappa$ along this sequence; the polynomial dependence on $\hat\kappa$ allowed there is consistent with this.
\end{remark}

\subsection{A polynomial deterministic price for one hidden exchange}\label{sec:super}

Without a condition restriction, two switched coordinates already defeat every deterministic algorithm with a polylogarithmic number of calls.

\begin{theorem}[One hidden exchange, exact or dense trusted tail]\label{th:super}
Let $Q\ge1$, $n=800(Q+2)\big(1+\lfloor\log_2(Q+2)\rfloor\big)^2$ and $\tau=8/(25n^2)$. For every deterministic algorithm in the original projection model with at most $Q$ calls there are two instances with identical transcripts and no common near point. Each instance is a cost change, and within each instance the old and new programs share the affine slice in $\R^n$. The instances have the following properties.
\begin{enumerate}
\item The public data agree: both costs, the right-hand side, the exact old $\tau$-centre, the old optimal basis, the old optimal primal and slack vectors, and a list of $n/8$ candidate index pairs containing the entering and leaving pair. The equality matrices differ. The tangent has dimension $n/2$.
\item Both programs have unique, nondegenerate, strictly complementary optima with positive basic variables and positive reduced costs in $[1/2,2]$. One variable enters and one leaves ($k=2$), and the two basis matrices are identical in the corresponding slot order, so $\kappa_{01}=1$.
\item The entering ratio and the leaving reciprocal lie in $[1/\tau,1.01/\tau]$, so $w=\Theta(n^2)$. The other ratios can be prescribed all equal to one, or all different from one in $[0.99,1.01]$ with $0<\Dg<1/100$.
\item The instances lie outside \eqref{eq:warmsmall}: $\tau\Lambda>\sqrt2/(6\sqrt n)$.
\end{enumerate}
Hence a near point requires at least $Q+1$ calls, which is $\Omega(n/\ln^2n)=\Omega(\sqrt w/\ln^2w)$ along this sequence of $n$. For every $n\ge9600$, appending free coordinates gives instances of dimension $n$ with properties 1--4 (except the tangent dimension) on which a near point requires $\Omega(n/\ln^2n)$ calls.
\end{theorem}

With $K\le4$ this rules out a deterministic bound $O(K\operatorname{polylog}(nw))$ in the original projection model. The proof keeps many candidates alive through each call by the following deletion lemma.

\begin{lemma}[Deleting columns after a projection]\label{lem:delete}
Let $\Psi$ be a positive definite matrix of order $a$, and let $\Psi'=\Psi-\Psi_1\succeq0$ where $\Psi_1\succeq0$ has rank at most $p$. Let $1\le p\le c<a$. Then $\Psi'$ has a positive definite principal submatrix of order $a-c$ whose inverse has trace at most $\frac{c+1}{c+1-p}\tr\Psi^{-1}$. Deleting further indices from it does not increase the trace of the inverse.
\end{lemma}

\begin{proof}
Put $a_0=a-c$ and let $\mathcal E_j(\cdot)$ be the elementary symmetric polynomial of degree $j$ in the eigenvalues of a matrix or the entries of a list; for a matrix it is the sum of the principal minors of order $j$. Weight each principal submatrix $\Psi'_{\mathcal I}$ of order $a_0$ by $\det\Psi'_{\mathcal I}\ge0$. The total weight $\mathcal E_{a_0}(\Psi')$ is positive, because $\Psi'=\Psi$ on $\ker\Psi_1$, so $\Psi'$ has at least $a-p\ge a_0$ positive eigenvalues. For $\det\Psi'_{\mathcal I}>0$ the cofactor formula gives $\det\Psi'_{\mathcal I}\tr(\Psi_{\mathcal I}'^{-1})=\sum_{i\in\mathcal I}\det\Psi'_{\mathcal I\setminus i}$, and each principal minor of order $a_0-1$ lies in exactly $c+1$ sets $\mathcal I$. So the weighted mean of $\tr(\Psi_{\mathcal I}'^{-1})$ over the positive definite $\Psi'_{\mathcal I}$ is at most $(c+1)\mathcal E_{a_0-1}(\Psi')/\mathcal E_{a_0}(\Psi')$.

Let $\lambda$ list the $a-p$ largest eigenvalues of $\Psi'$, all positive, and $\lambda'$ the other $p$. By the minimax principle on $\ker\Psi_1$, the $j$th largest eigenvalue of $\Psi'$ is at least the $(j+p)$th largest of $\Psi$, so $\sum_j1/\lambda_j\le\tr\Psi^{-1}$. For $1\le i\le a_0$,
\[
 \frac{\mathcal E_{i-1}(\lambda)}{\mathcal E_i(\lambda)}=\frac{\mathcal E_{a-p-i+1}(1/\lambda)}{\mathcal E_{a-p-i}(1/\lambda)}
 \le\frac{\sum_j1/\lambda_j}{a-p-i+1}\le\frac{\tr\Psi^{-1}}{c+1-p},
\]
since $(\sum_j1/\lambda_j)\mathcal E_l(1/\lambda)\ge(l+1)\mathcal E_{l+1}(1/\lambda)$: each product of $l+1$ distinct entries arises $l+1$ times. Expanding $\mathcal E_j(\Psi')=\sum_{l=0}^p\mathcal E_l(\lambda')\mathcal E_{j-l}(\lambda)$, with negative subscripts giving zero, and comparing term by term gives the same bound for $\mathcal E_{a_0-1}(\Psi')/\mathcal E_{a_0}(\Psi')$. Some positive definite $\Psi'_{\mathcal I}$ is at most the weighted mean. For the last assertion, eigenvalues of a principal submatrix of order one less interlace, so its $j$th reciprocal eigenvalue is at most the $(j+1)$st reciprocal eigenvalue of the matrix.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:super}]
Put $L=Q+2$, $J_2=1+\lfloor\log_2L\rfloor$, $n_c=n/8=100LJ_2^2$ and $\bar w=1/\tau=200n_c^2$. Use blocks $X,Y$ of $4n_c$ coordinates each. The first $n_c$ coordinates of each block form the candidate pairs $(X_i,Y_i)$, with coordinate vectors $e_i$ and $f_i$; the other $3n_c$ are auxiliary. Sums over $j$ run over the candidates. Put $\omega=\sqrt{\bar w^2+1}$, $\zeta=2\bar w/(\bar w^2-1)\le3/\bar w$ and
\[
 t_i=(\bar we_i-f_i)/\omega,\qquad t_i'=(e_i+\bar wf_i)/\omega,\qquad Z_i=t_i'+\zeta\textstyle\sum_{j\ne i}t_j .
\]
The $t_i,t_i'$ are orthonormal, $t_i\perp Z_i$, and $\zeta n_c\le3/(200n_c)$.

\paragraph{Public directions and costs.}
Put $\alpha=(1+\zeta(n_c-1)\bar w)/(\bar w-\zeta(n_c-1))$, and let $\mathsf g\in\R^{4n_c}$ equal $1/\bar w$ on candidate $X$ coordinates and $(4\alpha-1/\bar w)/3$ on auxiliary ones. Then $1/\bar w<\alpha<1/100$ and $\mathsf g$ has mean $\alpha$. The tangent $\cU$ will contain $p=(-\one_X,\alpha\one_Y)$ and $\cU^\perp$ will contain $a=(\mathsf g,\one_Y)$. The mean identity gives $p^\top a=0$; also $a^\top t_i=(\bar w\mathsf g_i-1)/\omega=0$ and $\omega\,p^\top Z_i=-1+\alpha \bar w-\zeta(n_c-1)(\bar w+\alpha)=0$. So $p,t_i\in\cU$ and $a,Z_i\in\cU^\perp$ are compatible for any one candidate $i$.

The physical variables are $(\tau X,Y)$ and the primal slice is $\one+\cU$ in prediction coordinates. A scaled cost $(c_X,c_Y)$ is the physical cost $(c_X,\tau c_Y)$, so the scaled barrier problem has parameter one, and the old scaled cost $c_0=\one$ has centre $\one$. Fix $0\le\eta\le1/(100\sqrt{n_c})$ and put $x_-=1-\eta$, $x_+=1+\alpha\eta$, $x^{(0)}=\one+\eta p=(x_-\one_X,x_+\one_Y)$, $\lambda=1/x_--1/(\bar wx_+)$. The new scaled cost is $c_1=1/x^{(0)}-(2\lambda \bar w/\omega)\sum_jt_j$. Let $x^{(i)}$ equal $x^{(0)}$ except for $(X_i,Y_i)=(\bar wx_+,x_-/\bar w)$. Then
\[
 x^{(i)}-x^{(0)}=(x_+-x_-/\bar w)\,\omega t_i,\qquad 1/x^{(i)}-c_1=\lambda\omega^{-1}(\bar w^2-1)Z_i .
\]
For the second identity, the reciprocal changes on the pair by $\lambda(-e_i+\bar wf_i)$, and $\lambda(-e_i+\bar wf_i)+(2\lambda \bar w/\omega)t_i=\lambda(\bar w^2-1)t_i'/\omega$, while $(\bar w^2-1)\zeta=2\bar w$. So $t_i\in\cU$ and $Z_i\in\cU^\perp$ make $x^{(i)}$ feasible and stationary, and by strict convexity it is the unique new centre.

\paragraph{An adaptive transcript.}
The adversary keeps orthonormal column lists $\mathsf U$, $\mathsf V$ committed to $\cU$ and $\cU^\perp$, with orthogonal spans, initially $p/\norm p$ and $a/\norm a$. The rows of $\mathsf U$ on the auxiliary $X$ coordinates, and of $\mathsf V$ on the auxiliary $Y$ coordinates, must have full column rank; initially both have rank one. Let $\Upsilon=I-\mathsf U\mathsf U^\top-\mathsf V\mathsf V^\top$, and let $\mathsf C=[\mathsf C_t,\mathsf C_Z]$ have the columns $t_i$ and $Z_i$ of the surviving candidates, always defined with all $n_c$ terms. The invariants, for the Gram matrix $\Psi$ of the surviving columns, are
\[
 \mathsf V^\top \mathsf C_t=0,\qquad \mathsf U^\top \mathsf C_Z=0,\qquad \Psi=\mathsf C^\top\Upsilon \mathsf C\succ0,\qquad \tr\Psi^{-1}<8n_c .
\]
Initially $\tr\Psi^{-1}\le4n_c$: on the $2n_c$ candidate coordinates the two normalized public columns have squared norms $1/4$ and at most $(1+1/\bar w^2)/4$ and inner product at most $\alpha/4$ in magnitude, so their restricted Gram matrix has norm below $0.3$ and $v^\top\Psi v\ge0.7\norm{\mathsf Cv}^2$; and $\mathsf C$ differs from the isometry with columns $t_i,t_i'$ by at most $\zeta n_c<0.1$, so $\Psi\succeq0.7\cdot0.9^2I\succeq I/2$. The same estimate gives $\Psi\preceq\norm{\mathsf C}_{\op}^2I\preceq1.04\,I$ at all times.

The adversary processes up to $L$ probes: first $\one$ and $\sum_jt_j$, whose replies it publishes (this makes the projected new cost public, as $1/x^{(0)}$ lies in the span of $\one$ and $p$), then the at most $Q$ probes of the algorithm. When a column of $\mathsf C$ is deleted its mate is deleted too, so candidates lost are at most designated deletions. For a probe $u$ with $\Upsilon u=0$ the probe lies in the span of the lists and the reply $\mathsf U\mathsf U^\top u$ is correct for every consistent completion. Otherwise put $u_{\perp}=\Upsilon u/\norm{\Upsilon u}$ and $v_u=\mathsf C^\top u_{\perp}$. Apply Lemma~\ref{lem:delete} to $\Psi-v_uv_u^\top=\mathsf C^\top(\Upsilon-u_{\perp}u_{\perp}^\top)\mathsf C\succeq0$ with rank bound one and four deletions, and restrict $\mathsf C$, $\Psi$, $v_u$ to the retained columns. The inverse trace of the restricted downdate is below $(5/4)8n_c$, so $\Psi-v_uv_u^\top\succ(10n_c)^{-1}I$. Let $\mathsf D=\diag(I,-I)$ on the two column blocks. The zero conditions give $\mathsf C_t^\top\Upsilon \mathsf C_Z=\mathsf C_t^\top \mathsf C_Z$, with entries $\zeta$ off the diagonal and $0$ on it, so $\norm{\mathsf D\Psi\mathsf D-\Psi}_{\op}=2\norm{\mathsf C_t^\top \mathsf C_Z}_{\op}\le2\zeta n_c\le3/(100n_c)$. Hence $\mathsf D\Psi\mathsf D-v_uv_u^\top\succ(7/(100n_c))I$, and conjugating by $\mathsf D$, $\Psi-\mathsf D v_uv_u^\top\mathsf D\succ(7/(100n_c))I$. Congruence with $\Psi^{-1/2}$ and $\Psi\preceq1.04I$ give $v_u^\top\mathsf D\Psi^{-1}\mathsf D v_u<1-7/(104n_c)$. So $y_0=\Upsilon \mathsf C\Psi^{-1}\mathsf D v_u$ satisfies
\[
 \mathsf C^\top y_0=\mathsf D v_u,\qquad \norm{y_0}^2=v_u^\top\mathsf D\Psi^{-1}\mathsf D v_u<1-1/(15n_c).
\]
Pad $y_0$ to a unit vector $y=y_0+y_X+y_Y$, with $y_X$, $y_Y$ supported on the auxiliary $X$ and $Y$ coordinates, of equal norms $\norm{y_X}^2=\norm{y_Y}^2=(1-\norm{y_0}^2)/2>1/(30n_c)$, and orthogonal to $\mathsf U,\mathsf V,u_{\perp},y_0$; they exist since each support has $3n_c$ coordinates and there are at most $2L+4$ conditions. The columns of $\mathsf C$ vanish on auxiliary coordinates, so $\mathsf C^\top y=\mathsf D v_u$. Also $y\ne\pm u_{\perp}$, since otherwise $u_{\perp}^\top y_0$ would equal both $\pm1$ and $\pm\norm{y_0}^2$.

Append the normalized vectors $u_{\perp}+y$ to $\mathsf U$ and $u_{\perp}-y$ to $\mathsf V$. They are orthogonal to each other as $\norm{u_{\perp}}=\norm y=1$, and to the old lists as $u_{\perp},y_0,y_X,y_Y$ are. The zero conditions persist: $(u_{\perp}-y)^\top \mathsf C_t=(v_u-\mathsf D v_u)_t^\top=0$ and $(u_{\perp}+y)^\top \mathsf C_Z=(v_u+\mathsf D v_u)_Z^\top=0$. The new $\mathsf U$ column has inner product $\norm{y_X}^2\ne0$ with $y_X$, to which all old $\mathsf U$ columns are orthogonal, so the rank condition persists; likewise for $\mathsf V$ with $y_Y$. The reply is $\mathsf U\mathsf U^\top u$ with the enlarged list. It is correct for every consistent completion, since $u_{\perp}$ is half the sum of $u_{\perp}+y$ and $u_{\perp}-y$, so the probe lies in the span of the two lists.

\paragraph{A dyadic deletion schedule.}
It remains to justify $\tr\Psi^{-1}<8n_c$ before each probe. After probe number $l$ (zero residuals included) let $2^{v_l}$ be the largest power of two dividing $l$, and let $\vartheta_l$ be the inverse trace after the cleanup at time $l$, with $\vartheta_0\le4n_c$. Restrict the Gram matrix right after the cleanup at time $l-2^{v_l}$ to the columns surviving at time $l$; this does not increase its inverse trace. The current Gram matrix is this restriction minus a positive semidefinite matrix of rank at most $2^{v_l+1}$, because each of the $2^{v_l}$ probes added at most two orthonormal columns to the lists and the surviving columns of $\mathsf C$ have not changed. Lemma~\ref{lem:delete} with rank bound $2^{v_l+1}$ and $8J_2\,2^{v_l}$ deletions, followed by deletion of mates, gives $\vartheta_l\le(1-1/(4J_2))^{-1}\vartheta_{l-2^{v_l}}$. Subtracting $2^{v_l}$ clears the lowest set bit of $l$, and $l\le L<2^{J_2}$ has at most $J_2$ set bits. Iterating and using $-\ln(1-\delta)\le\delta/(1-\delta)$ gives $\vartheta_l\le4Me^{1/3}<8n_c$. For each $v\ge0$ at most $L/2^v$ times $l\le L$ have $v_l=v$, and $v_l<J_2$. So at most $4L+8LJ_2^2<n_c/2$ candidates are lost in total, every deletion count is below the current order, and at least two candidates survive. Measuring each cleanup from the start of a whole dyadic block avoids compounding a constant loss at every step.

\paragraph{Completing a graph.}
For a survivor $i$, append $t_i$ to $\mathsf U$ and $Z_i$ to $\mathsf V$. The spans stay orthogonal by the zero conditions and $t_i^\top Z_i=0$. The $X$ rows of the enlarged $\mathsf U$ and the $Y$ rows of the enlarged $\mathsf V$ have full column rank: the old columns have full rank on the auxiliary coordinates, where the new column vanishes, and the new column is nonzero on its candidate block. Write $\mathsf U=\binom{\mathsf U_X}{\mathsf U_Y}$ and $\mathsf V=\binom{\mathsf V_X}{\mathsf V_Y}$, so $\mathsf U_X^\top \mathsf V_X+\mathsf U_Y^\top \mathsf V_Y=0$. Define $\mathsf M$ by $\mathsf M \mathsf U_X=\mathsf U_Y$ on $\im \mathsf U_X$ and $\mathsf M x=-\mathsf V_Y(\mathsf V_Y^\top \mathsf V_Y)^{-1}\mathsf V_X^\top x$ on $(\im \mathsf U_X)^\perp$. Then $\mathsf M^\top \mathsf V_Y=-\mathsf V_X$: on $\im \mathsf U_X$ by compatibility and on its complement by construction. The graph $\cU=\{(x,\mathsf M x)\}$ has dimension $n/2$ and contains $\mathsf U$, and its complement $\{(-\mathsf M^\top v,v)\}$ contains $\mathsf V$. So $\cU$ realizes every commitment and gives the new centre $x^{(i)}$. Since $p\in\cU$, the slice is $Y-\mathsf M X=(1+\alpha)\one_Y$, and the physical equality matrix is $[-\mathsf M/\tau,\ I]$ with the same right-hand side in every completion.

\paragraph{The actual pivot.}
The old optimal point and reduced costs are $x^0=\one+p=(0,(1+\alpha)\one_Y)$ and $s^0=\one-a=(\one_X-\mathsf g,0)$: feasible since $a\in\cU^\perp$ and $\mathsf g<\one$, with complementary supports. For the new program take $x^1=x^0+(1+\alpha)(\bar we_i-f_i)$ and $s^1=1/x^{(i)}-a/x_+$. The primal move is tangent, and $s^1$ is dual feasible by stationarity of $x^{(i)}$ and $a\in\cU^\perp$. The variable $Y_i$ drops to zero and $X_i$ becomes positive. The slack at $X_i$ vanishes as $\mathsf g_i=1/\bar w$, the slack at $Y_i$ is $\bar w/x_--1/x_+>0$, the other $Y$ slacks vanish, and the other $X$ slacks are $1/x_--\mathsf g_j/x_+>0$. Complementarity proves optimality. The old physical basis is the identity. Since $t_i\in\cU$, $\mathsf M e_i=-f_i/\bar w$, so the entering physical column $-\mathsf M e_i/\tau=f_i$ equals the leaving one, and the new basis is the identity in the same slot order. Both optima are nondegenerate and strictly complementary, hence unique on both sides. Every positive physical basic variable equals $1+\alpha$, the $X$ slacks are already physical, and the physical slack at the leaving index is $\tau(\bar w/x_--1/x_+)$; all lie in $[1/2,2]$.

\paragraph{Separation, tail and rates.}
Complete the transcript separately for two survivors. In a coordinate whose target is $\bar wx_+$ in one completion and $x_-$ in the other, no point is near both, since each relative factor would lie in $(1/2,2)$. The entering ratio $\bar wx_+$ and the leaving reciprocal $\bar w/x_-=w$ lie in $[\bar w,1.01\bar w]$, and these values and $\Dg$ agree for the two completions. The choice $\eta=0$ gives an exact tail. For $\eta>0$ every other entry becomes $x_-\in[0.99,1)$ or $x_+\in(1,1.01]$, and $\Dg=(4n_c-1)\eta^2(1/x_-+\alpha^2/x_+)\in(0,1/100)$. The algorithm needs more than $Q=L-2$ calls. As $J_2\le2\log_2L$ and $L\le n$, $n\le3200\,L\log_2^2n$, so $L-1=\Omega(n/\ln^2n)$, and $\bar w=3.125\,n^2$ gives $\Omega(\sqrt w/\ln^2w)$.

For $n\ge9600$ let $L\ge3$ be largest with $n_L=800LJ_2(L)^2\le n$. As $L+1\le2L$ and $J_2(L+1)\le2J_2(L)$, $n<8n_L$. Append $n-n_L$ coordinates that no equality involves, with prediction $\tau$ in physical units, old physical cost $1$ and new physical cost $1$, or $1/x_-$ for the perturbed tail. Each stays nonbasic at zero with reduced cost in $[1/2,2]$, its centre ratio is $1$ or $x_-$, the projection is the identity on it, and its position is public. Transcripts, bases and $\Lambda$ are unchanged, the perturbed tail has $\Dg<68n_c\eta^2\cdot1.002<1/100$, and $L-1=\Omega(n/\ln^2n)$, $w=\Theta(n^2)$.

\paragraph{Outside the small-parameter range.}
Then $\norm{v_Y}\le\norm{T}_{\op}\norm{v_X}$ for $v\in\cU$ and $\norm{v_X}\le\norm{T}_{\op}\norm{v_Y}$ for $v\in\cU^\perp$. The probe $\one$ has nonzero residual, because $\mathsf g$ is not constant and so $\one\notin\operatorname{span}(p,a)$. Its padding satisfies $\ip{u_{\perp}-y}{y_X}=-\norm{y_X}^2$, and $u_{\perp}-y\in\cU^\perp$ has norm at most $2$, so $\norm{y_X}^2=|\ip{(u_{\perp}-y)_X}{y_X}|\le2\norm{T}_{\op}\norm{y_X}$. With $\norm{y_X}>1/\sqrt{30n_c}$ this gives $\norm{T}_{\op}>1/(12\sqrt{n_c})$. The old tableau is $A_{B_0}^{-1}A_{\bar B_0}=-\mathsf M/\tau$, so $\tau\Lambda\ge\norm{T}_{\op}>1/(12\sqrt{n_c})$, whereas \eqref{eq:warmsmall} with $\mu\le1$ and $n\ge8n_c$ requires $\tau\Lambda\le1/(32\sqrt n)<1/(90\sqrt{n_c})$.
\end{proof}

The completion depends on the probes, so the bound is specific to deterministic algorithms and is compatible with the randomized exact-support method of Theorem~\ref{g:sketch}. Reading all columns and applying Lemma~\ref{lem:s:ell} takes $O(n)$ calls, so on this family the upper and lower bounds match asymptotically up to a factor $O(\ln^2n)$. The Woodbury simulation of Section~\ref{sec:oldlower} gives $Q_1+Q_2=\Omega(n/\ln^2n)$.

The instances of Theorem~\ref{th:super} have $\kappa\ge\Lambda>\sqrt2/(6\tau\sqrt n)$ and violate \eqref{eq:warmsmall}, while those of Theorems~\ref{th:swaplower} and~\ref{th:certlower} lie inside it, where Theorem~\ref{th:warm} gives $O_\kappa(K)$ calls with a constant polynomial in $\kappa$. Whether a lower bound with polynomial dependence on $\kappa$ holds inside \eqref{eq:warmsmall} is open.

\begin{remark}[One random probe on this family]\label{rem:oneprobe}
Use the notation of the proof of Theorem~\ref{th:super}, and suppose the construction parameters are supplied. Sample a standard Gaussian vector $v$ and test $t_j^\top(v-\Pi v)=0$ for all $n_c$ candidates. The true pair $i$ passes because $t_i\in\cU$. For a false candidate $j$, $Z_i^\top t_j=\zeta\ne0$ and $Z_i\in\cU^\perp$ give $(I-\Pi)t_j\ne0$, so its test $((I-\Pi)t_j)^\top v$ vanishes with probability zero. A finite union bound gives almost sure identification from one call. With explicit access to the physical equality matrix one can also find the unique pair of identical columns among the candidates, since the columns of $X_j$ and $Y_j$ agree exactly when $t_j\in\cU$. Neither observation gives an algorithm for general linear programs with a nonzero trusted tail.
\end{remark}

\section{One factorization for an unknown error}\label{sec:single}

This section proves the upper bounds of Theorem~\ref{th:headline}. The target parameter $\tau$ is fixed, and the prediction $d$ is any interior point. All work happens in the single frame at $d$ of the frame method \cite{2701.long-steps-self-concordant-barriers}. The algorithms never learn the error. They guess a scale, pay a bounded price for each wrong guess, and stop only when the test of Lemma~\ref{lem:cert} passes. The main tool is a clip of the Minty variable $z$ to a convex set that contains $\zs$ when the guess is valid. On this set $F$ is a contraction, so clipped fixed-point steps converge linearly, and a short Halpern run \cite{Halpern67,Lieder21} then certifies the result. The bounds are linear in $w^2$, so the method pays when the spread is small; for large spreads the list-based methods of Section~\ref{sec:support} are the right tool.

\paragraph{Notation and accounting.}
In the frame at $d$ put
\[
 R=\norm{z_0-\zs},\qquad
 M(z)=\nabla^2g(\prox_g(z)),\qquad
 W_*=\max\big\{\norm{M(\zs)}_{\op},\norm{M(\zs)^{-1}}_{\op}\big\}.
\]
Since $\prox_g(z_0)=H^{1/2}d$ and $\nabla^2g(H^{1/2}d)=I$, we have $M(z_0)=I$. So $W_*$ measures how far the barrier Hessian at the target is from the Hessian at the prediction. As in Lemma~\ref{lem:core}, $D(z)$ is the distance $D_\tau$ of the physical primal point $H^{-1/2}\xi(z)$. \emph{Halpern steps anchored at $y_0$} are the steps $y_{t+1}=(y_0+(t+1)N(y_t))/(t+2)$ of Lemma~\ref{lem:core}, and a \emph{Picard step} is $z\mapsto N(z)$. Every evaluation of $N$ is one call, and each test of Lemma~\ref{lem:cert} costs one more call. All frames in this section use one factorization of the constraint system. Eigendecompositions (one per evaluation of $F$ and per spectral clip, for semidefinite programs) and solves with barrier Hessians (for proximal points and for the two local norms of a test, for a general barrier) involve no constraint matrix. We count them separately, as local work. All constants in this section are absolute; Proposition~\ref{g:adaptive} is used only with growth factors $\lambda=2$ and $\lambda=(3/2)^4$.

\subsection{An endpoint bound for every self-concordant barrier}

The first lemma says when a short Halpern run is guaranteed to pass the test.

\begin{lemma}[Certifying a short final run]\label{g:finish}
Let $W\ge W_*$ and let $z$ satisfy $\norm{z-\zs}\le\sqrt W$. After $T\ge100W$ Halpern steps anchored at $z$ in the same frame, the last point passes the test $\rho\le1/11$ of Lemma~\ref{lem:cert}.
\end{lemma}

\begin{proof}
Let $y$ be the last point. By Lemma~\ref{lem:core} with $R_0=\norm{z-\zs}\le\sqrt W$,
\[
 4D(y)\le\frac{W}{T+1}<\frac1{100},\qquad \norm{G(y)}\le\frac{2\sqrt W}{T+1}.
\]
So $D(y)\le1/400$, and Lemma~\ref{lem:sc} gives $\norm{\prox_g(y)-\xi_*}_{g,\xi_*}\le D(y)+\sqrt{D(y)}\le1/400+1/20<0.06$. By the Hessian comparison of Lemma~\ref{lem:sc}, $M(y)$ lies between $0.94^{2}M(\zs)$ and $0.94^{-2}M(\zs)$. Since $W^{-1}I\preceq M(\zs)\preceq WI$, both $M(y)$ and $M(y)^{-1}$ are at most $W\,0.94^{-2}I$. Hence both local norms of $G(y)$ at $\prox_g(y)$ are at most $(\sqrt W/0.94)\norm{G(y)}$, and
\[
 \rho(y)\le\frac{\sqrt W}{0.94}\cdot\frac{2\sqrt W}{T+1}\le\frac{2}{0.94\cdot100}<0.022<\frac1{11}.\qedhere
\]
\end{proof}

\begin{theorem}[Endpoint distortion]\label{g:endpoint}
Let $\phi$ be any standard self-concordant barrier. There is an algorithm that knows neither $R$ nor $W_*$ and returns a certified near point with one factorization of the constraint system, $O(W_*+\sqrt{W_*}\,R)$ calls and $O(1+\ln(1+W_*+R))$ tests.
\end{theorem}

The bound is linear in the Hessian distortion and in the radius. The rest of the section replaces the factor $R$ by a logarithm.

\begin{proof}
Put $\Delta(z)=\norm{z-\zs}$. Since $z-\zs=(\xi(z)-\xi_*)+(\nabla g(\xi(z))-\nabla g(\xi_*))$, and the Euclidean norm is at most $\sqrt{W_*}$ times the primal and the dual local norm at $\xi_*$, Lemma~\ref{lem:sc} gives
\[
 \Delta(z)\le 2\sqrt{W_*}\big(D(z)+\sqrt{D(z)}\big).
\]
Suppose $\Delta(z)\ge\sqrt{W_*}$. If $D(z)\le1$, then $\Delta(z)\le4\sqrt{W_*}\sqrt{D(z)}$, so $D(z)\ge\Delta(z)^2/(16W_*)\ge\Delta(z)/(16\sqrt{W_*})$. If $D(z)>1$, then $\Delta(z)\le4\sqrt{W_*}D(z)$. In both cases $D(z)\ge\Delta(z)/(16\sqrt{W_*})$. The energy inequality of Lemma~\ref{lem:core} gives, for the Picard step $z^+=N(z)$,
\[
 \Delta(z)-\Delta(z^+)=\frac{\Delta(z)^2-\Delta(z^+)^2}{\Delta(z)+\Delta(z^+)}\ge\frac{4D(z)}{2\Delta(z)}\ge\frac1{8\sqrt{W_*}}.
\]
So a Picard trajectory from $z_0$ reaches $\Delta\le\sqrt{W_*}$ within $\lceil8R\sqrt{W_*}\rceil$ steps, and stays there because $N$ is nonexpansive and fixes $\zs$.

The algorithm runs this trajectory. After $t=1,2,4,\dots$ cumulative Picard steps it saves the current point, runs $t$ Halpern steps anchored there, and tests the last point. On failure it resumes the saved trajectory. Let $t^\circ$ be the first dyadic $t$ with $t\ge\max\{8R\sqrt{W_*}+1,\,100W_*\}$. At $t^\circ$ the saved point has $\Delta\le\sqrt{W_*}$, so Lemma~\ref{g:finish} with $W=W_*$ certifies the trial. The algorithm uses at most $t^\circ$ Picard steps and $\sum_{t\le t^\circ}(t+1)\le 2t^\circ+\log_2(2t^\circ)$ calls for the trials. Since $t^\circ\le 2\max\{8R\sqrt{W_*}+1,100W_*\}$, the total is $O(W_*+\sqrt{W_*}R)$, with $O(\log t^\circ)$ tests.
\end{proof}

\subsection{Clipping the Minty variable}

We now reduce the dependence on the radius from linear to logarithmic. Recall $\log_+t=\ln\max\{1,t\}$ from Section~\ref{sec:core}. A closed convex set $\mathcal Z$ in the $z$-space enters only through its Euclidean projector $\operatorname{proj}_{\mathcal Z}$, whose cost is paid at each clipped step.

\begin{lemma}[Contraction on a convex set]\label{g:clip}
Let $W\ge1$ and let $\mathcal Z$ be a closed convex set with $\zs\in\mathcal Z$ and $W^{-1}I\preceq M(z)\preceq WI$ for all $z\in\mathcal Z$. Put $\omega=(W-1)/(W+1)$. Start at $u_0=\operatorname{proj}_{\mathcal Z}z_0$, take $t$ clipped steps $u_{j+1}=\operatorname{proj}_{\mathcal Z}N(u_j)$, and then $T$ Halpern steps anchored at $u_t$, all in one frame. The output $y$ satisfies
\[
 D(y)\le\frac{\omega^{2t}R^2}{4(T+1)}\qquad(\omega^0=1).
\]
If $\widehat R\ge R$, then $t=\lceil(W+1)\log_+(\widehat R^2/W)/4\rceil$ and $T=\lceil100W\rceil$ give an output that passes the test.
\end{lemma}

\begin{proof}
Differentiating the optimality condition $\xi+\nabla g(\xi)=z$ of the proximal map gives $\xi'(z)=(I+M(z))^{-1}$ and
\[
 F'(z)=2(I+M(z))^{-1}-I=(I-M(z))(I+M(z))^{-1}.
\]
This symmetric operator has the eigenvalues $(1-a)/(1+a)$, where $a$ runs over the eigenvalues of $M(z)$, and $a\in[1/W,W]$ for $z\in\mathcal Z$. So its norm is at most $\omega$. Integrating along segments in the convex set $\mathcal Z$ shows that $F$ is $\omega$-Lipschitz on $\mathcal Z$, and so is $N=\Gamma F+h$ since $\Gamma$ is a contraction. The projector is nonexpansive and fixes $\zs\in\mathcal Z$, so $\operatorname{proj}_{\mathcal Z}N(\zs)=\zs$. Hence $\norm{u_0-\zs}\le R$ and $\norm{u_{j+1}-\zs}\le\omega\norm{u_j-\zs}$, which gives $\norm{u_t-\zs}\le\omega^tR$. The Halpern steps use the unclipped map $N$, so Lemma~\ref{lem:core} applies and gives $4D(y)\le\norm{u_t-\zs}^2/(T+1)$. This is the first assertion.

For the second, $\ln(1/\omega)=2\operatorname{artanh}(1/W)\ge2/(W+1)$, so $\omega\le e^{-2/(W+1)}$ and
\[
 \norm{u_t-\zs}\le e^{-2t/(W+1)}R\le e^{-\log_+(\widehat R^2/W)/2}R=R\min\{1,\sqrt W/\widehat R\}\le\sqrt W,
\]
where the last step uses $R\le\widehat R$ if $\widehat R\le\sqrt W$. Since $\zs\in\mathcal Z$, we have $W\ge W_*$, and Lemma~\ref{g:finish} applies.
\end{proof}

With an unknown error, the difficulty is how much to spend on a guess before the next one. A short unclipped run gives an observable radius estimate. It is correct when the guess is valid and never much too large.

\begin{lemma}[Observable radius]\label{g:radius}
Let $W\ge1$. Run $\lceil W\rceil$ Halpern steps anchored at $z_0$, let $z$ be the last point, and put
\[
 \widehat R=8\big(\norm{z-z_0}+W\norm{G(z)}\big).
\]
Then $\widehat R\le32R$. If moreover
\begin{equation}\label{g:radiuscondition}
 R^2\le 2\norm{y-z_0}^2+8W\,D(y)\qquad\text{for all }y,
\end{equation}
then $\widehat R\ge R$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:core}, $\norm{z-\zs}\le R$, so $\norm{z-z_0}\le2R$, and $W\norm{G(z)}\le 2WR/(\lceil W\rceil+1)\le2R$. This gives $\widehat R\le32R$. Now assume \eqref{g:radiuscondition}. Since $N(z)=z-G(z)$, the energy inequality gives
\[
 4D(z)\le\norm{z-\zs}^2-\norm{z-\zs-G(z)}^2=2\ip{G(z)}{z-\zs}-\norm{G(z)}^2\le2\norm{G(z)}R.
\]
Put $\bar R=\widehat R/8$. Then \eqref{g:radiuscondition} at $y=z$ gives $R^2\le2\norm{z-z_0}^2+4W\norm{G(z)}R\le2\bar R^2+4\bar RR$. Hence $R\le(2+\sqrt6)\,\bar R<8\bar R=\widehat R$.
\end{proof}

A proposal is a pair $(W,\mathcal Z)$ with $W\ge1$ and $\mathcal Z$ closed and convex. Call it \emph{valid} if $\zs\in\mathcal Z$, $W^{-1}I\preceq M\preceq WI$ on $\mathcal Z$, and \eqref{g:radiuscondition} holds. A trial of a proposal computes $\widehat R$ by Lemma~\ref{g:radius}, runs the algorithm of Lemma~\ref{g:clip} with the parameters stated there, and tests the output.

\begin{proposition}[Adaptive one-frame clipping]\label{g:adaptive}
Let $\lambda>1$ and let $(W_i,\mathcal Z_i)_{i\ge1}$ be proposals with $W_{i+1}\ge\lambda W_i$. Suppose some proposal is valid, and let $W$ be the value of the first valid one. Running the trials in order and stopping at the first passed test returns a certified near point with one factorization of the constraint system and
\[
 O_\lambda\big(W[1+\log_+(R^2/W)]\big)
\]
calls, failed trials included. It uses one test and $O(W_i[1+\log_+(R^2/W_i)])$ projections onto $\mathcal Z_i$ per trial.
\end{proposition}

This is the engine of the section: an unknown error costs only a constant factor over a known one, once valid proposals exist.

\begin{proof}
A passed test certifies the output whether or not the proposal is valid. At the first valid proposal, Lemma~\ref{g:radius} gives $\widehat R\ge R$ and Lemma~\ref{g:clip} gives a passing output, so the method stops at or before it. By the unconditional bound $\widehat R\le32R$, trial $i$ costs
\[
 \lceil W_i\rceil+\big\lceil (W_i+1)\log_+(1024R^2/W_i)/4\big\rceil+\lceil100W_i\rceil+1
 =O\big(\psi(W_i)\big),\qquad \psi(t)=t\big(1+\log_+(R^2/t)\big).
\]
The function $\psi$ is nondecreasing on $(0,\infty)$: it equals $t$ for $t\ge R^2$, and for $t<R^2$ its derivative is $\ln(R^2/t)>0$. If the valid proposal has index $i_0$, then $W_i\le\lambda^{-(i_0-i)}W$ for $i\le i_0$. With $j=i_0-i$,
\[
 \psi(W_i)\le\psi(\lambda^{-j}W)\le\lambda^{-j}W\big(1+\log_+(R^2/W)+j\ln\lambda\big).
\]
Summing over $j\ge0$ and using $\sum_j\lambda^{-j}=\lambda/(\lambda-1)$ and $\sum_jj\lambda^{-j}=\lambda/(\lambda-1)^2$ gives the bound.
\end{proof}

\subsection{The orthant and the positive semidefinite cone}

Let $\phi$ be the logarithmic barrier of the orthant or the log-determinant barrier, and let $d$ be a positive vector or a positive definite matrix. As in Section~\ref{sec:core}, let $r_i$ be the ratios $x_{*,i}/d_i$, or the eigenvalues of $\xi_*=d^{-1/2}x_*d^{-1/2}$ in a semidefinite program of order $n$, and let $E_i=E(r_i)$ and $w=\max_i\max\{r_i,1/r_i\}$. Put $\ell_i=\ln r_i$, so that $\ln w=\max_i|\ell_i|=\delta_{\mathrm T}(d,x_*)$.

In the frame at $d$ the scaled barrier is $g(\xi)=-\ln\det\xi$ up to a constant, so $\xi(z)$ has the eigenvectors of $z$ and the eigenvalues
\[
 \xi(\zeta)=\tfrac12\big(\zeta+\sqrt{\zeta^2+4}\big),\qquad\text{which solves }\ \xi-\xi^{-1}=\zeta .
\]
Moreover $z_0=I-I=0$ and $\zs=\xi_*-\xi_*^{-1}$, with the entrywise analogue on the orthant. So $\zs$ has eigenvalues $r_i-r_i^{-1}=2\sinh\ell_i$, and
\[
 R^2=\sum_i(r_i-r_i^{-1})^2=4\sum_i\sinh^2\ell_i .
\]

\begin{theorem}[Unknown spectral radius and error distribution]\label{g:spectral}
For the logarithmic barrier of the orthant or the log-determinant barrier, there is a deterministic algorithm that is given only the interior prediction $d$ and returns a certified near point with one factorization of the constraint system and
\[
 O\Big(w^2\Big[1+\log_+\frac{R^2}{w^2}\Big]\Big)=O\big(w^2[1+\ln K]\big)
\]
calls, and at most as many spectral (or coordinatewise) clips. No error rank, radius or accuracy parameter enters the algorithm. Here $R^2/w^2\le k+4\Dg$ for every exceptional set $S$ of $k$ coordinates (of eigenvalues, for semidefinite programs), so the bound holds with $K=1+k+\Dg$ for every such $S$. If at most $k$ of the $r_i$ differ from one, the bound is $O(w^2[1+\ln(1+k)])$.
\end{theorem}

The cost depends on the worst ratio only through the factor $w^2$, and on the number of bad ratios only logarithmically.

\begin{proof}
\emph{Proposals.} For $W=1,2,4,\dots$ put
\[
 \vartheta_W=\sqrt W-1/\sqrt W,\qquad \mathcal Z_W=\{z:\ -\vartheta_WI\preceq z\preceq\vartheta_WI\},
\]
with the box $[-\vartheta_W,\vartheta_W]^n$ on the orthant. The Euclidean projection onto $\mathcal Z_W$ clips the eigenvalues of the input to $[-\vartheta_W,\vartheta_W]$. Indeed, write the input as $V\diag(\zeta)V^\top$ with $V$ orthogonal, and let $y\in\mathcal Z_W$. The diagonal entries of $V^\top yV$ lie in $[-\vartheta_W,\vartheta_W]$, so replacing $V^\top yV$ by its diagonal part keeps $y$ in $\mathcal Z_W$ and does not increase the Frobenius distance to $\diag(\zeta)$. So the nearest point is diagonal in the basis $V$, and then the problem splits into scalar clips.

\emph{Hessian condition.} Since $\xi(\vartheta_W)=\sqrt W$ and $\xi(\cdot)$ is increasing, $\zs\in\mathcal Z_W$ if and only if $\max_i|r_i-r_i^{-1}|\le\vartheta_W$, that is, $W\ge w^2$. On $\mathcal Z_W$ the eigenvalues of $\xi(z)$ lie in $[1/\sqrt W,\sqrt W]$. The Hessian of $-\ln\det$ at $\xi$ acts by $U\mapsto\xi^{-1}U\xi^{-1}$, with eigenvalues $1/(\xi_a\xi_b)\in[1/W,W]$. So the hypotheses of Lemma~\ref{g:clip} hold for $W\ge w^2$.

\emph{Radius condition.} Let $W\ge w^2$ and let $y$ be arbitrary. Diagonalize $y=\sum_i\zeta_iu_iu_i^\top$ and $\zs=\sum_j\eta_jv_jv_j^\top$ in orthonormal bases $(u_i)$ and $(v_j)$, where $\eta_j=r_j-r_j^{-1}$. Put $p_{ij}=\ip{u_i}{v_j}^2$; on the orthant take $u_i=v_i$, so that $p_{ij}=\mathbf 1_{i=j}$. The matrix $(p_{ij})$ has all row and column sums equal to one. The distance $D$ is invariant under the linear change $\xi=H^{1/2}x$, so $D(y)$ is the symmetric distance of $\xi(y)$ and $\xi_*=\xi(\zs)$ for $-\ln\det$:
\[
 D(y)=\tr\big(\xi(y)\xi_*^{-1}\big)+\tr\big(\xi_*\xi(y)^{-1}\big)-2n
 =\sum_{i,j}p_{ij}D_{ij},\qquad D_{ij}=\frac{\xi(\zeta_i)}{\xi(\eta_j)}+\frac{\xi(\eta_j)}{\xi(\zeta_i)}-2 .
\]
Here each trace expands as $\tr(\sum_i a_iu_iu_i^\top\sum_jb_jv_jv_j^\top)=\sum_{i,j}a_ib_jp_{ij}$, and $2n=\sum_{i,j}2p_{ij}$. Put $f(\zeta)=\sqrt{\zeta^2+4}$. Since $\xi(\zeta)=(\zeta+f(\zeta))/2$ and $\xi(\zeta)^{-1}=(f(\zeta)-\zeta)/2$, the scalar distance factors as
\[
 D_{ij}=\big(\xi(\zeta_i)-\xi(\eta_j)\big)\big(\xi(\eta_j)^{-1}-\xi(\zeta_i)^{-1}\big),\qquad
 4D_{ij}=(\zeta_i-\eta_j)^2-\big(f(\zeta_i)-f(\eta_j)\big)^2 .
\]
We claim $\eta_j^2\le2\zeta_i^2+8WD_{ij}$ for every pair $(i,j)$. Note $|\eta_j|\le\vartheta_W$ because $\zs\in\mathcal Z_W$.
\begin{itemize}
\item If $|\zeta_i|\le\vartheta_W$, both arguments lie in $[-\vartheta_W,\vartheta_W]$, where $|f'(\zeta)|=|\zeta|/f(\zeta)\le\vartheta_W/f(\vartheta_W)=(W-1)/(W+1)=\omega$. So $4D_{ij}\ge(1-\omega^2)(\zeta_i-\eta_j)^2$. Since $1-\omega^2=4W/(W+1)^2\ge1/W$ for $W\ge1$, we get $(\zeta_i-\eta_j)^2\le4WD_{ij}$, and $\eta_j^2\le2\zeta_i^2+2(\zeta_i-\eta_j)^2\le2\zeta_i^2+8WD_{ij}$.
\item If $|\zeta_i|>\vartheta_W$, then $\eta_j^2\le\vartheta_W^2<\zeta_i^2$, and the claim holds because $D_{ij}\ge0$.
\end{itemize}
Multiply the claim by $p_{ij}\ge0$ and sum over $i,j$. The column sums give $\sum_{i,j}p_{ij}\eta_j^2=\norm{\zs}^2=R^2$, the row sums give $\sum_{i,j}p_{ij}\zeta_i^2=\norm y^2=\norm{y-z_0}^2$, and $\sum_{i,j}p_{ij}D_{ij}=D(y)$. This is \eqref{g:radiuscondition}.

\emph{Cost.} Every proposal with $W\ge w^2$ is valid. Proposition~\ref{g:adaptive} with $\lambda=2$ applies, and the first valid value is $W<2w^2$. Since $\psi$ is nondecreasing, the cost is $O(\psi(2w^2))=O(w^2[1+\log_+(R^2/w^2)])$. It remains to bound $R^2/w^2$. Since $w\ge e^{|\ell_i|}$ and $E_i=e^{|\ell_i|}(1-e^{-|\ell_i|})^2$, each term satisfies
\[
 \frac{4\sinh^2\ell_i}{w^2}\le4e^{-2|\ell_i|}\sinh^2\ell_i=\big(1-e^{-2|\ell_i|}\big)^2\le\min\big\{1,4(1-e^{-|\ell_i|})^2\big\}\le\min\{1,4E_i\}.
\]
Hence, for every exceptional set $S$ of $k$ indices,
\[
 \frac{R^2}{w^2}=\sum_i\frac{4\sinh^2\ell_i}{w^2}\le\sum_i\min\{1,4E_i\}\le k+4\Dg<4K,
\]
so $\log_+(R^2/w^2)\le\ln(4K)$, which gives the bound $O(w^2[1+\ln K])$. If only the $r_i$ with $i\in S$ differ from one, then $\Dg=0$ and $K=1+k$.
\end{proof}

The next corollary prepends a short schedule of trials for errors close to one. It keeps the bound of Theorem~\ref{g:spectral} and gives the second rate of Theorem~\ref{th:headline}.

\begin{corollary}[Adaptation to very small errors]\label{g:narrow}
In the setting of Theorem~\ref{g:spectral}, there is a deterministic algorithm that is given only $d$, keeps the bound of Theorem~\ref{g:spectral} on every input, and uses
\[
 O\Big(1+\frac{\ln(1+R^2)}{\ln((w^2+1)/(w^2-1))}\Big)
\]
calls when $1<w^2\le2$, and $O(1)$ calls when $w=1$. In particular, if $0<\gamma\le1/4$, all ratios satisfy $|r_i-1|\le\gamma$ and at most $k$ of them differ from one, it uses $O\big(1+\ln(1+k\gamma^2)/(1+\ln(1/\gamma))\big)$ calls, without knowing $k$ or $\gamma$.
\end{corollary}

\begin{proof}
\emph{Schedule.} First compute $\widehat R$ by Lemma~\ref{g:radius} with $W=2$, and put $J=\max\{1,\lceil\log_2(1+\widehat R)\rceil\}$. Then, for $t=1,2,4,\dots$ up to and including the first $t\ge J$, run one trial with
\[
 \omega_t=2^{-\lceil J/t\rceil},\qquad W_t=\frac{1+\omega_t}{1-\omega_t}\le3:
\]
take $t$ clipped steps from $z_0=0$ with the set $\mathcal Z_{W_t}$ of the proof of Theorem~\ref{g:spectral}, then $300$ Halpern steps anchored at the result, and test. Stop at the first passed test. If every trial fails, run the algorithm of Theorem~\ref{g:spectral}. Note that $\omega_t=(W_t-1)/(W_t+1)$ is exactly the contraction factor of Lemma~\ref{g:clip} for $W_t$, and $\omega_t\le1/2$ gives $W_t\le3$.

\emph{Every input.} The prelude costs $O(1)$. There are at most $1+\lceil\log_2J\rceil$ trials, and the trial with parameter $t$ costs $t+302$ calls, so all trials cost at most $4J+302(2+\log_2J)=O(J)$. By $\widehat R\le32R$ we have $\log_2(1+\widehat R)\le5+\log_2(1+R)$, and $(1+R)^2\le2(1+R^2)$. So $J=O(1+\ln(1+R^2))$. Since $1+R^2\le w^2(1+R^2/w^2)$ and $\ln(w^2)\le w^2$, this is $O(w^2[1+\log_+(R^2/w^2)])$, which the bound of Theorem~\ref{g:spectral} absorbs. A passed test is sound whether or not its trial is valid.

\emph{Valid trials succeed.} Let $w^2\le2$. The proof of Theorem~\ref{g:spectral} shows \eqref{g:radiuscondition} for every $W\ge w^2$, so the prelude has $\widehat R\ge R$. Call trial $t$ valid if $W_t\ge w^2$. Then $\zs\in\mathcal Z_{W_t}$, and by Lemma~\ref{g:clip} the clipped steps end at distance at most
\[
 \omega_t^{\,t}R=2^{-t\lceil J/t\rceil}R\le2^{-J}R\le\frac{R}{1+\widehat R}\le1\le\sqrt{W_t}
\]
from $\zs$. Also $W_t\ge W_*$ because $\zs\in\mathcal Z_{W_t}$, and $300\ge100W_t$. So Lemma~\ref{g:finish} shows that a valid trial passes the test.

\emph{Which trials are valid.} If $w=1$, the first trial ($t=1$) is valid since $W_1\ge1$, and the total cost is $O(1)$. Let $1<w^2\le2$ and put $\alpha=\log_2\big((w^2+1)/(w^2-1)\big)$; then $\alpha\ge\log_23>1$. Trial $t$ is valid if and only if $\omega_t\ge(w^2-1)/(w^2+1)=2^{-\alpha}$, that is, $\lceil J/t\rceil\le\alpha$. Since $\lceil J/t\rceil$ is an integer, this holds if and only if $\lceil J/t\rceil\le\lfloor\alpha\rfloor$, which holds for every $t\ge J/\lfloor\alpha\rfloor$. Let $t_1$ be the first dyadic $t\ge J/\lfloor\alpha\rfloor$. Since $J/\lfloor\alpha\rfloor\le J$, $t_1$ is at most the first dyadic $t\ge J$, so trial $t_1$ is in the schedule, and $t_1\le\max\{1,2J/\lfloor\alpha\rfloor\}\le\max\{1,4J/\alpha\}$. The trials up to $t_1$ cost at most $2t_1+302(1+\log_2t_1)=O(1+J/\alpha)$, and with the prelude and $J=O(1+\ln(1+R^2))$ and $\alpha>1$ this is $O(1+\ln(1+R^2)/\alpha)$. This is the stated bound, since $\alpha=\ln((w^2+1)/(w^2-1))/\ln2$.

\emph{Small errors.} Let $|r_i-1|\le\gamma\le1/4$ for all $i$, with at most $k$ ratios different from one. Then $r_i\ge3/4$ and $|r_i-r_i^{-1}|=|r_i-1|(r_i+1)/r_i\le\gamma(9/4)/(3/4)=3\gamma$, so $R^2\le9k\gamma^2$. Also $\ln w\le-\ln(1-\gamma)\le\gamma/(1-\gamma)\le4\gamma/3$, so $(w^2-1)/(w^2+1)=\tanh(\ln w)\le4\gamma/3\le1/3$. This gives $w^2\le2$ and $\alpha\ge\log_2(3/(4\gamma))\ge\log_2(1/\gamma)-0.42$. As $\log_2(1/\gamma)\ge2$, we get $\alpha\ge0.79\log_2(1/\gamma)\ge\ln(1/\gamma)$, and with $\alpha>1$ also $\alpha\ge(1+\ln(1/\gamma))/2$. The bound becomes $O(1+\ln(1+9k\gamma^2)/(1+\ln(1/\gamma)))=O(1+\ln(1+k\gamma^2)/(1+\ln(1/\gamma)))$.
\end{proof}

A public box gives a prediction at once: its geometric midpoint. Here $\beta$ is the width of the box, so $w^2\le\beta$.

\begin{corollary}[Known and unknown one-sided boxes]\label{g:onesided}
For the logarithmic barrier of the orthant in $\R^n$ or the log-determinant barrier of order $n$, let $\Sigma$ be interior and $\Sigma\preceq x_*\preceq\beta\Sigma$ with $\beta\ge1$. If $\beta$ is known, the prediction $d=\sqrt\beta\,\Sigma$ gives a certified near point with one factorization of the constraint system and $O(\beta\ln(2n))$ calls. The same bound holds, still with one factorization, if only $\Sigma$ is given and $\beta$ is unknown.
\end{corollary}

\begin{proof}
\emph{Known width.} With $d=\sqrt\beta\Sigma$ the ratios lie in $[\beta^{-1/2},\beta^{1/2}]$, so $w^2\le\beta$. Each term of $R^2$ is at most $w^2$, so $R^2\le nw^2$, and Theorem~\ref{g:spectral} gives $O(w^2[1+\ln n])=O(\beta\ln(2n))$.

\emph{Unknown width.} For $W=1,2,4,\dots$ use the prediction $d_W=\sqrt W\,\Sigma$ and run the algorithm of Lemma~\ref{g:clip} in the frame at $d_W$, with the set $\mathcal Z_W$ and $\widehat R=\sqrt{nW}$, and test the output. If $W\ge\beta$, the ratios relative to $d_W$ lie in $[W^{-1/2},\beta W^{-1/2}]\subseteq[W^{-1/2},W^{1/2}]$, so this frame has $w^2\le W$ and $R^2\le nW$. So $\zs\in\mathcal Z_W$ and $\widehat R\ge R$, and Lemma~\ref{g:clip} shows that the first $W\ge\beta$ succeeds. Each trial costs $O(W(1+\ln n))$ calls, and the first $W\ge\beta$ is below $2\beta$. Summing the geometric series gives $O(\beta\ln(2n))$.

\emph{One factorization.} Let $\xi,\sigma,\Pi,\xi_b,\sigma_c$ be the scaled variables, projection and offsets of the frame at $\Sigma$, so that $\xi_b\in\ker\Pi$ and $\sigma_c\in\im\Pi$. For $d=a\Sigma$ with $a>0$, homogeneity of the logarithmic barrier gives $\nabla^2\phi(a\Sigma)=a^{-2}\nabla^2\phi(\Sigma)$. So the new scaled variables are $\xi/a$ and $a\sigma$, the subspace $\nabla^2\phi(a\Sigma)^{1/2}\cU$ and hence $\Pi$ are unchanged, the offsets become $\xi_b/a$ and $a\sigma_c$, and the scaled barrier changes only by a constant. Every frame map $N=\Gamma F+2(\xi_b/a-a\sigma_c)$ therefore uses the same projection, and all trials share the factorization built at $\Sigma$. For a general monotone affine relation this invariance can fail.
\end{proof}

For a public box of width $\beta$ this gives $O(\beta\ln 2n)$ calls with one factorization, for every $\beta\ge1$. It strictly improves the box theorem of \cite{2701.long-step-matrix-factorizations}, which uses $\lceil2/c\rceil$ frames and needs $\beta\le n^{1/2-c}$ for a fixed $c>0$: there the output is clipped into the box between frames, while here the Minty variable is clipped inside one frame. By Theorems~\ref{th:sharp} and~\ref{l:adaptive} the bound is optimal up to a constant factor in the deterministic semidefinite projection model, for all sufficiently large $n$ and $64\le\beta\le n^{1/(4q)}$, against any algorithm with at most $q$ adaptively chosen frames.

Even the scale of the box may be unknown. Only the shape of $\Sigma$ matters.

\begin{corollary}[A prediction up to scale]\label{g:projective}
For the logarithmic barrier of the orthant in $\R^n$ or the log-determinant barrier of order $n$, let $\Sigma$ be interior, let $r_{\min}\le r_{\max}$ be the smallest and largest eigenvalues of $\Sigma^{-1/2}x_*\Sigma^{-1/2}$ (the smallest and largest ratios $x_{*,i}/\Sigma_i$ on the orthant), and put $\beta=r_{\max}/r_{\min}$. An algorithm given $\Sigma$ but not $r_{\min}$ or $r_{\max}$ returns a certified near point with one factorization of the constraint system and $O(\beta[1+\ln\beta]\ln(2n))$ calls.
\end{corollary}

\begin{proof}
\emph{Two scale candidates.} Take $\Pi,\xi_b,\sigma_c$ from the frame at $\Sigma$ as in the previous proof; $\xi_b$ and $\sigma_c$ cost one call each. In this frame the target pair is $\xi_*=\Sigma^{-1/2}x_*\Sigma^{-1/2}$ and $\sigma_*=\xi_*^{-1}$. From $\xi_*\in\xi_b+\im\Pi$ and $\sigma_*\in\sigma_c+\ker\Pi$ we get $\xi_b=(I-\Pi)\xi_*$ and $\sigma_c=\Pi\xi_*^{-1}$. Hence $\norm{\xi_b}\le\norm{\xi_*}\le\sqrt n\,r_{\max}$ and $\norm{\sigma_c}\le\norm{\xi_*^{-1}}\le\sqrt n/r_{\min}$. Put $p_1=\norm{\xi_b}/\sqrt n\le r_{\max}$ and, if $\sigma_c\ne0$, $p_2=\sqrt n/\norm{\sigma_c}\ge r_{\min}$. Moreover
\[
 n=\ip{\xi_*}{\xi_*^{-1}}=\ip{(I-\Pi)\xi_*}{\xi_*^{-1}}+\ip{\xi_*}{\Pi\xi_*^{-1}}=\ip{\xi_b}{\xi_*^{-1}}+\ip{\xi_*}{\sigma_c}\le\norm{\xi_b}\frac{\sqrt n}{r_{\min}}+\sqrt n\,r_{\max}\norm{\sigma_c} .
\]
Dividing by $n$ gives $p_1/r_{\min}+r_{\max}/p_2\ge1$ (omit a term whose candidate is zero or undefined). So $p_1\ge r_{\min}/2$ or $p_2\le2r_{\max}$. In the first case $p_1\in[r_{\min}/2,r_{\max}]$, in the second $p_2\in[r_{\min},2r_{\max}]$. So at least one positive candidate $p\in\{p_1,p_2\}$ lies in $[r_{\min}/2,2r_{\max}]$.

\emph{Trials.} For each dyadic width guess $\hat\beta=1,2,4,\dots$, each available candidate $p$, and each integer $j$ with $|j|\le\lceil\log_2(2\sqrt{\hat\beta})\rceil$, run the algorithm of Lemma~\ref{g:clip} in the frame at $d=2^jp\Sigma$, with $W=2\hat\beta$, the set $\mathcal Z_W$ and $\widehat R=\sqrt{nW}$, and test the output.

\emph{Success.} Let $\hat\beta\ge\beta$ and let $p\in[r_{\min}/2,2r_{\max}]$ be a good candidate. Then $|\log_2(\sqrt{r_{\min}r_{\max}}/p)|\le\log_2(2\sqrt\beta)$, and the nearest integer $j$ to $\log_2(\sqrt{r_{\min}r_{\max}}/p)$ is tried. The scale $a=2^jp$ is within a factor $\sqrt2$ of $\sqrt{r_{\min}r_{\max}}$. Relative to $d=a\Sigma$ the ratios lie in $[r_{\min}/a,r_{\max}/a]\subseteq[(2\beta)^{-1/2},(2\beta)^{1/2}]$. So $w^2\le2\beta\le W$ and $R^2\le nw^2\le nW$, and Lemma~\ref{g:clip} certifies this trial.

\emph{Cost.} Each trial costs $O(W(1+\ln n))$ calls. A width guess $\hat\beta$ has $O(1+\ln\hat\beta)$ trials, so it costs $O(\hat\beta[1+\ln\hat\beta]\ln(2n))$. The first $\hat\beta\ge\beta$ is below $2\beta$, and the geometric sum gives the claim. All frames $d=a\Sigma$ share the projection of the frame at $\Sigma$ by the previous proof.
\end{proof}

\subsection{Products of arbitrary self-concordant barriers}

The spectral formula above uses a special feature of the logarithmic barriers. A coarser result holds without it. Let $\phi=\sum_i\phi_i$ on a product, each $\phi_i$ a standard self-concordant barrier on its block; the coupling through $\Gamma$ is arbitrary. Let $D_i^0$ be the symmetric distance between the predicted block $d_i$ and the target block $x_{*,i}$, and put
\[
 D_\infty=\max_iD_i^0,\qquad D_+=\sum_i\big(D_i^0+(D_i^0)^2\big).
\]

\begin{proposition}[Arbitrary block barriers]\label{g:blocks}
There are algorithms that know neither $D_\infty$ nor $D_+$ and return a certified near point with one factorization of the constraint system and, respectively,
\[
 O\big((1+D_\infty)^2+(1+D_\infty)\sqrt{D_+}\big)\qquad\text{or}\qquad
 O\big((1+D_\infty)^4[1+\log_+(D_+/(1+D_\infty)^4)]\big)
\]
calls. The second clips each block to a Euclidean ball in the $z$ variables. If only $k$ blocks have nonzero error, the second bound is $O((1+D_\infty)^4[1+\ln(1+k)])$. Alternating the two algorithms call by call achieves the smaller bound up to a factor $2$.
\end{proposition}

So a sparse error costs a logarithm in its support size even without spectral structure, at the price of a fourth power of the largest block error.

\begin{proof}
\emph{Hessian comparison.} Let $x,d$ be two points of one block with symmetric distance $D$. We show
\[
 \norm v_x\le16(1+D)\norm v_d,\qquad \norm v_d\le16(1+D)\norm v_x\qquad\text{for all }v.
\]
Take $\norm v_d=1$ and $y=d+v/2$, an interior point by Lemma~\ref{lem:sc}. By the Hessian comparison of that lemma,
\[
 \norm{\nabla\phi(y)-\nabla\phi(d)}_d^*\le\int_0^1\tfrac12\big(1-\tfrac s2\big)^{-2}ds=\int_0^{1/2}(1-t)^{-2}dt=1 .
\]
Expand $D(x,y)$ about $d$:
\[
 D(x,y)=D(x,d)-\ip{\nabla\phi(x)-\nabla\phi(d)}{y-d}-\ip{\nabla\phi(y)-\nabla\phi(d)}{x-d}+D(y,d).
\]
By Lemma~\ref{lem:sc} and the dual Cauchy--Schwarz inequality the middle terms are at most $\tfrac12(D+\sqrt D)$ and $D+\sqrt D$ in absolute value, and $D(y,d)\le1\cdot\tfrac12$. With $\sqrt D\le(1+D)/2$ this gives $D(x,y)\le D+\tfrac32(D+\sqrt D)+\tfrac12\le4(1+D)$. Lemma~\ref{lem:sc} at $x$ then gives
\[
 \norm v_x=2\norm{y-d}_x\le2\big(\norm{y-x}_x+\norm{d-x}_x\big)\le2\big(4(1+D)+1+D+1\big)\le16(1+D).
\]
Exchanging $x$ and $d$ gives the reverse inequality.

\emph{First bound.} The frame Hessian is block diagonal, and $M(\zs)$ is the target Hessian in the local norm of $d$, block by block. The comparison gives $W_*\le256(1+D_\infty)^2$. In block $i$, the Euclidean norm of the frame is the local norm at $d_i$, so Lemma~\ref{lem:sc} gives $\norm{z_{0,i}-z_{*,i}}\le2(D_i^0+\sqrt{D_i^0})$, and squaring, $R^2\le8D_+$. Theorem~\ref{g:endpoint} gives the first bound.

\emph{Proposals.} For $\hat D_\infty=1,2,4,\dots$ let $\mathcal Z$ be the product of the balls $\norm{z_i-z_{0,i}}\le2(\hat D_\infty+\sqrt{\hat D_\infty})$ and $W=1024(1+\hat D_\infty)^4$. If $\hat D_\infty\ge D_\infty$, then $\zs\in\mathcal Z$ by the bound above. The proximal map acts block by block. For two inputs in one block, the identity $\norm{\Delta z}^2-\norm{\Delta F}^2=4D$ of Lemma~\ref{lem:core} shows that the symmetric distance between $\xi(z_i)$ and the frame point $\xi(z_{0,i})$ is at most $\norm{z_i-z_{0,i}}^2/4\le(\hat D_\infty+\sqrt{\hat D_\infty})^2\le2(\hat D_\infty^2+\hat D_\infty)$ on the ball. Since the Euclidean norm of the frame is the local norm at the frame point, the Hessian comparison gives $\norm v_{\xi(z_i)}\le c\norm v$ and $\norm v\le c\norm v_{\xi(z_i)}$ with $c=16(1+2\hat D_\infty+2\hat D_\infty^2)\le32(1+\hat D_\infty)^2$. As $c^2\le W$, this gives $W^{-1}I\preceq M\preceq WI$ on $\mathcal Z$, so the hypotheses of Lemma~\ref{g:clip} hold.

\emph{Radius condition.} Let $\hat D_\infty\ge D_\infty$ and let $y$ be arbitrary. If block $y_i$ lies in its ball, then $F_i$ is $\omega$-Lipschitz on that ball (proof of Lemma~\ref{g:clip}), so $4D_i(y_i)=\norm{y_i-z_{*,i}}^2-\norm{F_i(y_i)-F_i(z_{*,i})}^2\ge(1-\omega^2)\norm{y_i-z_{*,i}}^2\ge\norm{y_i-z_{*,i}}^2/W$. Hence $\norm{z_{*,i}-z_{0,i}}^2\le2\norm{y_i-z_{0,i}}^2+2\norm{y_i-z_{*,i}}^2\le2\norm{y_i-z_{0,i}}^2+8WD_i(y_i)$. If $y_i$ lies outside its ball, then $\norm{z_{*,i}-z_{0,i}}\le\norm{y_i-z_{0,i}}$. Summing over blocks, with $D(y)=\sum_iD_i(y_i)$, proves \eqref{g:radiuscondition}.

\emph{Cost.} Consecutive values of $W$ grow by at least $(3/2)^4$. The first valid guess has $D_\infty\le\hat D_\infty\le\max\{1,2D_\infty\}$, so its $W$ lies between $1024(1+D_\infty)^4$ and $1024(2+2D_\infty)^4$. Proposition~\ref{g:adaptive} and $R^2\le8D_+$ give the second bound. If only $k$ blocks have nonzero error, $D_+\le k(D_\infty+D_\infty^2)\le k(1+D_\infty)^4$.
\end{proof}

\subsection{Thompson boxes without a spectral formula}\label{sec:cone}

A bound linear in the box width extends to products of cones that carry arbitrary barriers of bounded parameter. The constant depends on the largest individual barrier parameter $\nu_{\max}$, not on the total parameter $\nu$. No logarithmic homogeneity is needed.

\begin{theorem}[Products of cones]\label{g:cone}
Let $\cK=\prod_i\cK_i$, where each $\cK_i$ is a closed pointed cone with nonempty interior and carries a self-concordant barrier $\phi_i$ with parameter at most $\nu_{\max}\ge1$, and let $\phi=\sum_i\phi_i$. Let $w\ge1$ be the smallest number with
\[
 w^{-1}d_i\preceq_{\cK_i}x_{*,i}\preceq_{\cK_i}w\,d_i\qquad\text{for every }i,
\]
where $a\preceq_{\cK_i}b$ means $b-a\in\cK_i$. There is an algorithm that is given $\nu_{\max}$ and $d$ but no radius and returns a certified near point with one factorization of the constraint system and
\[
 O\Big(\nu_{\max}^4w^2\Big[1+\log_+\frac{R^2}{\nu_{\max}^4w^2}\Big]\Big)
\]
calls. If only $k$ blocks have $x_{*,i}\ne d_i$, this is $O(\nu_{\max}^4w^2[1+\ln(1+k)])$. For a public box $\Sigma\preceq_\cK x_*\preceq_\cK\beta\Sigma$, the prediction $d=\sqrt\beta\,\Sigma$ has $w^2\le\beta$.
\end{theorem}

For the orthant $\nu_{\max}=1$ and $w$ is the quantity of Theorem~\ref{g:spectral}, so this recovers the linear dependence on $w^2$ with a worse constant. The degree $4$ in $\nu_{\max}$ comes from squaring the Hessian comparison of Proposition~\ref{g:blocks}.

\begin{proof}
\emph{Three facts about one barrier.} Let $\varphi$ be a self-concordant barrier with parameter at most $\nu_{\max}$ on the interior of a closed pointed cone $\cK'$, and let $x$ be interior.
\begin{enumerate}
\item \emph{$-\nabla\varphi(x)$ lies in the dual cone.} Let $v\in\cK'$ and $f(t)=\varphi(x+tv)$ for $t\ge0$; these points are interior. Suppose $f'(t_0)>0$. By convexity $f'>0$ on $[t_0,\infty)$, and the barrier inequality $f''\ge(f')^2/\nu_{\max}$ gives $(1/f')'\le-1/\nu_{\max}$ there. Then $1/f'$ reaches $0$ at a finite time, so $f'$ blows up at a finite time, which contradicts the smoothness of $\varphi$ on the interior. So $f'\le0$, in particular $\ip{\nabla\varphi(x)}v\le0$.
\item \emph{$\ip{-\nabla\varphi(x)}x\le\nu_{\max}$.} Let $f(t)=\varphi(tx)$ for $t>0$. By fact~1, $f'\le0$. If $f'(t_1)=0$, strict convexity gives $f'>0$ after $t_1$, a contradiction; so $f'<0$. Again $(1/f')'\le-1/\nu_{\max}$. Integrating from $a$ to $1$ gives $1/f'(1)\le1/f'(a)-(1-a)/\nu_{\max}\le-(1-a)/\nu_{\max}$. Letting $a\downarrow0$ gives $-f'(1)\le\nu_{\max}$.
\item \emph{$\norm x_x\le\ip{-\nabla\varphi(x)}x$.} Let $f(t)=\varphi(x+tx)$ for $t\ge0$ and $\varrho=\norm x_x$. As in the proof of Lemma~\ref{lem:sc}, the reciprocal of the local norm of $x$ along this ray has derivative at most one in absolute value, so $f''(t)\ge \varrho^2/(1+t\varrho)^2$. By fact~1, $f'\le0$. So $-f'(0)\ge f'(t)-f'(0)\ge \varrho-\varrho/(1+t\varrho)$ for all $t$, and $t\to\infty$ gives the claim.
\end{enumerate}

\emph{Distances in one block.} Fix block $i$ and work in its frame. The frame point is $\xi_d=H^{1/2}d_i$ with $\sigma_d=-\nabla g(\xi_d)$, and $\norm{\xi_d}=\norm{d_i}_{d_i}\le\nu_{\max}$ and $\norm{\sigma_d}=\norm{\nabla\phi_i(d_i)}^*_{d_i}\le\sqrt{\nu_{\max}}\le\nu_{\max}$ by facts~2 and~3. The scaled barrier is a barrier with parameter at most $\nu_{\max}$ for the scaled cone $H^{1/2}\cK_i$, so facts~1--3 hold for it. For any $z_i$ write $\Delta\xi=\xi(z_i)-\xi_d$ and $\Delta\sigma=\sigma(z_i)-\sigma_d$. Since $\ip{\Delta\xi}{\Delta\sigma}\le0$ by monotonicity of the gradient, $\norm{\Delta\xi}^2+\norm{\Delta\sigma}^2\le\norm{\Delta\xi-\Delta\sigma}^2=\norm{z_i-z_{0,i}}^2$. The symmetric distance of $\xi(z_i)$ to $\xi_d$ is
\[
 \ip{\sigma_d-\sigma(z_i)}{\xi(z_i)-\xi_d}\le\ip{\sigma(z_i)}{\xi_d}+\ip{\sigma_d}{\xi(z_i)}\le2\nu_{\max}+\nu_{\max}\big(\norm{\Delta\sigma}+\norm{\Delta\xi}\big)\le2\nu_{\max}\big(1+\norm{z_i-z_{0,i}}\big),
\]
where the first inequality drops $-\ip{\sigma(z_i)}{\xi(z_i)}\le0$ and $-\ip{\sigma_d}{\xi_d}\le0$ (fact~1), and the second uses fact~2 and the bounds on $\norm{\xi_d}$ and $\norm{\sigma_d}$.

For the target, fact~1 and the order bounds give $\ip{-\nabla\phi_i(d_i)}{x_{*,i}}\le w\ip{-\nabla\phi_i(d_i)}{d_i}\le w\nu_{\max}$ and $\ip{-\nabla\phi_i(x_{*,i})}{d_i}\le w\ip{-\nabla\phi_i(x_{*,i})}{x_{*,i}}\le w\nu_{\max}$. The same expansion gives $D_i^0\le2\nu_{\max}w$. By the block form of \eqref{eq:frame}, and since $2\nu_{\max}w\ge1$, the block radius is $\norm{z_{0,i}-z_{*,i}}\le2(2\nu_{\max}w+\sqrt{2\nu_{\max}w})\le8\nu_{\max}w$.

\emph{Proposals.} For $\hat\beta=1,2,4,\dots$ let $\mathcal Z$ be the product of the balls $\norm{z_i-z_{0,i}}\le8\nu_{\max}\sqrt{\hat\beta}$. On $\mathcal Z$ the distance of each block to its frame point is at most $2\nu_{\max}(1+8\nu_{\max}\sqrt{\hat\beta})\le18\nu_{\max}^2\sqrt{\hat\beta}$. The Hessian comparison of Proposition~\ref{g:blocks} gives $\norm v_{\xi(z_i)}\le c\norm v$ and $\norm v\le c\norm v_{\xi(z_i)}$ with $c=16(1+18\nu_{\max}^2\sqrt{\hat\beta})\le304\,\nu_{\max}^2\sqrt{\hat\beta}$. As $c^2\le 92416\,\nu_{\max}^4\hat\beta$, the value $W=10^5\nu_{\max}^4\hat\beta$ satisfies $W^{-1}I\preceq M\preceq WI$ on $\mathcal Z$. If $\hat\beta\ge w^2$, the target lies in $\mathcal Z$. The inside/outside argument in the proof of Proposition~\ref{g:blocks} then proves \eqref{g:radiuscondition}.

\emph{Cost.} Proposition~\ref{g:adaptive} with $\lambda=2$ applies. The first valid guess has $\hat\beta<2w^2$, so its $W$ lies between $10^5\nu_{\max}^4w^2$ and $2\cdot10^5\nu_{\max}^4w^2$, which gives the bound. If only $k$ blocks are inaccurate, $R^2\le64k\nu_{\max}^2w^2\le64k\nu_{\max}^4w^2$. For the public box, $d=\sqrt\beta\Sigma$ gives $\beta^{-1/2}d\preceq_\cK x_*\preceq_\cK\beta^{1/2}d$, so $w^2\le\beta$.
\end{proof}

The total parameter $\nu$ may be arbitrarily large while $\nu_{\max}$ stays fixed. For a single large barrier, such as the log-determinant barrier, $\nu_{\max}=\nu$ and Theorem~\ref{g:spectral} is the sharper tool. Section~\ref{sec:lower} shows that even for the log-determinant barrier no bound in terms of the width alone is possible: $\Omega(\beta\ln n)$ calls are needed.

\section{Lower bounds for spectral predictions}\label{sec:lower}

Section~\ref{sec:single} centres from a spectral prediction with one factorization: a public box $\Sigma\preceq x_*\preceq\beta\Sigma$ costs $O(\beta\ln 2n)$ calls (Corollary~\ref{g:onesided}), and a narrow box $|r_i-1|\le\gamma$ costs $O(1+\ln(1+n\gamma^2)/(1+\ln(1/\gamma)))$ calls (Corollary~\ref{g:narrow}). In the deterministic SDP projection model both rates are asymptotically optimal: the narrow-box rate for $0<\gamma\le1/4$ as $n\gamma^2\to\infty$, and the box rate for $64\le\beta\le n^{1/(4q)}$ against $q$ adaptive frames. The narrow-box rate stays optimal even with a new frame for every call, so a box of fixed width $\beta>1$ does not give constant work: its cost grows like $\ln n$, and for fixed $\beta$ the two bounds match up to a factor depending on $\beta$. For $64\le\beta\le n^{1/4}$ we prove $\Omega(\beta\ln n)$ with one frame (Section~\ref{sec:sharp}), and for $\beta\ge64$ with $q$ adaptive frames when $q\ln\beta\le(\ln n)/4$ (Section~\ref{sec:adaptive}). Section~\ref{sec:limits} shows that a known optimum and the old central path do not help. The model and the residuals are those of the oracle lower bounds of~\cite{2701.long-step-matrix-factorizations}; there no box is given and the bounds concern the width of a common prediction, while here the box is public and the bounds count calls.

\begin{definition}[Projection model]\label{def:sdpmodel}
Work in $\mathbb S^n$ with the Frobenius inner product. An instance is the SDP with affine space $I+\cU$, objective $2\tr x$ and barrier $-\ln\det x$. Its centre at parameter $\tau$ minimizes $2\tr x/\tau-\ln\det x$ on $(I+\cU)\cap\{x\succ0\}$. The old centre at $\tau=2$ is $I$, the unconstrained minimizer. The target $x_*$ is the centre at $\tau=1$. The subspace $\cU$ is hidden. The algorithm knows $n$, $\dim\cU$, the old centre, and a promised box that contains $x_*$. A \emph{call} chooses a \emph{frame} $\Phi\succ0$ and a matrix $Y\in\mathbb S^n$, and receives the Frobenius projection $\widehat Y=\Pi_\Phi(Y)$ of $Y$ onto $\Phi\cU\Phi=\{\Phi U\Phi:U\in\cU\}$. The algorithm is deterministic, chooses every call from the previous replies, and does unrestricted exact computation between calls. Its costs are the number $Q$ of calls and the number $q$ of distinct frames. It outputs some $\hat x\succ0$ and succeeds if, at $\tau=1$,
\[
 D_\tau(\hat x)=\tr(\hat x^{-1}x_*+x_*^{-1}\hat x)-2n\le1/100 .
\]
\end{definition}

The frame at a prediction $d$ is $\Phi=d^{-1/2}$, and a call of Section~\ref{sec:single} in that frame is one call of this model, so the algorithms of Section~\ref{sec:single} work in this model with $q=1$. The oracle reveals no entries of the equality map or its factors.

\paragraph{Residuals.}
For a call $(\Phi,Y)$ with reply $\widehat Y$, the \emph{residual} is $Z=\Phi(Y-\widehat Y)\Phi$. If $\cU\subseteq\cU'$ and every added column $U$ of $\cU'$ satisfies $\ip ZU=0$, then $\widehat Y$ is also the projection onto $\Phi\cU'\Phi$: it lies in $\Phi\cU'\Phi$, and $\ip{Y-\widehat Y}{\Phi U\Phi}=\ip ZU=0$~\cite{2701.long-step-matrix-factorizations}. So an adversary may commit columns one at a time, answer by projecting onto the congruence by $\Phi$ of the committed span, and later add only columns that annihilate all recorded residuals. Write $\ip U{U'}_\Phi=\tr(U\Phi^2U'\Phi^2)=\ip{\Phi U\Phi}{\Phi U'\Phi}$ for the scaled inner product.

If $D_\tau(\hat x)\le1/100$, every eigenvalue $\lambda$ of $x_*^{-1/2}\hat xx_*^{-1/2}$ has $\lambda+\lambda^{-1}-2\le1/100$, hence $\lambda\le1.11$, and
\begin{equation}\label{eq:relnorm}
 \norm{x_*^{-1/2}\hat xx_*^{-1/2}-I}_F^2=\sum\lambda(\lambda+\lambda^{-1}-2)\le1.11/100 .
\end{equation}
If $P$ projects onto an invariant subspace of $x_*$ on which $\norm{x_*}_{\op}\le c$, then $\norm{P(\hat x-x_*)P}_F\le c\sqrt{1.11/100}<0.106\,c$, even if $\hat x$ is dense.

\subsection{Boxes of fixed width}\label{sec:fixedbox}

\begin{lemma}[Prescribed spectra against linear constraints]\label{l:spectra}
Let $V$ be a Euclidean space, let $Z_1,\ldots,Z_p$ be symmetric matrices on $V$, and let $L,a$ be positive integers with $\dim V\ge(L+1)(a+p)$. Then some symmetric matrix on $V$ is orthogonal to every $Z_i$ and has nonzero eigenvalues $1$ with multiplicity $a$ and $-1/L$ with multiplicity $La$.
\end{lemma}

\begin{proof}
We choose $a$ groups of $L+1$ vectors each, all orthonormal, such that $v^\top Z_iv'=0$ for every $i$ and every two distinct vectors $v,v'$ of one group. Choose the vectors one by one. Orthogonality to the earlier vectors costs at most $(L+1)a-1$ linear equations. The constraints against the earlier vectors of the current group cost at most $Lp$. The total is less than $\dim V$, so a unit vector exists. In a group $v_0,\ldots,v_L$ put $v=(L+1)^{-1/2}\sum_iv_i$, let $P$ be the group projector, and put $\mathsf S=((L+1)vv^\top-P)/L$. Then $\mathsf S$ has eigenvalue $1$ on $v$ and $-1/L$ on the rest of the group. In the basis $v_0,\ldots,v_L$ it has zero diagonal and off-diagonal entries $1/L$, while the compressions of the $Z_i$ are diagonal in this basis. So $\ip{\mathsf S}{Z_i}=0$. The groups are mutually orthogonal, and the sum of the group matrices has the required spectrum.
\end{proof}

\begin{theorem}[Box lower bound]\label{l:box}
Let $Q\ge0$ be an integer and $\theta>0$, and assume
\begin{equation}\label{l:size}
 n\ \ge\ 1024\,(1+\theta)^2\big\lceil Q+\theta+\theta^{-1}\big\rceil\,(1+3/\theta)^Q .
\end{equation}
For every deterministic algorithm in the projection model with at most $Q$ calls and any number of frames, there are two instances with $\dim\cU=Q+1$, identical transcripts, and no common successful output. Both targets satisfy $(32(1+\theta))^{-1}I\preceq x_*\preceq2(1+\theta)I$. If $\theta=\gamma^2/64$ with $0<\gamma\le1/4$, both satisfy $(1-\gamma)I\preceq x_*\preceq(1+\gamma)I$. The algorithm may receive the box in advance.
\end{theorem}

So about $\ln n/\ln(1+3/\theta)$ calls do not suffice for a box of fixed width, even with a fresh dense frame at every call.

\paragraph{Idea.}
A link has two traceless directions, one supported on a positive eigenspace of the other; they are Frobenius-orthogonal, but the barrier couples them. Geometrically decreasing ranks keep the coupling at a fixed scale along the chain, and spectra fixed in advance give centrality before the eigenvectors are chosen.

\begin{proof}
Put ${\theta_+}=1+\theta$, $u=\lceil Q+\theta+\theta^{-1}\rceil$, $J=Q+1$ and $L=\lceil2\theta\rceil$. Define multiples of four by $a_J=8u$ and $a_j=4\lceil(1+2/\theta)a_{j+1}/4\rceil$ for $j=J-1,\ldots,1$. Since $a_{j+1}\ge4\theta$, we have $1+2/\theta\le a_j/a_{j+1}\le1+3/\theta$, hence $\sum_ja_j\le(1+\theta/2)a_1$ and $a_1\le8u(1+3/\theta)^Q$. Use a source block of $n_0=\lceil64{\theta_+}^2a_1\rceil$ axes and $J$ private blocks of $n_j=2(L+1)a_j$ axes. As $L+1\le2{\theta_+}$, they occupy at most $69{\theta_+}^2a_1\le552\,{\theta_+}^2u(1+3/\theta)^Q\le69n/128$ axes by~\eqref{l:size}. All other axes stay at the identity.

\smallskip\noindent\textbf{Directions.}
For $j<J$ the matrix $\mathsf S_j$ on block $j$ has the spectrum of Lemma~\ref{l:spectra} with multiplicity $a=a_j$: eigenvalue $1$ with multiplicity $a_j$ and $-1/L$ with multiplicity $La_j$. The matrix $V_j$ is supported on the $+1$ eigenspace of $\mathsf S_j$ and has eigenvalues $+1$ and $-1$ with multiplicity $a_j/4$ each, and zeros elsewhere. The matrix $V_J$ has the same spectrum on block $J$, with no support restriction. All are traceless and extended by zero. With free variables $y_1,\ldots,y_J$ the blocks are
\[
 x_0=(1-\lambda y_1)I,\qquad
 x_j=I+t_jy_jV_j+\theta y_{j+1}\mathsf S_j\ (1\le j<J),\qquad
 x_J=I+t_Jy_JV_J ,
\]
with positive coefficients $\lambda,t_j$ fixed below. The source recovers $y_1$, and $\mathsf S_j$ recovers $y_{j+1}$ since $\ip{\mathsf S_j}{V_j}=\tr V_j=0$. So the columns are independent and $\dim\cU=J$. The origin gives $x=I$. Strict convexity and coercivity give a unique centre at every parameter.

\smallskip\noindent\textbf{Exact stationarity.}
We arrange $y_j=1$ for all $j$ at the target. Let $\theta_{+,j}={\theta_+}$ for $j<J$ and $\theta_{+,J}=1$, and define
\[
 c_\theta=\frac1{1-\theta/L}-\frac1{\theta_+},\qquad
 \varpi_J=a_J\theta,\qquad
 \varpi_j=\frac{\theta_+}\theta\big(\varpi_{j+1}+\theta c_\theta a_j\big)\quad(j<J),\qquad
 t_j=\theta_{+,j}\sqrt{\frac{2\varpi_j/a_j}{1+2\varpi_j/a_j}} ,
\]
so that $\varpi_j=a_jt_j^2/(2(\theta_{+,j}^2-t_j^2))$. Then $c_\theta>0$, $\varpi_j>0$, $0<t_j<\theta_{+,j}$ and $\theta/L\le1/2$, so all nonsource blocks are positive definite at $y=\one$. There, on the $+1$ eigenspace of $\mathsf S_j$, block $j<J$ has eigenvalues ${\theta_+}\pm t_j$, each $a_j/4$ times, and ${\theta_+}$, $a_j/2$ times; on the other eigenspace it has $1-\theta/L$. The block $J$ has eigenvalues $1\pm t_J$ and $1$.

The derivative of $2\tr x-\ln\det x$ in a direction $U$ is $\ip{2I-x^{-1}}U$, and the trace part vanishes on traceless directions. The contribution of block $j$ to the $y_j$-derivative is $-t_j\tr(x_j^{-1}V_j)=\frac{a_jt_j}4\big(\frac1{\theta_{+,j}-t_j}-\frac1{\theta_{+,j}+t_j}\big)=\varpi_j$. For $j<J$ its contribution to the $y_{j+1}$-derivative is
\[
 \theta\Big(\frac{a_j}{1-\theta/L}-\frac{a_j}{2{\theta_+}}-\frac{a_j}4\Big(\frac1{{\theta_+}+t_j}+\frac1{{\theta_+}-t_j}\Big)\Big)
 =\theta c_\theta a_j-\frac\theta{\theta_+}\varpi_j=-\varpi_{j+1},
\]
using $\frac{a_j}4\cdot\frac{2{\theta_+}}{{\theta_+}^2-t_j^2}=\frac{a_j}{2{\theta_+}}+\frac{\varpi_j}{\theta_+}$. Thus the derivatives in $y_2,\ldots,y_J$ vanish.

Put $\bar\varpi_j=\varpi_j/a_j$. Since $L\ge1$, $c_\theta=\theta(1+1/L)/({\theta_+}(1-\theta/L))\le4\theta/{\theta_+}$, and $a_{j+1}/a_j\le\theta/(\theta+2)$ gives
$\bar\varpi_j\le{\theta_+}\bar\varpi_{j+1}/(\theta+2)+4\theta$, with $\bar\varpi_J=\theta$. Backward induction gives $\bar\varpi_j\le8\theta{\theta_+}$, because $8\theta{\theta_+}/(\theta+2)\ge4\theta$. The source contributes $-n_0\lambda(2-(1-\lambda)^{-1})$ to the $y_1$-derivative. At $\lambda=\theta/(4{\theta_+})\le1/4$ its magnitude is at least $n_0\theta/(6{\theta_+})>8\theta{\theta_+} a_1\ge\varpi_1$, and at $\lambda=0$ it vanishes. By continuity some $\lambda\in(0,\theta/(4{\theta_+}))$ cancels $\varpi_1$. The point $y=\one$ is thus strictly feasible and stationary, whatever orientations are chosen later.

\smallskip\noindent\textbf{Boxes.}
For $j<J$, ${\theta_+}-t_j\ge{\theta_+}/(2(1+2\bar\varpi_j))\ge1/(32{\theta_+})$, since $1+16\theta{\theta_+}\le16{\theta_+}^2$. Similarly $1-t_J\ge1/(2+4\theta)$, the source is at least $3/4$, the eigenvalue $1-\theta/L$ is at least $1/2$, and the largest eigenvalue is at most $2{\theta_+}$. If $\theta=\gamma^2/64$ and $\gamma\le1/4$, then $t_j\le{\theta_+}\sqrt{16\theta{\theta_+}}\le5\sqrt\theta$, so every eigenvalue differs from $1$ by at most $\theta+5\sqrt\theta\le\gamma$.

\smallskip\noindent\textbf{Adaptive transcript.}
The column of $y_j$ is $\Psi_j=t_jV_j+\Xi_j$, where $\Xi_1=-\lambda I$ on the source and $\Xi_j=\theta \mathsf S_{j-1}$ for $j>1$. Pad an early stop with ignored calls up to $Q$ calls. On call $j\le Q$ with frame $\Phi$ and probe $Y$, first choose $\mathsf S_j$ by Lemma~\ref{l:spectra} so that it annihilates the block-$j$ compressions of $Z_1,\ldots,Z_{j-1}$, $\Phi Y\Phi$, $\Phi^2\Psi_i\Phi^2$ for $i<j$, and $\Phi^2\Xi_j\Phi^2$. These are at most $2j$ constraints, and $n_j=2(L+1)a_j\ge(L+1)(a_j+2Q)$ as $a_j\ge8Q$. Then choose $V_j$ on the $+1$ eigenspace of $\mathsf S_j$ against $Z_1,\ldots,Z_{j-1}$ and $\Phi^2\mathsf S_j\Phi^2$, by the lemma with $L=1$, multiplicity $a_j/4$ and at most $j$ constraints; the dimension $a_j\ge2(a_j/4+Q)$ suffices. Commit $\Psi_j$, return the projection onto the span of $\Phi\Psi_i\Phi$, $i\le j$, and record $Z_j$.

We claim that $\Psi_j$ annihilates $Z_1,\ldots,Z_{j-1}$ and that $\Xi_{j+1}=\theta \mathsf S_j$ annihilates $Z_1,\ldots,Z_j$. The first part holds for $V_j$ by construction and for $\Xi_j$ by the second part at $j-1$ (vacuous for $j=1$). For the second part only $Z_j$ is new. The matrix $\mathsf S_j$ annihilates $\Phi Y\Phi$. It is $\Phi$-orthogonal to $\Psi_i$ for $i<j$, to $\Xi_j$, and to $t_jV_j$ by the last constraint for $V_j$; hence it is $\Phi$-orthogonal to $\Psi_j$. Since the reply lies in the scaled span, $\ip{\mathsf S_j}{\Phi\widehat Y\Phi}=0$ and so $\ip{\mathsf S_j}{Z_j}=0$. This uses the actual frame of the call, even when it mixes all blocks.

Finally choose $V_J$ by Lemma~\ref{l:spectra} against $Z_1,\ldots,Z_Q$ with $L=1$ and multiplicity $a_J/4$, and use either $V_J$ or $-V_J$. Then every column annihilates every residual recorded before it was committed, so each reply is correct for both completed subspaces. By determinism both instances give the same output, while spectra and stationarity are unchanged.

\smallskip\noindent\textbf{Separation.}
The two targets differ by $2t_JV_J$, of squared Frobenius norm $2a_Jt_J^2=4a_J\theta/(1+2\theta)>1$ by the choice $a_J=8u$. The terminal block is an invariant subspace of both targets with $\norm{x_*}_{\op}\le2$ there. By~\eqref{eq:relnorm} a successful output is within $0.22$ of either target in Frobenius norm on the terminal compression, so a common successful output would contradict the triangle inequality.
\end{proof}

\begin{corollary}[Consequences of the rank schedule]\label{l:boxrates}
In the projection model the following call lower bounds hold, with absolute constants and any number of frames.
\begin{enumerate}
\item For $0<\gamma\le1/4$, the public box $(1-\gamma)I\preceq x_*\preceq(1+\gamma)I$ requires $\Omega\big(\ln(n\gamma^2)/(1+\ln(1/\gamma))\big)$ calls as $n\gamma^2\to\infty$. Hence a public box $\Sigma\preceq x_*\preceq\beta\Sigma$ of fixed width $\beta>1$ requires $\Omega\big(\ln n/\ln(2+1/(\beta-1))\big)$ calls as $n\to\infty$.
\item For $\beta\ge256$ and $n/\beta^{3/2}\to\infty$, a public box of width $\beta$ requires $\Omega\big(\sqrt\beta\ln(n/\beta^{3/2})\big)$ calls.
\item In both items $n$ may be replaced on the right by a promised number $k\le n$ of erroneous spectral directions. The bounds still hold if the box and the $k$-dimensional physical subspace containing $x_*-I$ are supplied. For fixed $\gamma$, the box of item~1 together with a promise $D_\tau(I)\le\bar D$ gives $\Omega_\gamma(\ln\min\{\bar D,n\})$ as $\min\{\bar D,n\}\to\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
For item~1 put $\theta=\gamma^2/64$. With $1+Q\le2^Q$, the right side of~\eqref{l:size} is at most $a_0\gamma^{-2}(400/\gamma^2)^Q$ for an absolute $a_0$. A budget $Q$ that succeeds violates~\eqref{l:size}, hence $Q>\ln(n\gamma^2/a_0)/\ln(400/\gamma^2)$. For width $\beta$ put $\gamma=\min\{1/4,(\beta-1)/(\beta+1)\}$; the box $[(1-\gamma)I,(1+\gamma)I]$ has width at most $\beta$, and a supplied box may always be enlarged. Also $1+\ln(1/\gamma)\le2\ln(2+1/(\beta-1))+2$.

For item~2 put $\theta=\sqrt\beta/8-1\ge\sqrt\beta/16$ and $a=n/\beta^{3/2}$. The endpoints of the box of Theorem~\ref{l:box} have ratio $64(1+\theta)^2=\beta$. With $Q=\lfloor\theta\ln a/6\rfloor$ we get $(1+3/\theta)^Q\le a^{1/2}$ and $\lceil Q+\theta+\theta^{-1}\rceil=O(\theta(1+\ln a))$, so the right side of~\eqref{l:size} is $O(\beta^{3/2}(1+\ln a)\sqrt a)=o(n)$ as $a\to\infty$.

For item~3 run the construction on $k$ public axes and fix the others at the identity. The residuals and constraints are formed with the full ambient frames and compressed only after the displayed matrix products are formed, so their number is unchanged. In the box of item~1 each of the $k$ eigenvalues $t\ne1$ of $x_*$ adds $(t-1)^2/t\le\gamma^2/(1-\gamma)$ to $D_\tau(I)$, so take $k=\min\{n,\lfloor(1-\gamma)\bar D/\gamma^2\rfloor\}$.
\end{proof}

\paragraph{Matching the narrow-box rate.}
Item~1 is attained with one frame. In the frame $I$, clip every Minty argument spectrally to the interval with endpoints $(1\mp\gamma)-(1\mp\gamma)^{-1}$ before applying the reflected resolvent, which for $-\ln\det$ is the spectral map of $t\mapsto\sqrt{t^2+4}$. The fixed point $\zs=x_*-x_*^{-1}$ has its spectrum in the interval, so it is unchanged. Both endpoints have modulus at most $3\gamma$ and the derivative $t/\sqrt{t^2+4}$ has modulus at most $|t|/2$, so the clipped scalar map $f_\gamma$ is $(3\gamma/2)$-Lipschitz on $\R$. Its spectral map has the same Frobenius Lipschitz constant: for eigenbases $u_i,v_j$ of two arguments with eigenvalues $p_i,q_j$, the squared output difference is $\sum_{ij}(u_i^\top v_j)^2(f_\gamma(p_i)-f_\gamma(q_j))^2$. The affine reflection keeps the constant. From $z_0=0$, $T$ plain iterations give $\norm{z_T-\zs}_F\le3\gamma\sqrt n(3\gamma/2)^T$, and Lemma~\ref{lem:core} gives $D_\tau(\xi(z_T))\le\norm{z_T-\zs}_F^2/4$. So $O(1+\ln(1+n\gamma^2)/(1+\ln(1/\gamma)))$ calls suffice, as in Corollary~\ref{g:narrow}; with an error of rank $k$, replace $n$ by $k$.

\paragraph{Equality products and solves.}
The bounds also hold in the linear-algebra model of~\cite{2701.long-step-matrix-factorizations}, with an equality map $\cA$ of orthonormal rows and kernel $\cU$, the right-hand side $\cA I$, and calls $X\mapsto\cA X$, $v\mapsto\cA^*v$ and $v\mapsto(\cA\mathcal M_d\cA^*)^{-1}v$ with $\mathcal M_d(X)=dXd$, each right-hand side counting as one call: an algorithm with $Q-1$ such calls is simulated with at most $Q$ calls of the projection model in Theorem~\ref{l:box}. The simulation is that of~\cite{2701.long-step-matrix-factorizations}. The adversary builds $\cA^*$ incrementally by matched orthonormal lists of multipliers and matrices that lie in $\cU^\perp$ for both completions. An adjoint call sends a new multiplier component to a unit matrix on common unused axes. For $\cA X$ one call with frame $I$ gives the residual $Z=X-\Pi_I(X)\in\cU^\perp$, and $\cA X=\cA Z$ is read off the lists after matching a fresh component; $\cA I$ costs one such call. For a solve with right-hand side $v$, put $X_v=\cA^*v$ and $\Phi=d^{-1/2}$. The residual $Z=\Phi\big(\Phi X_v\Phi-\Pi_\Phi(\Phi X_v\Phi)\big)\Phi$ lies in $\cU^\perp$, and $\mathcal M_dZ-X_v=-\Phi^{-1}\Pi_\Phi(\Phi X_v\Phi)\Phi^{-1}\in\cU$; so $y=\cA Z$ satisfies $\cA^*y=Z$ and $\cA\mathcal M_d\cA^*y=v$. At most $2Q+1$ directions are matched, more than $n/4$ axes are unused, and at the end the lists are completed separately for the two instances. This does not cover readable factors, explicit input, or randomized algorithms.

\subsection{Sharp width dependence with one frame}\label{sec:sharp}

First let the algorithm fix one frame, possibly dense, with its first call. For growing widths this complements Theorem~\ref{l:box}.

\begin{theorem}[Width lower bound with one frame]\label{th:sharp}
For all sufficiently large $n$ and $64\le\beta\le n^{1/4}$ the following holds. Every deterministic algorithm in the projection model with one frame and at most $\lfloor\beta\ln n/1024\rfloor$ calls fails on some instance with the public box $\beta^{-1/2}I\preceq x_*\preceq\beta^{1/2}I$. In particular $\Omega(\beta\ln n)$ calls are necessary.
\end{theorem}

Together with Corollary~\ref{g:onesided}, a public box of width $64\le\beta\le n^{1/4}$ costs $\Theta(\beta\ln n)$ calls with one frame, asymptotically.

\begin{proof}
Put $\eta=\sqrt\beta/2\ge4$ and $\omega=\eta^2=\beta/4\ge16$, and let $Q=\lfloor\omega\ln n/256\rfloor$, $J=Q+2$ and $a=\lceil n^{1/3}\rceil$. For large $n$, uniformly in $\beta$, we have $a\ge Q+2$ and $J\ge\omega$. Pad shorter runs to $Q$ calls. The algorithm may know $\dim\cU=J$.

\smallskip\noindent\textbf{A common compression.}
Once the frame $\Phi$ is chosen, take a physical subspace of dimension $\lfloor n/2\rfloor$ on which the compression of $\Phi^2$ is a multiple $\varrho I$ of the identity. To build it, pair the $i$-th smallest eigenvalue of $\Phi^2$ with the $i$-th largest, and in each pair choose a unit vector whose Rayleigh quotient is a common median $\varrho$. Vectors from different pairs are orthogonal in both inner products. For matrices $X,X'$ supported on this subspace, $\ip X{X'}_\Phi=\varrho^2\ip X{X'}$. No invariance of the subspace under $\Phi$ is needed.

\smallskip\noindent\textbf{Blocks.}
Inside this subspace allocate a source of $n_0=\lceil1000\eta aJ\rceil$ axes and $J$ pairs of disjoint blocks of $4a$ axes each. This fits, since $\eta aJ=O(n^{1/8+1/3+1/4}\ln n)=o(n)$. All other axes stay at the identity. Use free variables $\zeta,y_1,\ldots,y_{J-1}$, and put $y_0=\eta\zeta/16$ and $y_J=0$. The source is $(1-\lambda\zeta)I$ with $\lambda$ fixed below, and pair $j$ is
\[
 x^+_j=(1+(\eta-1)\zeta)I+(y_{j-1}+y_j)V^+_j,\qquad
 x^-_j=(1+(\eta^{-1}-1)\zeta)I+(y_j-y_{j-1})V^-_j ,
\]
where $V^\pm_j$ have eigenvalues $+1$ and $-1$ with multiplicity $a$ each and zeros elsewhere. Orientations are chosen later. The source determines $\zeta$ and each link recovers the next $y_j$, so the columns are independent. The origin is the old centre.

\smallskip\noindent\textbf{The profile.}
Fix $\zeta=1$ and put $p_j=y_j/\eta$, $u_j=\omega(p_{j-1}-p_j)$ and $v_j=p_{j-1}+p_j$. Then $x^+_j=\eta(I+v_jV^+_j)$ and $x^-_j=\eta^{-1}(I-u_jV^-_j)$, and up to a constant and the factor $a$ the problem in the interior variables is
\[
 \min\ \sum_{j=1}^J\big[-\ln(1-u_j^2)-\ln(1-v_j^2)\big],\qquad |u_j|,|v_j|<1,\quad p_0=1/16,\quad p_J=0 .
\]
The linear interpolation is strictly feasible, and strict convexity with divergence at the boundary gives a unique minimizer. With $\alpha(t)=t/(1-t^2)$ its equations are
\[
 \omega\big(\alpha(u_j)-\alpha(u_{j+1})\big)=\alpha(v_j)+\alpha(v_{j+1})\qquad(1\le j<J).
\]

We show $0<p_j<1/16$ for $0<j<J$. For a central value $p$, a neighbour $q$ contributes $\alpha(p+q)+\omega\alpha(\omega(p-q))$ to half the derivative in $p$. At an interior maximum with $p>0$ this is positive for both neighbours: if $p+q\ge0$ both terms are nonnegative and not both zero, and if $p+q<0$ then $\omega(p-q)>|p+q|$ and the second term dominates. So no interior index attains a positive maximum, and since $p_0=1/16$, all interior $p_j$ are below $1/16$. The same argument with reversed signs excludes a negative interior minimum. At a zero interior minimum, a neighbour $q\ge0$ contributes $\alpha(q)-\omega\alpha(\omega q)\le0$, with equality only at $q=0$; so both neighbours vanish, and propagation contradicts $p_0>0$. Hence $u_J=\omega p_{J-1}>0$, the right side of the equations is positive, and $u_j$ decreases in $j$; in particular $p_j$ decreases.

Since $v_j\le1/8$ and $\alpha(1/8)<0.13$, $\alpha(u_j)$ drops by less than $0.26/\omega$ per step. Also $\sum_ju_j=\omega/16$. If $u_1\ge1/2$, the first $\lfloor\omega/2\rfloor\le J$ entries have $\alpha(u_j)\ge2/3-0.13>1/2$, hence $u_j>1/3$, and their sum exceeds $\omega/16$, a contradiction. So $u_j<1/2$ for all $j$. Put $U_j=\alpha(u_j)$. Using $\alpha(v)\le2v$ for $v\le1/8$ and the monotonicity of $p$, we get $U_j\le U_{j+1}+8p_{j-1}/\omega$ and $p_{j-1}\le p_j+U_j/\omega$. Let $\Upsilon_j=\max\{U_j,p_{j-1}\}$. Substituting the second inequality in the first gives $U_j(1-8/\omega^2)\le(1+8/\omega)\Upsilon_{j+1}$, and $\omega\ge16$ yields $\Upsilon_j\le(1+16/\omega)\Upsilon_{j+1}$. Since $\Upsilon_1\ge p_0=1/16$ and $\Upsilon_J=U_J$, and since $u\ge\frac34\alpha(u)$ for $u<1/2$, we obtain $u_J\ge\frac3{64}\exp(-16J/\omega)$.

\smallskip\noindent\textbf{Balancing the source.}
At the profile all high eigenvalues lie in $[7\eta/8,9\eta/8]$ and all low ones in $[\eta^{-1}/2,3\eta^{-1}/2]$. Differentiate in $\zeta$ with the interior variables fixed. The baseline term of each block is positive, since $2-1/t$ at every eigenvalue $t$ of the block and the baseline slope $\eta-1$ or $\eta^{-1}-1$ have the same sign. Its total is at most $16\eta aJ$, using $|2-1/t|\le2\eta$ on low blocks and $\le2$ on high ones. The term from $p_0=\zeta/16$ is $2a(\alpha(v_1)+\omega\alpha(u_1))/16>0$, at most $\eta aJ$ since $J\ge\omega$. The source term is $-n_0\lambda(2-(1-\lambda)^{-1})$; it equals $-n_0/6<-17\eta aJ$ at $\lambda=1/4$ and vanishes at $\lambda=0$. Choose $\lambda\in(0,1/4)$ by continuity to cancel the positive terms. This gives stationarity, hence centrality, for all orientations. The eigenvalues lie in $[\eta^{-1}/2,2\eta]=[\beta^{-1/2},\beta^{1/2}]$, which is the promised box.

\smallskip\noindent\textbf{Adversary.}
Put $V_j=V^+_j+V^-_j$ and $V'_j=V^+_j-V^-_j$. They are orthogonal in $\ip\cdot\cdot_\Phi$, since $\norm{V^+_j}_F=\norm{V^-_j}_F$ and the compression of $\Phi^2$ is scalar. Different links have disjoint supports, and all link matrices are traceless. The column of $\zeta$ is the baseline column, which equals $(\eta-1)I$ on high blocks, $(\eta^{-1}-1)I$ on low blocks and $-\lambda I$ on the source, plus $\eta V'_1/16$. The column of $y_j$ is $V_j+V'_{j+1}$.

Fix pair $1$ at the start. On call $j$ with probe $Y$, choose pair $j+1$ so that $V^\pm_{j+1}$ both annihilate $\Phi Y\Phi$ and all earlier residuals, by Lemma~\ref{l:spectra} with $L=1$ on their blocks. Return the projection onto the scaled columns of $\zeta,y_1,\ldots,y_j$. All these matrices lie in the compressed subspace, where $\ip\cdot\cdot_\Phi=\varrho^2\ip\cdot\cdot$. The unattached $V_{j+1}$ annihilates $\Phi Y\Phi$ and the earlier residuals. It is $\Phi$-orthogonal to every committed column: to the baseline column because it is traceless, to $V_j+V'_{j+1}$ by disjointness and $V_{j+1}\perp_\Phi V'_{j+1}$, and to the rest by disjointness. So it annihilates the new residual as well, and the next column $V_{j+1}+V'_{j+2}$ preserves all answers. After the last call choose pair $J$ against all recorded residuals and take either sign of $V^-_J$. Both completions are consistent.

In the last low block the two targets are $\eta^{-1}(I\mp u_JV^-_J)$. After division by $\eta^{-1}$ they differ by $2\sqrt{2a}\,u_J$ in Frobenius norm. This tends to infinity, since $16J/\omega\le(\ln n)/16+2$ gives $u_J\ge c\,n^{-1/16}$ while $a\ge n^{1/3}$. By~\eqref{eq:relnorm}, each successful output is within $1.5\times0.106$ of its target on this block after the same division. So no output succeeds on both.
\end{proof}

The proof uses the fixed frame to choose the common compression; Theorem~\ref{l:box} has no such restriction. If at most $k$ relative eigenvalues may differ from one, both proofs apply with $k$ in place of $n$ on a public $k$-dimensional block, with the identity elsewhere. The scaled inner products on the block use the compression of $\Phi^2$, and the constraints use the compression of $\Phi Y\Phi$, also for frames that couple the block to the rest.

\subsection{Adaptive frames}\label{sec:adaptive}

A frame chosen after a reply can destroy the common compression. We therefore start a new chain, a \emph{stage}, at every first use of a frame, and also when a stage has used its call allowance. The stage structure follows the frame--call trade-off of~\cite{2701.long-step-matrix-factorizations}. The construction adds a nonzero derivative passed between stages, with stage multiplicities that decrease fast enough to compensate its decay.

\begin{theorem}[Adaptive width lower bound]\label{l:adaptive}
Let $q\ge1$ be an integer, $\beta\ge64$ and $q\ln\beta\le\frac14\ln n$. For all sufficiently large $n$, every deterministic algorithm in the projection model with at most $q$ distinct frames, chosen adaptively and interleaved arbitrarily, needs $\Omega(\beta\ln n)$ calls, with an absolute constant, on some instance with the public box $\beta^{-1/2}I\preceq x_*\preceq\beta^{1/2}I$. The same holds with a public $k$-dimensional physical subspace containing $x_*-I$, with $k$ in place of $n$ in the bound and the hypotheses.
\end{theorem}

So a bounded number of factorizations, or even $q=o(\ln n/\ln\beta)$ of them, cannot beat the one-frame rate by more than a constant factor: with Corollary~\ref{g:onesided}, the cost is $\Theta(\beta\ln n)$ asymptotically. When $(\ln n)/q$ exceeds a large absolute constant and $n$ is large, the construction shows explicitly that $q\lfloor\beta\ln n/(8192q)\rfloor$ calls do not suffice; the absolute constant for all $q$ then follows by the compactness step at the end of the proof. The thresholds behind ``sufficiently large'' are astronomical: the construction for Theorem~\ref{th:sharp} needs $\ln n\ge224$ at $\beta=64$, and the one below first fits at $n$ of order $10^{809}$ for $q=1$ and $\beta=64$.

\begin{proof}
First let $n\to\infty$ along a sequence with $\psi=(\ln n)/q\to\infty$. Put $\eta=\sqrt\beta/2$, $\omega=\eta^2$, $Q_0=\lfloor\omega\psi/2048\rfloor$, $J=Q_0+2$ and $Q=qQ_0$. Then $J\ge\omega$ eventually and $Q=\Omega(\beta\ln n)$. We build two indistinguishable instances for any algorithm with at most $Q$ calls. Let $\Delta=\frac1{16}\exp(-16J/\omega)$, $f=\lceil128\eta J/(\omega\Delta^2)\rceil$ and $a_i=\lceil n^{1/3}\rceil f^{2q-i}$ for $1\le i\le2q$. All counts and scalar coefficients below are independent of the replies.

\smallskip\noindent\textbf{Stage variables.}
Stage $i\le2q$ has one scalar $\zeta_i$ and interior scalars $y_{i,1},\ldots,y_{i,J-1}$. Put $\zeta_{2q+1}=0$, $y_{i,0}=\eta\zeta_i/16$ and $y_{i,J}=\eta\varpi_i\zeta_{i+1}$, with $0\le\varpi_i\le\Delta/4$ and $\varpi_{2q}=0$. Link $j$ of stage $i$ has the two active blocks of Theorem~\ref{th:sharp}, with $\zeta_i$, $y_{i,j}$, multiplicity $a=a_i$ and matrices $V^\pm_{i,j}$. To hide the baseline of each new stage, every link carries compensating coordinates. Let $L=\lceil2(\eta-1)\rceil$. The high baseline perturbation is $(\eta-1)\zeta_i\mathsf S^+_{i,j}$, where $\mathsf S^+_{i,j}$ has $4a$ eigenvalues $+1$, $4aL$ eigenvalues $-1/L$, and zeros elsewhere; the active high block is its $+1$ eigenspace, which supports $V^+_{i,j}$. The low baseline perturbation is $(\eta^{-1}-1)\zeta_i\mathsf S^-_{i,j}$, where $\mathsf S^-_{i,j}$ has $4a$ eigenvalues of each sign and zeros elsewhere; its $+1$ eigenspace supports $V^-_{i,j}$. All baseline matrices have disjoint supports. At $\zeta_i=1$ the extra coordinates equal $1-(\eta-1)/L\in[1/2,1)$ or $2-\eta^{-1}$. Write $\Xi_i$ for the total baseline coefficient of $\zeta_i$. A separate source $(1-\lambda\zeta_1)I$ has $n_0=\lceil1000\eta a_1J\rceil$ axes, and all other axes stay at the identity. In each stage the extra coordinates recover $\zeta_i$, and the active blocks then recover the interior variables in order. So the columns are independent and $\dim\cU=2qJ$. All perturbations vanish at the origin, the old centre.

\smallskip\noindent\textbf{A profile with nonzero right endpoint.}
We set $\zeta_i=1$ for all $i$. Drop the stage index and use $p_j,u_j,v_j,\alpha$ as in Theorem~\ref{th:sharp}, now with $p_J=\varpi\in[0,\Delta/4]$. The same strictly convex problem has a unique strictly feasible minimizer. It depends continuously on $\varpi$: the Hessian in the interior variables is positive definite, because the squared first-difference form with fixed endpoints is positive definite and $-\ln(1-t^2)$ has positive second derivative, so the implicit function theorem applies at every $\varpi$, endpoints included. The maximum argument of Theorem~\ref{th:sharp} gives $0<p_j\le1/16$ at interior indices. The equations make $U_j=\alpha(u_j)$ decreasing, so $(p_j)$ is convex and $p_{j+1}\le\max\{p_j,\varpi\}$.

We do not yet know that the $u_j$ are positive. With $U^+_j=\max\{U_j,0\}$ and $\Upsilon_j=\max\{U_j,p_{j-1},\varpi\}$ we have $p_{j-1}\le p_j+U^+_j/\omega$ and $U_j\le U_{j+1}+\frac8\omega(\Upsilon_{j+1}+U^+_j/\omega)$, since $\alpha(v)\le2v$ on $[0,1/8]$ and each of $p_{j-1},p_j,p_{j+1}$ is at most $\Upsilon_{j+1}+U^+_j/\omega$. Hence $U^+_j\le(1+8/\omega)\Upsilon_{j+1}/(1-8/\omega^2)$ and $\Upsilon_j\le(1+16/\omega)\Upsilon_{j+1}$ for $\omega\ge16$. This gives $\Upsilon_J\ge\Delta$. Since $\varpi\le\Delta/4$ and $p_{J-1}\le\varpi+U^+_J/\omega$, we get $U_J\ge\Delta$, so all $u_j$ are positive. The bound on $u_1$ from Theorem~\ref{th:sharp} still holds, because $\sum_ju_j=\omega(1/16-\varpi)\le\omega/16$. Thus $u_j<1/2$ and $u_J\ge3\Delta/4$.

\smallskip\noindent\textbf{Balancing before any orientation is chosen.}
Let $\mathcal R_i(\varpi_i)$ be the contribution of stage $i$ to the $\zeta_i$-derivative with the interior variables fixed at the profile. It includes the left endpoint and excludes the source and the preceding stage. We claim $0<\mathcal R_i(\varpi_i)\le20\eta a_iJ$. A high baseline has zero trace derivative, and its barrier derivative is $(\eta-1)\sum_a(1/t-1/\lambda_a)$, where $t=1-(\eta-1)/L$ and $\lambda_a\in[7\eta/8,9\eta/8]$ runs over the $4a_i$ active high eigenvalues; it is positive and at most $8\eta a_i$. A low baseline gives $(1-\eta^{-1})\sum_a(1/\lambda'_a-1/(2-\eta^{-1}))$ over the $4a_i$ active low eigenvalues $\lambda'_a\in[\eta^{-1}/2,3\eta^{-1}/2]$, also positive and at most $8\eta a_i$. The left endpoint adds $2a_i(\alpha(v_1)+\omega U_1)/16\in(0,\eta a_iJ]$. This proves the claim.

For $i<2q$, the contribution of stage $i$ to the $\zeta_{i+1}$-derivative is $-\mathcal W_i(\varpi_i)$ with $\mathcal W_i(\varpi)=2a_i\varpi(\omega U_J-\alpha(v_J))$, because $p_J=\varpi\zeta_{i+1}$ and the interior variables are fixed. Now $v_J=2\varpi+u_J/\omega\le\Delta/2+U_J/\omega$, so $\alpha(v_J)\le2v_J\le(1+2/\omega)U_J$. Hence $\mathcal W_i(0)=0$ and, using $a_i=fa_{i+1}$, $\mathcal W_i(\Delta/4)\ge a_i\omega\Delta^2/4\ge32\eta a_{i+1}J>\mathcal R_{i+1}(\varpi_{i+1})$. Starting from $\varpi_{2q}=0$, choose $\varpi_{2q-1},\ldots,\varpi_1$ in turn by continuity so that $\mathcal W_i(\varpi_i)=\mathcal R_{i+1}(\varpi_{i+1})$. Finally choose $\lambda\in(0,1/4)$ from the source derivative as in Theorem~\ref{th:sharp}, since $n_0/6>\mathcal R_1(\varpi_1)$. All derivatives vanish, and strict convexity identifies the target. The eigenvalue bounds for the active blocks, the extra coordinates and the source give the public box. Only spectra and support relations were used, so all coefficients are fixed before the first call.

\smallskip\noindent\textbf{Private dimensions.}
Reserve for stage $i$ a separate physical space of dimension $n_i=2^qJ(L+3)(4a_i+Q)$. We have $Q+2qJ+2=o(n^{1/3})$, since $Q=O(\beta\ln n)$, $q=o(\ln n)$ and $\beta\le n^{1/4}$; so every $a_i$ exceeds the constraint counts below. For the total, $L+3\le3\eta$, $f\ge2$ and $\sum_ia_i\le2a_1$ give $n_0+\sum_in_i=O(2^q\eta Ja_1)$. For uniformity in $q$, use $J=O(\omega\psi)$ and $f=O(\eta\psi\exp(32J/\omega))$. For an absolute $a_0$ the space is at most $n^{1/3}(a_0\psi)^{2q}\eta^{2q+2}\exp(64qJ/\omega)$. Here $(a_0\psi)^{2q}=n^{o(1)}$ as $\psi\to\infty$; $\eta^{2q+2}\le\beta^{q+1}\le n^{(q+1)/(4q)}\le n^{1/2}$; and $64qJ/\omega\le(\ln n)/32+O(q)$. So the space is $o(n)$.

\smallskip\noindent\textbf{Activation and completion.}
Start stage $1$ at the first call. Switch to a new stage before a call that introduces an unused frame, and after $Q_0$ replies in the current stage; a simultaneous switch counts once. There are at most $q-1$ switches of the first kind and $q$ of the second, so at most $2q$ stages. Earlier frames may be reused. At each switch, complete the outgoing stage as described below before starting the next one.

At activation, the list of frames seen so far, the pending one included, is fixed for the stage. Apply the median compression of Theorem~\ref{th:sharp} in turn to the compressions of the squares of these frames to the private space, each time passing to a subspace of half the dimension rounded down. An earlier scalar compression stays scalar. The final dimension is at least $J(L+3)(4a_i+Q)$. In it allocate, for each link, disjoint supports of dimensions $(L+1)(4a_i+Q)$ and $2(4a_i+Q)$ for the two baseline matrices. Lemma~\ref{l:spectra} gives the prescribed spectra against all recorded residuals, compressed to these supports. So $\Xi_i$ annihilates all earlier residuals.

Within the stage write $V_j=V^+_{i,j}+V^-_{i,j}$ and $V'_j=V^+_{i,j}-V^-_{i,j}$. In the scaled inner product of every frame of the list, $V_j\perp V'_j$ by the scalar compression and equal norms. The column of $\zeta_i$ is $\Xi_i+\eta V'_1/16$ plus the source term $-\lambda I$ if $i=1$, or plus the term $\eta\varpi_{i-1}V_{i-1,J}$ of the preceding stage, where $V_{i-1,J}=V^+_{i-1,J}+V^-_{i-1,J}$. Each interior column is $V_j+V'_{j+1}$.

Choose pair $1$ on its two active eigenspaces against all recorded residuals, and commit the column of $\zeta_i$. On call $j$ of the stage, with frame $\Phi$ and probe $Y$, choose pair $j+1$ so that each of $V^+_{i,j+1},V^-_{i,j+1}$ annihilates all recorded residuals, $\Phi Y\Phi$, and $\Phi^2X\Phi^2$ for every committed column $X$ and for $X=V_j$. There are at most $Q+2qJ+2$ constraints, so Lemma~\ref{l:spectra} with $L=1$ and multiplicity $a_i$ applies in each active space of dimension $4a_i$. The weighted constraints use the full matrices, also across private spaces.

Commit $V_j+V'_{j+1}$ and return the projection onto the congruence by $\Phi$ of the committed span. By induction the unattached $V_j$ annihilates all earlier residuals, so the new column preserves the earlier answers. The new $V_{j+1}$ annihilates $\Phi Y\Phi$, and it is $\Phi$-orthogonal to every committed column, by the weighted constraints and by $V_{j+1}\perp_\Phi V'_{j+1}$. So it annihilates the newest residual too, which restores the invariant.

A stage answers at most $Q_0=J-2$ calls. To complete it, choose all remaining pairs against every recorded residual and add the remaining interior columns. The unused $V_{i,J}$ then annihilates all residuals, which is the entry invariant of the next $\zeta_{i+1}$ column. After the algorithm stops, build every remaining stage in the same way; no compression is needed, since no further reply is given. In the last stage the final pair is chosen during completion, so either sign of $V^-_{2q,J}$ gives the same answers. After division by $\eta^{-1}$ the last low block separates the two targets by at least $2\sqrt{2a_{2q}}\cdot3\Delta/4$ in Frobenius norm. This tends to infinity, since $16J/\omega\le(\ln n)/(128q)+2$ and $a_{2q}\ge n^{1/3}$. As in Theorem~\ref{th:sharp}, no output is near both targets.

Finally, suppose the bound failed with every absolute constant. Then some sequence of instances and algorithms has budgets $o(\beta\ln n)$. A subsequence with bounded $\beta$ contradicts Corollary~\ref{l:boxrates} with $\gamma=1/4$, since that box lies inside the public box. Otherwise $\beta\to\infty$ and $\psi\ge4\ln\beta\to\infty$, and the construction applies. For a public $k$-dimensional physical subspace, compress each $\Phi^2$ to it before the median steps, and form the residuals and weighted constraints in the full space.
\end{proof}

In the linear-algebra model of the paragraph ``Equality products and solves'' in Section~\ref{sec:fixedbox}, count the identity among the frames, so that the hypothesis becomes $(q+1)\ln\beta\le\frac14\ln n$, and allow one more call for the initial right-hand side. The same bound follows from the matched-list simulation, because the private spaces and the source use $o(n)$ axes independently of the calls and leave a fixed common complement.

\subsection{What a prediction must specify}\label{sec:limits}

The hard instances above keep the old centre exact at another parameter. The next result shows that even a known optimum and the whole old central path do not help.

\begin{theorem}[Same optimal point and known old central path]\label{l:face}
The lower bounds of Theorems~\ref{l:box} and~\ref{l:adaptive} hold, up to constant factors in calls and dimension, for a change of objective at a fixed parameter, even when the whole old central path is given and both programs have the same known unique primal optimum $0$. All primal eigenvalues vanish at this optimum.
\end{theorem}

So the difficulty lies in the centre, not in the optimal face: no bound in terms of face changes alone, independent of $n$, can hold for centring.

\begin{proof}
Take a hard instance of order $n$, put $n'=3n$, and use the SDP in the variable $x'=\diag(tI+U,tI_{n'})$ with $U\in\cU$ and $t\in\R$, a linear subspace. The old objective matrix is $I_{n+n'}$; at each parameter $\tau$ the centre is $\tau I_{n+n'}$, the unconstrained minimizer. The new objective matrix at parameter $1$ is $\diag(2I_n,aI_{n'})$ with $a=1-(2n-\tr x_*^{-1})/n'$, where $x_*$ is the unlifted target. Its spectrum, hence $a$, is fixed before the first reply in both constructions, so the new objective gives the algorithm no scalar that depends on orientations chosen after its calls. Since $n'>2n$, $a>0$. Both objective matrices are positive definite, so $0$ is the unique optimum of both programs. The new centre is $\diag(x_*,I_{n'})$: the derivatives along $\cU$ vanish as before, and the derivative in $t$ is $2n-\tr x_*^{-1}+n'(a-1)=0$. The box bounds are unchanged, and the separation persists on the same terminal block.

To simulate a lifted call with frame $\overline\Phi$, let $\iota$ embed the first $n$ axes, and put $\Phi_\iota=\overline\Phi\iota$, $\Phi=(\Phi_\iota^\top\Phi_\iota)^{1/2}$ and $V=\Phi_\iota\Phi^{-1}$, an isometry. The projection onto the scaled copy $\overline\Phi\iota\,\cU\,\iota^\top\overline\Phi=V(\Phi\cU\Phi)V^\top$ is $Y\mapsto V\,\Pi_\Phi(V^\top YV)\,V^\top$, one base call with frame $\Phi$. The full scaled space adds the known direction $\overline\Phi^2$. Subtract from it its projection onto the copy, which is nonzero by linear independence before congruence, and then project onto the resulting orthogonal direction. Two base calls with the same frame suffice, and distinct lifted frames give at most as many base frames. Run the original construction with twice the budget. Both lifted instances have the same transcript and no common near output.
\end{proof}

The optimal face here is a singleton. For a nontrivial bounded face, add a disjoint pair of positive entries with sum two and zero cost: the relative log-barrier centre on the segment and the central entries stay $(1,1)$ at every parameter, so the face has zero projective movement. With block-diagonal frames this costs no extra calls; for dense congruences one more base call per lifted call orthogonalizes the two known scaled directions. Finding the optimum is trivial in these examples; the cost lies in computing a near centre.

\paragraph{Prediction at another parameter.}
An exact centre at another parameter need not control the target box. In the same model, \cite{2701.long-step-matrix-factorizations} gives two indistinguishable targets at a factor-two change of parameter for which every common box has width $\Omega(n^2)$, for all budgets with $Q\ge\sqrt n$ and $q^{1/2}Q^{3/2}=o(n)$ or $q^{3/2}Q^{5/4}=o(n)$; for example $q=O(1)$ and $Q=\widetilde O(\sqrt n)$ do not suffice, nor does $q=O(\ln\ln n)$ at that budget. Factorizations alone admit no unconditional lower bound: $n(n+1)/2$ calls with frame $I$ on a basis of $\mathbb S^n$ determine $\cU$. For a ratio $\lambda>1$ of the two parameters, Lemma~\ref{lem:pathstep} bounds the Bregman distance between the old exact centre and the target by $\nu(\lambda-1)^2/\lambda$, which is small when $\lambda-1$ is small compared with $\nu^{-1/2}$. A prediction made directly for the requested parameter needs no path following, but its error may depend strongly on that parameter.

\subsection{Summary for spectral predictions}\label{sec:specsummary}

We collect the upper bounds of Section~\ref{sec:single} and the lower bounds of this section. For semidefinite programs, $r_1,\dots,r_n$ are the eigenvalues of $d^{-1/2}x_*d^{-1/2}$, and for linear programs $r_i=x_{*,i}/d_i$. So $w^2$ is the width of the smallest box around $d$ that contains the target, and for an exceptional set $S$ of $k$ coordinates or eigenvalues, $K=1+k+\Dg$ with $\Dg=\sum_{i\notin S}E_i$.

\begin{theorem}[Cost of a spectral prediction]\label{th:headline}

For the logarithmic barriers of linear and semidefinite programming, a deterministic algorithm given only $d$ returns a certified near point with one factorization and $O\big(w^2[1+\ln K]\big)$ calls, for every exceptional set $S$. For a public box $\Sigma\preceq x_*\preceq\beta\Sigma$, the prediction $d=\sqrt\beta\,\Sigma$ gives $O(\beta\ln(2n))$. In the deterministic semidefinite projection model, for all sufficiently large $n$ and $64\le\beta\le n^{1/(4q)}$, every algorithm that uses at most $q$ adaptively chosen frames needs $\Omega(\beta\ln n)$ calls on some public box of width $\beta$. If at most $k$ ratios differ from $1$ and all satisfy $|r_i-1|\le\gamma\le1/4$, the same algorithm uses $O\big(1+\ln(1+k\gamma^2)/(1+\ln(1/\gamma))\big)$ calls without knowing $k$ or $\gamma$; this is the algorithm of Corollary~\ref{g:narrow}. In the semidefinite projection model the growing term is necessary as $k\gamma^2\to\infty$, even with a new frame at every call.

\end{theorem}

\begin{proof}
The upper bounds are Theorem~\ref{g:spectral} and Corollaries~\ref{g:onesided} and~\ref{g:narrow}. The lower bound for boxes is Theorem~\ref{l:adaptive} (Theorem~\ref{th:sharp} for $q=1$), and the necessity of the growing term for narrow errors is Corollary~\ref{l:boxrates}.
\end{proof}

The bound improves the box theorem of \cite{2701.long-step-matrix-factorizations}, which uses several frames, to one frame. The lower bounds survive, up to constant factors, when the whole old central path and the new optimal point are known (Theorem~\ref{l:face}). The matching of $O(\beta\ln 2n)$ and $\Omega(\beta\ln n)$ is asymptotic: the explicit thresholds in $n$ are astronomically large.

\section{Changes of constraints, robustness and repeated problems}\label{sec:applications}

We apply the frame tools to changes of a solved program (new cuts, a tighter branching bound, a shifted horizon, a new cost), bound the price of robustness, and treat sequences of programs, where a factorization is reused and predictions are selected or learned. All constants hidden by $O(\cdot)$ in this section are absolute.

\paragraph{Setting.}
We work at the requested parameter $\tau$ and assume that the new centre exists. Let $p$ be an interior point for the original barrier $\phi$ that satisfies the original equations, $p\in x_b+\cU$. Put $f_\tau(x)=\phi(x)+\ip cx/\tau$ and $\norm u_p^2=\ip{\nabla^2\phi(p)u}{u}$. The restricted dual norm of a vector $\zeta$ and the stationarity error of $p$ are
\[
 \norm\zeta_{\cU,p}^*=\sup\big\{\ip\zeta u:\ u\in\cU,\ \norm u_p\le1\big\}
 =\big\|\Pi\,\nabla^2\phi(p)^{-1/2}\zeta\big\|,\qquad
 \eta=\norm{\nabla f_\tau(p)}_{\cU,p}^*,
\]
where $\Pi$ projects onto $\nabla^2\phi(p)^{1/2}\cU$; the identity follows by the change of variables $u\mapsto\nabla^2\phi(p)^{1/2}u$, so each norm costs one call in the frame of $p$. For $\cU=\ker A$ and any multiplier $y$, the norm $\norm{\zeta+A^\top y}_p^*$ is an upper bound without projection. The error $\eta$ vanishes exactly at the original centre. A point only near that centre need not satisfy the equations, which the comparisons below need.

For $x\in x_b+\cU$ write $D=D(x,p)$. Lemma~\ref{lem:sc} gives
\begin{equation}\label{app:sc}
 \norm{x-p}_p,\ \ \norm{\nabla\phi(x)-\nabla\phi(p)}_{\cU,p}^*\ \le\ D+\sqrt D,
\end{equation}
and both are also at most $D+1$, since the restricted norm is at most the unrestricted one.

\subsection{New cuts and tighter branching bounds}

Insert $k$ inequalities with slacks $s_i(x)=t_i-\ip{a_i}x$, each with the barrier $-\ln s_i$ and no linear cost. The new centre $x_*$ minimizes $f_\tau-\sum_i\ln s_i$ on $x_b+\cU$. Let $D=D(x_*,p)$ be its distance to $p$ in the original barrier alone.

\begin{theorem}[Adding inequalities]\label{app:cuts}
Assume $\eta<1$ and $s_i(p)\ge0$ for every cut. Then
\[
 D\le \hat E=\frac{k+\eta}{1-\eta},
\]
with equality $D=k$ when $\eta=0$ and every cut passes through $p$, that is, $s_i(p)=0$. For a single cut put $v=\norm{a_1}_{\cU,p}^*$. If $v=0$, the slack is constant on $x_b+\cU$ and the cut does not change the centre. If $v>0$, put $\gamma=[-s_1(p)]_+/v$ and assume $\eta+\gamma<1$. Then
\[
 D\le \hat E=\frac{(1+\eta)(1+\gamma)}{1-\eta-\gamma}.
\]
\end{theorem}

The new distance depends on the number of cuts and the stationarity error of the old point, not on how far the cuts move the slacks.

\begin{proof}
Stationarity of $f_\tau-\sum_i\ln s_i$ at $x_*$ says that $\nabla f_\tau(x_*)+\sum_ia_i/s_i(x_*)$ is orthogonal to $\cU$. Testing it against $x_*-p\in\cU$ and using $\ip{a_i}{x_*-p}=s_i(p)-s_i(x_*)$ gives $\ip{\nabla f_\tau(x_*)}{x_*-p}=\sum_i(1-s_i(p)/s_i(x_*))$. The linear cost cancels in $D=\ip{\nabla f_\tau(x_*)-\nabla f_\tau(p)}{x_*-p}$, so
\begin{equation}\label{eq:app:cutid}
 D=\sum_i\Big(1-\frac{s_i(p)}{s_i(x_*)}\Big)-\ip{\nabla f_\tau(p)}{x_*-p}
 \le\sum_i\Big(1-\frac{s_i(p)}{s_i(x_*)}\Big)+\eta(D+1),
\end{equation}
where the last step uses $\ip{\nabla f_\tau(p)}{x_*-p}\le\eta\norm{x_*-p}_p$ and~\eqref{app:sc} with the bound $D+1$. If $s_i(p)\ge0$, each term of the sum is at most $1$, so $D\le k+\eta(D+1)$; this is the first bound. If $\eta=0$ and all $s_i(p)=0$, the identity~\eqref{eq:app:cutid} reads $D=k$.

For a single cut, stationarity gives $\nabla f_\tau(x_*)=-a_1/s_1(x_*)$ on $\cU$, so $v/s_1(x_*)=\norm{\nabla f_\tau(x_*)}_{\cU,p}^*$. By the triangle inequality and~\eqref{app:sc}, $v/s_1(x_*)\le\norm{\nabla\phi(x_*)-\nabla\phi(p)}_{\cU,p}^*+\eta\le D+1+\eta$. Hence $1-s_1(p)/s_1(x_*)\le1+\gamma v/s_1(x_*)\le1+\gamma(D+1+\eta)$. Substituting into~\eqref{eq:app:cutid} gives $D(1-\eta-\gamma)\le1+\eta+\gamma(1+\eta)=(1+\eta)(1+\gamma)$.
\end{proof}

\begin{example}
Take the orthant $\R^n_{>0}$ with $\phi(x)=-\sum_i\ln x_i$, no equations ($\cU=\R^n$), $c=\one$ and $\tau=1$. The centre is $p=\one$, so $\eta=0$. Add the cuts $x_i\le1$ for $i\le k$; they pass through $p$. The new centre has $x_i=1$ for $i>k$, and for $i\le k$ it solves $1-1/x+1/(1-x)=0$, that is, $x^2-3x+1=0$, so $x=(3-\sqrt5)/2$. Then $(x-1)^2=x^2-2x+1=x$, and $D=k(1-1/x)(x-1)=k(x-1)^2/x=k$. So the bound $\hat E=k$ of Theorem~\ref{app:cuts} is attained.
\end{example}

A deep cut can move the centre arbitrarily far. Minimizing $x-\ln x$ over $x>0$ gives $p=1$; adding the cut $x>M$ with $M>1$ gives $x_*>M$ and $D=x_*-2+1/x_*>M-2$. Here $\gamma=M-1$, and the hypothesis $\eta+\gamma<1$ fails once $M\ge2$.

\paragraph{Cost of a cut.}
For the orthant barrier, Theorem~\ref{th:finish} with the $k$ new slacks as initial list returns a point passing Lemma~\ref{lem:cert} with one factorization and $O(1+k+\hat E)$ calls, although the prediction violates the new equations.

For a general barrier, frame at $d=(p,d_{\cL})$ with arbitrary positive slack predictions $d_{\cL}$, even for a cut through $p$; this point is interior and need not satisfy the new equations. The original barrier is the trusted block, with error $D\le \hat E$, and the $k$ slacks are the exceptional block. The algorithm of Proposition~\ref{th:unknown} runs the reduced iteration of Section~\ref{sec:support}, tests its iterates by Lemma~\ref{lem:cert} and stops at the first pass. It uses one new factorization and $O(k+(1+\hat E)^2)$ calls, and needs neither $\hat E$ nor the slack ratio. For known $\hat E$, Theorem~\ref{thm:s:general} with $\hat R=2(\hat E+\sqrt{\hat E})$ and $\theta=1/100$ gives explicit constants: $k+3+\lceil1600(\hat E+\sqrt{\hat E})^2\rceil$ calls attain distance $1/100$. This fixed length is only the worst case; the test stops the iteration at the first pass. So at a fixed margin from $\eta+\gamma=1$ a shallow cut costs a constant number of calls, whatever the slack ratio; for $k=1$ the inner equation has a closed form, so the local arithmetic is also independent of the ratio.

\paragraph{Reusing the old factorization.}
Suppose $\Pi$ at $p$ is stored. In the scaled variables $\xi$ of the frame $(p,d_{\cL})$, $\Pi_0=\diag(\Pi,I_k)$ projects onto the original tangent space with free slacks. Write the new equations as $A'\xi=b'$; their slack part is $\diag(d_{\cL})$. For any $\xi_b$ in the extended original affine space, the projection onto the new tangent space and a new feasible offset are
\[
 \Pi'=\Pi_0-\Pi_0A'^\top(A'\Pi_0A'^\top)^{-1}A'\Pi_0,\qquad
 \xi_b'=\xi_b+\Pi_0A'^\top(A'\Pi_0A'^\top)^{-1}(b'-A'\xi_b).
\]
The $k\times k$ matrix $A'\Pi_0A'^\top$ is positive definite: for $y\ne0$ the slack block of $\Pi_0A'^\top y$ is $\diag(d_{\cL})y\ne0$. Substitution gives $A'\Pi'=0$, $(\Pi')^2=\Pi'$ and $A'\xi_b'=b'$, and $\Pi'$ fixes every vector of $\im \Pi_0\cap\ker A'$. The correction lies in $\im \Pi_0A'^\top$, which is orthogonal to $\im \Pi_0\cap\ker A'$ because $\ip{\Pi_0A'^\top y}{u}=\ip{y}{A'u}=0$ there. Computing $\Pi_0A'^\top$ takes $k$ calls, after which only a $k\times k$ matrix is factored, and each application of $\Pi'$ costs one call with $\Pi$ plus matrix--vector work. So one cut at a fixed margin needs no new factorization of the full system and a constant number of calls with the old projection.

\paragraph{An anchor from a passing test.}
A previous passing test supplies a feasible anchor. In its frame let $\xi$ be the tested point, take for $p$ the corrected primal point $\xi-G/2$ of Lemma~\ref{lem:cert}, and use the corrected slack $\sigma+G/2$ as the multiplier witness, so that the stationarity residual at $p$ is $\nabla g(\xi-G/2)+\sigma+G/2$ up to the range of the constraints. With $\rho\le1/11$ the displacement $G/2$ has local norm $\delta\le\rho$ at $\xi$. Integrating the Hessian bound of Lemma~\ref{lem:sc} along the displacement gives $\norm{\nabla g(\xi-G/2)-\nabla g(\xi)}_\xi^*\le\delta/(1-\delta)\le\rho/(1-\rho)$, and the dual correction $G/2$ adds at most $\rho$. Passing to the dual norm at $p$ costs a factor $1/(1-\rho)$, so $\eta\le(\rho+\rho/(1-\rho))/(1-\rho)<1/4$.

\begin{corollary}[Branch tightening]\label{app:branch}
Let the original objective contain one slack barrier $-\ln(s(x)+\Delta)$ with $s(x)=t_0-\ip ax$ and $\Delta>0$, and replace it by $-\ln s(x)$, leaving all other terms unchanged. Assume that $p$ is the exact original centre and that $s(p)\ge0$. Then one new frame and a constant number of calls give a certified near point of the new centre, independently of $\Delta$ and of the old and new slack sizes. If $p$ is feasible with $s(p)\ge0$ and stationarity error $\eta<1$, measured in the old barrier, the same holds at a fixed margin from $\eta=1$.
\end{corollary}

The hypothesis $s(p)\ge0$ says that the old centre satisfies the tighter bound. In branching the new bound usually cuts off the old centre; that case is treated after the proof.

\begin{proof}
Let $f_\tau$ be the old normalized objective, including $-\ln(s+\Delta)$, and let $D_{\rm old}=\ip{\nabla f_\tau(x_*)-\nabla f_\tau(p)}{x_*-p}$ be the symmetric distance in the old barrier. The new objective is $f_\tau+\ln(s+\Delta)-\ln s$, so stationarity gives $\nabla f_\tau(x_*)=-a\Delta/(s_*(s_*+\Delta))$ on $\cU$, with $s_*=s(x_*)$. Since $p$ is the old centre, $\nabla f_\tau(p)$ is orthogonal to $\cU$. Testing on $x_*-p$ and using $\ip a{x_*-p}=s(p)-s_*$ gives
\begin{equation*}
 D_{\rm old}=\frac{\Delta\,(s_*-s(p))}{s_*(s_*+\Delta)}\le\frac{\Delta}{s_*+\Delta}\le1 .
\end{equation*}
Deleting the convex term $-\ln(s+\Delta)$ can only decrease the symmetric distance, so the remaining barrier has distance at most $1$. Take the remaining barrier as the trusted block and the new slack as the only exceptional coordinate, and apply the cost bound above with $k=1$ and $\hat E=1$. For a feasible $p$ with $s(p)\ge0$ and error $\eta$, the same calculation has the additional term $-\ip{\nabla f_\tau(p)}{x_*-p}\le\eta(D_{\rm old}+1)$, hence $D_{\rm old}\le(1+\eta)/(1-\eta)$.
\end{proof}

If $s(p)<0$, the identity in the proof gives $D_{\rm old}=\Delta(s_*+|s(p)|)/(s_*(s_*+\Delta))$, which is unbounded as $s_*\to0$, so the corollary does not extend. Shallow violations are covered by the $\gamma$-bound of Theorem~\ref{app:cuts}. Apply it to the program without the old slack term, with the cut $s\ge0$. If $p$ is the old centre, the gradient of the program without the old term is $\nabla f_\tau(p)-a/(s(p)+\Delta)$, so its stationarity error is $\eta=v/(s(p)+\Delta)$, with $v=\norm a_{\cU,p}^*$ measured in the remaining barrier; also $\gamma=|s(p)|/v$. Whenever $v/(s(p)+\Delta)+|s(p)|/v<1$, the new distance is at most $(1+\eta)(1+\gamma)/(1-\eta-\gamma)$, and the cost bound above applies.

\subsection{Shifted horizons and semidefinite cost changes}

Fix the affine space and the barrier, let $p$ be feasible, and let $\eta$ now be its stationarity error for the new normalized cost. Stationarity at $x_*$ and~\eqref{app:sc} give $D=-\ip{\nabla f_\tau(p)}{x_*-p}\le\eta(D+\sqrt D)$, hence
\begin{equation}\label{app:res}
 D\le \hat E=\Big(\frac{\eta}{1-\eta}\Big)^2\qquad(\eta<1).
\end{equation}
In the frame of $p$ the squared radius is at most $4(\hat E+\sqrt{\hat E})^2$ by~\eqref{eq:frame}, so by Lemma~\ref{lem:core} one factorization and $\lceil100(\hat E+\sqrt{\hat E})^2\rceil$ Halpern iterations attain distance $1/100$; a passing test may stop earlier, and $p$ itself is a near point when $\hat E\le1/100$.

\begin{proposition}[Shifted horizon with a stable correction]\label{app:mpc}
Consider a conic model predictive control problem with stages $j=1,\dots,J$, product barrier $\sum_j\phi_j(x_j)$, fixed $x_0$, and dynamics $U_jx_{j-1}+V_jx_j=t_j$. Shift the previous interior prediction by one stage and append an interior terminal block to obtain $d$, with $d_0=x_0$. Assume that each $V_j$ has a right inverse $V_j^+$ and that, in the stage norms $\norm\cdot_j$ at $d_j$,
\[
 \norm{V_j^+U_ju}_j\le\alpha\norm u_{j-1}\ \ (j\ge2),\qquad
 \Big(\sum_{j=1}^J\norm{V_j^+(t_j-U_jd_{j-1}-V_jd_j)}_j^2\Big)^{1/2}\le\theta_0<1-\alpha,
\]
with $0\le\alpha<1$. Then a forward sweep gives a feasible interior point $p$. Assume moreover that a supplied multiplier has normalized stationarity residuals at $p$ whose stage dual norms at $p_j$ are at most $a_0(\lambda^{j-1}+\lambda^{J-j})$, with $0\le\lambda<1$ and $\bar\eta=2a_0/\sqrt{1-\lambda^2}<1$. Then~\eqref{app:res} holds with $\eta=\bar\eta$, and the iteration count is independent of the horizon $J$.
\end{proposition}

Stable dynamics and residuals that decay away from the two ends of the horizon thus give a warm start whose cost does not grow with the horizon.

\begin{proof}
Set $\Delta_0=0$ and $\Delta_j=V_j^+(t_j-U_jd_{j-1}-V_jd_j-U_j\Delta_{j-1})$, and put $p_j=d_j+\Delta_j$. Then $V_jp_j=t_j-U_j(d_{j-1}+\Delta_{j-1})=t_j-U_jp_{j-1}$, so $p$ satisfies the dynamics. By the triangle inequality $\norm{\Delta_j}_j\le\norm{V_j^+(t_j-U_jd_{j-1}-V_jd_j)}_j+\alpha\norm{\Delta_{j-1}}_{j-1}$. Taking the Euclidean norm over $j$ of the stage norms gives $\norm \Delta_d\le\theta_0+\alpha\norm \Delta_d$, so $\norm \Delta_d\le\theta_0/(1-\alpha)<1$, and $p$ is interior by Lemma~\ref{lem:sc}.

The Hessian of the product barrier at $p$ is block diagonal, so the squared dual norm at $p$ of the residual is the sum of the squared stage dual norms at $p_j$. This bounds the restricted norm $\eta$ from above, as noted in the setting. By the triangle inequality in $\ell_2$ and two geometric series, $\eta\le a_0(\sum_j\lambda^{2(j-1)})^{1/2}+a_0(\sum_j\lambda^{2(J-j)})^{1/2}\le2a_0/\sqrt{1-\lambda^2}=\bar\eta$.
\end{proof}

The conditions are checked for the shifted prediction, and the sweep and residuals are extra work. If the residuals are measured at $d_j$ instead, replace $\bar\eta$ by $\bar\eta/(1-\theta_0/(1-\alpha))$, by the dual Hessian comparison of Lemma~\ref{lem:sc} with $\norm{\Delta_j}_j\le\theta_0/(1-\alpha)$. If instead the terminal block consists of $k$ unpredicted orthant coordinates and the shifted stages satisfy $D(d_j,x_{*,j})\le a_0\lambda^{j-1}$, then the one-frame elimination bound of Proposition~\ref{th:unknown} applies with trusted error at most $a_0/(1-\lambda)$, and the shifted frame need not satisfy the dynamics.

\begin{proposition}[Semidefinite cost paths]\label{app:sdp}
Fix the affine constraints, with tangent space $\cU$, and the barrier $-\ln\det x$. Let $x_\tau$ be the exact centre for cost $c$ and parameter $\tau$, and change them to $c'$ and $\tau'$. Put
\[
 \eta=\Big\|\Pi_{x_\tau^{-1/2}\cU x_\tau^{-1/2}}\big[x_\tau^{1/2}(c'/\tau'-c/\tau)x_\tau^{1/2}\big]\Big\|_F .
\]
If $\eta<1$, then~\eqref{app:res} and its iteration bound hold in the frame of $x_\tau$. Any upper bound on $\eta$ may replace it.
\end{proposition}

In particular a rank-one change $a\,uu^\top$ of the cost at fixed $\tau$ has $\eta\le|a|\,u^\top x_\tau u/\tau$, so the cost of the update depends only on the size of the change in the metric of the old centre.

\begin{proof}
Old stationarity says that $\nabla\phi(x_\tau)+c/\tau$ is orthogonal to $\cU$, so the new gradient $\nabla\phi(x_\tau)+c'/\tau'$ has the same restricted norm as $c'/\tau'-c/\tau$. The Hessian of $-\ln\det$ at $x_\tau$ maps $y$ to $x_\tau^{-1}yx_\tau^{-1}$; its square root acts by congruence with $x_\tau^{-1/2}$ and the inverse square root by congruence with $x_\tau^{1/2}$. So the displayed quantity is the restricted dual norm of the new gradient. For $c'-c=a\,uu^\top$ and $\tau'=\tau$, dropping the projection gives $\eta\le|a|\,\norm{x_\tau^{1/2}uu^\top x_\tau^{1/2}}_F/\tau=|a|\,u^\top x_\tau u/\tau$. A feasible old point with stationarity error $\eta_0$ in place of $x_\tau$ gives $\eta+\eta_0$ by the triangle inequality.
\end{proof}

\subsection{Robustness and the price of additional frames}\label{sec:robust}

We trade the two resources against each other. A fresh frame costs one factorization; a constant number of calls includes computing the offset. The prediction-free method below starts from a supplied near point at a larger parameter.

\begin{theorem}[Decreasing budgets]\label{r:decreasing}
Let $d$ be a prediction with $D_\tau(d)\le \Delta$ for a known $\Delta\ge3$. A method that returns a point passing Lemma~\ref{lem:cert} uses $O(1+\ln(1+\ln \Delta))$ factorizations and $O(\Delta)$ calls in total. Suppose instead that the barrier is a self-concordant barrier on a trusted block plus the logarithmic barrier on a known set of $k$ orthant coordinates, and that $\Delta\ge3$ bounds the trusted error alone. Then the same number of factorizations and $O(\Delta+k[1+\ln(1+\ln \Delta)])$ calls suffice, with small systems charged as in Section~\ref{sec:support}.
\end{theorem}

The total number of calls stays linear in the error, as for a single frame, while the number of frames grows only doubly logarithmically.

\begin{proof}
Put $J=\lceil\log_2(1+\log_2\Delta)\rceil$ and run rounds $j=0,\dots,J-1$ with budgets $T_j=\lceil128\,\Delta_j\rceil$, where $\Delta_j=\Delta2^{-j}$. Each round frames at the previous output and runs $T_j$ Halpern steps. Let $D_j$ be the distance at the start of round $j$, so $D_0\le \Delta$. Without elimination, \eqref{eq:frame} and Lemma~\ref{lem:core} give $D_{j+1}\le(D_j+\sqrt{D_j})^2/(T_j+1)\le2(D_j^2+D_j)/(T_j+1)$. With elimination, $D_j$ is the trusted distance. The exceptional frame coordinates are reset to their original predictions, and the reduced Halpern iteration runs with inner tolerance $1/[64(4\Delta+2)(T_j+1)]$ in Lemma~\ref{lem:s:ell}. If $D_j\le \Delta$, the trusted radius satisfies $R_{\cL^c}\le2(\Delta+\sqrt \Delta)\le4\Delta$, and the comparison of exact and computed iterates in the proof of Theorem~\ref{thm:s:general}, with $\hat R=4\Delta$, adds at most $(4\Delta+1)T_j/[64(4\Delta+2)(T_j+1)]<1/64$. So the same bound holds with an additional $1/64$. The exceptional block needs no accuracy between rounds.

For $j<J$ we have $2^j<1+\log_2\Delta\le \Delta$, hence $\Delta_j>1$. By $T_j+1\ge128\Delta_j$: if $D_j\le1$ then $D_{j+1}\le 2/64+1/64<1$. Otherwise $D_j^2+D_j\le2D_j^2$ and $D_{j+1}\le D_j^2/(32\Delta_j)+1/64$. If moreover $D_{j+1}>1$, then $\tfrac{63}{64}D_{j+1}\le D_j^2/(32\Delta_j)$, so $D_{j+1}\le D_j^2/(16\Delta_j)$. While all distances exceed one, induction gives $D_j/\Delta_j\le8^{-(2^j-1)}$: the case $j=0$ is $D_0\le \Delta$, and $D_{j+1}/\Delta_{j+1}\le(D_j/\Delta_j)^2/8$. This also confirms $D_j\le \Delta$. At $j=J$, since $2^J-1\ge\log_2\Delta$, it gives $D_J\le \Delta_J8^{-\log_2\Delta}=\Delta_J\Delta^{-3}\le \Delta^{-2}<1$. In every case the final distance is at most one. The budgets sum to $O(\Delta)+J=O(\Delta)$.

To finish, reach distance $10^{-4}$: with elimination by Theorem~\ref{thm:s:general} with $\hat R=4$ and $\theta=10^{-4}$, valid since $R_{\cL^c}\le2(1+1)=4$ for trusted distance at most one; without it by $10^5$ Halpern steps in a fresh frame, since then $R\le4$ and Lemma~\ref{lem:core} gives distance at most $16/(4\cdot10^5)$. Then frame at the output and test $z_0$. The Hessian there is the identity, so $\rho(z_0)=\norm{G(z_0)}\le2R\le4(10^{-4}+10^{-2})<1/11$. In particular a near point of the full barrier is certified with a constant number of fresh frames and calls. In the reduced rounds Lemma~\ref{lem:s:ell} applies at every call with the given tolerance and the root bound~\eqref{eq:s:size}, using that every input of the reduced map lies within distance $4\Delta+1$ of $z_{*,\cL^c}$. The $k$ stored columns are read once per reduced frame, which gives the term $k[1+\ln(1+\ln \Delta)]$.
\end{proof}

For an arbitrary original barrier and $k$ cuts with $s_i(p)\ge0$ at the exact old centre, Theorem~\ref{app:cuts} gives trusted error at most $k$. Theorem~\ref{r:decreasing} with $\Delta=3+k$ then uses $O(1+\ln(1+\ln(3+k)))$ frames with $O(1+k)$ calls each. The error of the slack predictions enters only the small systems, logarithmically, and not the number of calls.

The next lemma bounds how far the central path moves when the parameter shrinks by a fixed factor.

\begin{lemma}[One step along the central path]\label{lem:pathstep}
Let $\lambda>1$ and $\tau'>0$, and let $x$ and $y$ be the centres of the same program at the parameters $\tau'$ and $\tau'/\lambda$. Then
\[
 D(x,y)\le\nu\,\frac{(\lambda-1)^2}{\lambda}.
\]
\end{lemma}

So a step with $\lambda=1+\nu^{-1/2}$ moves the centre by a symmetric Bregman distance below one.

\begin{proof}
Put $\psi(t)=\phi(x+t(y-x))$ for $t\in[0,1]$. The centres satisfy $\nabla\phi(x)+c/\tau'\perp\cU$ and $\nabla\phi(y)+\lambda c/\tau'\perp\cU$, and $y-x\in\cU$. So $\psi'(0)=-\ip c{y-x}/\tau'$ and $\psi'(1)=\lambda\psi'(0)$, and
\[
 D(x,y)=\psi'(1)-\psi'(0)=(\lambda-1)\psi'(0).
\]
If $D(x,y)=0$ there is nothing to prove. Otherwise $D(x,y)>0$, so $\psi'(0)>0$, and $\psi'$ is positive on $[0,1]$ because it is nondecreasing. The barrier inequality $\psi''\ge(\psi')^2/\nu$ says that $1/\psi'$ has derivative at most $-1/\nu$, so $1/\psi'(0)-1/\psi'(1)\ge1/\nu$. With $\psi'(1)=\lambda\psi'(0)$ this reads $(1-1/\lambda)/\psi'(0)\ge1/\nu$, that is, $\psi'(0)\le\nu(1-1/\lambda)$. Hence $D(x,y)=(\lambda-1)\psi'(0)\le\nu(\lambda-1)(1-1/\lambda)=\nu(\lambda-1)^2/\lambda$.
\end{proof}

\begin{proposition}[A certified prediction-free budget]\label{r:cold}
Let a near point at parameter $\tau_0\ge\tau$ be given for the same program. Put $\lambda_0=1+\ln\nu$, $\Delta=\max\{3,\lambda_0\nu\}$ and $L_c=1+\lceil\ln(\tau_0/\tau)/\ln\lambda_0\rceil$. A method without prediction returns a certified near point of $x_\tau$ with
\[
 \mathsf F_c=O\big(L_c[1+\ln(1+\ln \Delta)]\big)\ \text{factorizations and}\qquad \Q_c=O(L_c\Delta)\ \text{calls}.
\]
In particular $\mathsf F_c=O(1+\ln(1+\ln\nu)+\ln(\tau_0/\tau))$.
\end{proposition}

This is the benchmark for the safeguard below: a short-step path-following method recast in frames.

\begin{proof}
Let $x$ and $y$ be the centres at $\tau'$ and $\tau'/\lambda$ with $1\le\lambda\le\lambda_0$. By Lemma~\ref{lem:pathstep} (trivially for $\lambda=1$), $D(x,y)\le\nu(\lambda-1)^2/\lambda\le\nu(\lambda-1)<\lambda_0\nu\le \Delta$.

Let $d$ be near $x$. By Lemma~\ref{lem:sc}, $\norm{d-x}_d$ and the dual gradient difference are at most $0.11$, and norms at $d$ and at $x$ differ by a factor at most $1/0.89$. So the Minty distance to the target $y$ in the frame of $d$ is at most $0.22+2(\Delta+\sqrt \Delta)/0.89\le5\Delta$. A first run of $\lceil128\Delta\rceil$ Halpern steps gives distance at most $25\Delta^2/(512\Delta)<\Delta$ by Lemma~\ref{lem:core}. Theorem~\ref{r:decreasing} then gives a certified near point of $y$. Repeat with ratio $\lambda_0$, truncating the last ratio, and certify directly if $\tau_0=\tau$. There are at most $L_c$ stages. For the last claim, $\ln \Delta\le\ln\nu+\ln(1+\ln\nu)\le2\ln\nu$, so $1+\ln(1+\ln \Delta)\le1+\ln2+\ln\lambda_0$, and the ratio $(1+\ln(1+\ln \Delta))/\ln\lambda_0$ is bounded by an absolute constant because $\nu\ge3$.
\end{proof}

\begin{theorem}[Safeguarded predictions]\label{r:safe}
Let a prediction-free method certify its output with at most $\mathsf F_c$ factorizations and $\Q_c$ calls, where $\mathsf F_c,\Q_c\ge1$ are known integers. Let a one-frame method certify its output from a prediction and take $\Q_p$ calls, with $\Q_p=\infty$ allowed. There is a method that uses
\[
 \Q\le\begin{cases}\Q_p,&\Q_p\le\Q_c,\\ 2\Q_c,&\Q_p>\Q_c,\end{cases}
 \qquad
 \mathsf F\le1+\mathsf F_c\,\one_{\{\Q_p>\Q_c\}} .
\]
In particular $\Q\le2\min\{\Q_p,\Q_c\}$. The method needs no error parameter.
\end{theorem}

A prediction therefore never costs more than twice the prediction-free budget, and a good prediction is used at full benefit; this is the competitive use of a warm start in the sense of \cite{SB24}, here for both factorizations and calls.

\begin{proof}
Run the guided method for at most $\Q_c$ calls and accept only a certified output. If it fails, run the prediction-free method from its own start. If $\Q_p\le\Q_c$, the first run finishes with $\Q_p$ calls and one factorization. Otherwise the two runs use at most $\Q_c+\Q_c$ calls and $1+\mathsf F_c$ factorizations. The argument holds pathwise for a randomized guided method. Invalid or missing predictions go directly to the fallback. We count calls with $\Pi$, with a fresh offset charged when needed.
\end{proof}

The bound $\min\{\Q_p,2\Q_c\}$ does not hold in general: if $\Q_c<\Q_p<2\Q_c$, the first run can fail after $\Q_c$ calls and the fallback can take $\Q_c$ more. A constant number of guided methods in one frame can be interleaved at a constant loss. If local nonlinear solves can be expensive, cap their work too before the fallback; interleaving by elementary priced operations gives twice the smaller priced total for any single scalar price, but not the cheapest local work and the fewest calls at once.

For unknown $E=D_\tau(d)$, Theorem~\ref{th:finish} with an empty list gives $O(1+E)$ calls in one frame on the orthant, and Proposition~\ref{g:blocks} with one block gives $O((1+E)^2)$ for general barriers. Restarting Theorem~\ref{r:decreasing} from the same anchor with $\Delta=3,6,12,\dots$, accepting only by the final test, gives $O(1+E)$ calls and $O(\ln(2+E)[1+\ln(1+\ln(3+E))])$ frames. Capping both resources at their prediction-free budgets before the fallback costs at most twice each budget and keeps the guided bound when both budgets suffice. Whether both resources can be constant-competitive at once against all multi-frame methods is open.

\subsection{Repeated problems and learned predictions}\label{sec:learning}

\paragraph{Reusing a stored factorization.}
Consider $J$ orthant or semidefinite programs with a fixed tangent space $\cU$ and varying offsets, costs or parameters. The projection at a fixed frame is then the same for all of them; we assume that each new offset costs $O(1)$ calls. Let $x_t$ be the requested centres and
\[
 \delta_{\mathrm T}(x,y)=\inf\{a\ge0:\ e^{-a}x\preceq y\preceq e^ax\},\qquad
 V=\sum_{t=2}^{J}\delta_{\mathrm T}(x_{t-1},x_t),
\]
with diagonal matrices for the orthant. Composing order bounds gives the triangle inequality. A near point $y$ of $x$ has $\delta_{\mathrm T}(x,y)\le1/10$, because every relative eigenvalue $r$ satisfies $(\ln r)^2\le r+1/r-2\le1/100$.

\begin{theorem}[Changes of the stored frame]\label{g:cache}
Let a near point of $x_1$ be given and let $\vartheta>0$. The sequence can be served with at most $1+2V/\vartheta$ factorizations, including the first stored factorization. Each program after the first takes $O(e^{2\vartheta}\ln(2n))$ calls, plus $O(e^{2\delta_{\mathrm T}(x_{t-1},x_t)}\ln(2n))$ at a refresh at time $t$. No distance and no value of $V$ is needed as input.
\end{theorem}

The number of factorizations is thus governed by the total drift of the centres in the Thompson metric, and not by the number of programs.

\begin{proof}
Store the last returned point and, separately, the projection at an anchor $d$ that was near $x_{t_0}$ when stored; initially $t_0=1$. At time $t$, run Lemma~\ref{g:clip} in the frame of $d$ with the spectral set of Theorem~\ref{g:spectral}, $W=e^{2(\vartheta+1/10)}$, $\widehat R=\sqrt{nW}$ and the budgets of that lemma, and test the result by Lemma~\ref{lem:cert}. If the test passes, keep the projection. If it fails, run Theorem~\ref{g:spectral} with the last returned point as prediction, store a fresh projection at the new certified point, and set $t_0=t$.

If the drift from $t_0$ to $t$ is at most $\vartheta$, then $\delta_{\mathrm T}(d,x_t)\le\vartheta+1/10$ by the triangle inequality. Since $w=e^{\delta_{\mathrm T}(d,x_t)}$ for every prediction $d$, the target lies in the spectral set, and $R^2\le nw^2\le\widehat R^2$. So Lemma~\ref{g:clip} applies and the trial passes, at cost $O(W[1+\ln n])$. Consequently a failure at $t$ means drift larger than $\vartheta$ on the transitions from $t_0$ to $t$, and these intervals are disjoint from those charged at earlier failures. There are at most $V/\vartheta$ failures, each costing two factorizations. At a refresh the prediction is near $x_{t-1}$, so its $w^2$ is at most $e^{2\delta_{\mathrm T}(x_{t-1},x_t)+1/5}$, and Theorem~\ref{g:spectral} with $R^2\le nw^2$ gives the stated extra calls.
\end{proof}

For a grid $\mathcal G$ of parameters, keep one state per grid point; with $V_\tau$ the drift at grid point $\tau$, the count is at most $|\mathcal G|+2\sum_{\tau\in\mathcal G}V_\tau/\vartheta$ once initial near points are supplied, and each grid point may be updated on demand. A change of $\cU$ invalidates the stored projection, but the returned point is still a prediction, at the price of one new frame.

\begin{corollary}[Drift up to scale]\label{th:hilbert}
Let $\delta_{\mathrm H}(x,y)$ be the logarithm of the ratio of the largest to the smallest eigenvalue of $x^{-1/2}yx^{-1/2}$, and put $V_{\rm H}=\sum_{t=2}^J\delta_{\mathrm H}(x_{t-1},x_t)$ and $\Delta_t=\delta_{\mathrm H}(x_{t-1},x_t)$. Under the assumptions of Theorem~\ref{g:cache}, at most $1+2V_{\rm H}/\vartheta$ factorizations suffice, with $O(e^\vartheta(1+\vartheta)\ln(2n))$ calls per program and an additional $O(e^{\Delta_t}(1+\Delta_t)\ln(2n))$ at a refresh at time $t$.
\end{corollary}

A common rescaling of all centres does not count as drift here.

\begin{proof}
Composing lower and upper order bounds proves the triangle inequality for $\delta_{\mathrm H}$, and a near point has $\delta_{\mathrm H}\le1/5$. At the stored anchor use the known-width trial of Corollary~\ref{g:projective} with width guess $e^{\vartheta+1/5}$, trying both scale candidates and the prescribed shifts; all of them use the stored projection. A failure means drift larger than $\vartheta$ in $\delta_{\mathrm H}$ since the last refresh. At a failure use the adaptive version of that corollary at the last output, then store a fresh projection, and apply the disjoint-interval argument of Theorem~\ref{g:cache}. The argument applies separately at each stored grid point.
\end{proof}

\paragraph{Online selection with a capped cost.}
Following the template of learned predictions \cite{DILMV21,SO22}, we select among prediction rules online and learn them from data. An instance $\omega$ contains the history and the features seen before a prediction is chosen. Fix a certified fallback that uses at most $\Q_c(\omega)\ge1$ calls, with this integer known to the algorithm. Run Theorem~\ref{g:spectral} for at most $\Q_c$ calls and invoke the fallback if it does not certify; this adds at most one factorization. With $\Q$ the calls actually used, the normalized cost is $\ell=\Q/(2\Q_c)\in[0,1]$ by Theorem~\ref{r:safe}. Factorizations can be priced into any known bounded cost instead.

The next proof is the importance-weighted exponential update for adversarial bandits \cite{ACFS02}.

\begin{theorem}[Bandit selection]\label{g:bandit}
Let $n_r\ge2$ prediction rules propose points in each of $J$ rounds, and let $\ell_t(i)$ be the capped cost of rule $i$ in round $t$. Assume that all $n_r$ costs of round $t$ are fixed before the random choice $i_t$ of that round, possibly as functions of earlier choices and observations, and that only $\ell_t(i_t)$ is observed. For known $J$ there is a selection rule with
\[
 \E\sum_{t=1}^J\big(\ell_t(i_t)-\ell_t(i)\big)\le\sqrt{2Jn_r\ln n_r}
\]
for every fixed rule $i$. For unknown $J$, the doubling trick gives the bound $(2+\sqrt2)\sqrt{2Jn_r\ln n_r}$.
\end{theorem}

The comparison is on the realized sequence of instances; for a fixed cost sequence it is with the best rule in hindsight.

\begin{proof}
Start with weights $u_{1,j}=1$. In round $t$ draw $i_t=j$ with probability $p_{t,j}=u_{t,j}/U_t$, where $U_t=\sum_iu_{t,i}$, and set
\[
 \hat\ell_{t,j}=\frac{\one_{\{i_t=j\}}\,\ell_t(i_t)}{p_{t,j}},\qquad
 u_{t+1,j}=u_{t,j}\exp(-\lambda\hat\ell_{t,j}),
\]
with step size $\lambda>0$. The weights stay positive. By $e^{-v}\le1-v+v^2/2$ for $v\ge0$ and $\ln v\le v-1$, $\ln(U_{t+1}/U_t)=\ln\sum_jp_{t,j}e^{-\lambda\hat\ell_{t,j}}\le-\lambda\sum_jp_{t,j}\hat\ell_{t,j}+\frac{\lambda^2}2\sum_jp_{t,j}\hat\ell_{t,j}^2$. Summing over $t$, and bounding $\ln U_{J+1}\ge\ln u_{J+1,i}=-\lambda\sum_t\hat\ell_{t,i}$ and $\ln U_1=\ln n_r$, gives
\[
 \sum_t\Big(\sum_jp_{t,j}\hat\ell_{t,j}-\hat\ell_{t,i}\Big)
 \le\frac{\ln n_r}{\lambda}+\frac\lambda2\sum_{t,j}p_{t,j}\hat\ell_{t,j}^2 .
\]
Given the past and the costs of round $t$, each estimate is unbiased, $\E\sum_jp_{t,j}\hat\ell_{t,j}=\E\,\ell_t(i_t)$, and $\E\sum_jp_{t,j}\hat\ell_{t,j}^2=\sum_j\ell_t(j)^2\le n_r$. Taking expectations gives regret at most $\ln n_r/\lambda+\lambda Jn_r/2$, and $\lambda=\sqrt{2\ln n_r/(Jn_r)}$ gives $\sqrt{2Jn_r\ln n_r}$. For unknown $J$, restart the method at rounds $2^a$, $a=0,1,\dots$, with horizon $2^a$. The regret against $i$ is at most the sum of the epoch regrets, $\sum_{a\le\log_2J}\sqrt{2\cdot2^an_r\ln n_r}\le\frac{\sqrt2}{\sqrt2-1}\sqrt{2Jn_r\ln n_r}$, and $\sqrt2/(\sqrt2-1)=2+\sqrt2$.
\end{proof}

\paragraph{Learning a bound on the cost.}
For a rule $f$ that predicts $d=f(\omega)$, define the surrogate, computed from a labelled target,
\[
 \bar\ell_f(\omega)=\min\Big\{1,\ \frac{\alpha_{\rm sp}w^2}{\Q_c(\omega)}\big[1+\log_+(R^2/w^2)\big]\Big\},
\]
where $w$ and $R$ are as in Theorem~\ref{g:spectral} and $\alpha_{\rm sp}$ is an absolute constant that dominates the constant of that theorem. Then $\ell_f\le\bar\ell_f$ pointwise: if the uncapped term is below one, the guided run finishes within its budget, and otherwise $\ell_f\le1$. For the basic dyadic algorithm, counting map evaluations, $\alpha_{\rm sp}=2000$ suffices. Indeed, by $\widehat R\le32R$ the trial at $W$ costs at most $110W(1+\log_+(R^2/W))$, and summing as in Proposition~\ref{g:adaptive} up to the last trial, which has $W<2w^2$, gives less than $750\,w^2(1+\log_+(R^2/w^2))$.

Let $\mathcal F$ be a class of prediction rules. Assume that the sets $\{(\omega,u):\bar\ell_f(\omega)>u\}$, $f\in\mathcal F$, form a class of VC dimension at most $P$; equivalently, the composed surrogate costs have pseudo-dimension at most $P$. This is an assumption on the costs: a bound for the coordinates of the predictors alone does not imply it. Assume also that the functions and suprema involved are measurable, for instance for a countable class. The guarantee is in the PAC framework for algorithm selection \cite{GR17}.

\begin{theorem}[Learning from labelled instances]\label{g:learn}
Let $\mathcal D$ be a distribution of labelled instances and $\mathcal D_J$ the empirical distribution of $J$ independent samples. Let $\widehat f$ satisfy $\mathcal D_J\bar\ell_{\widehat f}\le\inf_f\mathcal D_J\bar\ell_f+\delta$. For $0<\zeta<1$ put
\[
 \cN=\sum_{j=0}^{\min\{P,2J^2\}}\binom{2J^2}{j},\qquad
 a_J=\frac2J+\sqrt{\frac8J\ln\frac{4\cN}{\zeta}}.
\]
With probability at least $1-\zeta$ over the samples, the expected normalized cost on a fresh instance satisfies
\[
 \mathcal D\ell_{\widehat f}\le\inf_{f\in\mathcal F}\mathcal D\bar\ell_f+\delta+2a_J .
\]
The expectation over the samples adds at most $\zeta$. For a constant budget $\Q_c$, multiplying by $2\Q_c$ bounds the expected number of calls.
\end{theorem}

Since $\ln \cN=O(P\ln(2J))$, the excess cost decays like $\sqrt{P\ln(2J)/J}$ up to the optimization slack $\delta$.

\begin{proof}
Round each surrogate to $\tilde\ell_f=J^{-1}\sum_{j=1}^J\one_{\{\bar\ell_f>j/J\}}$; the pointwise error is at most $1/J$. On $2J$ instances the vector of rounded values is determined by the labels of the $2J^2$ instance--threshold pairs, so at most $\cN$ vectors occur. To prove this count, split the traces of a binary class of VC dimension at most $P$ on $t$ points by their last bit. The two families of prefixes have a union of dimension at most $P$ and an intersection of dimension at most $P-1$, since a set shattered by the intersection stays shattered by the class after adding the last point. The number of traces is the sum of the sizes of the union and the intersection, and induction with Pascal's identity gives $\sum_{j=0}^{\min\{P,t\}}\binom tj$; for $P=0$ or $t=0$ there is at most one trace.

Let $a=a_J-2/J$ and draw an independent ghost sample with empirical distribution $\mathcal D_J'$. Suppose $\sup_f|(\mathcal D_J-\mathcal D)\tilde\ell_f|>a$, and fix a witnessing rule given the first sample. Its ghost mean differs from $\mathcal D\tilde\ell_f$ by at most $a/2$ with probability at least $1-1/(Ja^2)\ge1/2$, by Chebyshev's inequality with variance at most $1/(4J)$ and $Ja^2\ge8\ln4>2$. So the first event has probability at most twice that of $\sup_f|(\mathcal D_J-\mathcal D_J')\tilde\ell_f|>a/2$.

This probability does not change if each pair of observations is swapped independently with probability $1/2$. Given the unordered pairs, each fixed difference of means is $J^{-1}\sum_i\varsigma_iv_i$ with independent uniform signs and $|v_i|\le1$. By $\cosh x\le e^{x^2/2}$ and the exponential Markov inequality, its two-sided tail at $a/2$ is at most $2\exp(-Ja^2/8)$. A union bound over the at most $\cN$ rounded vectors and the ghost factor give failure probability at most $4\cN\exp(-Ja^2/8)=\zeta$. Returning to the unrounded surrogates gives $\sup_f|(\mathcal D_J-\mathcal D)\bar\ell_f|\le a_J$. Apply this twice to the empirical minimization inequality and use $\ell_{\widehat f}\le\bar\ell_{\widehat f}$.
\end{proof}

Training needs labels or another way to evaluate the surrogate, and the theorem does not bound the cost of computing the empirical minimizer.

\begin{corollary}[An explicit learnable family]\label{th:loglinear}
For orthant programs with at most $n$ coordinates and features $v_i(\omega)\in\R^L$, let $f_\theta(\omega)_i=\exp(\ip\theta{v_i(\omega)})$ for $\theta\in\R^L$. Theorem~\ref{g:learn} applies to the surrogate
\[
 \bar\ell'_\theta=\min\big\{1,\ \alpha_{\rm sp}w_\theta^2(1+\ln n)/\Q_c\big\},
\]
where $\ln w_\theta=\max_i|\ip\theta{v_i(\omega)}-\ln x_{*,i}|$; it dominates $\bar\ell_{f_\theta}$, and $P\le(L+1)\max\{4,2\log_2(2en)\}=O((L+1)\ln(2n))$.
\end{corollary}

So log-linear predictions of the centre are learnable from a number of samples that grows only logarithmically with the dimension; the statement concerns sample complexity only.

\begin{proof}
Since $w=w_\theta$ for the prediction $f_\theta(\omega)$ and $R^2\le nw^2$, we have $\bar\ell'_\theta\ge\bar\ell_{f_\theta}$. Fix a labelled instance and a threshold $u$. For $u\ge1$ or $u\le0$ membership in the strict subgraph is constant. For $u\in(0,1)$ it is the condition $\ln w_\theta>c$ with $c=\tfrac12\ln(u\Q_c/(\alpha_{\rm sp}(1+\ln n)))$, which is constant if $c<0$ and otherwise is the disjunction of the $2n$ strict affine inequalities $\pm(\ip\theta{v_i}-\ln x_{*,i})>c$. Each of them is a strict homogeneous halfspace condition $\ip{(\theta,1)}{y}>0$ for a vector $y\in\R^{L+1}$. So on $Z$ pairs the labels are determined by the labels of homogeneous halfspaces on at most $2nZ$ vectors of $\R^{L+1}$.

Homogeneous halfspaces in $\R^{L+1}$ have VC dimension at most $L+1$. Indeed, $L+2$ vectors satisfy a linear dependence $\sum_k\alpha_ky_k=0$, oriented so that some $\alpha_k>0$. The labelling that is positive exactly where $\alpha_k>0$ is impossible: for a normal $\theta'$ realizing it, $\sum_k\alpha_k\ip{\theta'}{y_k}$ would be strictly positive, but it is zero.

If $Z\ge L+1$ pairs are shattered, the counting bound in the proof of Theorem~\ref{g:learn} gives $2^Z\le(2enZ/(L+1))^{L+1}$. To see this, multiply $\sum_{j\le L+1}\binom tj$ with $t=2nZ$ by $((L+1)/t)^{L+1}$ and bound the result by $(1+(L+1)/t)^t\le e^{L+1}$. With $a=Z/(L+1)$ this reads $a\ln2\le\ln(2en)+\ln a$. For $a\ge4$ we have $\ln a\le a(\ln2)/2$, hence $a\le2\log_2(2en)$. This proves the bound on $P$.
\end{proof}

\section{Discussion and open problems}\label{sec:discussion}

The error of a prediction for an interior-point method is not one number. A prediction can be wrong in a few coordinates by huge factors and right everywhere else, and the cost of using it depends on what else the algorithm knows. With a list of the bad coordinates, the cost is linear in their number and independent of how bad they are. With a condition bound and no list, a warm start finds its switches with a logarithmic number of calls. With neither, one hidden exchange can cost almost linearly many calls in the dimension. Being correct on every input without a condition bound has its own price, $\Omega(\min\{k,\ln w\})$.

\paragraph{Scope of the bounds.}
All theorems are asymptotic. The warm-start constants are polynomial in the condition parameter, of degree $10$ in Theorem~\ref{th:warm} and $25$ in Theorem~\ref{th:logwarm}, and they exceed the trivial bound of $n$ calls at moderate sizes. The small-parameter condition of Theorem~\ref{th:lead} holds in the terminal phase of a run; on the family of Figure~\ref{fig:profile} the threshold $\mu^2/(32\Lambda\sqrt n)$ lies between $4\cdot10^{-12}$ and $2\cdot10^{-8}$ on sixteen measured instances. The one-factorization bound of Theorem~\ref{th:headline} is linear in $w^2$ and pays for small spreads. The $\Omega(\beta\ln n)$ bounds for semidefinite programs hold only for astronomically large $n$. We count calls, not elapsed time; the small systems are nonlinear, and greedy selections and positivity repairs are sequential. Arithmetic is exact. In floating point the elimination solver needs about $2\log_2 w$ bits for exceptional ratios up to $w$, and the certificate test needs rounding errors well below $1/(11w^2)$ (Section~\ref{sec:support}).

\paragraph{Open problems.}
\begin{enumerate}
\item \emph{Randomized detection.} One Gaussian projection defeats the instances of Theorem~\ref{th:super}. Is there a randomized algorithm that locates $k$ two-sided errors with $O(K\,\mathrm{polylog}\,w)$ calls when the trusted coordinates carry a nonzero error?
\item \emph{The right condition.} Theorem~\ref{th:lead} uses $\kappa=\max\{\mu^{-1},M_0,\Lambda\}$, which is not invariant under column scaling, while the iteration and its rates are. What is the weakest scale-invariant condition under which a logarithmic number of calls suffices, and what is the true polynomial dependence on it? A lower bound with polynomial dependence on $\kappa$ inside the small-parameter range is open.
\item \emph{Beyond the terminal phase.} Can the exchange be made to work at larger $\tau$, where the central path has not yet settled on the optimal supports?
\item \emph{Explicit input and precision.} The lower bounds allow only products with the projection. With explicit access to $A$, or to entries of the factors, the picture may change, as it does for the box theorem in \cite{2701.long-step-matrix-factorizations}. A bit-complexity version of the certified algorithms is also open.
\item \emph{Cones.} The exchange uses the primal-dual symmetry of the orthant coordinate by coordinate. Its analogue for semidefinite programs, where a switch is a change of rank, is open.
\end{enumerate}

\paragraph{Methodology.} This paper was produced with AI systems under the direction of the author. The results and their proofs were found by GPT-6.3 Astra Pro (OpenAI) in a collaboration directed through the author's account. Claude (Anthropic), used through Claude Code, posed the questions, proposed the primal-dual exchange as the way to handle errors of both signs, ran the experiments, organized independent checks of every proof by separate instances together with numerical reproductions, derived the explicit degrees and the regime limits, and wrote the text. No independent human expert has checked the proofs.

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}